\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage{booktabs,array,enumitem}
\usepackage{tcolorbox}
\tcbuselibrary{breakable}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\hypersetup{pdftitle={Doubly-Efficient 2-Server PIR with Quasi-Polylogarithmic Communication}, pdfauthor={Seyoon Ragavan}}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{remark}{Remark}{Remarks}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}
\AddToHook{env/remark/begin}{\crefalias{theorem}{remark}}

\definecolor{leangreen}{RGB}{0,110,70}
\definecolor{leanbg}{RGB}{226,242,234}
\newcommand{\leanrepo}{https://github.com/sragavan99/design-pir-quasipolylog}

\makeatletter
\newcommand{\leanentry}[5]{\@namedef{lean@entry@#1}{\@nameuse{lean@badge@#5}{#2}{#3}{#4}}}
\newcommand{\lean@arrow}{\ensuremath{\nearrow}}
\newcommand{\lean@box}[1]{\pretolerance=-1\relax\hfil\penalty5000\hfilneg\colorbox{leanbg}{\normalfont\scriptsize\ttfamily\frenchspacing\color{leangreen}#1}\hspace{0.4em}}
\newcommand{\lean@link}[2]{\href{#1}{\textcolor{leangreen}{#2~\lean@arrow}}}
\@namedef{lean@badge@full}#1#2#3{\lean@box{\lean@link{#2}{Lean:~#1}~$\cdot$~\lean@link{#3}{proof}}}
\@namedef{lean@badge@partial}#1#2#3{\lean@box{\lean@link{#2}{Lean,~partial:~#1}~$\cdot$~\lean@link{#3}{proof}}}
\@namedef{lean@badge@def}#1#2#3{\lean@box{\lean@link{#2}{Lean:~#1}}}
\newcommand{\leanextra}[4]{\@ifundefined{lean@extra@#1}{\@namedef{lean@extra@#1}{}}{}\expandafter\g@addto@macro\csname lean@extra@#1\endcsname{\lean@box{\lean@link{#3}{Lean:~#2}~$\cdot$~\lean@link{#4}{proof}}}}
\newcommand{\leanref}[1]{\ifcsname lean@entry@#1\endcsname\@nameuse{lean@entry@#1}\fi\ifcsname lean@extra@#1\endcsname\@nameuse{lean@extra@#1}\fi\ignorespaces}
\makeatother
\providecommand{\leanextra}[4]{}

\leanentry{cor:3dpf}{cor\_3dpf}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Codes.lean\#L192-L198}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/cor_3dpf.lean\#L12-L46}{full}
\leanentry{cor:3ldc}{cor\_3ldc}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Codes.lean\#L183-L190}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/cor_3ldc.lean\#L9-L65}{full}
\leanentry{cor:4dpf}{cor\_4dpf}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Codes.lean\#L125-L133}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/cor_4dpf.lean\#L11-L20}{full}
\leanentry{cor:4ldc-2step}{cor\_4ldc\_2step}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Codes.lean\#L136-L181}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/cor_4ldc_2step.lean\#L13-L66}{full}
\leanentry{cor:4ldc-doubling}{cor\_4ldc\_doubling}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Codes.lean\#L109-L123}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/cor_4ldc_doubling.lean\#L46-L132}{full}
\leanentry{cor:cds-graph}{cor\_cds\_graph}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Cds.lean\#L122-L126}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/cor_cds_graph.lean\#L7-L20}{full}
\leanentry{cor:cds-index}{cor\_cds\_index}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Cds.lean\#L91-L96}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/cor_cds_index.lean\#L10-L62}{full}
\leanentry{cor:cds-pparty}{cor\_cds\_pparty}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Cds.lean\#L108-L120}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/cor_cds_pparty.lean\#L10-L111}{full}
\leanentry{cor:cds-pred}{cor\_cds\_pred}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Cds.lean\#L98-L106}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/cor_cds_pred.lean\#L8-L62}{full}
\leanentry{cor:depir-no-prep}{cor\_depir\_no\_prep}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/DepirTime.lean\#L90-L139}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/cor_depir_no_prep.lean\#L13-L16}{full}
\leanentry{cor:finer-identity}{cor\_finer\_identity}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Finer.lean\#L155-L165}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/cor_finer_identity.lean\#L9-L58}{full}
\leanentry{cor:hd-exists}{cor\_hd\_exists}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/RowPolyMore.lean\#L197-L204}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/cor_hd_exists.lean\#L8-L33}{full}
\leanentry{cor:lagrange-tower}{cor\_lagrange\_tower}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Tower.lean\#L65-L92}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/cor_lagrange_tower.lean\#L12-L33}{full}
\leanentry{cor:lb-log-form}{cor\_lb\_log\_form}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/LowerBound.lean\#L46-L54}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/cor_lb_log_form.lean\#L8-L41}{full}
\leanentry{cor:lifted-seed}{cor\_lifted\_seed}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/DesignsMore.lean\#L45-L51}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/cor_lifted_seed.lean\#L12-L19}{full}
\leanentry{cor:loglog-query-code}{cor\_loglog\_query\_code}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Codes.lean\#L220-L229}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/cor_loglog_query_code.lean\#L9-L41}{full}
\leanentry{cor:many-party-dpf}{cor\_many\_party\_dpf}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Codes.lean\#L200-L218}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/cor_many_party_dpf.lean\#L16-L169}{full}
\leanentry{cor:probe-only}{cor\_probe\_only}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Depir.lean\#L46-L63}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/cor_probe_only.lean\#L9-L61}{full}
\leanentry{cor:s-servers-all}{cor\_s\_servers\_all}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/MultiServer.lean\#L118-L125}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/cor_s_servers_all.lean\#L18-L79}{full}
\leanentry{cor:s-servers-tradeoff}{cor\_s\_servers\_tradeoff}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/MultiServer.lean\#L105-L116}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/cor_s_servers_tradeoff.lean\#L16-L104}{full}
\leanentry{def:cds}{def\_cds\_claim}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Cds.lean\#L15-L36}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/def_cds_claim.lean\#L9-L42}{full}
\leanentry{def:product-task}{def\_product\_task\_claim}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Tasks.lean\#L12-L34}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/def_product_task_claim.lean\#L9-L77}{full}
\leanentry{def:tree-data}{def\_tree\_data\_claim}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/TPrivate.lean\#L24-L27}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/def_tree_data_claim.lean\#L5-L32}{full}
\leanentry{lem:Eh-designs}{lem\_Eh\_designs}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/MultiServer.lean\#L68-L74}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_Eh_designs.lean\#L31-L118}{full}
\leanentry{lem:adaptive-tree}{lem\_adaptive\_tree}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Finer.lean\#L24-L30}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_adaptive_tree.lean\#L8-L10}{full}
\leanentry{lem:admissible-counts}{lem\_admissible\_counts}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Finer.lean\#L49-L57}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_admissible_counts.lean\#L6-L8}{full}
\leanentry{lem:block-summary}{lem\_block\_summary}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/BlockSummary.lean\#L8-L25}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_block_summary.lean\#L7-L8}{full}
\leanentry{lem:boolean-cube}{lem\_boolean\_cube}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Designs.lean\#L15-L36}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_boolean_cube.lean\#L12-L18}{full}
\leanentry{lem:cap-steps}{lem\_cap\_steps}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Main.lean\#L81-L86}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_cap_steps.lean\#L7-L48}{full}
\leanentry{lem:chain-inv}{lem\_chain\_inv}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/RowPolyMore.lean\#L116-L133}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_chain_inv.lean\#L8-L95}{full}
\leanentry{lem:chain-x0}{lem\_chain\_x0}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/MultiServer.lean\#L76-L83}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_chain_x0.lean\#L58-L223}{full}
\leanentry{lem:char2-fields}{lem\_char2\_fields}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Prelims.lean\#L9-L38}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_char2_fields.lean\#L10-L52}{full}
\leanentry{lem:child-task}{lem\_child\_task}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/DepirTree.lean\#L105-L134}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_child_task.lean\#L6-L7}{full}
\leanentry{lem:client-time}{lem\_client\_time\_1}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/ClientTime.lean\#L11-L67}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_client_time_1.lean\#L14-L46}{full}
\leanentry{lem:code-matrix}{lem\_code\_matrix}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/RowPolyMore.lean\#L18-L23}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_code_matrix.lean\#L6-L11}{full}
\leanentry{lem:code-poly}{lem\_code\_poly}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/RowPolyMore.lean\#L9-L16}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_code_poly.lean\#L6-L11}{full}
\leanentry{lem:copies-to-row}{lem\_copies\_to\_row}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Finer.lean\#L15-L22}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_copies_to_row.lean\#L9-L12}{full}
\leanentry{lem:cost-cap}{lem\_cost\_cap}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Main.lean\#L75-L79}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_cost_cap.lean\#L9-L36}{full}
\leanentry{lem:cycle-lift}{lem\_cycle\_lift}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Designs.lean\#L92-L107}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_cycle_lift.lean\#L12-L15}{full}
\leanentry{lem:cyclic-compile}{lem\_cyclic\_compile}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Codes.lean\#L58-L83}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_cyclic_compile.lean\#L13-L28}{full}
\leanentry{lem:depir-counts}{lem\_depir\_counts}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/DepirTree.lean\#L221-L235}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_depir_counts.lean\#L166-L187}{full}
\leanentry{lem:depir-no-prep-t-time}{lem\_depir\_no\_prep\_t\_time}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/ServerTime.lean\#L113-L139}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_depir_no_prep_t_time.lean\#L32-L35}{full}
\leanentry{lem:depir-no-prep-time}{lem\_depir\_no\_prep\_time}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/ServerTime.lean\#L94-L111}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_depir_no_prep_time.lean\#L41-L66}{full}
\leanentry{lem:depir-t-time}{lem\_depir\_t\_time}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/ServerTime.lean\#L29-L58}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_depir_t_time.lean\#L18-L20}{full}
\leanentry{lem:depir-tree}{lem\_depir\_tree}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/DepirTree.lean\#L169-L219}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_depir_tree.lean\#L17-L47}{full}
\leanentry{lem:depir-two-time}{lem\_depir\_two\_time}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/ServerTime.lean\#L11-L27}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_depir_two_time.lean\#L11-L38}{full}
\leanentry{lem:diff-basic}{lem\_diff\_basic}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Designs.lean\#L38-L55}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_diff_basic.lean\#L12-L21}{partial}
\leanentry{lem:distance-matrix}{lem\_distance\_matrix}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Finer.lean\#L32-L37}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_distance_matrix.lean\#L8-L10}{full}
\leanentry{lem:doubling-compile}{lem\_doubling\_compile}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Codes.lean\#L18-L56}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_doubling_compile.lean\#L15-L43}{full}
\leanentry{lem:elementary-onesided}{lem\_elementary\_onesided}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/MultiServer.lean\#L127-L134}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_elementary_onesided.lean\#L8-L43}{full}
\leanentry{lem:exchange}{lem\_exchange}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/LowerBound.lean\#L21-L27}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_exchange.lean\#L6-L28}{full}
\leanentry{lem:finer-chain}{lem\_finer\_chain}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Finer.lean\#L107-L123}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_finer_chain.lean\#L6-L7}{full}
\leanentry{lem:finer-direction}{lem\_finer\_direction}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Finer.lean\#L71-L77}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_finer_direction.lean\#L6-L8}{full}
\leanentry{lem:finer-interp}{lem\_finer\_interp}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Finer.lean\#L146-L153}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_finer_interp.lean\#L13-L92}{full}
\leanentry{lem:finer-leaf}{lem\_finer\_leaf}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Finer.lean\#L87-L105}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_finer_leaf.lean\#L5-L5}{full}
\leanentry{lem:finer-quotient}{lem\_finer\_quotient}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Finer.lean\#L136-L144}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_finer_quotient.lean\#L9-L61}{full}
\leanentry{lem:finer-split}{lem\_finer\_split}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Finer.lean\#L79-L85}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_finer_split.lean\#L7-L9}{full}
\leanentry{lem:finer-tree}{lem\_finer\_tree}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Finer.lean\#L125-L134}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_finer_tree.lean\#L9-L42}{full}
\leanentry{lem:flag-restrict}{lem\_flag\_restrict}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/RowPolyMore.lean\#L161-L174}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_flag_restrict.lean\#L8-L92}{full}
\leanentry{lem:gap-one}{lem\_gap\_one}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Tower.lean\#L34-L49}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_gap_one.lean\#L9-L36}{full}
\leanentry{lem:general-interp}{lem\_general\_interp}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/RowPolyMore.lean\#L189-L195}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_general_interp.lean\#L8-L37}{full}
\leanentry{lem:graph-from-cds}{lem\_graph\_from\_cds}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Cds.lean\#L81-L89}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_graph_from_cds.lean\#L7-L33}{full}
\leanentry{lem:homogeneous}{lem\_homogeneous}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/MainMore.lean\#L10-L22}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_homogeneous.lean\#L10-L19}{full}
\leanentry{lem:id-to-table}{lem\_id\_to\_table}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/RowPolyMore.lean\#L61-L67}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_id_to_table.lean\#L6-L16}{full}
\leanentry{lem:interp-functional}{lem\_interp\_functional}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Truncation.lean\#L9-L21}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_interp_functional.lean\#L5-L6}{full}
\leanentry{lem:joint-mask}{lem\_joint\_mask}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/DepirTree.lean\#L68-L102}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_joint_mask.lean\#L8-L9}{full}
\leanentry{lem:layer-interp}{lem\_layer\_interp}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/RowPolyMore.lean\#L69-L79}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_layer_interp.lean\#L9-L36}{full}
\leanentry{lem:lb-choice-of-k}{lem\_lb\_choice\_of\_k}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/LowerBound.lean\#L56-L64}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_lb_choice_of_k.lean\#L7-L103}{full}
\leanentry{lem:leaf-bound}{lem\_leaf\_bound}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/RowPolyMore.lean\#L135-L145}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_leaf_bound.lean\#L9-L46}{full}
\leanentry{lem:leaf-table}{lem\_leaf\_table}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/DepirTree.lean\#L137-L167}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_leaf_table.lean\#L6-L7}{full}
\leanentry{lem:lowering-interp}{lem\_lowering\_interp}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Truncation.lean\#L23-L35}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_lowering_interp.lean\#L7-L8}{full}
\leanentry{lem:min-servers}{lem\_min\_servers}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Prelims.lean\#L40-L44}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_min_servers.lean\#L5-L39}{full}
\leanentry{lem:normalise}{lem\_normalise}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/DesignsMore.lean\#L11-L24}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_normalise.lean\#L10-L15}{full}
\leanentry{lem:one-per-row}{lem\_one\_per\_row}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/MainMore.lean\#L24-L35}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_one_per_row.lean\#L11-L13}{full}
\leanentry{lem:one-split}{lem\_one\_split}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/RowPolyMore.lean\#L105-L114}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_one_split.lean\#L8-L48}{full}
\leanentry{lem:one-step-deg}{lem\_one\_step\_deg}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/MultiServer.lean\#L11-L42}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_one_step_deg.lean\#L8-L43}{full}
\leanentry{lem:onesided-chain}{lem\_onesided\_chain}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/MultiServer.lean\#L143-L149}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_onesided_chain.lean\#L85-L99}{full}
\leanentry{lem:pass}{lem\_pass}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Main.lean\#L59-L73}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_pass.lean\#L13-L114}{full}
\leanentry{lem:pass-count}{lem\_pass\_count}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Main.lean\#L88-L107}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_pass_count.lean\#L10-L17}{full}
\leanentry{lem:preprocess-time}{lem\_preprocess\_time}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/ServerTime.lean\#L60-L92}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_preprocess_time.lean\#L9-L11}{full}
\leanentry{lem:private-product}{lem\_private\_product}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Cds.lean\#L54-L57}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_private_product.lean\#L7-L8}{full}
\leanentry{lem:quotient-step}{lem\_quotient\_step}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/RowPolyMore.lean\#L176-L187}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_quotient_step.lean\#L6-L32}{full}
\leanentry{lem:rep-ordering}{lem\_rep\_ordering}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/DepirTree.lean\#L11-L33}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_rep_ordering.lean\#L8-L16}{full}
\leanentry{lem:rotation}{lem\_rotation}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Main.lean\#L116-L125}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_rotation.lean\#L10-L14}{full}
\leanentry{lem:row-forms}{lem\_row\_forms}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Tower.lean\#L11-L32}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_row_forms.lean\#L8-L32}{full}
\leanentry{lem:sched-degree}{lem\_sched\_degree}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Main.lean\#L109-L114}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_sched_degree.lean\#L10-L33}{full}
\leanentry{lem:schedule-designs}{lem\_schedule\_designs}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Main.lean\#L127-L137}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_schedule_designs.lean\#L9-L21}{full}
\leanentry{lem:seed-design}{lem\_seed\_design}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Designs.lean\#L83-L90}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_seed_design.lean\#L9-L27}{full}
\leanentry{lem:shell}{lem\_shell}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Finer.lean\#L59-L69}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_shell.lean\#L6-L8}{full}
\leanentry{lem:shift-identity}{lem\_shift\_identity}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/DesignsMore.lean\#L26-L43}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_shift_identity.lean\#L8-L15}{full}
\leanentry{lem:small-rows}{lem\_small\_rows}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Finer.lean\#L39-L47}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_small_rows.lean\#L13-L34}{full}
\leanentry{lem:smooth-code-compile}{lem\_smooth\_code\_compile}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Codes.lean\#L86-L107}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_smooth_code_compile.lean\#L7-L11}{full}
\leanentry{lem:split-arith}{lem\_split\_arith}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/RowPolyMore.lean\#L81-L91}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_split_arith.lean\#L6-L20}{full}
\leanentry{lem:split-direction}{lem\_split\_direction}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/RowPolyMore.lean\#L93-L103}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_split_direction.lean\#L8-L29}{full}
\leanentry{lem:split-tree}{lem\_split\_tree}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/RowPolyMore.lean\#L147-L159}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_split_tree.lean\#L12-L66}{full}
\leanentry{lem:stage-expansion}{lem\_stage\_expansion}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Truncation.lean\#L37-L50}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_stage_expansion.lean\#L9-L10}{full}
\leanentry{lem:stage-level-data}{lem\_stage\_level\_data}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/TPrivate.lean\#L51-L66}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_stage_level_data.lean\#L11-L14}{full}
\leanentry{lem:subtree-scheme}{lem\_subtree\_scheme}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/DepirTree.lean\#L36-L65}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_subtree_scheme.lean\#L9-L15}{full}
\leanentry{lem:tabulate}{lem\_tabulate}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/TimeTables.lean\#L10-L22}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_tabulate.lean\#L6-L6}{full}
\leanentry{lem:tabulated-answer}{lem\_tabulated\_answer}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/BlockSummary.lean\#L28-L46}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_tabulated_answer.lean\#L5-L6}{full}
\leanentry{lem:tower}{lem\_tower}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Tower.lean\#L51-L63}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_tower.lean\#L14-L54}{full}
\leanentry{lem:transcendence-bound}{lem\_transcendence\_bound}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/LowerBound.lean\#L29-L44}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_transcendence_bound.lean\#L131-L152}{full}
\leanentry{lem:tree-arrays}{lem\_tree\_arrays}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/TimeTables.lean\#L25-L34}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_tree_arrays.lean\#L5-L5}{full}
\leanentry{lem:two-children}{lem\_two\_children}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Truncation.lean\#L52-L75}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_two_children.lean\#L7-L8}{full}
\leanentry{lem:unit-linearize}{lem\_unit\_linearize}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/LowerBound.lean\#L12-L19}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_unit_linearize.lean\#L5-L25}{full}
\leanentry{lem:word-weights}{lem\_word\_weights}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/RowPolyMore.lean\#L48-L59}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_word_weights.lean\#L8-L24}{full}
\leanentry{lem:words-parity}{lem\_words\_parity}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/RowPolyMore.lean\#L25-L35}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_words_parity.lean\#L8-L21}{full}
\leanentry{prop:binary-recursion}{prop\_binary\_recursion}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/MultiServer.lean\#L44-L66}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/prop_binary_recursion.lean\#L67-L165}{full}
\leanentry{prop:fork}{prop\_fork}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/TPrivate.lean\#L7-L22}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/prop_fork.lean\#L8-L11}{full}
\leanentry{prop:general-schedule}{prop\_general\_schedule}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Main.lean\#L139-L148}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/prop_general_schedule.lean\#L13-L88}{full}
\leanentry{prop:lifted-sqrt}{prop\_lifted\_sqrt}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/DesignsMore.lean\#L53-L77}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/prop_lifted_sqrt.lean\#L27-L51}{full}
\leanentry{prop:lowering}{prop\_lowering}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Main.lean\#L41-L57}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/prop_lowering.lean\#L85-L116}{full}
\leanentry{prop:onesided-78}{prop\_onesided\_78}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/MultiServer.lean\#L136-L141}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/prop_onesided_78.lean\#L8-L12}{full}
\leanentry{prop:table-to-row}{prop\_table\_to\_row}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/RowPolyMore.lean\#L37-L46}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/prop_table_to_row.lean\#L6-L10}{full}
\leanentry{prop:tree-scheme}{prop\_tree\_scheme}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/TPrivate.lean\#L29-L49}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/prop_tree_scheme.lean\#L8-L9}{full}
\leanentry{prop:truncation}{prop\_truncation}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Truncation.lean\#L77-L98}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/prop_truncation.lean\#L7-L8}{full}
\leanentry{thm:cds-2party}{thm\_cds\_2party}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Cds.lean\#L39-L52}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/thm_cds_2party.lean\#L7-L12}{full}
\leanentry{thm:cds-split}{thm\_cds\_split}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Cds.lean\#L60-L79}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/thm_cds_split.lean\#L7-L13}{full}
\leanentry{thm:depir-t}{thm\_depir\_t}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/DepirTime.lean\#L38-L63}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/thm_depir_t.lean\#L19-L20}{full}
\leanentry{thm:depir-two}{thm\_depir\_two}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/DepirTime.lean\#L12-L36}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/thm_depir_two.lean\#L12-L16}{full}
\leanentry{thm:design-to-pir}{thm\_design\_to\_pir}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Designs.lean\#L57-L81}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/thm_design_to_pir.lean\#L7-L13}{full}
\leanentry{thm:intro-depir}{thm\_intro\_depir}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/DepirTime.lean\#L65-L88}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/thm_intro_depir.lean\#L7-L17}{full}
\leanentry{thm:intro-main}{thm\_intro\_main}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Intro.lean\#L12-L21}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/thm_intro_main.lean\#L6-L6}{full}
\leanentry{thm:linear-lb}{thm\_linear\_lb}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/LowerBound.lean\#L66-L119}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/thm_linear_lb.lean\#L5-L30}{full}
\leanentry{thm:loglog-servers}{thm\_loglog\_servers}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/MultiServer.lean\#L151-L168}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/thm_loglog_servers.lean\#L8-L25}{full}
\leanentry{thm:main}{thm\_main}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Main.lean\#L158-L168}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/thm_main.lean\#L11-L36}{full}
\leanentry{thm:main-design}{thm\_main\_design}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Main.lean\#L150-L156}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/thm_main_design.lean\#L8-L30}{full}
\leanentry{thm:main-sharp}{thm\_main\_sharp}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Finer.lean\#L167-L175}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/thm_main_sharp.lean\#L13-L40}{full}
\leanentry{thm:row-barrier}{thm\_row\_barrier}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/MainMore.lean\#L37-L58}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/thm_row_barrier.lean\#L12-L44}{full}
\leanentry{thm:row-poly}{thm\_row\_poly}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Main.lean\#L35-L39}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/thm_row_poly.lean\#L43-L53}{full}
\leanentry{thm:row-poly-finer}{thm\_row\_poly\_finer}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Finer.lean\#L11-L13}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/thm_row_poly_finer.lean\#L37-L88}{full}
\leanentry{thm:s-servers}{thm\_s\_servers}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/MultiServer.lean\#L85-L103}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/thm_s_servers.lean\#L11-L102}{full}
\leanentry{thm:stages}{thm\_stages}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/MainMore.lean\#L60-L68}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/thm_stages.lean\#L13-L27}{full}
\leanentry{thm:t-private}{thm\_t\_private}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/TPrivate.lean\#L68-L90}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/thm_t_private.lean\#L12-L97}{full}
\leanentry{def:admissible}{is\_finer\_admissible}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Defs/Finer.lean\#L32-L48}{}{def}
\leanentry{def:design}{IsDesign}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Defs/Designs.lean\#L112-L115}{}{def}
\leanentry{def:dpf}{DPF}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Defs/Codes.lean\#L40-L83}{}{def}
\leanentry{def:dual-flag}{DualFlag}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Defs/RowPolyMore.lean\#L109-L216}{}{def}
\leanentry{def:function-class}{PointFunction}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Defs/RowPolyMore.lean\#L36-L72}{}{def}
\leanentry{def:hd-identity}{is\_interpolation\_identity}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Defs/RowPolyMore.lean\#L74-L88}{}{def}
\leanentry{def:hdm-table}{is\_word\_family}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Defs/RowPolyMore.lean\#L10-L31}{}{def}
\leanentry{def:lagrange-tower}{lagrangeTowerWith}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Defs/TowerWithGenerators.lean\#L82-L110}{}{def}
\leanentry{def:lb-model}{LowerBoundScheme}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Defs/LowerBound.lean\#L17-L89}{}{def}
\leanentry{def:ldc}{XorDecoder}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Defs/Codes.lean\#L11-L36}{}{def}
\leanentry{def:onesided}{IsOneSidedStep}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Defs/MultiServer.lean\#L48-L58}{}{def}
\leanentry{def:pir}{Scheme}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Defs/Schemes.lean\#L34-L56}{}{def}
\leanentry{def:private-product}{PrivateProductProtocol}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Defs/Cds.lean\#L88-L133}{}{def}
\leanentry{def:raw-probe}{ReadsOnly}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Defs/Probes.lean\#L42-L46}{}{def}
\leanentry{def:row-poly}{IsRowPoly}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Defs/RowPoly.lean\#L23-L29}{}{def}
\leanentry{def:schedule}{stageCap}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Defs/Schedule.lean\#L68-L105}{}{def}
\leanentry{def:slope}{RowPolySlope}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Defs/RowPoly.lean\#L36-L44}{}{def}
\leanentry{def:ss}{ForbiddenGraphSS}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Defs/Cds.lean\#L137-L177}{}{def}
\leanentry{def:word-ram}{WordRAM.RunsWithinAddressBound}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Defs/AddressBoundedRAM.lean\#L39-L131}{}{def}
\leanentry{def:xor-probe}{ReadsWithXor}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Defs/Probes.lean\#L48-L77}{}{def}
\leanextra{thm:design-to-pir}{thm\_design\_to\_pir\_1}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Tasks.lean\#L37-L52}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/thm_design_to_pir_1.lean\#L6-L12}
\leanextra{thm:design-to-pir}{thm\_design\_to\_pir\_2}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/Tasks.lean\#L54-L72}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/thm_design_to_pir_2.lean\#L6-L9}
\leanextra{lem:client-time}{lem\_client\_time\_2}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Statements/ClientTime.lean\#L38-L67}{https://github.com/sragavan99/design-pir-quasipolylog/blob/6203cfaf4395ca8766fccf9d39d126dfcd861de9/DesignPIR/Proofs/lem_client_time_2.lean\#L33-L35}

\newcommand{\F}{\mathbb{F}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cC}{\mathcal{C}}

\newcommand{\cF}{\mathcal{F}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cU}{\mathcal{U}}

\newcommand{\cX}{\mathcal{X}}
\newcommand{\As}{\mathcal{A}^*}
\newcommand{\Us}{\mathcal{U}^*}
\newcommand{\DB}{\mathsf{DB}}
\newcommand{\bl}{\bm{\lambda}}
\newcommand{\bd}{\bm{\delta}}
\newcommand{\by}{\mathbf{y}}
\newcommand{\ba}{\mathbf{a}}
\newcommand{\bu}{\mathbf{u}}
\newcommand{\bs}{\mathbf{s}}
\newcommand{\bb}{\mathbf{b}}
\newcommand{\bv}{\mathbf{v}}
\newcommand{\bx}{\mathbf{x}}
\newcommand{\bz}{\mathbf{z}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cost}{\mathrm{cost}}
\newcommand{\wt}{\mathrm{wt}}
\newcommand{\Query}{\mathsf{Query}}
\newcommand{\Answer}{\mathsf{Answer}}
\newcommand{\Reconstruct}{\mathsf{Reconstruct}}
\newcommand{\Preprocess}{\mathsf{Preprocess}}
\newcommand{\st}{\mathsf{st}}
\newcommand{\qu}{\mathsf{qu}}
\newcommand{\ans}{\mathsf{ans}}
\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\Ans}{Ans}
\DeclareMathOperator{\sel}{sel}
\DeclareMathOperator{\Enc}{Enc}
\DeclareMathOperator{\Addr}{Addr}
\DeclareMathOperator{\Eval}{Eval}
\DeclareMathOperator{\Gen}{Gen}
\DeclareMathOperator{\INDEX}{INDEX}
\DeclareMathOperator{\aug}{aug}

\title{Doubly-Efficient 2-Server PIR\\with Quasi-Polylogarithmic Communication}
\author{Seyoon Ragavan\\MIT\\\href{mailto:sragavan@mit.edu}{\texttt{sragavan@mit.edu}}}
\date{\today}

\begin{document}
\pagenumbering{roman}
\maketitle

\begin{abstract}
We give a two-server private information retrieval (PIR) scheme for $n$-bit databases with communication $2^{O((\log\log n)^2)} = (\log n)^{O(\log\log n)}$, improving the bound $2^{O(\sqrt{\log n\log\log n})}$ of Dvir and Gopi (J.~ACM 2016). Previous constructions had communication $2^{(\log n)^{\Omega(1)}}$, even for a larger constant number of servers. Our construction works entirely over $\F_2$, using polynomials that satisfy a certain algebraic identity. This departs from the matching-vector framework that powered prior constructions with $n^{o(1)}$ communication in the few-server regime, as well as the Reed--Muller framework that was the state of the art in the many-server regime. This new framework for PIR also yields all of the following:

\begin{itemize}
\item Doubly-efficient two-server PIR with slightly worse communication $2^{O((\log \log n)^3)}$: for any $\varepsilon > 0$, there is a polynomial-time preprocessing procedure after which each server answers in time $O(n^\varepsilon)$. The client's runtime is $2^{O((\log \log n)^3)}$. The previous two-server constructions by Beimel, Ishai, and Malkin (CRYPTO 2000) and Henzinger and Ragavan (EUROCRYPT 2026) only attained $O(n^\varepsilon)$ time for $\varepsilon > 1/2$, and the communication also grew as $O(n^\varepsilon)$. Our result is asymptotic: the polynomial that bounds the preprocessing has galactic degree.
\item PIR with $\operatorname{poly}(\log n)$ communication and $O(\log \log n)$ servers. Previous constructions attaining the same communication used the Reed--Muller framework and required $\Theta(\log n/\log \log n)$ servers.
\item $t$-private PIR with $t+1$ servers and communication $2^{\operatorname{poly}(\log \log n)}$ for every constant $t$, by adapting the compiler of Barkol, Ishai, and Weinreb (Algorithmica 2010). Previously, $t$-privacy with any subpolynomial communication was only known for $2^t$ or more servers.
\item Perfectly secure 3-party distributed point functions on $[n]$ with outputs in $\F_2$ and keys of length $2^{\operatorname{poly}(\log \log n)}$, via a standard compiler applied to our 2-private 3-server PIR protocol. The previous construction by Boyle, Gilboa, Ishai, and Kolobov (ITC 2022) had key length $2^{O(\sqrt{\log n \log \log n})}$ and attained only statistical security.
\end{itemize}

Finally, we prove a new lower bound via a polynomial-method argument: every perfectly private two-server scheme whose client reconstructs linearly over a finite field communicates $\Omega(\log^2 n/\log\log n)$ bits. The two-server constructions in this work and prior works (that we are aware of) attaining $n^{o(1)}$ communication are in scope, as they use linear reconstruction. In this linear-reconstruction setting, the best lower bound previously known was $(6-o(1))\log n$, which holds for every two-server scheme (Lee 2026); whether $O(\log n)$ communication can be ruled out was open even for linear schemes over $\F_2$ (Applebaum, Ishai, and Shechter, CRYPTO 2026).
\end{abstract}

\newpage
% Statement on AI Use: own page after the abstract, roman page number,
% unnumbered entry in the table of contents.
\phantomsection
\section*{Statement on AI Use}
\addcontentsline{toc}{section}{Statement on AI Use}

The results in this paper were found, proved and written up with extensive use of AI models, and most of the mathematics came from them. This statement describes how the work was done and how its claims were checked. The author is responsible for the paper, including any errors.

\paragraph{Digestion and exposition.}
Over the next two months, until February 2027, the author will check the paper in full and improve its exposition. Then, depending on interest, the author will give virtual talks explaining the paper; they will be recorded and posted publicly on YouTube.

\paragraph{Research.}
The research ran from 20 November to 9 December 2026, in a shared repository. The author chose the problem and the targets, posed the questions behind several of the results (privacy against $t$ servers with $t+1$ servers, composing schemes across servers in the style of Kushilevitz and Ostrovsky, and aiming for polylogarithmic communication), and decided which lines of work to pursue. Models acting as research managers kept a registry of about 160 work packages, wrote briefs, read the results and prepared them for checking. The constructions came from long autonomous runs of other models, about a hundred in all, which read the repository and delivered their results for the author to merge. Within the first week, these runs found designs that gave communication $2^{O(\sqrt{\log n\log\log n})}$, the order of the bound of Dvir and Gopi, with a smaller constant in the exponent. Pushing this line further, the author hoped for $2^{O(\sqrt{\log n})}$. To the author's surprise, a run at the start of December found the lowering step, which gave $2^{O((\log\log n)^3)}$, and within two days the row polynomials brought this to $2^{O((\log\log n)^2)}$. Every step of the two-server construction (the cycle lift, the lowering step, the row polynomials and the improved constant) came from such runs, as did the one-sided steps and the lower bound. A research manager proved the results with more servers (\Cref{sec:multiserver}) after a question from the author.

\paragraph{Models.}
The constructions and proofs came mainly from GPT-6 Astra and GPT-6.2 Astra; GPT-6.2 Astra found the row polynomials of \Cref{sec:rowpoly} and the schedule behind the constant of \Cref{thm:intro-main}. GPT-5.6 Sol and GPT-6 Astra audited results, and GPT-6.1 Sol checked their novelty against the literature. Claude Opus 5.5 and Claude Fable 5.2 served as research managers, and Claude Fable 5.2 also carried out further exploratory runs. Gemini Carbon and Gemini Neon were used for discussion and for proposals, none of which led to results in this paper. Claude Opus 5.5 and GPT-6.2 Sol formalised the paper in Lean.

\paragraph{Checking.}
Before a result was accepted, a model without access to the project's discussions checked a frozen write-up of it and gave a verdict on each step; there were 20 such audits, and repaired results were audited again. Results from the first weeks of the project were also formalised in Lean~4. The author has not yet checked the proofs line by line. Until then, the correctness of this paper rests on these audits and on its formalisation in Lean at \url{\leanrepo}, which covers almost all its results (\Cref{sec:organization}).

\paragraph{Writing.}
This paper was drafted by Claude Opus 5.5 and Gemini Carbon from the checked write-ups, under a writing workflow that the author set up, and its citations were checked against the sources. The author decided its scope, structure, notation and presentation, and every point raised in review. Access to the models was funded as described in the acknowledgements.

\newpage
\setcounter{tocdepth}{2}
\tableofcontents
\newpage
\pagenumbering{arabic}

\section{Introduction}\label{sec:intro}

In private information retrieval (PIR)~\cite{CGKS95,CGKS98}, a client wants to read the bit $\DB_i$ of a database $\DB \in \{0,1\}^n$ without revealing the index $i$. If a single server holds the database and privacy must hold against an unbounded server, the server has to send essentially all $n$ bits~\cite{CGKS98}. Chor, Goldreich, Kushilevitz, and Sudan showed that two servers can do much better. Each server holds a copy of $\DB$, and the two do not communicate. The client sends one query to each server and receives one answer from each; it must recover $\DB_i$ from the two answers, while each query on its own is distributed independently of $i$. The cost of a scheme is its communication: the total number of bits sent and received.

Their two-server scheme sends $O(n^{1/3})$ bits~\cite{CGKS98}. The next improvement for two servers came from matching-vector families. Building on the three-server schemes of Yekhanin~\cite{Yek08} and Efremenko~\cite{Efr12}, Dvir and Gopi~\cite{DG16} gave a two-server scheme with $2^{O(\sqrt{\log n \log\log n})}$ bits of communication, the best two-server bound before this paper. With more servers, matching vectors combined with derivatives give $2^{\tilde O((\log n)^{1/3})}$ for three servers~\cite{GKS25}, and sparser decoding polynomials give $2^{\tilde O((\log n)^{1/s})}$ for $s$ servers, for every constant $s$, under a number-theoretic conjecture that is verified for $s \le 15$~\cite{GR26}. The best lower bound for two servers is $(6 - o(1))\log n$~\cite{Lee26}; here and throughout, logarithms are base~$2$.

Our main result is a two-server scheme whose communication is quasi-polylogarithmic in $n$.

\begin{theorem}[Two-server PIR; \Cref{thm:main-sharp}]\label{thm:intro-main}\leanref{thm:intro-main}
For all sufficiently large $n$ there is a correct and private one-round two-server PIR scheme for $n$ records with total communication at most
\[
  2^{(c^* + o(1))(\log\log n)^2} = (\log n)^{O(\log\log n)},
\]
where $c^* < 3.777$ is the explicit constant of \Cref{thm:main-sharp}.
\end{theorem}

Each server's answer is $\F_2$-linear in the database, and the client recovers $\DB_i$ as an $\F_2$-linear function of the two answers. We bound the running times of the client and the servers only for a second instantiation of the construction, the doubly-efficient one of \Cref{sec:intro-depir}. \Cref{thm:intro-main} is formalised in Lean, as are almost all the other results of this paper (\Cref{sec:organization}).

Every earlier scheme with a constant number of servers and subpolynomial communication that we are aware of is built on matching-vector families, over composite moduli~\cite{Gro00,DGY11} or, if there are infinitely many Mersenne primes, over a Mersenne prime~\cite{Yek08}. These schemes mix two characteristics: the client hides its query by a shift in a group $\Z_m^h$ (for two servers, $m = 6$), and the servers answer over a field whose characteristic is coprime to a factor of~$m$. Efremenko~\cite{Efr12rep} pointed to modular representations, in which the characteristic of the field divides the order of the group, as a promising direction for improving locally decodable codes. Our scheme works over $\F_2$ alone: its queries are tables of bits, the client hides them by adding a vector over $\F_2$, and the answers are sums of products of table entries over $\F_2$. Extension fields of $\F_2$ appear in the analysis, but not in the scheme.

\subsection{Doubly-efficient PIR}\label{sec:intro-depir}

Without preprocessing, the servers together must read $n$ bits in expectation for every query~\cite{BIM00}. In PIR with preprocessing~\cite{BIM00}, each server first stores a string computed from the database alone, and then answers each query in sublinear time; in the multi-server setting this is also called doubly-efficient PIR~\cite{GLM25,HR26b}. In the earlier information-theoretic schemes of this kind with polynomial storage and a constant number of servers, the communication is a power of~$n$, and in most of them each server sends the bits it reads~\cite{BIM00,GLM25,HR26a,HR26b}.

Our construction has a doubly-efficient instantiation, in which every lowering step is of the simplest kind (\Cref{sec:intro-approach}).

\begin{theorem}[Two-server doubly-efficient PIR; \Cref{thm:depir-two}]\label{thm:intro-depir}\leanref{thm:intro-depir}
For every $0 < \varepsilon \le 1$ there is an exponent $\alpha(\varepsilon) = 2^{O(\log^3(2/\varepsilon))}$ such that for all sufficiently large $n$ there is a correct and private one-round two-server PIR scheme for $n$ records with total communication $2^{O((\log\log n)^3)}$ and the following running times on a word RAM with words of $O_\varepsilon(\log n)$ bits (\Cref{def:word-ram}). Each server preprocesses the database, in time $O_\varepsilon(n^{\alpha(\varepsilon)}\log n)$, into a string of $O_\varepsilon(n^{\alpha(\varepsilon)})$ bits, and then answers each query in time $O_\varepsilon(n^\varepsilon)$. The client runs in time $2^{O((\log\log n)^3)}$. The constants in the two bounds $2^{O((\log\log n)^3)}$ do not depend on $\varepsilon$.
\end{theorem}

To our knowledge, \Cref{thm:intro-depir} and its $t$-private version (\Cref{thm:depir-t}) give the first information-theoretic schemes with a constant number of servers, polynomial storage, and server time $n^{1-\Omega(1)}$ whose communication is $n^{o(1)}$; such schemes were asked for by Henzinger and Ragavan~\cite[full version, Section~7]{HR26a}. \Cref{thm:intro-main,thm:intro-depir} are asymptotic, and the concrete costs of our constructions are galactic. The exponent $\alpha(\varepsilon)$ is very large: for $\varepsilon = 1$, the proof gives $\alpha(1)$ just below $2^{1464}$ (\Cref{rem:alpha-one}). The communication bounds also take effect only for very large databases. Ignoring lower-order terms, the communication of \Cref{thm:intro-depir} is below $n$ bits only for $n$ beyond about $2^{256}$, and the bound of \Cref{thm:intro-main} is below the $O(n^{1/3})$ bits of~\cite{CGKS98} only for $n$ beyond about $2^{1180}$ (\Cref{rem:concrete-costs}). A server that has not preprocessed the database can instead compute, for each query, just the stored bits it would read. This gives two-server PIR without preprocessing in which the communication is $2^{O((\log\log n)^3)}$ and, for every fixed $\varepsilon > 0$, the servers run in time $O(n^{1+\varepsilon})$ (\Cref{cor:depir-no-prep}). By the bound of~\cite{BIM00} above, this server time is optimal up to a factor $n^\varepsilon$.

\subsection{Further results}\label{sec:results}

The same construction gives the following schemes; we also prove a lower bound for schemes with linear reconstruction. \Cref{tab:summary} compares them with earlier work. Unless stated otherwise, every scheme has one round, perfect information-theoretic privacy, and exact reconstruction.

\paragraph{More servers (\Cref{sec:multiserver}).}
In our two-server schemes, the bit that a server would contribute if it knew the target is a polynomial of low degree in the bits of the target. Instead of sending its coefficients, the server can let two further servers retrieve its value at the target, in the spirit of Kushilevitz--Ostrovsky recursion~\cite{KO97}. This gives $s$-server schemes with communication $2^{O((\log\log n)^2/\log s)}$ for every $2 \le s \le \log n$ (\Cref{cor:s-servers-all}). With steps that treat the two servers differently, and query tables indexed by at most two bits of the record index, $O(\log\log n)$ servers suffice for communication $O(\log^2 n\,(\log\log n)^2)$ with one-bit answers (\Cref{thm:loglog-servers}). The fewest servers previously known to give polylogarithmic communication were $\Theta(\log n/\log\log n)$~\cite{CGKS95,WY05}.

\paragraph{Privacy against $t$ servers (\Cref{sec:t-private}).}
A scheme is $t$-private if any $t$ servers together learn nothing about $i$; this needs at least $t + 1$ servers for sublinear communication. Running our construction at the nodes of the server tree of Barkol, Ishai, and Weinreb~\cite{BIW10} gives, for every $t \ge 1$, a $t$-private scheme with $t + 1$ servers and communication $2^{O_t((\log\log n)^{r+1})}$, where $r = \lceil \log(t+1) \rceil$ (\Cref{thm:t-private}). To our knowledge, these are the first $t$-private schemes with $t + 1$ servers and communication $o(\sqrt n)$ for any $t \ge 2$ (see \Cref{sec:concurrent} for concurrent work); Zhang~\cite{Zha25} and Applebaum and Shechter~\cite{AS26} note that $o(\sqrt n)$ was open, and the best bound was $O(\sqrt n)$~\cite[Corollary~6.2]{BIK05}. The preprocessing behind \Cref{thm:intro-depir} also works at every node of the server tree: with $t + 1$ servers, it gives $t$-private doubly-efficient PIR with polynomial storage and preprocessing time, server time $O_{t,\varepsilon}(n^\varepsilon)$, and communication $2^{O_{t,\varepsilon}((\log\log n)^{2r+1})}$ (\Cref{thm:depir-t}).

\paragraph{Codes, distributed point functions, and secret sharing (\Cref{sec:compiled}).}
Since our answers and reconstruction are $\F_2$-linear, known compilers turn the schemes into other objects:
\begin{itemize}[leftmargin=2em]
  \item binary, linear, perfectly smooth $4$-query locally decodable codes (LDCs) of length $N$ with $\log N = 2^{O((\log\log n)^2)}$, and perfectly secure $4$-party distributed point functions (DPFs) over $\F_2$ with keys of that many bits (\Cref{cor:4ldc-doubling,cor:4dpf});
  \item the same for $3$ queries and $3$ parties at $2^{O((\log\log n)^3)}$, by applying the cyclic layout of Boyle, Gilboa, Ishai, and Kolobov~\cite{BGIK22} to our $2$-private three-server scheme (\Cref{lem:cyclic-compile,cor:3ldc,cor:3dpf}); for output groups $\F_2^\ell$, this answers their question whether a perfectly secure $3$-party DPF with keys of $n^{o(1)}$ bits exists~\cite{BGIK22} (see also~\cite{BGIS26});
  \item conditional disclosure of secrets (CDS) for the index function on $n$ inputs with communication $2^{O((\log\log n)^2)}$, for every predicate on $v$-bit inputs with $v^{O(\log v)}$ bits, and secret sharing for forbidden graphs on $v$ vertices with shares of $2^{O((\log\log v)^2)}$ bits (\Cref{cor:cds-index,cor:cds-pred,cor:cds-graph}), through the compiler of Liu, Vaikuntanathan, and Wee~\cite{LVW17,LVW18}.
\end{itemize}
Before this paper, the shortest $3$-query codes were Efremenko's binary codes~\cite{Efr12} and their successors, with $\log N = 2^{O(\sqrt{\log n\log\log n})}$; these are smooth but not perfectly smooth, and the best binary, perfectly smooth $3$-query codes decoded by XOR had $\log N = O(\sqrt n)$~\cite[Theorem~6.8]{BIK05}. Concurrent and later work gives shorter $3$-query codes (\Cref{sec:concurrent}).

\paragraph{A lower bound (\Cref{sec:lowerbound}).}
Every scheme above reconstructs linearly. We show that every one-round, perfectly private, exact two-server scheme whose client reconstructs by a linear function of the two answers over some finite field communicates $\Omega(\log^2 n/\log\log n)$ bits (\Cref{thm:linear-lb}). The servers may compute anything, and the coefficients of the linear function may depend on the target and on all of the client's randomness. This answers, for perfectly private schemes with exact reconstruction, a question of Applebaum, Ishai, and Shechter~\cite[Section~1.1.3]{AIS26}, who note that it remains open whether two-server linear PIR over $\F_2$ with $O(\log n)$ communication can be ruled out. The proof is a short algebraic argument about the transcendence degree of a field generated by few elements determined by one server's query. It extends to schemes in which one server is unrestricted and the other's answers depend on few linear functions of the database (\Cref{rem:asymmetric-lb}).

\begin{table}[!htbp]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.9cm}>{\raggedright\arraybackslash}p{3.7cm}>{\raggedright\arraybackslash}p{3.4cm}>{\raggedright\arraybackslash}p{5.0cm}@{}}
\toprule
Setting & Earlier work & This paper & Concurrent and later work \\
\midrule
Two servers & $2^{O(\sqrt{\log n\log\log n})}$~\cite{DG16} & $2^{O((\log\log n)^2)}$ & $2^{O((\log\log n)^2)}$, polynomial-time servers~\cite{BPP26}; every finite field, arithmetic model, error at most $2^{-n}$~\cite{WanArith26}; servers in time $n^{1+o(1)}$ without preprocessing~\cite{ZysMulti26} \\
$s$ servers, $2 \le s \le \log n$ & $2^{\tilde O((\log n)^{1/3})}$ for $s = 3$~\cite{GKS25}; $2^{\tilde O((\log n)^{1/s})}$ for constant $s$, under a number-theoretic conjecture verified for $s \le 15$~\cite{GR26} & $2^{O((\log\log n)^2/\log s)}$ & --- \\
Polylogarithmic communication & $\Theta(\log n/\log\log n)$ servers~\cite{CGKS95,WY05} & $O(\log\log n)$ servers & --- \\
$t$-private, $t+1$ servers ($t \ge 2$) & $O(\sqrt n)$~\cite{BIK05} & $2^{O_t((\log\log n)^{r+1})}$ & $2^{O(\sqrt{\log n\log\log n})}$ for every fixed $t$~\cite{AHY26}; $2^{O_t((\log\log n)^2)}$~\cite{ZysMulti26} \\
Doubly-efficient, two servers & $n^{\Omega(1)}$~\cite{BIM00,GLM25,HR26a,HR26b} & $2^{O((\log\log n)^3)}$ & $2^{O((\log\log n)^2)}$, any fixed number of servers, private against all but one~\cite{ZysDEPIR26} \\
Smooth binary LDCs: $\log N$ & $3$ queries: $2^{O(\sqrt{\log n\log\log n})}$~\cite{Efr12} & $4$ queries: $2^{O((\log\log n)^2)}$\newline $3$ queries: $2^{O((\log\log n)^3)}$ & $3$ queries: $2^{O((\log\log n)^2)}$~\cite{BPP26,Bha26} \\
Perfectly secure DPFs: key length & $3$ parties: $O(\sqrt n)$~\cite{BIK05,BGIK22}\newline $4$ parties: $2^{O(\sqrt{\log n\log\log n})}$~\cite[Theorem~6]{LKZ25} & $4$ parties: $2^{O((\log\log n)^2)}$\newline $3$ parties: $2^{O((\log\log n)^3)}$ & $3$ parties: $2^{O((\log\log n)^2)}$~\cite{BPP26,Bha26,ZysMulti26} \\
CDS for the index function & $2^{O(\sqrt{\log n\log\log n})}$~\cite{LVW17} & $2^{O((\log\log n)^2)}$ & --- \\
CDS for every predicate on $v$-bit inputs & $2^{O(\sqrt{v\log v})}$~\cite{LVW17} & $v^{O(\log v)}$ & $v^{O(\log v)}$~\cite{BPP26}; $\operatorname{poly}(v)$~\cite{BVL26,Yue26} \\
Lower bound, linear reconstruction over a finite field & $(6 - o(1))\log n$, any scheme~\cite{Lee26} & $\Omega(\log^2 n/\log\log n)$ & extended to arithmetic schemes without error or division~\cite{WanArith26} \\
\bottomrule
\end{tabular}
\caption{Main results, with the closest earlier communication bounds we are aware of and concurrent and later work. The last column lists concurrent work~\cite{AHY26,BPP26,Yue26} and later work~\cite{Bha26,BVL26,WanArith26,WanDesigns26,ZysDEPIR26,ZysMulti26}, discussed in \Cref{sec:concurrent}. Here $n$ is the number of database bits (the domain size for DPFs and the index function), $v$ is the input length of a predicate, $r = \lceil\log(t+1)\rceil$, and $N$ is the length of a locally decodable code (LDC). All schemes have perfect privacy and exact reconstruction, except where the table says otherwise. In the doubly-efficient row, each server computes $\operatorname{poly}(n)$ bits from the database alone, in time $\operatorname{poly}(n)$, where the polynomial has very high degree, and then answers each query in time $O(n^\varepsilon)$, for any fixed $\varepsilon > 0$; the client runs in time $2^{O((\log\log n)^3)}$.}
\label{tab:summary}
\end{table}

\subsection{Our approach}\label{sec:intro-approach}

Our schemes are described by polynomial identities over $\F_2$, which we call designs. We first define designs and their schemes, then the two operations that build them, and finally the doubly-efficient instantiation; \Cref{sec:overview} gives more detail.

\paragraph{Designs.}
Write each record index as a binary word $z \in \{0,1\}^w$ with $w = \lceil \log n \rceil$, and the target as $i \in \{0,1\}^w$. For a record $z$, let the \emph{agreement vector} $\bl(z) \in \{0,1\}^w$ mark where $z$ agrees with the target: $\lambda_p(z) = 1$ exactly when $z_p = i_p$. The target is the only record with $\lambda_1 \cdots \lambda_w = 1$. For a set $\bu \subseteq [w]$ of positions, $z_\bu$ denotes the restriction of $z$ to $\bu$.

A scheme in this paper is described by a \emph{design}: a multilinear polynomial $F(\bl, \by)$ over $\F_2$ in variables $\lambda_1, \dots, \lambda_w$ and \emph{entries} $y_\bu$, one for each set $\bu \subseteq [w]$ of positions (each entry will be a lookup in a table), such that, for all binary $\bl$ and $\by$,
\begin{equation}\label{eq:intro-design}
  F\bigl(\bl, \by + \bd(\bl)\bigr) + F(\bl, \by) = \lambda_1 \cdots \lambda_w, \qquad \text{where } \bd(\bl)_\bu = \textstyle\prod_{p \in \bu} \lambda_p .
\end{equation}
Write $F = \sum_\ba \bl^\ba f_\ba(\by)$, where $\bl^\ba = \prod_{p \in \ba} \lambda_p$. The sets $\bu$ with $y_\bu$ in $F$ are its \emph{query sets} and the sets $\ba$ with $f_\ba \ne 0$ are its \emph{answer sets}.

The scheme of $F$ works as follows (\Cref{thm:design-to-pir}). For each query set $\bu$, the client sends the first server a uniformly random table $\{0,1\}^\bu \to \{0,1\}$, and the second server the same table with the entry at $i_\bu$ flipped. Each server sets $y_\bu(z)$ to the entry of its table at $z_\bu$; for every record $z$ the two servers' values then differ by exactly $\bd(\bl(z))$. For each answer set $\ba$ and each $\gamma \in \{0,1\}^\ba$, a server returns the bit $\sum_z \DB_z f_\ba(\by(z))$, summed over the records $z$ with $z_\ba = \gamma$. The client adds the two servers' bits at $\gamma = i_\ba$, over all $\ba$. Since $z_\ba = i_\ba$ exactly when $\bl(z)^\ba = 1$, by \eqref{eq:intro-design} the sum is $\sum_z \DB_z \lambda_1(z) \cdots \lambda_w(z) = \DB_i$. Each server sees only uniformly random tables, so it learns nothing about $i$.

Each query set $\bu$ costs $2^{|\bu|}$ bits of upload and each answer set $\ba$ costs $2^{|\ba|}$ bits of download. If every query set has at most $k$ positions and every answer set at most $T$ (the \emph{query cap} and the \emph{answer cap}), each server receives at most $(1+2w)^k$ bits and sends at most $(1+2w)^T$, so the communication is $2^{O((k+T)\log\log n)}$. To reach $2^{O((\log\log n)^2)}$ we need designs on $w \approx \log n$ positions whose query and answer sets have $O(\log\log n)$ positions.

The number of entries in a term of $F$, its degree in $\by$, does not enter the communication: each server evaluates $f_\ba$ record by record. High degree is also necessary: with at most one entry per term, the communication is at least about $\sqrt n$ (\Cref{sec:ov-designs}). More generally, every design of degree $d$ in $\by$ satisfies $w \le dk + T$ (\Cref{prop:lifted-sqrt}), so designs on about $\log n$ positions whose query and answer sets have $O(\log\log n)$ positions have degree $\Omega(\log n/\log\log n)$ in $\by$.

\paragraph{Two operations.}
The classical cube scheme of~\cite{CGKS98} is the design $\lambda_1 y_{\{2\}} y_{\{3\}} + \lambda_2 y_{\{3\}} y_{\{1\}} + \lambda_3 y_{\{1\}} y_{\{2\}}$ on three positions; in characteristic~$2$ its cross terms cancel in pairs and leave $\lambda_1\lambda_2\lambda_3$ (\Cref{sec:ov-designs} works through this example). The same cancellation gives the \emph{cycle lift} (\Cref{lem:cycle-lift}), which turns a design $F$ on $w$ positions into a design $F^\uparrow$ on $2w + 1$ positions arranged in a cycle. For each position $p$, it places copies of $F$ on the $w$ positions that follow $p$ and on the $w$ positions after those, and multiplies the two copies by $\lambda_p$; $F^\uparrow$ is the sum over all $p$. The lift keeps the query sets the same, but it roughly doubles the answer sets. Lifting the seed design $y_{[k]}$ alone already gives communication $2^{O(\sqrt{\log n \log\log n})}$, the form of the Dvir--Gopi bound (\Cref{sec:ov-polyloglog}).

To go further we need a second operation, which makes answer sets smaller; it is the main new ingredient of this paper. When each entry $y_\bu$ is shifted by $\bl^\bu$, the term $\lambda_p y_\bu$ changes by $\lambda_p \bl^\bu$, exactly as $y_{\bu \cup \{p\}}$ does, so a term with one entry can move an answer position into its query set. With $D \ge 2$ entries this fails: $\lambda_p$ multiplies every part of the change, so $p$ would have to join all $D$ query sets. Our \emph{lowering} step (\Cref{prop:lowering}) removes $h$ positions from the answer set $\ba$ of a term $\bl^\ba y_{\bu_1} \cdots y_{\bu_D}$ while adding at most one position to each query set; its new terms take their entries from the \emph{rows} of the term (the entries $y_{\bu_i}$ and $y_{\bu_i \cup \{p\}}$, $p \in \ba$, form the row of $\bu_i$). It packs the $|\ba|$ bits $\lambda_p$, $p \in \ba$, into one element $\alpha$ of the field with $2^{|\ba|}$ elements, which vanishes exactly when all of them are $1$, so that $\bl^\ba = 1 + \alpha^{2^{|\ba|} - 1}$. In characteristic~$2$, squaring is linear, so the power $\alpha^e$ is a polynomial of degree only $\operatorname{wt}(e)$ in the bits $\lambda_p$, where $\operatorname{wt}(e)$ is the number of ones in the binary expansion of $e$. Which powers occur is governed by a polynomial $P(Z_1, \dots, Z_D)$ over $\F_2$ with one variable per row. If $P$ has a property we call \emph{gap~$h$}, every new answer set is smaller by at least $h$. Then the field disappears again: the new design is a polynomial over $\F_2$. \Cref{sec:ov-lowering} carries out these steps for a single term.

The lowering needs a polynomial of gap~$h$ whose degree is below $2^{|\ba|}$, and the number of entries in a new term is bounded by its \emph{entry degree}, the largest total binary weight of the exponents of its monomials. We construct such \emph{row polynomials} of every gap $h$ in every number $D$ of variables, with degree $2^{O(h)}\operatorname{poly}(D)$ and entry degree $D + O(h)$ (\Cref{thm:row-poly}). This is a statement about polynomials over $\F_2$ alone, and PIR does not enter its proof.

\paragraph{The construction.}
The scheme alternates the two operations. In the simplest schedule, stage $j$ lifts once and then lowers $O(1)$ times with gap at most $j$. After $J \approx \log\log n$ stages, the design has about $\log n$ positions and query and answer sets of $O(\log\log n)$ positions, which gives communication $2^{O((\log\log n)^2)}$. A finer schedule and row polynomials of smaller degree give the constant $c^*$ (\Cref{sec:ov-main-idea,sec:finer}).

\paragraph{The doubly-efficient instantiation.}
The scheme of \Cref{thm:intro-depir} uses the same lifts and lowerings, and the scheme of the resulting design, but every lowering uses the simplest row polynomial, $Z_1 \cdots Z_D$, which has gap one. With gap one, the servers can tabulate their answers. When a lowering removes positions from the answer set $\ba$ of a term $\bl^\ba y_{\bu_1} \cdots y_{\bu_D}$, its new terms take their entries from the rows of the term, and with $Z_1 \cdots Z_D$, every new term takes exactly one entry from each row. So the stages can be unwound: each answer bit becomes a sum of products whose factors each depend, once the record's letters on $O_\varepsilon(\log n)$ pivot and answer positions are fixed, on the record only through a block of $O_\varepsilon(1)$ positions, and on the query only through a short summary (\Cref{sec:ov-fast}). Each server tabulates these sums in advance, for all values of the summaries, and answers by adding $O_\varepsilon(n^\varepsilon)$ stored bits; computing which bits to add takes time $O_\varepsilon(n^\varepsilon)$ as well (\Cref{sec:depir-time}).

Gap one costs a factor $\log\log n$ in the exponent of the communication. Each lift roughly doubles the answer sets, and a lowering of gap one removes only one position from an answer set while adding one to each query set. So stage $j$ needs about $j$ lowerings instead of $O(1)$, and after $J \approx \log\log n$ stages the query sets have about $J^2/2$ positions instead of $O(J)$. Under the hypotheses of \Cref{thm:row-barrier} (the rows of the term are pairwise disjoint and one of its query sets misses the answer set), a lowering in which every new term takes at most one entry from each row, and every query set gains at most one position, removes at most one position from the answer set. These hypotheses hold for every term lowered in the first stage that lowers, but not for every term lowered later, so it is open whether such lowerings can do better here; later work reaches the exponent~$2$ by other means (\Cref{sec:concurrent}).

\subsection{Concurrent and subsequent work}\label{sec:concurrent}

Ball, Podolskii, and Prior~\cite{BPP26} obtained, concurrently and independently, a two-server scheme with the same communication, $2^{O((\log\log n)^2)}$. The constructions differ. Theirs comes from private simultaneous messages protocols for every function, which split the evaluation into a function of a uniform prefix and a low-degree correction, and its answers are linear over a prime field $\F_p$ of odd characteristic with $p = \Theta(\log n)$. Ours is a polynomial identity over $\F_2$. \Cref{tab:summary} compares the results. Their servers run in polynomial time without preprocessing at the same communication, while we prove near-linear server time only with communication $2^{O((\log\log n)^3)}$ (\Cref{cor:depir-no-prep}); their method also gives private simultaneous messages and symmetric PIR. Ours gives the doubly-efficient schemes, privacy against $t$ servers, the trade-offs with more servers and the lower bound. Because our answers are over $\F_2$, it also gives binary, perfectly smooth codes with $4$ queries and $\log N = 2^{O((\log\log n)^2)}$; their binary $3$-query codes reach $\log N = 2^{O((\log\log n)^2)}$ only with decoding probability about $3/4$, and $\log N = 2^{O((\log\log n)^3)}$ when exact.

Also concurrently and independently, Alman, Huang, and Yeo~\cite{AHY26} obtain $t$-private schemes with $t + 1$ servers and communication $2^{O(\sqrt{\log n\log\log n})}$ for every fixed $t \ge 2$, by combining matching vectors with a new non-linear secret-sharing scheme whose share conversions avoid the impossibility result of Alon~\cite{Alo26}. In the same setting, \Cref{thm:t-private} gives $2^{O_t((\log\log n)^{r+1})}$, where $r = \lceil\log(t+1)\rceil$.

Later work combines and extends these results. Bhattacharyya~\cite{Bha26} combines our row polynomials (\Cref{thm:row-poly}) with the characteristic-two decomposition of~\cite{BPP26} to obtain binary, perfectly smooth $3$-query codes with $\log N = 2^{O((\log\log n)^2)}$. By~\cite[Section~1.2]{BGIK22}, as in~\cite[Theorem~30]{BPP26}, these give perfectly secure $3$-party distributed point functions over $\F_2$ with keys of $2^{O((\log\log n)^2)}$ bits. This improves \Cref{cor:3ldc,cor:3dpf} and matches our $4$-query codes (\Cref{cor:4ldc-doubling}) with one query fewer. Zyskind~\cite{ZysMulti26} extends our method to more servers: for every fixed $t \ge 1$, $t$-private schemes with $t+1$ servers and communication $2^{O_t((\log\log n)^2)}$, whose servers answer in time $O_{t,\varepsilon}(n^{1+\varepsilon})$ without preprocessing, which improves the exponent $r+1$ of \Cref{thm:t-private} to $2$; a single two-server scheme with communication $2^{O((\log\log n)^2)}$ and server time $n^{1+o(1)}$, which improves the exponent $3$ of \Cref{cor:depir-no-prep}; and $t$-private distributed point functions over $\F_2$ for $2t+1$ parties with keys of $2^{O_t((\log\log n)^2)}$ bits. In a second paper, Zyskind~\cite{ZysDEPIR26} obtains doubly-efficient schemes with communication $2^{O((\log\log n)^2)}$: for every fixed $p \ge 2$ and $\varepsilon > 0$, $p$-server schemes private against any $p - 1$ servers, with polynomial preprocessing and storage, client time $2^{O_{p,\varepsilon}((\log\log n)^2)}$, and servers that answer in time $O_{p,\varepsilon}(n^\varepsilon)$ by nonadaptive reads and fixed XOR circuits. This improves the exponent $3$ of \Cref{thm:intro-depir} and the exponent $2r+1$ of \Cref{thm:depir-t} to $2$. Bogner and Verduyn Lunel~\cite{BVL26} use the one-bit answers of \Cref{thm:loglog-servers} to obtain CDS for every predicate on $v$-bit inputs with $\operatorname{poly}(v)$ bits of communication and randomness, improving the bound $v^{O(\log v)}$ of \Cref{cor:cds-pred} and~\cite[Corollary~32]{BPP26}; Yuen~\cite{Yue26} concurrently announced the same result. Wang~\cite{WanArith26} adapts the method of~\cite{BPP26} to the arithmetic model of Applebaum, Ishai, and Shechter~\cite{AIS26}, over every finite field, and extends \Cref{thm:linear-lb} to arithmetic schemes without error or division. In the other direction, Wang~\cite{WanDesigns26} shows that for every fixed $k$, the query and answer sets of a design on $w$ positions contain at least $\binom{w}{k+1}/\binom{M_k}{k+1}$ distinct sets of $k+1$ positions, for a constant $M_k$. So the cost of designs grows faster than every polynomial in $w$, and designs alone cannot give two-server schemes with communication $(\log n)^{O(1)}$.

\subsection{Related work}\label{sec:related}

\paragraph{PIR with few servers.}
After the cube scheme~\cite{CGKS98}, the communication of $s$-server schemes improved to $O(n^{1/(2s-1)})$~\cite{Amb97,BI01} and then to $n^{O(\log\log s/(s\log s))}$~\cite{BIKR02}, all in a single characteristic. Polylogarithmic communication with $\Theta(\log n/\log\log n)$ servers goes back to~\cite{CGKS95}; Woodruff and Yekhanin~\cite{WY05} recast these schemes through partial derivatives and improved the exponent. Matching-vector families~\cite{Gro00,Kut02} led to subpolynomial communication with a constant number of servers: three servers~\cite{Yek08,Efr12}, then two~\cite{DG16}, with improvements for three and most larger numbers of servers by derivatives~\cite{GKS25} and by sparser decoding polynomials~\cite{CFLWZ13,GR26}, in~\cite{GR26} under a number-theoretic conjecture. Alon, Beimel, and Lasri~\cite{ABL25} simplified these schemes through share conversions. Bounds on matching-vector families and on the sparsity of the polynomials they use~\cite{BDL13,GK26,PW26} limit how far this approach can go. Our designs use none of these tools. They are closest in spirit to the cube scheme and to the derivative view of~\cite{WY05}; the cycle lift is the cube identity applied recursively. Efremenko~\cite{Efr12rep} and Dvir~\cite{Dvi25} described locally decodable codes through representations of finite groups; \Cref{sec:group-algebra} relates designs to that view.

\paragraph{Privacy against coalitions.}
Polynomial interpolation gives $t$-private schemes with $s$ servers and communication $O(n^{1/\lfloor (2s-1)/t \rfloor})$~\cite{BI01,BIK05,WY05}, which is $O(\sqrt n)$ when $s = t+1$ and $t \ge 2$. Barkol, Ishai, and Weinreb~\cite{BIW10} built $t$-private schemes by letting servers retrieve their own answers recursively, and we use their tree of servers. For $t \ge 2$, $t$-private schemes with $t + 1$ servers had communication $O(\sqrt n)$~\cite{Zha25,AS26}, and Alon~\cite{Alo26} showed that the share conversions from $\Z_m$ to $\F_q$ with $q$ coprime to $m$, which the matching-vector schemes of~\cite{ABL25} use, do not exist for $t \ge 2$.

\paragraph{PIR with preprocessing.}
Beimel, Ishai, and Malkin~\cite{BIM00,BIM04} proved that without preprocessing the servers together must read the whole database in expectation, and introduced preprocessing to get around this; their information-theoretic schemes store $n^{O(1)}$ bits and answer with $n^\varepsilon$ reads and communication for $\varepsilon$ depending on the number of servers. Ghoshal, Li, Ma, Dai, and Shi~\cite{GLM25} extended these schemes, and Henzinger and Ragavan reduced the storage to quasilinear~\cite{HR26a} and then to $n + 1$ bits~\cite{HR26b}, for every constant number of servers; with two servers, the server time is $n^{0.82}$. We count the bits each server reads and the XOR gates it uses, as in~\cite{BIM00} with one fixed circuit added (\Cref{def:xor-probe}), and we also bound the time on a word RAM, including the time to compute which bits to read (\Cref{sec:depir-time}).

\paragraph{Locally decodable codes and distributed point functions.}
A perfectly smooth binary $q$-query locally decodable code~\cite{KT00} with XOR decoding is the same object as a $q$-server PIR scheme with one-bit answers and XOR reconstruction, and, when the answers are linear in the database, as a perfectly secure $q$-party distributed point function over $\F_2$. Before this paper, the shortest $3$-query codes came from matching vectors~\cite{Yek08,Efr12,DGY11} (see~\cite{Yek12} for a survey); the perfectly smooth ones are not binary, and the binary ones are not perfectly smooth. Distributed point functions were introduced by Gilboa and Ishai~\cite{GI14} and generalized to function secret sharing by Boyle, Gilboa, and Ishai~\cite{BGI15}. They have information-theoretic versions~\cite{BGIK22,LKZ25,DZ26}; see the survey~\cite{BGIS26}. For four parties over $\F_2$, the best earlier perfectly secure keys had $2^{O(\sqrt{\log n\log\log n})}$ bits~\cite[Theorem~6]{LKZ25}; each of their keys is uniform on a fixed set, so \Cref{lem:smooth-code-compile}(a) turns them into binary perfectly smooth $4$-query codes with $\log N$ of the same order. For three parties, perfect security was known only with keys of $O(\sqrt n)$ bits, and subpolynomial keys only with statistical security~\cite{BGIK22}. Our $4$-party schemes apply to our two-server scheme either the doubling of Beimel, Ishai, Kushilevitz, and Raymond~\cite{BIKR02}, which they credit to Goldreich, or a recursion on answers. Our $3$-party schemes combine the cyclic layout of~\cite{BGIK22} with our $2$-private three-server scheme.

\paragraph{Conditional disclosure of secrets.}
Conditional disclosure of secrets was introduced by Gertner, Ishai, Kushilevitz, and Malkin~\cite{GIKM00}. Liu, Vaikuntanathan, and Wee~\cite{LVW17,LVW18} turned two-server PIR with linear reconstruction into CDS, which gave $2^{O(\sqrt{\log n\log\log n})}$ for the index function, $2^{O(\sqrt{v\log v})}$ for general predicates on $v$-bit inputs, and the same improvement for forbidden-graph secret sharing~\cite{BIKK14}. The best lower bound for the index function is $\Omega(\log n)$~\cite{AARV21}. We apply their compiler to our designs. For many parties, the holders of the index compute the products that the compiler needs with a private simultaneous messages protocol for branching programs~\cite{IK02,LVW18}, as in~\cite{LVW18}.

\paragraph{Lower bounds.}
For two servers with no restriction, Wehner and de Wolf~\cite{WdW05} proved a lower bound of $(5 - o(1))\log n$ by a quantum argument~\cite{KW04}, and Lee~\cite{Lee26} improved it to $(6 - o(1))\log n$. For linear schemes with $a$-bit answers, Goldreich, Karloff, Schulman, and Trevisan~\cite{GKST02} proved $\Omega(n/2^a)$, which says nothing once $a \ge \log n$; Lee~\cite{Lee26} extended this bound to all schemes, and see also~\cite{DS07}. Our lower bound allows answers of any length but requires linear reconstruction.

\subsection{Organization}\label{sec:organization}

\Cref{sec:overview} gives an overview of the constructions and the lower bound. \Cref{sec:prelims} defines the models, including the word RAM on which we measure the running times of doubly-efficient PIR. \Cref{sec:designs} defines designs, proves that each gives a two-server scheme, and constructs the cycle lift. \Cref{sec:main} proves \Cref{thm:main}, taking the existence of row polynomials from \Cref{sec:rowpoly}. That section constructs them and ends with the finer row polynomial and the proof of \Cref{thm:intro-main}. \Cref{sec:multiserver} treats more servers; \Cref{sec:t-private}, privacy against $t$ servers; \Cref{sec:depir}, doubly-efficient PIR, including the running times of \Cref{thm:intro-depir}; \Cref{sec:compiled}, codes, distributed point functions, and CDS; and \Cref{sec:lowerbound}, the lower bound. \Cref{sec:discussion} lists open problems.

A first reading can start with the cube example of \Cref{sec:ov-designs}. \Cref{sec:design-basics,sec:design-to-pir,sec:cycle-lift} and \Cref{sec:row-poly-def,sec:lowering,sec:row-barrier,sec:stages}, with \Cref{thm:row-poly} used as a black box, already give two-server PIR with communication $2^{O((\log\log n)^2)}$ (\Cref{rem:explicit-64}); \Cref{sec:schedule,sec:finer} only improve the constant in the exponent, and the rest of \Cref{sec:rowpoly} only proves \Cref{thm:row-poly}. General product tasks and the models of doubly-efficient PIR in \Cref{sec:schemes}, and the definitions of \Cref{sec:ldc-dpf-cds}, are needed only from \Cref{sec:t-private} on. On a first reading of \Cref{sec:depir}, \Cref{sec:lowering-interp,sec:truncation,sec:depir-two-proof} and \Cref{sec:depir-time} can be skipped.

\paragraph{Formalisation in Lean.}
Every numbered theorem, lemma, proposition, corollary and definition of this paper outside \Cref{sec:group-algebra} is formalised in Lean~4, in the repository \url{\leanrepo}, and Lean's kernel checks every proof using only the standard axioms. Each formalised definition and result carries a tag after its heading, as \Cref{thm:intro-main} does; the tag links to the Lean statement and, for a result, to its Lean proof, at a fixed commit of the repository. Where the Lean states a result in several parts, the tag links all of them, except that for \Cref{thm:intro-depir,thm:depir-two,thm:depir-t} it links the statement with the running times, which contains the statement about bit reads and XOR gates. \Cref{lem:placing,lem:even-centre-code,lem:centre-shift,lem:onesided-level,lem:labels-time,lem:maps-time,lem:functionals-time,lem:summary-time,lem:selector-data,lem:curve-coefficient,lem:few-targets} carry no tag: they are proved only as steps inside the Lean proofs that use them. The one tag marked ``partial'', on \Cref{lem:diff-basic}, means that the consequence stated after ``in particular'' in part~(1) is not formalised; the proof of \Cref{lem:pass} uses it, and the Lean proof of \Cref{lem:pass} derives what it needs from the rest of the lemma instead. \Cref{sec:group-algebra} and the remarks are not formalised. The running times are stated for a word RAM that differs from that of \Cref{def:word-ram} in details of its instructions and in how inputs, the client's seed and outputs are passed. For the schemes of \Cref{sec:depir}, whose algorithms compute every message length from $n$, a run on that machine converts to a run on the machine of \Cref{def:word-ram} in time at most a constant times the stated time, plus the time to write out the output. The file \texttt{CORRESPONDENCE.md} in the repository lists the places where a Lean statement reads the paper in a way that a reader should confirm, or proves more than the paper states.

\subsection{Acknowledgements}

I thank Alexandra Henzinger, Aparna Gupte, and Edward Pyne for numerous valuable discussions during prior collaborations on PIR. I would also like to thank Vinod Vaikuntanathan, Henry Corrigan-Gibbs, and Yuval Ishai for useful discussions over the last few years on PIR. In particular, I thank Yuval for introducing me to the $t$-privacy and information-theoretic DPF questions.

The author's access to ChatGPT (Pro subscription and API tokens) was supported by RESI, the UK AISI alignment project, and the Simons Institute for the Theory of Computing; to Claude (Ultra subscription and API tokens) by RESI and Jane Street; and to Google Gemini (Ultra subscription) by RESI. This work was supported by NSF CNS-2534400 and in part by Jane Street.

\section{Technical overview}\label{sec:overview}

This section explains the constructions and the lower bound at the level of their main ideas. \Cref{fig:dag} shows how the parts of the paper depend on each other.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[
  box/.style={draw=black!70, rounded corners=2pt, fill=black!3, align=center, font=\footnotesize, inner sep=4pt},
  res/.style={draw=blue!60!black, rounded corners=2pt, fill=blue!4, align=center, font=\footnotesize, inner sep=4pt},
  arr/.style={-{Stealth[length=2mm]}, semithick, draw=black!70}
]
  \node[box, text width=6.2cm] (core) at (0,0) {Designs, their two-server schemes,\\ and the cycle lift (\Cref{sec:designs})};
  \node[box, text width=2.8cm] (rowpoly) at (-6.2,0) {Row polynomials\\ (\Cref{sec:rowpoly})};
  \node[box, text width=4.6cm] (gaph) at (-3.6,-1.7) {Lowering with row polynomials\\ of gap $h$ (\Cref{sec:main})};
  \node[box, text width=4.0cm] (gap1) at (4.4,-1.7) {Lowering with one entry\\ per row (\Cref{sec:depir-two})};
  \node[res, text width=2.4cm] (main) at (-6.6,-3.5) {Two servers:\\ $2^{O((\log\log n)^2)}$};
  \node[res, text width=2.2cm] (multi) at (-3.6,-3.5) {$s$ servers\\ (\Cref{sec:multiserver})};
  \node[res, text width=2.2cm] (tpriv) at (-0.6,-3.5) {$t$-private\\ (\Cref{sec:t-private})};
  \node[res, text width=3.4cm] (de) at (4.4,-3.5) {Doubly-efficient PIR\\ (\Cref{sec:depir-two,sec:depir-t})};
  \node[res, text width=4.4cm] (comp) at (-3.6,-5.2) {Codes, DPFs, CDS (\Cref{sec:compiled})};
  \node[res, text width=3.4cm] (lb) at (4.4,-5.2) {Lower bound (\Cref{sec:lowerbound})};
  \draw[arr] (core) -- (gaph);
  \draw[arr] (rowpoly) -- (gaph);
  \draw[arr] (core) -- (gap1);
  \draw[arr] (gaph) -- (main);
  \draw[arr] (gaph) -- (multi);
  \draw[arr] (gaph) -- (tpriv);
  \draw[arr] (gap1) -- (de);
  \draw[arr] (tpriv.east) -- (de.west);
  \draw[arr] (main) -- (comp);
  \draw[arr] (multi) -- (comp);
  \draw[arr] (tpriv) -- (comp);
\end{tikzpicture}
\caption{Dependencies between the parts of the paper. Both kinds of lowering are applied between cycle lifts. Row polynomials of gap $h$ give communication $2^{O((\log\log n)^2)}$; lowering with one entry per row gives $2^{O((\log\log n)^3)}$ but keeps the structure that preprocessing needs. The lower bound uses only the definitions of \Cref{sec:prelims}.}
\label{fig:dag}
\end{figure}

\subsection{Designs and their schemes}\label{sec:ov-designs}

\paragraph{The cube scheme as a design.}
In the two-server scheme of~\cite{CGKS98}, the records are indexed by $z = (z_1, z_2, z_3) \in [q]^3$ with $n = q^3$, and the target is $i = (i_1, i_2, i_3)$. The client sends the first server three uniformly random vectors $\mathbf{r}_1, \mathbf{r}_2, \mathbf{r}_3 \in \F_2^q$, and the second server the same vectors with the coordinates $i_1$, $i_2$, and $i_3$ flipped. Each server returns, for each $p \in \{1,2,3\}$ and each $c \in [q]$, the sum of $\DB_z\, \mathbf{r}_{p'}[z_{p'}]\, \mathbf{r}_{p''}[z_{p''}]$ over the records $z$ with $z_p = c$, where $\{p, p', p''\} = \{1, 2, 3\}$; this is $3q$ bits. The client adds the six bits at $c = i_p$.

To see why this works, fix one record $z$. Let $\lambda_p = 1$ if $z_p = i_p$ and $\lambda_p = 0$ otherwise, and let $y_p = \mathbf{r}_p[z_p]$ be the bit of the first server's $p$-th vector that $z$ reads. The second server reads $y_p + \lambda_p$. The coefficient of $\DB_z$ in the client's sum is $F_\triangle(\bl, \by + \bl) + F_\triangle(\bl, \by)$, where
\begin{equation}\label{eq:ov-triangle}
  F_\triangle(\bl, \by) = \lambda_1 y_2 y_3 + \lambda_2 y_3 y_1 + \lambda_3 y_1 y_2 .
\end{equation}
Expanding over $\F_2$, each cross term such as $\lambda_1\lambda_2 y_3$ appears exactly twice and cancels, and $\lambda_1\lambda_2\lambda_3$ appears three times, so the coefficient is $\lambda_1\lambda_2\lambda_3$: it is $1$ for the target and $0$ for every other record.

\begin{remark}\label{rem:ov-ugc}
The same identity, written as $\langle \bl, \nabla(y_1y_2y_3)(\by + t\bl)\rangle = \langle \bl, \nabla(y_1y_2y_3)(\by)\rangle + t^2\lambda_1\lambda_2\lambda_3$ over any field of characteristic~$2$, is the local rounding step in a recent construction for Unique Games~\cite[Lemma~3.2]{OAI26}; see also~\cite[Lemma~5.1]{Mos26}. There it is used on three coordinates over a large field; here we use it on $\log n$ binary coordinates and iterate it.
\end{remark}

\paragraph{Designs.}
We use binary records $z \in \{0,1\}^w$, $w = \lceil \log n \rceil$, and let tables read sets of positions instead of single coordinates. A table for a set $\bu \subseteq [w]$ is a function $\{0,1\}^\bu \to \F_2$, and the record $z$ reads the entry at $z_\bu$. If the second server's table is the first one with the entry at $i_\bu$ flipped, then the two entries read by $z$ differ by $\bl^\bu = \prod_{p \in \bu} \lambda_p$, where $\lambda_p = 1 + z_p + i_p$. This is the shift in \eqref{eq:intro-design}; with the difference operator $\Delta$, a \emph{design} is a polynomial $F$ with
\[
  (\Delta F)(\bl, \by) := F\bigl(\bl, \by + \bd(\bl)\bigr) + F(\bl, \by) = \lambda_1 \cdots \lambda_w, \qquad \bd(\bl)_\bu = \bl^\bu .
\]
The cube identity says that $F_\triangle$ is a design on three positions with entries $y_{\{1\}}, y_{\{2\}}, y_{\{3\}}$.

As in \Cref{sec:intro-approach}, the scheme of a design (\Cref{thm:design-to-pir}) sends one random table per query set, and the client recovers $\sum_z \DB_z (\Delta F)(\bl(z), \by(z)) = \DB_i$. For a family $\mathcal{S}$ of sets of positions, write $\operatorname{cost}_q(\mathcal{S}) = \sum_{\bs \in \mathcal{S}} q^{|\bs|}$. Each server receives $\operatorname{cost}_2(\mathcal{U})$ bits and sends $\operatorname{cost}_2(\mathcal{A})$ bits, where $\mathcal{U}$ and $\mathcal{A}$ are the query sets and answer sets of $F$. If every query set has at most $k$ positions and every answer set at most $T$, these are at most $(1 + 2w)^k$ and $(1 + 2w)^T$.

Two features of this cost shape the rest of the paper. First, the degree of $F$ in $\by$, the number of entries in a term, does not appear in it at all; nor does the number of terms, nor how much the query sets of a term overlap. Second, degree is necessary. If every term has at most one entry, then $\Delta(\bl^\ba y_\bu) = \bl^{\ba \cup \bu}$, so $\Delta F = \lambda_1 \cdots \lambda_w$ forces a term with $\ba \cup \bu = [w]$, hence $k + T \ge w$ and the communication is at least about $\sqrt n$. So a design whose scheme has subpolynomial communication must have large degree in $\by$ and small query and answer sets.

\paragraph{A way to think about designs.}
Since shifting twice by $\bd(\bl)$ is the identity over $\F_2$, the operator $\Delta$ satisfies $\Delta^2 = 0$. A design is a solution $F$ of $\Delta F = \lambda_1 \cdots \lambda_w$, and two solutions differ by an \emph{invariant}: a polynomial $I$ with $\Delta I = 0$. The task is to find, among all solutions, one whose query sets and answer sets are small. Our constructions do this by building a solution recursively and then repeatedly adding invariants that cancel the parts with large answer sets; the lowering step of \Cref{sec:ov-lowering} adds such an invariant. Matching-vector schemes work differently. There the shift is by an element of a group $\Z_m^h$ whose order has a factor coprime to the characteristic of the answers, characters diagonalize the shift, and schemes of degree~$1$ in the query suffice. Over $\F_2$ with $\F_2$-shifts no such diagonalization exists, since $\Delta$ is nilpotent, and the degree has to do the work. \Cref{sec:group-algebra} makes this comparison precise in the language of group algebras used by Efremenko~\cite{Efr12rep} and Dvir~\cite{Dvi25}.

\subsection{The cycle lift, and why it is not enough}\label{sec:ov-polyloglog}

\paragraph{The lift.}
The cube identity generalizes from a triangle to any odd cycle (\Cref{lem:cycle-lift}). Let $F$ be a design on $w$ positions. Arrange $2w + 1$ positions on a cycle, and for each pivot $p$ let $F_p$ be a copy of $F$ on the $w$ positions $p+1, \dots, p+w$ that follow it (\Cref{fig:cycle-lift}). Then
\[
  F^\uparrow = \sum_{p} \lambda_p\, F_p\, F_{p+w}
\]
is a design on $2w + 1$ positions. Since the shift is a ring homomorphism, $\Delta(GH) = \Delta G \cdot H + G \cdot \Delta H + \Delta G \cdot \Delta H$, so the pivot $p$ contributes three products: $\lambda_p\, \bl^{B_p} F_{p+w}$, $\lambda_p F_p\, \bl^{B_{p+w}}$, and the product of all $2w + 1$ variables, where $B_p$ is the block of $F_p$. The first product for pivot $p$ equals the second for pivot $p + w$, since both are a copy of $F$ on the same block times $\bl$ over the remaining $w + 1$ positions. So these cross terms cancel in pairs around the cycle, and the product of all variables appears $2w + 1$ times, an odd number. For $w = 1$ and $F = y_{\{1\}}$, the lift is $F_\triangle$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.15]
  \foreach \k in {0,...,6} {
    \pgfmathsetmacro{\ang}{90 - \k*360/7}
    \coordinate (P\k) at (\ang:1.6);
  }
  \draw[black!30] (0,0) circle (1.6);
  \draw[blue!70!black, line width=3pt, opacity=0.35] (90-360/7:1.6) arc (90-360/7:90-3*360/7:1.6);
  \draw[red!70!black, line width=3pt, opacity=0.35] (90-4*360/7:1.6) arc (90-4*360/7:90-6*360/7:1.6);
  \fill[black] (P0) circle (2.6pt);
  \foreach \k in {1,2,3} \fill[blue!70!black] (P\k) circle (2.2pt);
  \foreach \k in {4,5,6} \fill[red!70!black] (P\k) circle (2.2pt);
  \node[above] at (P0) {\small $p$};
  \node[blue!70!black] at (0:2.55) {\small copy $F_p$};
  \node[red!70!black] at (180:2.75) {\small copy $F_{p+w}$};
  \node at (0,0) {\small $\lambda_p\, F_p\, F_{p+w}$};
\end{tikzpicture}
\caption{The cycle lift for $w = 3$. The $2w + 1 = 7$ positions lie on a cycle. For the pivot $p$, a copy of $F$ is placed on the $w$ positions after $p$ and another on the $w$ positions after those; $F^\uparrow$ is the sum of $\lambda_p F_p F_{p+w}$ over all $7$ pivots.}
\label{fig:cycle-lift}
\end{figure}

Every query set of $F^\uparrow$ lies inside one block, so the lift keeps the query sets as they are. It turns $w$ positions into $2w + 1$, a term with $d$ entries into terms with $2d$ entries, and answer sets of size $T$ into answer sets of size $2T + 1$.

\paragraph{Lifting alone.}
Lift the seed design $y_{[k]}$ on $k$ positions $\ell$ times (\Cref{cor:lifted-seed}). The result has $w = (k+1)2^\ell - 1$ positions, query sets of size $k$, answer sets of size at most $2^\ell - 1$, and $2^\ell$ entries per term. Balancing the upload of about $2^k$ bits against the download of about $k^{2^\ell}$ bits gives communication $2^{O(\sqrt{\log n \log\log n})}$ (\Cref{prop:lifted-sqrt}), the form of the Dvir--Gopi bound. This is also where lifting stops. In every term of the lifted design that involves all positions, the query sets and the answer set are disjoint and cover $[w]$, so $w \le dk + T$ with $d = 2^\ell$, and the answer sets have about $w/k$ positions. To go further, terms need many more entries than answer positions, which lifting alone never gives.

\subsection{Lowering an answer set}\label{sec:ov-lowering}

\paragraph{The one-entry move.}
The terms $\lambda_p y_\bu$ and $y_{\bu \cup \{p\}}$ have the same difference, $\bl^{\bu \cup \{p\}}$. So a term with one entry can move a position from its answer set into its query set. Applied to every position of the design $\lambda_1 \cdots \lambda_w\, y_\emptyset$, in which a server sends the whole database, the move gives the design $y_{[w]}$. With $D \ge 2$ entries the move fails: the difference of $\lambda_p\, y_{\bu_1} \cdots y_{\bu_D}$ is $\lambda_p$ times a sum of $2^D - 1$ products, and $p$ would have to join all $D$ query sets. Moving a whole answer set $\ba$ this way adds $|\ba|$ positions to every query set. We want a step that works for terms with many entries, adds one position to each query set, and still removes many positions from $\ba$.

\paragraph{Packing an answer set into one field element.}
Consider a term $\tau = \bl^\ba\, y_{\bu_1} \cdots y_{\bu_D}$. Let $K$ be the field with $2^{|\ba|}$ elements, choose a basis $(e_p)_{p \in \ba}$ of $K$ over $\F_2$, and put $Q = 2^{|\ba|} - 1$. The element
\[
  \alpha = \sum_{p \in \ba} e_p (1 + \lambda_p) \in K
\]
is zero exactly when $\lambda_p = 1$ for all $p \in \ba$, and every nonzero element of $K$ satisfies $x^Q = 1$, so $\bl^\ba = 1 + \alpha^Q$. For each $i \le D$, the \emph{row} of $\bu_i$ consists of the entries $y_{\bu_i}$ and $y_{\bu_i \cup \{p\}}$ for $p \in \ba$, and
\[
  \zeta_i = \sum_{p \in \ba} e_p \bigl( y_{\bu_i} + y_{\bu_i \cup \{p\}} \bigr) \in K
\]
shifts by $\sum_p e_p(\bl^{\bu_i} + \bl^{\bu_i}\lambda_p) = \alpha\, \bl^{\bu_i}$, while $y_{\bu_i}$ shifts by $\bl^{\bu_i}$. So $\zeta_i + \alpha y_{\bu_i}$ is invariant under the shift.

Now take any polynomial $P(Z_1, \dots, Z_D)$ over $\F_2$ of degree at most $Q$ with $P(\mathbf{b}) = b_1 \cdots b_D$ for every $\mathbf{b} \in \{0,1\}^D$. The homogenization $I = \alpha^Q P\bigl((\zeta_i + \alpha y_{\bu_i})/\alpha\bigr)_i$ is a polynomial, because $\deg P \le Q$, and it is invariant. Expanding $P$ around the binary point $(y_{\bu_1}, \dots, y_{\bu_D})$ gives
\[
  I = \alpha^Q\, y_{\bu_1} \cdots y_{\bu_D} + \sum_{\beta \ne 0} \kappa_\beta(\by)\, \alpha^{Q - |\beta|}\, \zeta^\beta,
\]
where $\kappa_\beta(\by)$ is the coefficient of $Z^\beta$ in $P(Z + (y_{\bu_i})_i)$ and $|\beta| = \beta_1 + \dots + \beta_D$. Since $\tau = (1 + \alpha^Q)\, y_{\bu_1}\cdots y_{\bu_D}$, the polynomial
\[
  G = y_{\bu_1} \cdots y_{\bu_D} + \sum_{\beta \ne 0} \kappa_\beta(\by)\, \alpha^{Q - |\beta|}\, \zeta^\beta = \tau + I
\]
has the same difference as $\tau$. Its coefficients lie in $K$; applying an $\F_2$-linear map $K \to \F_2$ that fixes $1$ to every coefficient gives a polynomial over $\F_2$ that still has the difference $\Delta\tau$ (\Cref{prop:lowering}). The field is only a device for writing down the invariant $I$.

\paragraph{Counting with binary digits.}
In characteristic~$2$, squaring is $\F_2$-linear. Hence $\alpha^{2^t} = \sum_p e_p^{2^t}(1 + \lambda_p)$ is linear in $\bl$, and $\zeta_i^{2^t}$ is a linear combination of the entries of row $i$. Writing exponents in binary, $\alpha^{Q - |\beta|}$ has degree at most $\operatorname{wt}(Q - |\beta|) = |\ba| - \operatorname{wt}(|\beta|)$ in $\bl$, where $\operatorname{wt}$ counts ones in binary, and $\zeta^\beta$ is a product of at most $\sum_i \operatorname{wt}(\beta_i)$ entries, each with query set $\bu_i$ or $\bu_i \cup \{p\}$. So in $G$:
\begin{itemize}[leftmargin=2em]
  \item the term indexed by $\beta$ has an answer set inside $\ba$ of size at most $|\ba| - \operatorname{wt}(|\beta|)$;
  \item every query set gains at most one position;
  \item every term has at most as many entries as the larger of $D$ and the \emph{entry degree} of $P$, the largest value of $\sum_i \operatorname{wt}(\beta_i)$ over the monomials $Z^\beta$ of $P$.
\end{itemize}
Since $P$ agrees with $Z_1 \cdots Z_D$ on $\{0,1\}^D$, it has degree at least $D$, so a lowering applies only to answer sets of at least about $\log D$ positions.

\paragraph{An example.}
Let $\tau = \lambda_1 \lambda_2\, y_{\{3\}} y_{\{4\}}$ on four positions and $P = Z_1 Z_2$, so that $\ba = \{1,2\}$, $|\ba| = D = 2$ and $Q = 3$. Take $K = \F_4 = \{0, 1, \theta, \theta^2\}$ with $\theta^2 = \theta + 1$, and $e_1 = 1$, $e_2 = \theta$. Then $\alpha = \theta^2 + \lambda_1 + \theta\lambda_2$, $\zeta_1 = \theta^2 y_{\{3\}} + y_{\{1,3\}} + \theta\, y_{\{2,3\}}$, and
\[
  \zeta_1 + \alpha\, y_{\{3\}} = \bigl(y_{\{1,3\}} + \lambda_1 y_{\{3\}}\bigr) + \theta\bigl(y_{\{2,3\}} + \lambda_2 y_{\{3\}}\bigr)
\]
is invariant: both parts of the first bracket shift by $\lambda_1\lambda_3$, and both parts of the second by $\lambda_2\lambda_3$. The same holds for $\zeta_2$, with $4$ in place of $3$. Here $I = \alpha\,(\zeta_1 + \alpha y_{\{3\}})(\zeta_2 + \alpha y_{\{4\}})$. Since ${P(Z_1 + y_{\{3\}}, Z_2 + y_{\{4\}})} = Z_1 Z_2 + y_{\{4\}} Z_1 + y_{\{3\}} Z_2 + y_{\{3\}} y_{\{4\}}$, the formula for $G$ above becomes
\[
  G = y_{\{3\}} y_{\{4\}} + \alpha^2 \bigl(y_{\{4\}} \zeta_1 + y_{\{3\}} \zeta_2\bigr) + \alpha\, \zeta_1 \zeta_2, \qquad \alpha^2 = \theta + \lambda_1 + \theta^2 \lambda_2 .
\]
Since $\alpha$ and $\alpha^2$ have degree one in $\bl$, every term of $G$ has at most one answer position. For instance, $\lambda_1\, y_{\{2,3\}} y_{\{2,4\}}$ comes only from $\alpha\zeta_1\zeta_2$, with coefficient $1 \cdot \theta \cdot \theta = \theta^2$: position~$2$ has left the answer set and joined both query sets. The coordinate of $1$ in the basis $(1, \theta)$ sends $\theta^2 = 1 + \theta$ to $1$, so this term stays in the polynomial over $\F_2$.

\paragraph{Gap one, and exponent three.}
The simplest choice is $P = Z_1 \cdots Z_D$. Expanding $\prod_i (Z_i + y_{\bu_i})$ gives the monomials $Z_i$, with $|\beta| = 1$, so one lowering removes only one position from the answer set and adds one to each query set. Alternate lifts and such lowerings: at stage $j$ the lift raises the answer cap from $j - 1$ to $2j - 1$, and $j - 1$ lowerings bring it back to $j$. The query cap grows by $j - 1$ at stage $j$, so after $J \approx \log\log n$ stages it is about $J^2/2$, and the communication is $2^{O((\log\log n)^3)}$ (\Cref{cor:lagrange-tower}). This is already far below $2^{\sqrt{\log n}}$, and its rigid form, in which each new term takes one entry from each row, makes preprocessing possible (\Cref{sec:ov-fast}).

\subsection{Row polynomials and exponent two}\label{sec:ov-main-idea}

\paragraph{Gap $h$.}
To reach exponent~$2$, a lowering must remove many positions while each query set still gains only one. By the count above, it suffices that every $\beta \ne 0$ with $\kappa_\beta \ne 0$ has $\operatorname{wt}(|\beta|) \ge h$. We call $P(Z_1, \dots, Z_D)$ a \emph{row polynomial of gap~$h$} (\Cref{def:row-poly}) if for every $\mathbf{b} \in \{0,1\}^D$, the polynomial $P(Z + \mathbf{b})$ has constant term $b_1 \cdots b_D$ and no monomial $Z^\beta$ with $0 < \operatorname{wt}(|\beta|) < h$. A lowering with a row polynomial of gap $h$ removes $h$ positions from the answer set (\Cref{prop:lowering}). The product $Z_1 \cdots Z_D$ has gap~$1$.

On many terms, a lowering of gap $h \ge 2$ must produce terms that take several entries from one row: we prove that if the rows of a term are pairwise disjoint and one of its query sets is disjoint from its answer set, a lowering in which each new term takes at most one entry from each row, and each query set gains at most one position, removes at most one position from the answer set (\Cref{thm:row-barrier}). In the doubly-efficient instantiation, every term lowered in the first stage that lowers satisfies these hypotheses, but not every term lowered later.

\paragraph{The row polynomial lemma.}
For all $h, D \ge 1$ there is a row polynomial of gap $h$ in $D$ variables with degree $2^{O(h)}\operatorname{poly}(D)$ and entry degree $D + O(h)$ (\Cref{thm:row-poly}). The degree bound means that a lowering of gap $h$ applies to every answer set with $\Omega(h + \log D)$ positions. The entry-degree bound means that a lowering adds $O(h)$ entries to a term, so the number of entries grows additively rather than multiplicatively.

The lemma is a statement about polynomials over $\F_2$, and the rest of the paper uses it as a black box. Its proof has two parts. If $D < h$, a binary code of distance $2h - 1$ suffices: the Hamming balls of radius $h - 1$ around its codewords are disjoint, and a polynomial that equals $b_1 \cdots b_D$ on the ball around the codeword of $\mathbf{b}$ has gap $h$ after substituting powers $Z_i^{2^t}$ for the coordinates (\Cref{lem:code-poly,lem:code-matrix}). For larger $D$, the row polynomial is a sum of products, each of which raises all but at most $h-1$ of the variables to powers of two and applies a code polynomial to the others. Since $(Z_i + b)^c = Z_i^c + b$ for every power of two $c$ and $b \in \{0,1\}$, whether such a product contributes a forbidden monomial depends only on the binary weights of sums of its exponents. Choosing these products so that the unwanted monomials cancel reduces to an identity among evaluations of multilinear functions on $\F_2^m$ (\Cref{prop:table-to-row,lem:id-to-table}), which we prove by splitting along a chain of subspaces (\Cref{lem:general-interp}).

\paragraph{The schedule.}
Stage $j$ lifts the design $G_{j-1}$ and then lowers it. In the simplest schedule (\Cref{thm:stages}), $G_j$ has about $2^{j+1}$ positions, and its query sets and answer sets have $O(j)$ positions. The number of entries per term stays $2^{O(j)}$, so a lowering of gap at most $j$ applies to every answer set with $\Omega(j)$ positions, and the answer cap is chosen this large. The lift doubles the answer cap, and $O(1)$ lowerings of gap at most $j$ bring it back, each adding at most one position to every query set. At $J \approx \log\log n$ both caps are $O(\log\log n)$, and the communication is $2^{O((\log\log n)^2)}$.

Two observations improve the constant in the exponent. First, only the final design's sets are sent, so the answer sets may be large during the construction. If they have about $J^2$ positions, much more than the logarithm of the number of entries, then the degree bound of \Cref{thm:row-poly} allows a gap equal to a fixed fraction of the answer set. This fraction depends only on how fast the degree bound grows with $h$, so fewer lowerings undo the doubling caused by one lift. A few final lowerings bring the answer sets down to $O(J)$ positions. Second, the upload is governed by the number of query sets that occur rather than by all sets of the query cap. A lowering at stage $j$ adds one position, chosen among about $2^{j+1}$, to each query set, so it adds about $j$ to the logarithm of the number of query sets. If $\nu$ lowerings undo one lift, summing $\nu j$ over the stages $j \le J$ bounds the logarithm of the upload by about $\nu J^2/2$. \Cref{sec:schedule} works out the resulting constant with the row polynomials of \Cref{thm:row-poly} (\Cref{thm:main}), and \Cref{sec:finer} lowers it to the constant $c^*$ of \Cref{thm:intro-main} with row polynomials of smaller degree (\Cref{thm:main-sharp}).

\subsection{More servers and privacy against \texorpdfstring{$t$}{t} servers}\label{sec:ov-multi}

\paragraph{Answer recursion.}
Fix the first server's query $\by$. The bit $\sum_z \DB_z F(\bl(z), \by(z))$ that it would contribute if it knew the target is a polynomial of degree at most $T$ in the bits of the target, since $\bl$ enters only through monomials $\bl^\ba$ with $|\ba| \le T$. Instead of sending all coefficients, the server can act as a database for two further servers, which retrieve the value of this polynomial at the target with a second design, in the spirit of Kushilevitz and Ostrovsky~\cite{KO97}. Lowerings that shrink the answer sets by a constant factor make each level of this recursion reduce the degree by a constant factor, and each level of the recursion doubles the number of servers. This gives communication $2^{O((\log\log n)^2/\log s)}$ with $s$ servers, for $2 \le s \le \log n$ (\Cref{prop:binary-recursion,cor:s-servers-all}).

In \Cref{sec:one-sided} we treat the two servers of a level differently: one server computes an exact one-bit function of tables on sets of at most two positions, and only the other keeps a residual polynomial, whose degree is smaller by about one eighth (\Cref{prop:onesided-78}). The servers then form a path rather than a tree, and $O(\log\log n)$ servers reach polylogarithmic communication with one-bit answers (\Cref{thm:loglog-servers}).

\paragraph{The server tree.}
For $t$-privacy with $t + 1$ servers we use the tree of Barkol, Ishai, and Weinreb~\cite{BIW10} (\Cref{prop:fork}). A two-server scheme is at the root, and the answer of each of its servers is retrieved privately by a subtree of servers, as if that answer were a database. A coalition that misses a server in each subtree learns nothing about either query, and a coalition that sees one whole subtree learns only one of two queries, which is independent of the target by $1$-privacy. A balanced tree with $t + 1$ leaves has depth $r = \lceil \log(t+1) \rceil$. After padding every term of our design to exactly $d$ entries (\Cref{lem:rep-ordering}), each answer bit of a server is a sum over records of a product of $d$ table lookups. A subtree therefore has to retrieve one coordinate of such a sum of products, and a design at a later stage does this over a larger alphabet, whose letters are the pairs $(\bu, \gamma)$ of a query set $\bu$ and a word $\gamma$ on $\bu$. Each level of the tree multiplies the logarithm of the alphabet by $O(\log\log n)$, which turns the exponent $2$ into $r + 1$ (\Cref{thm:t-private}).

\subsection{Doubly-efficient PIR}\label{sec:ov-fast}

Without preprocessing, the servers together must read $n$ bits of the database in expectation for every query~\cite{BIM00}. To answer in time $n^\varepsilon$ after preprocessing, each answer bit must be a sum of few precomputed bits. The doubly-efficient instantiation (\Cref{thm:intro-depir}) uses the row polynomial $Z_1 \cdots Z_D$ of gap one in every lowering (\Cref{sec:ov-lowering}), and the designs it builds have this structure, for the following reason.

In a gap-one lowering, each new term takes exactly one entry from each row, and that entry is a linear function of the row's entries over $K$. Unwinding the construction from the last stage down to a fixed stage $j_*$, each answer bit becomes a sum of products $\phi_1 \cdots \phi_d$, $d = 2^{J - j_*}$, in which each factor $\phi_\ell$ depends only on the record's letters in one block of $w_{j_*} = O_\varepsilon(1)$ positions and on a short summary of the query (\Cref{sec:depir-two}). Two points keep this expansion small. First, the projection from $K$ to $\F_2$ is applied once to each product of the linear forms $\zeta_i$ of the rows, through one Lagrange interpolation formula, rather than to each factor (\Cref{sec:lowering-interp}). Second, the evaluations at stage $j$ can be moved down to a field of size $2^{O(j)}$. Together, these make the number of products grow by a factor of only $2^{O(j^2)}$ at stage $j$. In total there are $2^{O(j_*^2 d)}$ products. After fixing the record's letters on the $O(j_* d)$ pivot and answer positions, each product depends on the record only through its $d$ blocks.

A server therefore stores, for each product, each assignment to those positions, and each $d$-tuple of block summaries, the corresponding sum of database bits: $2^{O_\varepsilon(d)} = \operatorname{poly}(n)$ bits. To answer, it reads one stored bit for each product and assignment, $2^{O(j_*^2 d)} \le n^\varepsilon$ bits for a suitable $j_* = O(\log(1/\varepsilon))$, and adds them up with a fixed XOR circuit (\Cref{thm:depir-two}).

These counts of probes and gates leave out the time to compute which bits to read, and we bound this time as well. The address of each bit read contains $d$ block summaries, computed from the query. By its definition, a coordinate of a block summary is a sum over all subsets of the $O(j_* d)$ fixed positions, too many to add one by one. But it is also one coordinate of the composition of the linear maps of the lowerings between stage $j_*$ and the last stage, applied to the entries that one record reads from the query; the server evaluates it one lowering step at a time, in time $n^{o(1)}$. So each server answers in time $O_\varepsilon(n^\varepsilon)$ on a word RAM, including the time to compute its addresses and the wiring of its circuit. The preprocessing takes time polynomial in $n$, and the client, which does not use the designs, runs in time $2^{O((\log\log n)^3)}$ (\Cref{sec:depir-time}).

For $t$-privacy with $t + 1$ servers, the same unwinding is applied at every node of the server tree (\Cref{thm:depir-t}).

\subsection{Codes, distributed point functions, and secret sharing}\label{sec:ov-compilers-lb}

\paragraph{One-bit answers.}
A binary perfectly smooth locally decodable code with $q$ queries is a $q$-server scheme with one-bit answers and XOR reconstruction. Our two-server answers have many bits, but they and the reconstruction are $\F_2$-linear. Four servers with one-bit answers follow from two servers by the doubling of~\cite{BIKR02} or by recursing on the answers (\Cref{cor:4ldc-doubling,cor:4ldc-2step}). For three servers we use $2$-privacy (\Cref{lem:cyclic-compile}). Given a $2$-private three-server scheme with linear answers $\ans_b$ and reconstruction $\sum_b \langle \mathbf{c}_b, \ans_b \rangle = \DB_i$, the client picks uniform masks $\mathbf{m}_b$ and sends server $b$ the queries of servers $b$ and $b+1$ (indices modulo $3$) together with $\mathbf{c}_b + \mathbf{m}_b$ and $\mathbf{m}_{b+1}$. Server $b$ returns the single bit $\langle \mathbf{c}_b + \mathbf{m}_b, \ans_b \rangle + \langle \mathbf{m}_{b+1}, \ans_{b+1}\rangle$. The masks cancel in the sum of the three bits, and each server sees two queries, which are independent of the target by $2$-privacy, and two uniform vectors. This gives the codes and distributed point functions for three parties (\Cref{cor:3ldc,cor:3dpf}).

\paragraph{Conditional disclosure of secrets.}
If the client multiplies the shift by a secret bit $\sigma$, sending tables $\by$ and $\by + \sigma \bd$, the reconstruction returns $\sigma \cdot \DB_i$ (\Cref{lem:shift-identity}). With the transformation of Liu, Vaikuntanathan, and Wee~\cite{LVW17}, Alice, who holds $\DB$, and Bob, who holds $i$, can then reveal $\sigma$ to a referee exactly when $\DB_i = 1$ (\Cref{thm:cds-2party}).

\subsection{The lower bound}\label{sec:ov-lb}

Consider a two-server scheme over a finite field $\F$ in which the client reconstructs $\DB_i$ as a linear function of the two answers. Replacing each server's answer map by its differences on unit databases makes it linear in $\DB$ (\Cref{lem:unit-linearize}): for every target $i$ and every pair $(\qu_1, \qu_2)$ of queries that the client may send for it, there are vectors $\bv_1, \bv_2$ with $\bv_1^\top \mathbf{M}_{\qu_1} + \bv_2^\top \mathbf{M}_{\qu_2} = \mathbf{e}_i^\top$, where $\mathbf{M}_\qu$ is the matrix of the answer to $\qu$.

Adjoin $n$ algebraically independent elements $\xi_1, \dots, \xi_n$ to $\F$, and map the coordinate $j$ to the vector $\mathbf{m}(\xi_j) = (\xi_j^d, \dots, \xi_j^{2d-1})$. Each pair of reconstruction vectors gives points $Z_1 = \sum_j (\bv_1^\top \mathbf{M}_{\qu_1})_j\, \mathbf{m}(\xi_j)$ and $Z_2$ with $Z_1 + Z_2 = \mathbf{m}(\xi_i)$. By counting dimensions, a nonzero multilinear polynomial $P$ of a suitable degree $k$ vanishes at the points of all queries to the first server, while its $k$-th derivative in a suitable direction is a nonzero constant. So if we differentiate one variable at a time, alternating between the two servers' points, the vanishing stops at some step: for many targets, a derivative vanishes at the point of one server while the next derivative does not vanish at the point of the other. When $P(Z_1) = 0$ and $Q(Z_2) \ne 0$ for a derivative $Q$ of $P$, substituting $Z_1 = \mathbf{m}(\xi_i) - Z_2$ shows that $\xi_i$ is a root of a nonzero polynomial whose coefficients lie in a field generated by few elements determined by $\qu_2$. Since the $\xi_j$ are algebraically independent, only few targets $i$ can be algebraic over that field. Averaging over $\qu_2$, using privacy, bounds $n$ in terms of the answer and query lengths, and optimizing $k$ gives $\Omega(\log^2 n/\log\log n)$ (\Cref{lem:transcendence-bound,thm:linear-lb}).

\section{Preliminaries}\label{sec:prelims}

This section fixes notation and collects the definitions used in the rest of the paper. \Cref{sec:notation} states the notation, a lemma on polynomials over the Boolean cube, and the facts about fields of characteristic two that later sections use. \Cref{sec:schemes} defines multi-server schemes, product tasks, and the two cost models for doubly-efficient PIR. \Cref{sec:ldc-dpf-cds} defines locally decodable codes, distributed point functions, conditional disclosure of secrets and forbidden-graph secret sharing, which appear only in \Cref{sec:compiled}.

\subsection{Notation and algebraic facts}\label{sec:notation}

\paragraph{General notation.}
We write $\N = \{0, 1, 2, \dots\}$, $[m] = \{1, \dots, m\}$ for an integer $m \ge 0$, and $\F_2 = \{0, 1\}$ for the field with two elements. Logarithms are base~$2$, unless otherwise specified. Empty sums are $0$, and empty products are $1$. For a statement $P$, $\mathbf{1}[P]$ is $1$ if $P$ holds and $0$ otherwise. Vectors are written in bold and their coordinates in plain type. Matrices are bold capitals, such as $\mathbf{M}$, with entries $M_{j,i}$ in plain type. Field elements, linear maps, words over $\Sigma$ and table families are in plain type. Vectors are column vectors: a matrix acts on a vector as $\mathbf{M}\bv$, a vector on its left is written $\bv^\top\mathbf{M}$, where $^\top$ denotes the transpose, and $\langle \bx, \by \rangle = \bx^\top\by$ is the standard bilinear form. A subset $R$ of a finite set $S$ is identified with its indicator vector $\mathbf{1}_R \in \{0,1\}^S$, and for a vector $\bx$ indexed by $S$ we write $\bx^R = \prod_{r \in R} x_r$. The \emph{binary weight} $\wt(e)$ of an integer $e \ge 0$ is the number of ones in its binary expansion, and $\wt(\bv)$ is the number of nonzero coordinates of a vector $\bv$ over $\F_2$. The database is $\DB \in \{0,1\}^n$. Throughout, $n \ge 2$.

\paragraph{Asymptotic notation.}
$O$, $\Omega$ and $o$ refer to $n \to \infty$, or to the parameter named, and a bound that uses them holds for all sufficiently large $n$. Their constants are absolute unless a subscript names what they depend on ($O_t$, $O_c$, $O_{A,c_0}$).

\paragraph{Records, positions and targets.}
We usually index the records by words. Fix an alphabet $\Sigma$ with $q = |\Sigma| \ge 2$ letters and a length $w$ with $n \le q^w$, identify $[n]$ with a subset of $\Sigma^w$, and set $\DB_z = 0$ for the remaining words $z$. The elements of $[w]$ are \emph{positions}. Sets of positions are written in bold, as in $\ba, \bu, \bs \subseteq [w]$, and are identified with their indicator vectors in $\{0,1\}^w$. For a word $z \in \Sigma^w$ and a set $\bs \subseteq [w]$, $z_\bs \in \Sigma^\bs$ is the restriction of $z$ to the positions in $\bs$. The target is a word $i \in \Sigma^w$. The \emph{agreement vector} of a record $z$ is $\bl(z) \in \{0,1\}^w$, where $\lambda_p(z) = 1$ exactly when $z_p = i_p$. Thus $\bl(z)^\bs = \mathbf{1}[z_\bs = i_\bs]$ for every set $\bs$ of positions, and $\bl(z)^{[w]} = 1$ exactly when $z = i$.

\paragraph{Polynomials on the Boolean cube.}
A polynomial is \emph{multilinear} if it has degree at most one in each variable. Designs are multilinear polynomials that we evaluate only at binary points, and the following well-known lemma lets us pass between polynomials and functions on the Boolean cube.

\begin{lemma}[Polynomials on the Boolean cube~{\cite[Section~2.1]{Juk12}}]\label{lem:boolean-cube}\leanref{lem:boolean-cube}
Let $S$ be a finite set and $X$ a vector space over $\F_2$. Every map $g \colon \{0,1\}^S \to X$ is given by a unique multilinear polynomial $g(\bx) = \sum_{R \subseteq S} c_R \bx^R$ with coefficients $c_R \in X$, namely
\[
  c_R = \sum_{R' \subseteq R} g(\mathbf{1}_{R'}) \qquad (R \subseteq S).
\]
Let $\deg g = \max\{|R| : c_R \ne 0\}$, with $\deg 0 = -\infty$. Then:
\begin{enumerate}[leftmargin=2em]
  \item If $\deg g < |S|$, then $\sum_{\bx \in \{0,1\}^S} g(\bx) = 0$, whereas $\sum_{\bx \in \{0,1\}^S} \bx^S = 1$.
  \item If $A \colon \{0,1\}^{S'} \to \{0,1\}^S$ is an affine map over $\F_2$ (for instance, a map that fixes some coordinates to constants and keeps the others), then $\deg(g \circ A) \le \deg g$.
\end{enumerate}
\end{lemma}

\begin{proof}[Proof sketch]
The representation, its uniqueness and the formula for the coefficients (the M\"obius inversion formula, whose signs disappear over $\F_2$) are in~\cite[Section~2.1]{Juk12}; apply them to each coordinate of $g$. For~(1), the formula with $R = S$ reads $c_S = \sum_{\bx \in \{0,1\}^S} g(\bx)$. For~(2), $\bx^R \circ A$ is a product of $|R|$ affine functions, and expanding it and replacing $x^2$ by $x$ gives monomials of degree at most $|R|$.
\end{proof}

\paragraph{Fields of characteristic two.}
Extension fields of $\F_2$ appear in three places: the lowering step of \Cref{sec:main} packs the bits of an answer set into one element of a field $\F_{2^m}$, the row polynomials of \Cref{sec:rowpoly} come from evaluations over $\F_{2^m}$, and the doubly-efficient schemes of \Cref{sec:depir} evaluate designs over small fields. They use the following well-known facts. Item~(4), trace duality, is needed only in \Cref{sec:rowpoly}, to write every $\F_2$-linear functional on $\F_{2^m}$ as a sum of the powers $z^{2^j}$, whose exponents have binary weight one.

\begin{lemma}[Fields of characteristic two~\cite{LN97}]\label{lem:char2-fields}\leanref{lem:char2-fields}
\leavevmode
\begin{enumerate}[leftmargin=2em]
  \item For every integer $m \ge 1$ there is a field $\F_{2^m}$ with $2^m$ elements. It is a vector space of dimension $m$ over $\F_2$, and its multiplicative group is cyclic of order $2^m - 1$. Hence $z^{2^m - 1} = 1$ for every $z \ne 0$, and if $\theta$ generates the multiplicative group, then $1, \theta, \dots, \theta^{m-1}$ is a basis of $\F_{2^m}$ over $\F_2$.
  \item In every field of characteristic two, the map $z \mapsto z^{2^j}$ is $\F_2$-linear for every integer $j \ge 0$. Consequently, if $e = \sum_{j \in E} 2^j$ is the binary expansion of an integer $e \ge 0$, then $z^e = \prod_{j \in E} z^{2^j}$ is a product of $\wt(e)$ functions of $z$ that are $\F_2$-linear.
  \item (Lagrange interpolation.) Over every field, if $x_1, \dots, x_N$ are distinct and $Q$ is a polynomial of degree less than $N$, then
  \[
    Q(Z) = \sum_{k=1}^{N} Q(x_k) \prod_{l \ne k} \frac{Z - x_l}{x_k - x_l}.
  \]
  In particular, the coefficient of $Z^{N-1}$ in $Q$ is $\sum_{k=1}^N Q(x_k) \prod_{l \ne k} (x_k - x_l)^{-1}$.
  \item (Trace duality.) The trace $\Tr(z) = \sum_{j=0}^{m-1} z^{2^j}$ is a nonzero $\F_2$-linear map $\F_{2^m} \to \F_2$, and every $\F_2$-linear map $\mu \colon \F_{2^m} \to \F_2$ has the form $\mu(z) = \Tr(cz)$ for a unique $c \in \F_{2^m}$.
\end{enumerate}
\end{lemma}

\begin{proof}[Proof sketch]
The existence of $\F_{2^m}$ and the cyclic multiplicative group in~(1) are~\cite[Theorems~2.5 and~2.8]{LN97}; a generator $\theta$ generates $\F_{2^m}$ as a field, so its minimal polynomial over $\F_2$ has degree $m$, which gives the power basis. Item~(2) follows from $(y + z)^2 = y^2 + z^2$ by squaring $j$ times. Item~(3) is Lagrange's interpolation formula~\cite[Theorem~1.71]{LN97}, and its second claim compares the coefficients of $Z^{N-1}$. Item~(4) is~\cite[Theorems~2.23 and~2.24]{LN97}.
\end{proof}

\subsection{Multi-server schemes}\label{sec:schemes}

We use the syntax of~\cite{HR26a}. Most of our schemes retrieve one bit, but the scheme of a design (\Cref{sec:design-to-pir}) and the server tree (\Cref{sec:t-private}) retrieve more general values, so we define schemes for an arbitrary function.

\begin{definition}[Multi-server schemes]\label{def:pir}\leanref{def:pir}
Let $\cX$, $\cC$ and $\cB$ be finite sets of databases, targets and values, and let $f \colon \cX \times \cC \to \cB$ be a function, the \emph{task}. An \emph{$s$-server scheme} for $f$ consists of three algorithms.
\begin{itemize}[leftmargin=2em]
  \item $\Query(i) \to (\st, \qu_1, \dots, \qu_s)$, a randomized algorithm that takes a target $i \in \cC$ and outputs a state $\st$, which the client keeps, and a query $\qu_b$ for each server $b \in [s]$. Its randomness is a seed $\omega$ drawn uniformly from a finite nonempty set $\Omega$, and $\Query(i; \omega)$ denotes its output on the seed $\omega$.
  \item $\Answer^{\DB}(\qu_b) \to \ans_b$, a deterministic algorithm that has access to a database $\DB \in \cX$ and maps a query to an answer. It may depend on the server $b$; when it does, we write $\Answer_b$.
  \item $\Reconstruct(\st, \ans_1, \dots, \ans_s)$, a deterministic algorithm that outputs a value in $\cB$.
\end{itemize}
For each server $b$, the query $\qu_b$ and the answer $\ans_b$ are bit strings whose lengths $|\qu_b|$ and $|\ans_b|$ depend only on the scheme. The scheme is \emph{correct} if
\[
  \Reconstruct\bigl(\st, \Answer^{\DB}(\qu_1), \dots, \Answer^{\DB}(\qu_s)\bigr) = f(\DB, i)
\]
for every database $\DB$, every target $i$ and every seed $\omega$, where $(\st, \qu_1, \dots, \qu_s) = \Query(i; \omega)$. Server $b$ receives $|\qu_b|$ bits and sends $|\ans_b|$ bits, and the \emph{communication} of the scheme is $\sum_{b \in [s]} (|\qu_b| + |\ans_b|)$.
\begin{itemize}[leftmargin=2em]
  \item For an integer $t \ge 0$, the scheme is \emph{$t$-private} if for every set $\cK \subseteq [s]$ of at most $t$ servers, the joint distribution of the queries $(\qu_b)_{b \in \cK}$ is the same for all targets. A $1$-private scheme is also called \emph{private}.
  \item A \emph{PIR scheme for $n$ records} is a scheme for the task $f(\DB, i) = \DB_i$, with $\cX = \{0,1\}^n$, $\cC = [n]$ and $\cB = \{0,1\}$.
  \item A PIR scheme has \emph{$\F_2$-linear reconstruction} if for every state $\st$ there are vectors $\mathbf{c}_b \in \F_2^{|\ans_b|}$ ($b \in [s]$) such that $\Reconstruct(\st, \bx_1, \dots, \bx_s) = \sum_{b \in [s]} \langle \mathbf{c}_b, \bx_b \rangle$ for all $\bx_1 \in \F_2^{|\ans_1|}, \dots, \bx_s \in \F_2^{|\ans_s|}$, not only for answers that occur. The scheme is \emph{linear} if, in addition, the map $\DB \mapsto \Answer^{\DB}(\qu)$ from $\F_2^n$ is $\F_2$-linear for every query $\qu$.
\end{itemize}
\end{definition}

Privacy against $t$ servers requires $t + 1$ servers for communication below $n$:

\begin{lemma}[Too few servers]\label{lem:min-servers}\leanref{lem:min-servers}
Let $t \ge 1$ and $1 \le s \le t$. In every correct, $t$-private $s$-server PIR scheme for $n$ records, $|\ans_1| + \dots + |\ans_s| \ge n$.
\end{lemma}

\begin{proof}
Since $s \le t$, the joint distribution of all $s$ queries is the same for every target. So some tuple $(\qu_1, \dots, \qu_s)$ occurs for every target $i$, with some state $\st_i$. By correctness, $\DB_i$ is determined by $\st_i$ and the answers to this tuple, for every $i$. Hence these $|\ans_1| + \dots + |\ans_s|$ bits determine $\DB \in \{0,1\}^n$. This is the single-server bound of~\cite[Section~5.1]{CGKS98}, applied to all $s$ servers together.
\end{proof}

\paragraph{Product tasks.}
In the scheme of a design, each bit of a server's answer is a sum over records of products of table entries, one entry for each of several positions. The server tree of \Cref{sec:t-private} retrieves such sums with further designs. The following task describes them; PIR is the special case of one component and point selectors.

\begin{definition}[Product task]\label{def:product-task}\leanref{def:product-task}
Let $\Sigma$ be a finite alphabet, $D \ge 1$ an integer (the \emph{arity}), and $I$ a finite set of \emph{components}, and for each $\kappa \in I$ let $\xi_\kappa \colon \cX \to \{0,1\}^{\Sigma^D}$ map a finite set $\cX$ of databases to \emph{arrays}. A \emph{selector} is a function $\Sigma \to \{0,1\}$. The \emph{product task} $(\Sigma, D, (\xi_\kappa)_{\kappa \in I})$ has as targets the families $\tau = (\tau_{\kappa, p})_{\kappa \in I,\, p \in [D]}$ of selectors, values in $\F_2^I$, and task function
\[
  f(\DB, \tau) = \Bigl( \sum_{z \in \Sigma^D} \xi_\kappa(\DB)_z \prod_{p \in [D]} \tau_{\kappa, p}(z_p) \Bigr)_{\kappa \in I}.
\]
\end{definition}

\paragraph{PIR as a product task.}
Let $n \le |\Sigma|^D$, identify $[n]$ with a subset of $\Sigma^D$, and let $\xi(\DB) \in \{0,1\}^{\Sigma^D}$ be $\DB$ extended by zeros. For a target $i \in [n] \subseteq \Sigma^D$, the \emph{point selectors} $\tau_p(\gamma) = \mathbf{1}[\gamma = i_p]$ give $f(\DB, \tau) = \DB_i$, because $z = i$ is the only word with $\prod_{p} \tau_p(z_p) = 1$. Hence every $t$-private scheme for the one-component product task $(\Sigma, D, \xi)$ gives a $t$-private PIR scheme for $n$ records with the same query and answer lengths, and the PIR scheme is linear if the given scheme has $\F_2$-linear reconstruction and answers that are $\F_2$-linear in the array.

\paragraph{Doubly-efficient PIR.}
Without preprocessing, the servers together must read $n$ bits of the database in expectation for every query~\cite{BIM00}. In PIR with preprocessing~\cite{BIM00}, called doubly-efficient PIR in the multi-server setting~\cite{GLM25,HR26b}, a scheme also has a deterministic algorithm $\Preprocess(\DB) \to \DB'$. It computes, from the database alone, a bit string $\DB'$ whose length $|\DB'|$, the \emph{storage}, depends only on $n$. Each server stores $\DB'$ and answers with $\Answer^{\DB'}$. We count the cost of a server in one of the following two models.

\begin{definition}[Servers that only read]\label{def:raw-probe}\leanref{def:raw-probe}
In a scheme with preprocessing, server $b$ \emph{only reads} if there is a map $\Addr$ from its queries to tuples of positions of $\DB'$ such that, for every database and every query $\qu$, its answer is the string of bits of $\DB'$ at the positions $\Addr(\qu)$, in order. Its \emph{number of probes} is the length of the tuple $\Addr(\qu)$, which equals $|\ans_b|$.
\end{definition}

\begin{definition}[Reads and a fixed XOR circuit]\label{def:xor-probe}\leanref{def:xor-probe}
In a scheme with preprocessing, server $b$ \emph{reads and applies a fixed XOR circuit} if there are a map $\Addr$ from its queries to tuples of positions of $\DB'$, all of the same length, and one circuit of fan-in-two XOR gates, with one input for each entry of the tuple and one output for each bit of $\ans_b$, such that for every database and every query $\qu$, its answer is the output of the circuit on the bits of $\DB'$ at the positions $\Addr(\qu)$. The circuit is the same for all queries and databases and receives no query bits; an output may be a gate, an input, or the constant $0$. The server's \emph{number of probes} is the length of $\Addr(\qu)$, and its \emph{number of XOR gates} is the number of gates of the circuit.
\end{definition}

When we say that a scheme has storage $c n^{\alpha}$, and $c n^{\varepsilon}$ probes and XOR gates per answer, we mean that every server has storage at most $c n^{\alpha}$, at most $c n^{\varepsilon}$ probes and at most $c n^{\varepsilon}$ XOR gates. In both models the probes are nonadaptive: the positions to read depend on the query alone. The models count the bits stored, the bits read and the XOR gates applied to them. They do not count the time to compute $\Preprocess$ or the addresses $\Addr(\qu)$, nor the client's computation.

\paragraph{Running time.}
We bound running times only for the doubly-efficient schemes of \Cref{sec:depir}; for all other schemes we bound only the communication. Running times are measured on the following word RAM. \Cref{sec:depir-time} bounds the time of the client and of the servers, including the time to compute the addresses, and the time to compute $\Preprocess$.

\begin{definition}[Word RAM and running time]\label{def:word-ram}\leanref{def:word-ram}
A \emph{word RAM} with words of $W$ bits has a memory of words with addresses $0, 1, \dots, 2^W - 1$. Each of the following is one \emph{step}: addition, subtraction, multiplication, and division with remainder of two words read as integers in $[0, 2^W)$, where a sum, difference or product is taken modulo $2^W$ and the high $W$ bits of a product are returned as a second word; a comparison of two words; a bitwise Boolean operation or a shift by fewer than $W$ positions; reading or writing the word at an address held in a word; and, for the client only, drawing a uniformly random word. A bit string, such as $\DB$, $\DB'$ or a message, is stored packed in consecutive words, and the party that holds it can read each of these words.

Running times are defined for a family of schemes, one for each $n$ and each value of the parameters of the family (here $t$ and $\varepsilon$), and for a bound $g$, a function of $n$ and the parameters.
\begin{itemize}[leftmargin=2em]
  \item \emph{Inputs.} Each party receives $n$, the word length $W$ and the integer parameters; the client also receives its target, and server $b$ receives $b$, its query and, as the scheme specifies, $\DB$ or $\DB'$. Nothing else is given. Each party computes every object it uses, such as designs, dictionaries, fields, matrices, row polynomials, addresses and the wiring of a circuit, and this computation is part of its time.
  \item \emph{Agreement.} Parties that do not communicate must use identical objects. So wherever a construction fixes or chooses an object, or shows only that it exists, all parties compute it by one deterministic algorithm; our constructions are correct for every choice, and in particular for this one. Only the client uses randomness, for its seed.
  \item \emph{Uniformity.} Each party runs one algorithm for all $n$. It may depend on parameters that are fixed, such as $t$ and $\varepsilon$, but not on $n$.
  \item \emph{Word length.} An algorithm uses only the addresses below some number $B(n)$, and it must be correct, and meet its time bound, for every word length $W$ with $2^W \ge n + B(n)$. If $B(n)$ is polynomial in $n$, the least such $W$ is $\Theta(\log n)$; for the doubly-efficient schemes it is $O_{t,\varepsilon}(\log n)$.
  \item \emph{What is timed.} The \emph{client runs in time $g$} if $\Query$ and $\Reconstruct$ together take at most $g$ steps, for every target, seed and answers. \emph{Each server runs in time $g$} if it computes its answer within $g$ steps, for every database and every query, from $\DB$ in a scheme without preprocessing and from $\DB'$ in a scheme with preprocessing; each statement says which. The \emph{preprocessing takes time $g$} if $\Preprocess$ computes $\DB'$ from $n$ and $\DB$ within $g$ steps, for every database.
\end{itemize}
\end{definition}

\subsection{Codes, distributed point functions and secret sharing}\label{sec:ldc-dpf-cds}

The objects in this subsection appear only in \Cref{sec:compiled}, where known compilers produce them from our schemes.

\begin{definition}[Locally decodable codes]\label{def:ldc}\leanref{def:ldc}
Let $n, N, s \ge 1$ be integers. A \emph{binary code} of length $N$ is a map $\mathsf{C} \colon \F_2^n \to \F_2^N$; it is \emph{linear} if $\mathsf{C}$ is $\F_2$-linear. An \emph{$s$-query XOR decoder} for $\mathsf{C}$ assigns to each $i \in [n]$ a probability distribution over tuples $(\nu_1, \dots, \nu_s) \in [N]^s$; on a tuple drawn from it, the decoder outputs $\mathsf{C}(\bx)_{\nu_1} + \dots + \mathsf{C}(\bx)_{\nu_s}$. The decoder is \emph{exact} if this sum equals $x_i$ for every $\bx \in \F_2^n$, every $i \in [n]$ and every tuple in the support of the distribution for $i$. It is \emph{perfectly smooth} if, for every $i \in [n]$ and every $b \in [s]$, the coordinate $\nu_b$ is uniformly distributed on $[N]$.
\end{definition}

An exact, perfectly smooth $s$-query XOR decoder corrects errors: if a word differs from $\mathsf{C}(\bx)$ in at most $\delta N$ positions, each of the $s$ queries hits one of them with probability at most $\delta$, so by a union bound the decoder outputs $x_i$ with probability at least $1 - s\delta$~\cite{KT00,Yek12}.

\begin{definition}[Distributed point functions~\cite{BGIK22}]\label{def:dpf}\leanref{def:dpf}
Let $n, s \ge 1$ be integers and $\mathbb{G}$ a finite abelian group (in this paper, a vector space over $\F_2$). For $i \in [n]$ and $g \in \mathbb{G}$, the \emph{point function} $P_{i,g} \colon [n] \to \mathbb{G}$ is given by $P_{i,g}(i) = g$ and $P_{i,g}(z) = 0$ for $z \ne i$. An \emph{$s$-party distributed point function} for these functions consists of an algorithm $\Gen(i, g) \to (\mathsf{key}_1, \dots, \mathsf{key}_s)$, whose randomness is a seed drawn uniformly from a finite nonempty set, as in \Cref{def:pir}, and whose keys are bit strings from finite sets, and deterministic algorithms $\Eval_b(\mathsf{key}_b, z) \in \mathbb{G}$ for $b \in [s]$ and $z \in [n]$, with the following properties.
\begin{itemize}[leftmargin=2em]
  \item \emph{Correctness:} for all $i \in [n]$, $g \in \mathbb{G}$ and $z \in [n]$, $\sum_{b \in [s]} \Eval_b(\mathsf{key}_b, z) = P_{i,g}(z)$ with probability~$1$.
  \item \emph{Perfect security:} for each $b \in [s]$, the distribution of $\mathsf{key}_b$ is the same for all $(i, g) \in [n] \times \mathbb{G}$.
\end{itemize}
The \emph{key size} is the largest length of a key, over all parties.
\end{definition}

\begin{definition}[Conditional disclosure of secrets~\cite{GIKM00,LVW17,LVW18}]\label{def:cds}\leanref{def:cds}
\leavevmode
\begin{enumerate}[leftmargin=2em]
  \item \emph{Split-index CDS for $\INDEX$.} Fix an alphabet $\Sigma$, an integer $w \ge 1$, and a partition of $[w]$ into $p \ge 1$ sets $P_1, \dots, P_p$, some possibly empty. \emph{Alice} holds a database $\DB \in \{0,1\}^{\Sigma^w}$, the \emph{index holder} $H_j$ ($j \in [p]$) holds the restriction $i_{P_j}$ of an index $i \in \Sigma^w$, and the referee \emph{Carol} knows $\DB$ and $i$. Alice and $H_1, \dots, H_p$ share a secret bit $\sigma$ and a string $\rho$ drawn uniformly from a finite set, which Carol does not know. Each of Alice and $H_1, \dots, H_p$ sends Carol one message of fixed length, computed deterministically from its input, $\sigma$ and $\rho$, and Carol outputs a bit computed deterministically from $\DB$, $i$ and the $p + 1$ messages. The \emph{communication} is the total length of the $p + 1$ messages. The protocol is \emph{correct} if Carol outputs $\sigma$ whenever $\DB_i = 1$, for all $\sigma$ and $\rho$, and \emph{private} if, whenever $\DB_i = 0$, the joint distribution of the $p + 1$ messages is the same for $\sigma = 0$ and $\sigma = 1$. For $p = 1$ this is two-party CDS for the index function on $q^w$ inputs, where $q = |\Sigma|$, and padding with zeros extends it to every number of inputs.
  \item \emph{CDS for a predicate.} For a predicate $f \colon \cX_1 \times \dots \times \cX_p \to \{0,1\}$, parties $1, \dots, p$ hold inputs $x_j \in \cX_j$ and share a secret bit $\sigma$ and a string $\rho$ drawn uniformly from a finite set; party $j$ sends one message of fixed length, computed deterministically from $x_j$, $\sigma$ and $\rho$, to a referee who knows $x_1, \dots, x_p$ and outputs a bit computed deterministically from them and the messages. The \emph{communication} is the total length of the $p$ messages. The protocol is \emph{correct} if the referee outputs $\sigma$ whenever $f(x_1, \dots, x_p) = 1$, for all $\sigma$ and $\rho$, and \emph{private} if, whenever $f(x_1, \dots, x_p) = 0$, the joint distribution of the $p$ messages is the same for $\sigma = 0$ and $\sigma = 1$.
\end{enumerate}
\end{definition}

\begin{definition}[Forbidden-graph secret sharing~\cite{BIKK14,LVW17}]\label{def:ss}\leanref{def:ss}
Let $\Gamma$ be a graph on the vertex set $[v]$, $v \ge 2$, whose edges are the \emph{forbidden pairs}. A \emph{forbidden-graph secret-sharing scheme} for $\Gamma$ is a map from a secret bit $\sigma$ and a seed drawn uniformly from a finite nonempty set to bit strings $\mathsf{sh}_1, \dots, \mathsf{sh}_v$, the \emph{shares}, such that (a) for every pair of distinct vertices that is not an edge, and for every set of at least three vertices, some function of the shares of the set equals $\sigma$ for every seed; and (b) for every single vertex and every edge, the joint distribution of the shares of the set is the same for $\sigma = 0$ and $\sigma = 1$. The \emph{share size} is the largest length of a share.
\end{definition}

\providecommand{\cI}{\mathcal{I}}
\providecommand{\cJ}{\mathcal{J}}
\providecommand{\cL}{\mathcal{L}}
\providecommand{\cM}{\mathcal{M}}

\section{Designs}\label{sec:designs}

In this section, we define designs and show that every design gives a two-server scheme whose communication depends only on its query sets and answer sets. \Cref{sec:design-basics} defines designs and records how the difference operator acts on monomials. \Cref{sec:design-to-pir} constructs the scheme of a design (\Cref{thm:design-to-pir}). \Cref{sec:cycle-lift} constructs the cycle lift, shows that lifting alone gives communication $2^{O(\sqrt{\log n \log\log n})}$, and shows why its designs need large answer sets; the lowering steps of \Cref{sec:main} start from there. Finally, \Cref{sec:group-algebra} relates designs to group algebras. Nothing later in the paper depends on \Cref{sec:group-algebra}.

\subsection{Designs and the difference operator}\label{sec:design-basics}

In this subsection $X$ is a finite set of positions, usually $X = [w]$. We allow other sets because the cycle lift places copies of a design on blocks of positions.

\begin{definition}[Designs]\label{def:design}\leanref{def:design}
Let $\cR_X$ be the set of multilinear polynomials over $\F_2$ in variables $\lambda_p$, one for each position $p \in X$, and \emph{entries} $y_\bu$, one for each set $\bu \subseteq X$. We write $\bl = (\lambda_p)_{p \in X}$ and $\by = (y_\bu)_{\bu \subseteq X}$, and $\by^S = \prod_{\bu \in S} y_\bu$ for a set $S$ of subsets of $X$. By \Cref{lem:boolean-cube} we identify $\cR_X$ with the set of functions $\{0,1\}^X \times \{0,1\}^{2^X} \to \F_2$. The monomials $\bl^\ba \by^S$ form a basis of $\cR_X$, and $\bl^\ba\by^S \cdot \bl^{\ba'}\by^{S'} = \bl^{\ba \cup \ba'}\by^{S \cup S'}$.
\begin{itemize}[leftmargin=2em]
  \item The \emph{terms} of $F \in \cR_X$ are the monomials that occur in $F$. A term $\bl^\ba\by^S$ has \emph{answer set} $\ba$, \emph{query sets} $\bu \in S$, and $|S|$ \emph{entries}. It is \emph{covering} if $\ba \cup \bigcup_{\bu \in S} \bu = X$. The families of query sets and of answer sets of the terms of $F$ are $\cU(F)$ and $\cA(F)$. We write $F = \sum_{\ba \subseteq X} \bl^\ba f_\ba(\by)$ and call $f_\ba$ the \emph{coefficient} of $\ba$; it is zero unless $\ba \in \cA(F)$.
  \item $F$ has \emph{query cap} $k$, \emph{answer cap} $T$ and \emph{table degree} $d$ if $|\bu| \le k$ for every $\bu \in \cU(F)$, $|\ba| \le T$ for every $\ba \in \cA(F)$, and every term of $F$ has at most $d$ entries.
  \item The \emph{shift} is $\bd(\bl) \in \{0,1\}^{2^X}$, with $\bd(\bl)_\bu = \bl^\bu$, and the \emph{difference operator} is $(\Delta F)(\bl, \by) = F(\bl, \by + \bd(\bl)) + F(\bl, \by)$.
  \item $F$ is a \emph{design} on $X$ if $\Delta F = \bl^X$, that is,
  \begin{equation}\label{eq:design}
    F\bigl(\bl, \by + \bd(\bl)\bigr) + F(\bl, \by) = \prod_{p \in X} \lambda_p \qquad \text{for all } \bl \in \{0,1\}^X \text{ and } \by \in \{0,1\}^{2^X}.
  \end{equation}
\end{itemize}
\end{definition}

The difference operator is $\F_2$-linear, and it acts on monomials as follows.

\begin{lemma}[Monomials and renaming]\label{lem:diff-basic}\leanref{lem:diff-basic}
\leavevmode
\begin{enumerate}[leftmargin=2em]
  \item For every set $\ba \subseteq X$ and every set $S$ of subsets of $X$,
  \[
    \Delta(\bl^\ba \by^S) = \sum_{\emptyset \ne S' \subseteq S} \bl^{\ba \cup \bigcup_{\bu \in S'} \bu}\, \by^{S \setminus S'} .
  \]
  In particular $\Delta(\bl^\ba) = 0$, so deleting the terms without entries from a design leaves a design with the same query sets, no new answer sets, and the same caps and table degree.
  \item Let $\phi \colon X \to X'$ be a bijection, and let $\phi F \in \cR_{X'}$ be obtained from $F \in \cR_X$ by replacing every term $\bl^\ba \by^S$ by $\bl^{\phi(\ba)} \prod_{\bu \in S} y_{\phi(\bu)}$. Then $\Delta(\phi F) = \phi(\Delta F)$. Hence $\phi F$ is a design if and only if $F$ is, and $\phi$ preserves the caps, the number of entries of each term, and covering terms. Moreover, if $X \subseteq X''$, the difference of $F \in \cR_X$ computed in $\cR_{X''}$ is the same polynomial as its difference computed in $\cR_X$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), expand $\bl^\ba \prod_{\bu \in S}(y_\bu + \bl^\bu)$. Choosing $\bl^\bu$ for the sets $\bu$ in some $S' \subseteq S$ and $y_\bu$ for the others gives $\bl^\ba \prod_{\bu \in S'} \bl^\bu\, \by^{S \setminus S'}$, and $\bl^\ba \prod_{\bu \in S'}\bl^\bu = \bl^{\ba \cup \bigcup_{\bu \in S'}\bu}$ because $\lambda_p^2 = \lambda_p$. The choice $S' = \emptyset$ gives $\bl^\ba\by^S$, which cancels in $\Delta$. If $S = \emptyset$, the sum is empty. Since $\Delta$ is linear, removing the terms without entries does not change $\Delta F$.

For~(2), the substitution $\lambda_p \mapsto \lambda_{\phi(p)}$, $y_\bu \mapsto y_{\phi(\bu)}$ is a ring isomorphism $\cR_X \to \cR_{X'}$, and it maps $y_\bu + \bl^\bu$ to $y_{\phi(\bu)} + \bl^{\phi(\bu)}$. So it commutes with $\Delta$, and it maps $\bl^X$ to $\bl^{X'}$. As $\phi$ is a bijection, it preserves the sizes of all sets and the covering property. The last claim follows from~(1), whose right-hand side does not depend on the ambient set.
\end{proof}

\paragraph{Coefficients in an extension field.}
The lowering step of \Cref{sec:main} and the doubly-efficient schemes first write polynomials with coefficients in an extension field $K \supseteq \F_2$ and then project them to $\F_2$. For a multilinear polynomial $g = \sum_{\ba, S} c_{\ba, S}\, \bl^\ba \by^S$ with coefficients in $K$ and an $\F_2$-linear map $\pi \colon K \to \F_2$, let $\pi_* g = \sum_{\ba, S} \pi(c_{\ba,S})\, \bl^\ba\by^S$. Then $(\pi_* g)(\bl, \by) = \pi(g(\bl, \by))$ at every binary point, because every monomial takes a value in $\{0,1\}$ there. Define $\Delta g$ by the same formula as for $\cR_X$. By \Cref{lem:diff-basic}(1), $\Delta$ maps each monomial to a sum of monomials with coefficients in $\F_2$, so $\Delta(\pi_* g) = \pi_*(\Delta g)$. In particular, if $\pi(1) = 1$ and $\Delta g$ has all its coefficients in $\F_2$, then $\Delta(\pi_* g) = \Delta g$.

\paragraph{Covering terms.}
If a term $\bl^\ba\by^S$ is not covering, some position $p$ lies neither in $\ba$ nor in any query set of the term. By \Cref{lem:diff-basic}(1), $\lambda_p$ then divides no monomial of $\Delta(\bl^\ba\by^S)$. So terms that are not covering cannot produce $\bl^X$, and they can be removed:

\begin{lemma}\label{lem:normalise}\leanref{lem:normalise}
\leavevmode
\begin{enumerate}[leftmargin=2em]
  \item If $F$ is a design on $X$, then the sum of the covering terms of $F$ that have at least one entry is a design on $X$.
  \item (Inclusion--exclusion sieve.) Let $\ba \subseteq \bs \subseteq X$, and let $g(\by)$ be a sum of monomials $\by^S$ that each satisfy $X \setminus \bs \subseteq \ba \cup \bigcup_{\bu \in S}\bu$. Then
  \[
    \sum_{\bv \subseteq \bs \setminus \ba} g\Bigl( \bigl( \mathbf{1}[\bu \cap \bv = \emptyset]\, y_\bu \bigr)_{\bu \subseteq X} \Bigr)
  \]
  is the sum of those monomials $\by^S$ of $g$ for which $\bl^\ba \by^S$ is covering.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), let $\Pi$ be the linear map on $\cR_X$ that keeps every covering monomial and maps every other monomial to $0$. By \Cref{lem:diff-basic}(1), each monomial of $\Delta(\bl^\ba\by^S)$ is $\bl^{\ba'}\by^{S \setminus S'}$ with $\ba' = \ba \cup \bigcup_{\bu \in S'}\bu$, so $\ba' \cup \bigcup_{\bu \in S \setminus S'} \bu = \ba \cup \bigcup_{\bu \in S}\bu$. Hence $\Delta$ maps covering monomials to sums of covering monomials and the other monomials to sums of other monomials, and $\Pi\Delta = \Delta\Pi$. Applying $\Pi$ to $\Delta F = \bl^X$, which is covering, gives $\Delta(\Pi F) = \bl^X$. Removing from $\Pi F$ its term without entries, if there is one, leaves a design by \Cref{lem:diff-basic}(1).

For~(2), by linearity we may assume that $g = \by^S$. Let $W = \ba \cup \bigcup_{\bu \in S}\bu$, so $X \setminus \bs \subseteq W$. The substitution keeps $\by^S$ if no set in $S$ meets $\bv$, and maps it to $0$ otherwise. Since $\bv$ is disjoint from $\ba$, the monomial is kept exactly when $\bv \cap W = \emptyset$, that is, when $\bv \subseteq \bs \setminus W$. There are $2^{|\bs \setminus W|}$ such sets $\bv$, an odd number exactly when $\bs \subseteq W$, that is, when $W = X$.
\end{proof}

\subsection{The scheme of a design}\label{sec:design-to-pir}

We now show that every design $F$ on $[w]$ gives a two-server scheme (\Cref{thm:design-to-pir}). The client sends each server one table for each query set, and a server returns one bit for each answer set $\ba$ and each word $\gamma \in \Sigma^\ba$. We state the scheme for every alphabet and every product task, because \Cref{sec:t-private,sec:depir} use it in that form. For two-server PIR as in \Cref{sec:overview}, take $\Sigma = \{0,1\}$, one component and point selectors. The scheme rests on one identity, the shift identity~\eqref{eq:shift-identity}, which \Cref{sec:cds} also uses with a secret bit $\sigma$.

\paragraph{Setup.}
Fix a design $F = \sum_\ba \bl^\ba f_\ba(\by)$ on $[w]$, an alphabet $\Sigma$ with $q \ge 1$ letters, and two families $\Us \supseteq \cU(F)$ and $\As \supseteq \cA(F)$ of subsets of $[w]$, the \emph{dictionaries}, known to all parties. (Later constructions bound the communication through explicit dictionaries, which is easier than determining which sets remain after cancellations. Otherwise we take $\Us = \cU(F)$ and $\As = \cA(F)$.) For a family $\cS$ of sets of positions, let $\cost_q(\cS) = \sum_{\bs \in \cS} q^{|\bs|}$.
\begin{itemize}[leftmargin=2em]
  \item A \emph{table family} is a family $Y = (Y_\bu)_{\bu \in \Us}$ of tables $Y_\bu \colon \Sigma^\bu \to \F_2$. The table families form a vector space over $\F_2$ of dimension $\cost_q(\Us)$. A record $z \in \Sigma^w$ \emph{reads} the entries $Y[z] \in \{0,1\}^{2^{[w]}}$ given by $Y[z]_\bu = Y_\bu(z_\bu)$ for $\bu \in \Us$ and $Y[z]_\bu = 0$ otherwise.
  \item The \emph{answer} to a table family $Y$ on an array $\xi \in \{0,1\}^{\Sigma^w}$ is the vector $\Ans(\xi, Y)$ of $\cost_q(\As)$ bits with coordinates
  \[
    \Ans(\xi, Y)_{\ba, \gamma} = \sum_{z \in \Sigma^w :\, z_\ba = \gamma} \xi_z\, f_\ba(Y[z]) \qquad (\ba \in \As,\ \gamma \in \Sigma^\ba).
  \]
  \item For selectors $\tau = (\tau_p)_{p \in [w]}$, the \emph{shift} $\bd(\tau)$ is the table family with $\bd(\tau)_\bu(\gamma) = \prod_{p \in \bu} \tau_p(\gamma_p)$, and the \emph{selector vector} $\sel(\tau)$ has coordinates $\sel(\tau)_{\ba,\gamma} = \prod_{p \in \ba}\tau_p(\gamma_p)$. For a target $i \in \Sigma^w$, we write $\bd(i)$ and $\sel(i)$ for $\bd(\tau)$ and $\sel(\tau)$ with the point selectors $\tau_p(\gamma) = \mathbf{1}[\gamma = i_p]$. Then $\bd(i)_\bu$ is the indicator of the word $i_\bu$, and $\sel(i)_{\ba,\gamma} = \mathbf{1}[\gamma = i_\ba]$.
\end{itemize}
For a record $z$, put $\lambda_p(z) = \tau_p(z_p)$; for point selectors, $\bl(z)$ is the agreement vector. Then $\bd(\tau)[z]_\bu = \bl(z)^\bu$ for $\bu \in \Us$: the shift table family is read by $z$ as the shift $\bd(\bl(z))$ of \Cref{def:design}.

\begin{lemma}[Shift identity]\label{lem:shift-identity}\leanref{lem:shift-identity}
In the setup above, for every array $\xi \in \{0,1\}^{\Sigma^w}$, all selectors $\tau$, every table family $Y$ and every $\sigma \in \{0,1\}$,
\begin{equation}\label{eq:shift-identity}
  \bigl\langle \Ans\bigl(\xi, Y + \sigma\bd(\tau)\bigr) + \Ans(\xi, Y),\ \sel(\tau) \bigr\rangle = \sigma \sum_{z \in \Sigma^w} \xi_z \prod_{p \in [w]} \tau_p(z_p).
\end{equation}
In particular, for a target $i \in \Sigma^w$, $\langle \Ans(\xi, Y + \sigma\bd(i)) + \Ans(\xi, Y), \sel(i)\rangle = \sigma\, \xi_i$.
\end{lemma}

\begin{proof}
First, for every table family $Y'$,
\begin{align*}
  \bigl\langle \Ans(\xi, Y'), \sel(\tau) \bigr\rangle
  &= \sum_{\ba \in \As} \sum_{\gamma \in \Sigma^\ba} \prod_{p \in \ba}\tau_p(\gamma_p) \sum_{z :\, z_\ba = \gamma} \xi_z f_\ba(Y'[z]) \\
  &= \sum_{z \in \Sigma^w} \xi_z \sum_{\ba \in \As} \bl(z)^\ba f_\ba(Y'[z])
  = \sum_{z \in \Sigma^w} \xi_z\, F\bigl(\bl(z), Y'[z]\bigr),
\end{align*}
where the last step uses $f_\ba = 0$ for $\ba \notin \cA(F) \subseteq \As$.

Now let $Y' = Y + \sigma\bd(\tau)$, and fix a record $z$. For $\bu \in \Us$ we have $Y'[z]_\bu = Y[z]_\bu + \sigma\bl(z)^\bu$, so $Y'[z]$ and $Y[z] + \sigma\bd(\bl(z))$ agree on every coordinate in $\Us$. As $F$ depends only on the entries $y_\bu$ with $\bu \in \cU(F) \subseteq \Us$, we get $F(\bl(z), Y'[z]) = F(\bl(z), Y[z] + \sigma\bd(\bl(z)))$. Adding the first display for $Y'$ and for $Y$, the left-hand side of~\eqref{eq:shift-identity} becomes
\[
  \sum_{z \in \Sigma^w} \xi_z \Bigl( F\bigl(\bl(z), Y[z] + \sigma\bd(\bl(z))\bigr) + F\bigl(\bl(z), Y[z]\bigr) \Bigr).
\]
For $\sigma = 0$ this is $0$. For $\sigma = 1$ the bracket is $(\Delta F)(\bl(z), Y[z]) = \bl(z)^{[w]} = \prod_{p \in [w]} \tau_p(z_p)$, because $F$ is a design. For point selectors, $\prod_p \tau_p(z_p) = \mathbf{1}[z = i]$.
\end{proof}

\paragraph{The scheme.}
Let $(\Sigma, D, (\xi_\kappa)_{\kappa \in I})$ be a product task with $D \le w$ (\Cref{def:product-task}), and fix a letter $\diamond \in \Sigma$. We pad arrays and targets to length $w$. For a database $\DB$ and a word $z \in \Sigma^w$, let $\hat\xi_\kappa(\DB)_z = \xi_\kappa(\DB)_{z_{[D]}}$ if $z_p = \diamond$ for every $p \in [w] \setminus [D]$, and $\hat\xi_\kappa(\DB)_z = 0$ otherwise. Extend a target $\tau$ by the selectors $\tau_{\kappa,p}(\gamma) = \mathbf{1}[\gamma = \diamond]$ for $p \in [w] \setminus [D]$, and write $\tau_\kappa = (\tau_{\kappa,p})_{p \in [w]}$.

\textbf{Query.} On a target $\tau$, the client draws independent uniform table families $Y_\kappa$, one for each component $\kappa \in I$. It sends $\qu_1 = (Y_\kappa)_{\kappa \in I}$ to the first server and $\qu_2 = (Y_\kappa + \bd(\tau_\kappa))_{\kappa \in I}$ to the second, and keeps $\st = \tau$.

\textbf{Answer.} On a query $(Y'_\kappa)_{\kappa \in I}$, a server returns $\bigl(\Ans(\hat\xi_\kappa(\DB), Y'_\kappa)\bigr)_{\kappa \in I}$.

\textbf{Reconstruction.} On answers $\ans_1 = (\ans_{1,\kappa})_{\kappa \in I}$ and $\ans_2 = (\ans_{2,\kappa})_{\kappa \in I}$, the client outputs $\bigl(\langle \ans_{1,\kappa} + \ans_{2,\kappa}, \sel(\tau_\kappa)\rangle\bigr)_{\kappa \in I}$.

For PIR, take one component, $D = w$, $\xi(\DB)$ the database extended by zeros to $\Sigma^w$, and point selectors. The client then sends one table family $Y$ to the first server and the same tables with the entry at $i_\bu$ of each table $Y_\bu$ flipped to the second. A server returns the bits $\sum_{z :\, z_\ba = \gamma}\DB_z f_\ba(Y[z])$, and the client adds the coordinates $(\ba, i_\ba)$ of both answers over all $\ba \in \As$.

\begin{theorem}[The scheme of a design]\label{thm:design-to-pir}\leanref{thm:design-to-pir}
Let $F$ be a design on $[w]$ with dictionaries $\Us \supseteq \cU(F)$ and $\As \supseteq \cA(F)$, and let $\Sigma$ be an alphabet with $q \ge 1$ letters.
\begin{enumerate}[leftmargin=2em]
  \item For every product task $(\Sigma, D, (\xi_\kappa)_{\kappa \in I})$ with $D \le w$, the scheme above is a correct two-server scheme in which, for every target, each server's query is uniformly distributed over all $|I|$-tuples of table families; in particular, it is private. Each server receives $|I|\cost_q(\Us)$ bits and sends $|I|\cost_q(\As)$ bits.
  \item Each server's answer is $\F_2$-linear in the arrays $(\xi_\kappa(\DB))_{\kappa \in I}$. Reconstruction is $\F_2$-linear: if the two answers for $\kappa$ are replaced by any strings $\bx_1, \bx_2$, the output for $\kappa$ is $\langle \bx_1 + \bx_2, \sel(\tau_\kappa)\rangle$.
\end{enumerate}
In particular, for every $n \le 2^w$ there is a correct, private and linear two-server PIR scheme for $n$ records with $\F_2$-linear reconstruction, in which each server receives $\cost_2(\Us)$ bits and sends $\cost_2(\As)$ bits.
\end{theorem}

\begin{proof}
\emph{Correctness.} Fix a component $\kappa$ and the table family $Y_\kappa$. By \Cref{lem:shift-identity} with $\sigma = 1$, $\xi = \hat\xi_\kappa(\DB)$ and the selectors $\tau_\kappa$, the client's output for $\kappa$ is $\sum_{z \in \Sigma^w}\hat\xi_\kappa(\DB)_z \prod_{p \in [w]}\tau_{\kappa,p}(z_p)$. The array $\hat\xi_\kappa(\DB)$ vanishes unless $z_p = \diamond$ for all $p > D$, and then $\tau_{\kappa,p}(z_p) = 1$ for these $p$. So the sum is $\sum_{z' \in \Sigma^D}\xi_\kappa(\DB)_{z'}\prod_{p \in [D]}\tau_{\kappa,p}(z'_p)$, the value of the task for $\kappa$. This holds for every choice of the table families.

\emph{Privacy.} The first server receives independent uniform table families. The second receives $(Y_\kappa + \bd(\tau_\kappa))_{\kappa}$; adding a fixed vector is a bijection of the space of table families, so this query is uniform as well, for every target.

\emph{Cost.} A table family has $q^{|\bu|}$ bits for each $\bu \in \Us$, that is $\cost_q(\Us)$ bits, and $\Ans(\xi, Y)$ has one bit for each $\ba \in \As$ and $\gamma \in \Sigma^\ba$, that is $\cost_q(\As)$ bits.

\emph{Linearity.} For a fixed query, each bit $\Ans(\xi, Y)_{\ba,\gamma}$ is a sum of coordinates of $\xi$ whose coefficients $f_\ba(Y[z])$ do not depend on $\xi$, and the padding $\xi \mapsto \hat\xi$ is linear. The form of the output is immediate from the reconstruction rule.

For PIR, apply~(1) and~(2) with $\Sigma = \{0,1\}$ to the one-component product task with $D = w$ and $\xi(\DB)$ the database extended by zeros; by the paragraph on PIR as a product task after \Cref{def:product-task}, the point selectors turn it into a PIR scheme with the same lengths.
\end{proof}

\subsection{The seed design and the cycle lift}\label{sec:cycle-lift}

All our designs are built from the following design with a single term.

\begin{lemma}[Seed design]\label{lem:seed-design}\leanref{lem:seed-design}
For every set $X$ of $k \ge 1$ positions, the polynomial $y_X$ is a design on $X$ with query cap $k$, answer cap $0$ and table degree $1$.
\end{lemma}

\begin{proof}
We have $\Delta y_X = (y_X + \bl^X) + y_X = \bl^X$. The only term, $y_X$, has answer set $\emptyset$ and one entry, with query set $X$.
\end{proof}

The cycle lift extends the cube identity of \Cref{sec:ov-designs} from a triangle to a cycle of odd length. Let $F$ be a design on $[w]$. We place $2w + 1$ positions on a cycle: indices are read modulo $2w + 1$, with representatives in $[2w+1]$. (We use $2w + 1$ rather than $2w$ positions so that the number of pivots is odd.) For each \emph{pivot} $p \in [2w+1]$, let $B_p = \{p+1, \dots, p+w\}$ be the block of the $w$ positions after $p$, let $\phi_p \colon [w] \to B_p$ be the bijection $\phi_p(r) = p + r$, and let $F_p = \phi_p F$ be the copy of $F$ on $B_p$ (\Cref{lem:diff-basic}(2)). The sets $\{p\}$, $B_p$ and $B_{p+w}$ partition $[2w+1]$. The \emph{cycle lift} of $F$ is
\[
  F^\uparrow = \sum_{p \in [2w+1]} \lambda_p\, F_p\, F_{p+w} \in \cR_{[2w+1]}.
\]
The \emph{$\ell$-fold lift} is defined by $F^{\uparrow 0} = F$ and $F^{\uparrow \ell} = (F^{\uparrow(\ell-1)})^\uparrow$; it is a polynomial on $(w+1)2^\ell - 1$ positions.

\begin{lemma}[Cycle lift]\label{lem:cycle-lift}\leanref{lem:cycle-lift}
Let $F$ be a design on $[w]$ with query cap $k$, answer cap $T$ and table degree $d$. Then $F^\uparrow$ is a design on $[2w+1]$ with query cap $k$, answer cap $2T + 1$ and table degree $2d$. Every term of $F^\uparrow$ has the form $\lambda_p\mu\mu'$, where $p \in [2w+1]$, $\mu$ is a term of $F_p$ and $\mu'$ is a term of $F_{p+w}$. If $\emptyset \notin \cU(F)$, the number of entries of $\lambda_p\mu\mu'$ is the sum of the numbers of entries of $\mu$ and $\mu'$.
\end{lemma}

\begin{proof}
By \Cref{lem:diff-basic}(2), $\Delta F_p = \bl^{B_p}$. The shift $\by \mapsto \by + \bd(\bl)$ preserves products, so $\Delta(GH) = (G + \Delta G)(H + \Delta H) + GH = \Delta G \cdot H + G \cdot \Delta H + \Delta G \cdot \Delta H$ for all $G, H \in \cR_{[2w+1]}$, and $\Delta(\lambda_p G) = \lambda_p \Delta G$. Hence
\[
  \Delta F^\uparrow = \sum_{p} \lambda_p \bl^{B_p} F_{p+w} + \sum_{p} \lambda_p F_p \bl^{B_{p+w}} + \sum_{p} \lambda_p\bl^{B_p}\bl^{B_{p+w}},
\]
with all sums over $p \in [2w+1]$. Each summand of the third sum is $\bl^{[2w+1]}$, and there are $2w+1$ of them, an odd number, so the third sum is $\bl^{[2w+1]}$. We claim that the first two sums are equal. The summand of the second sum for the pivot $p + w$ is $\lambda_{p+w}F_{p+w}\bl^{B_{p+2w}}$. Since $p + 2w + 1 \equiv p$, we have $B_{p+2w} = \{p, \dots, p+w-1\}$, so $\{p+w\} \cup B_{p+2w} = \{p\} \cup B_p$, and this summand equals the summand of the first sum for $p$. As $p \mapsto p + w$ is a bijection of $[2w+1]$, the two sums agree. This proves the claim, so the first two sums cancel and $\Delta F^\uparrow = \bl^{[2w+1]}$.

Every term of $F^\uparrow$ occurs in some product $\lambda_p\mu\mu'$ of terms $\mu$ of $F_p$ and $\mu'$ of $F_{p+w}$, and this product is a single monomial. Its answer set is $\{p\}$ together with the answer sets of $\mu$ and $\mu'$, so it has at most $2T + 1$ positions. Its query sets are those of $\mu$ and $\mu'$, which are copies of query sets of $F$ and have at most $k$ positions. The query sets of $\mu$ lie in $B_p$ and those of $\mu'$ in the disjoint block $B_{p+w}$, so an entry of $\mu$ can equal an entry of $\mu'$ only if both are $y_\emptyset$. Hence the product has at most $2d$ entries, and exactly the sum of the two numbers if $\emptyset \notin \cU(F)$.
\end{proof}

\begin{corollary}[Lifted seed designs]\label{cor:lifted-seed}\leanref{cor:lifted-seed}
For all integers $k \ge 1$ and $\ell \ge 0$, the $\ell$-fold lift $(y_{[k]})^{\uparrow\ell}$ of the seed design is a design on $(k+1)2^\ell - 1$ positions with query cap $k$, answer cap $2^\ell - 1$ and table degree $2^\ell$.
\end{corollary}

\begin{proof}
For $\ell = 0$ this is \Cref{lem:seed-design}. If $(y_{[k]})^{\uparrow(\ell-1)}$ is a design on $(k+1)2^{\ell-1} - 1$ positions with query cap $k$, answer cap $2^{\ell-1} - 1$ and table degree $2^{\ell-1}$, then \Cref{lem:cycle-lift} shows that its lift is a design on $2((k+1)2^{\ell-1} - 1) + 1 = (k+1)2^\ell - 1$ positions with query cap $k$, answer cap $2^\ell - 1$ and table degree $2^\ell$.
\end{proof}

The next proposition records what lifting achieves on its own, and why disjoint query sets keep it from going further. In a lifted seed design, the answer set and the query sets of each term are pairwise disjoint and the table degree is $T + 1$, so part~(2) shows that small query sets force large answer sets.

\begin{proposition}[Lifting alone]\label{prop:lifted-sqrt}\leanref{prop:lifted-sqrt}
\leavevmode
\begin{enumerate}[leftmargin=2em]
  \item Let $k \ge 1$ and $\ell \ge 0$, put $d = 2^\ell$, and let $G = (y_{[k]})^{\uparrow\ell}$. Then $|\cU(G)| \le (d(k+1))^\ell$ and $|\cA(G)| \le 4^d (k+1)^{d-1}$. For all sufficiently large $n$, a suitable choice of $k$ and $\ell$ in \Cref{thm:design-to-pir} with $\Sigma = \{0,1\}$ gives a correct, private two-server PIR scheme for $n$ records with communication $2^{O(\sqrt{\log n\log\log n})}$.
  \item Every design on $[w]$ with query cap $k$, answer cap $T$ and table degree $d$ satisfies $w \le dk + T$. For the designs in~(1), where $T = d - 1$, equality holds: $w = (k+1)(T+1) - 1$.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), let $H_g = (y_{[k]})^{\uparrow g}$, which has $w_g = (k+1)2^g - 1$ positions. By \Cref{lem:cycle-lift}, every query set of $H_g$ is $\phi_p(\bu)$ for a pivot $p$ and some $\bu \in \cU(H_{g-1})$, and every answer set is $\{p\} \cup \phi_p(\ba) \cup \phi_{p+w_{g-1}}(\ba')$ with $\ba, \ba' \in \cA(H_{g-1})$. Hence $|\cU(H_g)| \le w_g |\cU(H_{g-1})|$ and $|\cA(H_g)| \le w_g |\cA(H_{g-1})|^2$, while $|\cU(H_0)| = |\cA(H_0)| = 1$. Using $w_g < (k+1)2^g$, $\sum_{g=1}^\ell 2^{\ell - g} = d - 1$ and $\sum_{g=1}^\ell g\,2^{\ell-g} = 2d - \ell - 2$, we get
\begin{align*}
  |\cU(G)| &\le \prod_{g=1}^\ell w_g \le \bigl((k+1)2^\ell\bigr)^\ell = (d(k+1))^\ell, \\
  |\cA(G)| &\le \prod_{g=1}^\ell w_g^{2^{\ell-g}} \le (k+1)^{d-1} 2^{2d - \ell - 2} \le 4^d (k+1)^{d-1}.
\end{align*}
By \Cref{thm:design-to-pir} with $\Sigma = \{0,1\}$, $\Us = \cU(G)$ and $\As = \cA(G)$, there is a scheme for every $n \le 2^{w_\ell}$. Query sets have at most $k$ positions and answer sets at most $d - 1$, so its communication $C$ (both servers) satisfies
\[
  C \le 2(d(k+1))^\ell 2^k + 2\cdot 4^d (k+1)^{d-1} 2^{d-1} \le 2(d(k+1))^\ell 2^k + (8(k+1))^d .
\]
Choose $d = 2^\ell = \Theta(\sqrt{\log n/\log\log n})$ and $k = \lceil (\log n + 1)/d\rceil = \Theta(\sqrt{\log n\log\log n})$. Then $w_\ell = d(k+1) - 1 \ge \log n$, so the scheme applies to $n$ records. The logarithms of the two terms are $k + O((\log\log n)^2)$ and $d\log(8(k+1))$, both $O(\sqrt{\log n\log\log n})$. (Balancing $k$ against $d\log k$ exactly, with $d$ a power of two within a factor $\sqrt2$ of the balance point, gives the exponent $(1+o(1))\sqrt{\log n\log\log n}$.)

For~(2), by \Cref{lem:normalise}(1) the covering terms of the design with at least one entry form a design, which is nonzero because $\Delta 0 = 0 \ne \bl^{[w]}$. So there is a covering term $\bl^\ba\by^S$ with $1 \le |S| \le d$, and $w = |\ba \cup \bigcup_{\bu \in S}\bu| \le |\ba| + \sum_{\bu \in S}|\bu| \le T + dk$. For the designs in~(1), $w = (k+1)2^\ell - 1 = (k+1)(T+1) - 1 = dk + T$.
\end{proof}

By part~(2), a design with $w \approx \log n$ positions whose query sets and answer sets all have $O(\log\log n)$ positions has table degree $\Omega(\log n/\log\log n)$; in a lifted seed design the table degree is $T + 1$, so this is impossible there. The lowering steps of \Cref{sec:main} produce terms with many entries.

\subsection{Designs and group algebras}\label{sec:group-algebra}

This subsection gives an explanation of why designs work, in the language of group algebras that Efremenko~\cite{Efr12rep} and Dvir~\cite{Dvi25} use for locally decodable codes. We first recall the view of designs from \Cref{sec:ov-designs} and compare it with matching-vector schemes. We then define the group-algebra notions we need, record the projected-orbit form of the constructions of~\cite{Efr12rep,Dvi25} (\Cref{prop:proj-orbit}), and show that designs are exactly the projected-orbit schemes of a particular $2$-group that are linear in one of two copies of the query (\Cref{thm:four-orbit,thm:wy-reduce}).

\paragraph{Invariants and nilpotent shifts.}
Shifting twice by $\bd(\bl)$ is the identity over $\F_2$, so $\Delta^2 = 0$: indeed $\Delta(\Delta F)(\bl, \by) = F(\bl, \by + 2\bd(\bl)) + F(\bl, \by) = 0$. A design is a solution of $\Delta F = \bl^{[w]}$, and two solutions differ by an \emph{invariant}, a polynomial $I$ with $\Delta I = 0$. The shift acts on functions of the query by the operator $1 + \Delta$, which is unipotent: it is the identity plus a nilpotent operator. By \Cref{lem:diff-basic}(1), $\Delta$ lowers the degree in $\by$.

Matching-vector schemes also hide the target by a shift of the query, but in a group $\Z_m^h$ whose order has a factor coprime to the characteristic of the field over which the servers answer (for two servers, $m = 6$). Every earlier scheme with a constant number of servers and subpolynomial communication that we know of has this form (\Cref{sec:intro}). Over a large enough field whose characteristic does not divide the order of a finite abelian group $A$, the characters $\chi \colon A \to \F^\times$ form a basis of the functions on $A$, and translating $\chi$ by $g$ multiplies it by the scalar $\chi(g)$. The characters thus diagonalize all shifts at once, and a scheme of degree one in the query suffices.\footnote{In the scheme of Dvir and Gopi~\cite{DG16}, the ring $\Z_6[\gamma]/(\gamma^6-1)$ has nilpotent elements (its reduction modulo $3$ is $\F_3[\gamma]/((\gamma^2-1)^3)$), but the $\F_3$ version of the scheme~\cite[Section~4.1]{DG16} evaluates at $\gamma = -1$, of order $2$, which is coprime to $3$.} For our shifts no such diagonalization exists: a unipotent operator $1 + \Delta$ with $\Delta \ne 0$ and $\Delta^2 = 0$ has $1$ as its only eigenvalue and is not diagonalizable. By \Cref{prop:lifted-sqrt}(2), degree one in $\by$ forces $k + T \ge w$. So a design with small query and answer sets must have large degree in $\by$, and its cross terms of lower degree must cancel.

\paragraph{Group algebras.}
Let $\Gamma$ be a finite group and $\F$ a field. The \emph{group algebra} $\F[\Gamma]$ is the vector space over $\F$ with basis $\Gamma$, with the multiplication that extends the product of $\Gamma$ bilinearly; its elements are formal sums $\sum_{g \in \Gamma} c_g g$. An element is \emph{$s$-sparse} if it is a linear combination of at most $s$ group elements. Every function $\Phi \colon \Gamma \to \F$ extends linearly to $\F[\Gamma]$, and we use the same letter for the extension. The \emph{augmentation} $\aug(\sum_g c_g g) = \sum_g c_g$ is a ring homomorphism $\F[\Gamma] \to \F$. Its kernel $\cJ$, the \emph{augmentation ideal}, is spanned by the elements $g - 1$. For $\eta \in \F[\Gamma]$, let $\cI = \F[\Gamma]\eta\F[\Gamma]$ be the two-sided ideal generated by $\eta$, let $\cI\cJ$ be the span of all products $xy$ with $x \in \cI$ and $y \in \cJ$, and write $[x]$ for the class of $x \in \cI$ in the quotient space $\cI/\cI\cJ$.

A \emph{representation} $(\rho, V)$ of $\Gamma$ is a homomorphism $\rho$ from $\Gamma$ to the invertible linear maps of a finite-dimensional vector space $V$ over $\F$; it extends linearly to $\F[\Gamma]$. It is \emph{irreducible} if $\{0\}$ and $V$ are the only subspaces mapped into themselves by every $\rho(g)$. The \emph{dual representation} on the dual space $V^*$ is $\rho^*(g)u = u \circ \rho(g^{-1})$. If $\Gamma$ acts on a finite set $\cM$, its \emph{permutation representation} on $\F^\cM$ is $(P_g\phi)(x) = \phi(g^{-1}x)$, and a \emph{$\Gamma$-homomorphism} $\Enc \colon V \to \F^\cM$ is a linear map with $\Enc \circ \rho(g) = P_g \circ \Enc$ for all $g \in \Gamma$. Finally, if an abelian group $Q$ acts on an abelian group $V$ by automorphisms $Y \mapsto c \cdot Y$, the \emph{semidirect product} $V \rtimes Q$ is the set $V \times Q$ with the product $(Y, c)(Y', c') = (Y + c \cdot Y',\ c + c')$.

\paragraph{Projected-orbit schemes.}
Efremenko~\cite[Theorems~3.1 and~6.1]{Efr12rep} and Dvir~\cite[Theorem~1.5]{Dvi25} build locally decodable codes from a group $\Gamma$, a representation $(\rho, V)$, and a sparse element $\eta = \sum_{b=1}^s c_b h_b$ of $\F[\Gamma]$ for which $\rho(\eta)$ has rank one (Efremenko) or low rank (Dvir); a codeword, indexed by a set on which $\Gamma$ acts, is read at $s$ points obtained from one random point by the elements $(h_b g)^{-1}$; for the regular action and full support these are $g h_1\tilde g, \dots, g h_s\tilde g$ for a uniform $\tilde g \in \Gamma$, up to inverting group elements. The following proposition records the form of this construction that gives perfectly smooth schemes with exact reconstruction, characterizes when it exists through the space $\cI/\cI\cJ$, and shows why the hypotheses of~\cite{Efr12rep,Dvi25} fail when $\aug(\eta) = 0$, which is the case for designs.

\begin{proposition}\label{prop:proj-orbit}\leanref{prop:proj-orbit}
Let $\Gamma$ be a finite group, $\F$ a field, $\eta = \sum_{b=1}^s c_b h_b \in \F[\Gamma]$ with $h_b \in \Gamma$, and $g_1, \dots, g_n \in \Gamma$, one for each record.
\begin{enumerate}[leftmargin=2em]
  \item Suppose that $\F$ is finite and that functions $\Phi_1, \dots, \Phi_n \colon \Gamma \to \F$ satisfy
  \begin{equation}\label{eq:orbit-sep}
    \Phi_z(g_i\eta\tilde g) = \mathbf{1}[i = z] \qquad \text{for all } i, z \in [n] \text{ and } \tilde g \in \Gamma.
  \end{equation}
  Then the following is a correct, private $s$-server scheme for the task $f(\DB, i) = \DB_i$ with databases in $\F^n$ and values in $\F$, where group elements and field elements are written as bit strings of fixed length: on target $i$, the client draws $\tilde g \in \Gamma$ uniformly and sends $g_i h_b \tilde g$ to server $b$; on a query $g$, a server returns $\sum_{z \in [n]}\DB_z\Phi_z(g)$; and the client outputs $\sum_{b \in [s]} c_b \ans_b$.
  \item $\cI\cJ = \F[\Gamma]\eta\cJ$, and the classes $[g\eta]$ ($g \in \Gamma$) span $\cI/\cI\cJ$. Functions $\Phi_1, \dots, \Phi_n$ that satisfy~\eqref{eq:orbit-sep} and vanish on $\cI\cJ$ exist if and only if the classes $[g_1\eta], \dots, [g_n\eta]$ are linearly independent in $\cI/\cI\cJ$.
  \item Let $(\rho, V)$ be a representation of $\Gamma$ such that $\rho(\eta)$ has rank one, let $\Gamma$ act on a finite set $\cM$, and hence on $\F^\cM$ by permuting coordinates, and let $\Enc \colon V \to \F^\cM$ be an injective $\Gamma$-homomorphism that maps the image of $\rho(\eta)$ onto a space that contains a nonzero constant function. If $\aug(\eta) = 0$, then for every $u \in V^*$ with $\ker u = \ker\rho(\eta)$, the elements $\rho^*(g)u$ ($g \in \Gamma$) do not span $V^*$. In particular, $\rho$ is not irreducible.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), each query $g_i h_b \tilde g$ is uniform on $\Gamma$, which gives privacy, and $\sum_b c_b\sum_z \DB_z\Phi_z(g_ih_b\tilde g) = \sum_z \DB_z\Phi_z(g_i\eta\tilde g) = \DB_i$ by linearity and~\eqref{eq:orbit-sep}.

For~(2), $\cJ$ is a two-sided ideal and $1 \in \F[\Gamma]$, so $\F[\Gamma]\cJ = \cJ$ and $\cI\cJ = \F[\Gamma]\eta\F[\Gamma]\cJ = \F[\Gamma]\eta\cJ$. For $g \in \Gamma$ and $r \in \F[\Gamma]$, $g\eta r - \aug(r)g\eta = g\eta(r - \aug(r)) \in \F[\Gamma]\eta\cJ$, so $[g\eta r] = \aug(r)[g\eta]$; as $\cI$ is spanned by the elements $g\eta r$, the classes $[g\eta]$ span $\cI/\cI\cJ$. If the classes $[g_z\eta]$ are independent, choose linear functionals $\psi_z$ on $\cI/\cI\cJ$ with $\psi_z([g_i\eta]) = \mathbf{1}[i = z]$, and let $\Phi_z$ be any linear extension to $\F[\Gamma]$ of $x \mapsto \psi_z([x])$ on $\cI$. Then $\Phi_z$ vanishes on $\cI\cJ$ and $\Phi_z(g_i\eta\tilde g) = \psi_z(\aug(\tilde g)[g_i\eta]) = \mathbf{1}[i = z]$, since $\aug(\tilde g) = 1$. Conversely, if $\sum_i c'_i g_i\eta \in \cI\cJ$ and the functions $\Phi_z$ satisfy~\eqref{eq:orbit-sep} and vanish on $\cI\cJ$, applying $\Phi_z$ and using~\eqref{eq:orbit-sep} with $\tilde g = 1$ gives $c'_z = 0$ for every $z$.

For~(3), let $\bv \ne 0$ span the image of $\rho(\eta)$, with $\Enc(\bv)$ a nonzero constant function. A permutation fixes constant functions, so $\Enc(\rho(g)\bv) = P_g\Enc(\bv) = \Enc(\bv)$, and $\rho(g)\bv = \bv$ for all $g$ because $\Enc$ is injective. Hence $\rho(\eta)\bv = \aug(\eta)\bv = 0$, so $\bv \in \ker\rho(\eta) = \ker u$, and $(\rho^*(g)u)(\bv) = u(\rho(g^{-1})\bv) = u(\bv) = 0$ for all $g$. All the functionals $\rho^*(g)u$ vanish at $\bv \ne 0$, so they do not span $V^*$. Finally, every $\rho(g)$ maps the line spanned by $\bv$ into itself. If $\rho$ were irreducible, $V$ would be this line, every $\rho(g)$ would be the identity, and $\rho(\eta)$ would be $\aug(\eta) = 0$ times the identity, which does not have rank one.
\end{proof}

In \Cref{prop:proj-orbit}(3), the representation, the $\Gamma$-homomorphism and the rank-one condition are those of~\cite[Theorem~6.1]{Efr12rep}, and a decoding factor of one needs $\Enc$ to map the image of $\rho(\eta)$ onto a space that contains a nonzero constant function. Dvir~\cite[Theorem~1.5]{Dvi25} also assumes an irreducible representation, to find translates that span the space, and obtains a locally decodable code rather than a scheme with decoding factor one. When $\aug(\eta) = 0$, the ideal $\cI$ lies in $\cJ$, and \Cref{prop:proj-orbit}(1)--(2) carry out the separation directly in $\cI/\cI\cJ$.

\paragraph{Designs as projected-orbit schemes.}
For designs, $\eta$ is a product of two factors $1 + \epsilon$, one for each of two copies of the query; this is why four servers appear. We first define the four-server analogue of a design. For a family $\cS$ of subsets of $[w]$ and $\bl \in \{0,1\}^w$, write $\bd(\bl)|_\cS = (\bl^\bs)_{\bs \in \cS}$.

\begin{definition}[Four-server polynomial]\label{def:four-design}\leanref{def:four-design}
Let $\Us$ and $\As$ be families of subsets of $[w]$. A \emph{four-server polynomial} with families $(\Us, \As)$ is a function $H \colon \F_2^{\Us} \times \F_2^{\As} \to \F_2$ such that for all $\bl \in \{0,1\}^w$, $\by \in \F_2^{\Us}$ and $\bv \in \F_2^{\As}$,
\begin{equation}\label{eq:four-design}
  H\bigl(\by + \bd(\bl)|_{\Us},\ \bv + \bd(\bl)|_{\As}\bigr) + H\bigl(\by + \bd(\bl)|_{\Us},\ \bv\bigr) + H\bigl(\by,\ \bv + \bd(\bl)|_{\As}\bigr) + H(\by, \bv) = \bl^{[w]}.
\end{equation}
\end{definition}

In words, the difference of $H$ in $\bv$, followed by the difference in $\by$, is $\bl^{[w]}$.

\paragraph{The group.}
Fix $q \ge 2$, let $\Sigma = \Z_q$, and let $\Us$ and $\As$ be families of subsets of $[w]$. Let $V$ be the vector space over $\F_2$ of pairs $(Y, W)$ of a table family $Y = (Y_\bu)_{\bu \in \Us}$ and a table family $W = (W_\ba)_{\ba \in \As}$, with tables $Y_\bu \colon \Z_q^\bu \to \F_2$ and $W_\ba \colon \Z_q^\ba \to \F_2$; it has dimension $\cost_q(\Us) + \cost_q(\As)$. The group $\Z_q^w$ acts on $V$ by translation, $(c \cdot Y)_\bu(\gamma) = Y_\bu(\gamma - c_\bu)$ and likewise on $W$. Let
\[
  \Gamma_q = V \rtimes \Z_q^w .
\]
Let $\mathbf{1}_0$ denote a table family in which every table is the indicator of the origin, put $\epsilon_1 = ((\mathbf{1}_0, 0), 0)$ and $\epsilon_2 = ((0, \mathbf{1}_0), 0)$, two commuting elements of order at most two, and
\[
  \eta = (1 + \epsilon_1)(1 + \epsilon_2) = 1 + \epsilon_1 + \epsilon_2 + \epsilon_1\epsilon_2 \in \F_2[\Gamma_q],
\]
a $4$-sparse element with $\aug(\eta) = 0$. For a record $z \in \Z_q^w$, let $g_z = (0, z) \in \Gamma_q$. Given $H \colon \F_2^{\Us} \times \F_2^{\As} \to \F_2$, define $\Phi \colon \Gamma_q \to \F_2$ by $\Phi((Y, W), c) = H\bigl((Y_\bu(0))_{\bu \in \Us}, (W_\ba(0))_{\ba \in \As}\bigr)$, and $\Phi_z(g) = \Phi(g_z^{-1}g)$. Since $g_z^{-1} = (0, -z)$ and $((-z)\cdot Y)_\bu(0) = Y_\bu(z_\bu)$,
\begin{equation}\label{eq:orbit-read}
  \Phi_z\bigl((Y, W), c\bigr) = H\bigl((Y_\bu(z_\bu))_{\bu \in \Us},\ (W_\ba(z_\ba))_{\ba \in \As}\bigr).
\end{equation}
So $\Phi_z$ evaluates $H$ at the entries that the record $z$ reads, as in \Cref{sec:design-to-pir}.

\begin{theorem}\label{thm:four-orbit}\leanref{thm:four-orbit}
Let $H \colon \F_2^{\Us} \times \F_2^{\As} \to \F_2$.
\begin{enumerate}[leftmargin=2em]
  \item The functions $(\Phi_z)_{z \in \Z_q^w}$ satisfy~\eqref{eq:orbit-sep} for $\Gamma_q$, $\eta$ and $(g_z)_{z \in \Z_q^w}$ if and only if $H$ is a four-server polynomial. In that case every $\Phi_z$ vanishes on $\cI\cJ$, and $\dim_{\F_2}\cI/\cI\cJ = q^w$.
  \item If $H$ is a four-server polynomial, the scheme of \Cref{prop:proj-orbit}(1), with the $\Z_q^w$-coordinate of each query omitted, is a correct, private four-server PIR scheme for $q^w$ records with one-bit answers. Each server receives $\cost_q(\Us) + \cost_q(\As)$ bits, so the communication is $4(\cost_q(\Us) + \cost_q(\As) + 1)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Fix a target $i$, an element $\tilde g \in \Gamma_q$ and $e, e' \in \{0,1\}$, and write $g_i\tilde g = ((\tilde Y, \tilde W), \tilde c)$. Since $g_i\epsilon_1 = ((i \cdot \mathbf{1}_0, 0), i)$ and similarly for $\epsilon_2$,
\[
  g_i\epsilon_1^e\epsilon_2^{e'}\tilde g = \bigl((\tilde Y + e\, i \cdot \mathbf{1}_0,\ \tilde W + e'\, i \cdot \mathbf{1}_0),\ \tilde c\bigr).
\]
The table $(i \cdot \mathbf{1}_0)_\bs$ is the indicator of $i_\bs$, so the record $z$ reads it as $\mathbf{1}[z_\bs = i_\bs] = \bl^\bs$, where $\bl$ is the agreement vector of $z$ with respect to $i$. Let $\by$ and $\bv$ be the entries that $z$ reads from $\tilde Y$ and $\tilde W$. By~\eqref{eq:orbit-read}, $\Phi_z(g_i\eta\tilde g)$ is the left-hand side of~\eqref{eq:four-design} at $(\bl, \by, \bv)$, and $\mathbf{1}[z = i] = \bl^{[w]}$. As $\tilde g$ ranges over $\Gamma_q$, $(\tilde Y, \tilde W)$ ranges over all of $V$, so $(\by, \bv)$ takes every value; and since $q \ge 2$, varying $i$ for a fixed $z$ realizes every $\bl \in \{0,1\}^w$. Hence~\eqref{eq:orbit-sep} holds for all $i$, $z$ and $\tilde g$ if and only if~\eqref{eq:four-design} holds for all $\bl$, $\by$ and $\bv$.

Suppose now that $H$ is a four-server polynomial. The computation above, with an arbitrary $g = ((Y_0, W_0), c_0)$ in place of $g_i$, gives $\Phi_z(g\eta\tilde g) = \mathbf{1}[z = c_0]$ for every $\tilde g$. Hence $\Phi_z(g\eta(\tilde g - 1)) = 0$, and $\Phi_z$ vanishes on $\cI\cJ = \F_2[\Gamma_q]\eta\cJ$ (\Cref{prop:proj-orbit}(2)). By \Cref{prop:proj-orbit}(2), the $q^w$ classes $[g_z\eta]$ are then independent in $\cI/\cI\cJ$. It remains to show that these classes span $\cI/\cI\cJ$. We have $((Y_0, W_0), c_0) = g_{c_0}\bigl((-c_0)\cdot(Y_0, W_0), 0\bigr)$, and $((-c_0)\cdot(Y_0, W_0), 0)$ commutes with $\eta$ because $V \times \{0\}$ is an abelian subgroup containing $\epsilon_1$ and $\epsilon_2$. So $[((Y_0, W_0), c_0)\eta] = [g_{c_0}\eta\,((-c_0)\cdot(Y_0, W_0), 0)] = [g_{c_0}\eta]$, and $\cI/\cI\cJ$ is spanned by the classes $[g_z\eta]$. Its dimension is therefore $q^w$.

For~(2), \Cref{prop:proj-orbit}(1) gives a correct, private scheme. By~\eqref{eq:orbit-read}, $\Phi_z((Y, W), c)$ does not depend on $c$, and the $V$-coordinate of a uniform element of $\Gamma_q$ is uniform on $V$. So the client may send only the $V$-coordinate, an element of $V$ of $\cost_q(\Us) + \cost_q(\As)$ bits, and each server returns one bit.
\end{proof}

Designs are the four-server polynomials of degree at most one in the second copy. The next theorem makes this precise and shows that the scheme of a design arises from the four-server scheme by the derivative step of Woodruff and Yekhanin~\cite{WY05}: the two servers that share a first copy are replaced by one server that sends all partial derivatives in the second copy.

\begin{theorem}[Designs from four-server polynomials]\label{thm:wy-reduce}\leanref{thm:wy-reduce}
Let $q \ge 2$, and let $\Us$ and $\As$ be families of subsets of $[w]$.
\begin{enumerate}[leftmargin=2em]
  \item Let $g$ and $f_\ba$ ($\ba \in \As$) be polynomials in the entries $y_\bu$ ($\bu \in \Us$), and put $H(\by, \bv) = g(\by) + \sum_{\ba \in \As} v_\ba f_\ba(\by)$ and $F(\bl, \by) = \sum_{\ba \in \As}\bl^\ba f_\ba(\by)$. Then $H$ is a four-server polynomial with families $(\Us, \As)$ if and only if $F$ is a design on $[w]$; in that case $\cU(F) \subseteq \Us$ and $\cA(F) \subseteq \As$.
  \item Let $F = \sum_{\ba \in \As}\bl^\ba f_\ba(\by)$ be a design with $\cU(F) \subseteq \Us$ and $\cA(F) \subseteq \As$, and let $H(\by, \bv) = \sum_{\ba \in \As} v_\ba f_\ba(\by)$. In the scheme of \Cref{thm:four-orbit}(2) for a target $i$ and a database $\DB$, let $\ans_{e,e'}$ be the answer of the server whose query contains $e$ times the shift in the first copy and $e'$ times the shift in the second, and let $Y^{(e)}$ be the first copy of its query. Then
  \[
    \ans_{e,0} + \ans_{e,1} = \sum_{\ba \in \As}\Ans\bigl(\DB, Y^{(e)}\bigr)_{\ba, i_\ba} \qquad (e \in \{0,1\}),
  \]
  where $\Ans$ is the answer of \Cref{sec:design-to-pir}. Replacing the two servers that share $Y^{(e)}$ by one server that returns the vector $\Ans(\DB, Y^{(e)})$ gives the two-server PIR scheme of \Cref{thm:design-to-pir}, and lowers the communication from $4(\cost_q(\Us) + \cost_q(\As) + 1)$ to $2(\cost_q(\Us) + \cost_q(\As))$ bits.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), the difference of $H$ in $\bv$ is $H(\by, \bv + \bd(\bl)|_{\As}) + H(\by, \bv) = \sum_\ba \bl^\ba f_\ba(\by) = F(\bl, \by)$; the term $g$ and the dependence on $\bv$ cancel. The left-hand side of~\eqref{eq:four-design} is the difference of this in $\by$, which is $F(\bl, \by + \bd(\bl)|_{\Us}) + F(\bl, \by) = (\Delta F)(\bl, \by)$, since $F$ depends only on entries with query sets in $\Us$. So~\eqref{eq:four-design} is equivalent to~\eqref{eq:design}. The inclusions hold because $F$ has only answer sets in $\As$ and entries with query sets in $\Us$.

For~(2), $H$ is linear in $\bv$, and the second copies of the two queries differ by the shift. So by~\eqref{eq:orbit-read},
\[
  \ans_{e,0} + \ans_{e,1} = \sum_{z}\DB_z\sum_{\ba \in \As}\bl(z)^\ba f_\ba\bigl(Y^{(e)}[z]\bigr) = \sum_{\ba \in \As}\Ans\bigl(\DB, Y^{(e)}\bigr)_{\ba, i_\ba},
\]
using $\bl(z)^\ba = \mathbf{1}[z_\ba = i_\ba]$. The vector $\Ans(\DB, Y^{(e)})$ consists of the partial derivatives of the server's polynomial in the variables $v_\ba$, and the client's sum over the coordinates $(\ba, i_\ba)$ is the derivative step of~\cite{WY05}. The two servers that remain receive $Y^{(0)}$ and $Y^{(1)} = Y^{(0)} + \bd(i)$, which is the scheme of \Cref{thm:design-to-pir}.
\end{proof}

\begin{remark}\label{rem:monomial-2group}
For $q = 2$ another group gives the same schemes, and it is smaller when the sets in $\Us \cup \As$ share many subsets. Let $\cB$ be a family of subsets of $[w]$ that contains $\Us \cup \As$ and is closed under taking subsets, and let $(\mathbf{e}_\bs)_{\bs \in \cB}$ be the standard basis of $\F_2^\cB$. For $p \in [w]$, let $N_p\mathbf{e}_\bs = \mathbf{e}_{\bs \cup \{p\}}$ if $p \notin \bs$ and $\bs \cup \{p\} \in \cB$, and $N_p\mathbf{e}_\bs = 0$ otherwise. These maps commute, because $\cB$ is closed under taking subsets, and satisfy $N_p^2 = 0$. So $c \cdot \bx = \prod_{p :\, c_p = 1}(1 + N_p)\bx$ defines an action of $\F_2^w$ on $\F_2^\cB$, with $(c \cdot \bx)_\bs = \sum_{\bu} x_{\bs \setminus \bu}$ over the sets $\bu \subseteq \bs$ with $c_p = 1$ for all $p \in \bu$. For the all-ones vector $\mathbf{1}_\cB$ this gives $(c \cdot \mathbf{1}_\cB)_\bs = \prod_{p \in \bs}(1 + c_p)$, which is $\bl^\bs$ for $c = z + i$, where $\bl$ is the agreement vector of $z$.

Replace $V$ by $\F_2^\cB \oplus \F_2^\cB$ with this action, $\mathbf{1}_0$ by $\mathbf{1}_\cB$ in each copy, and let $\Phi$ read the coordinates $\bu \in \Us$ of the first copy and $\ba \in \As$ of the second. Then \Cref{thm:four-orbit,thm:wy-reduce} hold for the group $(\F_2^\cB \oplus \F_2^\cB) \rtimes \F_2^w$ with the same proofs, and each server receives $2|\cB|$ bits instead of $\cost_2(\Us) + \cost_2(\As)$.

If $\cB$ consists of the subsets of the sets in $\Us \cup \As$, then $|\cB| \le \cost_2(\Us) + \cost_2(\As)$, and $|\cB|$ is much smaller when these sets share many subsets. The saving is limited, however: if the sets in $\Us$ have at most $k$ positions and those in $\As$ at most $T$, then $\cost_2(\Us) + \cost_2(\As) \le 2^{\max\{k,T\}} \cdot 2|\cB|$, so the logarithm of the communication changes by at most $\max\{k, T\}$. Moreover, $c \cdot \bx - \bx$ involves only coordinates $\bs$ with more positions than the coordinates of $\bx$ it comes from, and the commutator of $(\bx, 0)$ and $(\bx', c)$ is $(c \cdot \bx - \bx, 0)$. Hence if every set in $\cB$ has at most $\max\{k, T\}$ positions, as when $\cB$ consists of the subsets of the sets in $\Us \cup \As$, then the lower central series of the group reaches the trivial group after at most $\max\{k,T\} + 1$ steps: the group is a $2$-group of nilpotency class at most $\max\{k, T\} + 1$.
\end{remark}

% Section "Two-server PIR" (label sec:main). Drafted by `main', 9 December 2026.
\providecommand{\rot}{\operatorname{rot}}

\section{Two-server PIR}\label{sec:main}

In this section we prove \Cref{thm:main}. We first define row polynomials and state the bound on their degree (\Cref{sec:row-poly-def}); the bound is proved in \Cref{sec:rowpoly}. \Cref{sec:lowering} uses a row polynomial of gap~$h$ to remove $h$ positions from an answer set while adding at most one position to each query set, and \Cref{sec:row-barrier} shows that for $h \ge 2$, under a condition on the query sets, such a lowering must take several entries from some row. \Cref{sec:stages} alternates cycle lifts and lowerings in the simplest schedule, which already gives communication $2^{O((\log\log n)^2)}$ with explicit constants. Finally, \Cref{sec:schedule} lets the answer sets grow to about $(\log\log n)^2$ positions during the construction and counts the query sets that occur; this gives the constant in \Cref{thm:main}.

For a real number $A > 1$, put
\[
  \gamma_A = \frac{1}{\log\bigl(A/(A-1)\bigr)} ,
\]
so that a quantity multiplied $\gamma_A$ times by $1 - 1/A$ is halved. The main result of this section is the following theorem.

\begin{theorem}[Two-server PIR]\label{thm:main}\leanref{thm:main}
For all sufficiently large $n$ there is a correct and private one-round two-server PIR scheme for $n$ records whose total communication $C$ satisfies
\[
  \log C \le \Bigl(\frac{\gamma_{24}}{2} + o(1)\Bigr)(\log\log n)^2, \qquad \frac{\gamma_{24}}{2} = \frac{1}{2\log(24/23)} < 8.144 .
\]
Each answer is $\F_2$-linear in the database, and the client recovers $\DB_i$ as an $\F_2$-linear function of the two answers.
\end{theorem}

\Cref{thm:main-design} bounds the lower-order term by $O(\log\log n \cdot \log\log\log n)$, and its proof gives it explicitly. The stage designs of \Cref{sec:stages} alone give the constant $64$ in place of $\gamma_{24}/2$ (\Cref{rem:explicit-64}), and a finer row polynomial lowers the constant to less than $3.777$ (\Cref{thm:main-sharp}).

\subsection{Row polynomials}\label{sec:row-poly-def}

A lowering (\Cref{sec:lowering}) replaces a term $\bl^\ba y_{\bu_1} \cdots y_{\bu_D}$ by a polynomial with the same difference and smaller answer sets. It is governed by a polynomial over $\F_2$ with one variable $Z_i$ for each entry $y_{\bu_i}$; the variable $Z_i$ stands for the \emph{row} of $\bu_i$, which consists of the entries $y_{\bu_i}$ and $y_{\bu_i \cup \{p\}}$ for $p \in \ba$. These polynomials are ordinary polynomials: their exponents are not reduced. For $\beta \in \N^D$, write $Z^\beta = Z_1^{\beta_1} \cdots Z_D^{\beta_D}$ and $|\beta| = \beta_1 + \dots + \beta_D$, and recall that $\wt(e)$ is the number of ones in the binary expansion of an integer $e \ge 0$.

\begin{definition}[Row polynomials]\label{def:row-poly}\leanref{def:row-poly}
Let $h, D \ge 1$ be integers. A polynomial $P \in \F_2[Z_1, \dots, Z_D]$ is a \emph{row polynomial of gap~$h$} if for every $\bb \in \{0,1\}^D$, the polynomial $P(Z + \bb) = P(Z_1 + b_1, \dots, Z_D + b_D)$ has constant term $b_1 \cdots b_D$ and contains no monomial $Z^\beta$ with $0 < \wt(|\beta|) < h$. The \emph{entry degree} of $P$ is the largest value of $\wt(\beta_1) + \dots + \wt(\beta_D)$ over the monomials $Z^\beta$ of $P$.
\end{definition}

The entry degree is the $2$-weight degree of Moreno and Moreno~\cite[Definitions~1 and~2]{MM95}. In a lowering, a monomial $Z^\beta$ of $P$ gives terms with at most $\wt(\beta_1) + \dots + \wt(\beta_D)$ entries, hence the name. For $h = 1$ the gap condition says only that the constant term of $P(Z + \bb)$ is $b_1 \cdots b_D$, so the product $Z_1 \cdots Z_D$ is a row polynomial of gap~$1$, with degree and entry degree~$D$. Row polynomials of every gap exist, with degree exponential in $h$ but only polynomial in $D$:

\begin{theorem}[Row polynomials of every gap]\label{thm:row-poly}\leanref{thm:row-poly}
For all integers $h, D \ge 1$ there is a row polynomial of gap~$h$ in $D$ variables with degree at most $2^{24h} D^3$ and entry degree at most $D + 8h$.
\end{theorem}

We prove \Cref{thm:row-poly} in \Cref{sec:rowpoly}. Its proof is about polynomials over $\F_2$ alone; designs do not appear in it. In this section we use only the two bounds, in the following form, which also covers the finer row polynomials of \Cref{sec:finer}.

\begin{definition}[Slope]\label{def:slope}\leanref{def:slope}
Let $A \ge 1$ and $c_0 \ge 0$ be real numbers. \emph{Row polynomials of slope~$A$ with constant~$c_0$ exist} if for all integers $h, D \ge 1$ there is a row polynomial $P$ of gap~$h$ in $D$ variables with
\[
  \log \deg P \le Ah + 3\log D + c_0
\]
and entry degree at most $D + 8h$.
\end{definition}

By \Cref{thm:row-poly}, row polynomials of slope~$24$ with constant~$0$ exist.

\subsection{Lowering an answer set}\label{sec:lowering}

We now show how a row polynomial of gap~$h$ removes $h$ positions from the answer set of a term. \Cref{sec:ov-lowering} explains the idea: we pack the bits $\lambda_p$, $p \in \ba$, into one element $\alpha$ of a field of characteristic~$2$, write down a polynomial in $\alpha$ and in the rows that is invariant under the shift, and read off its terms from the binary expansions of its exponents.

\paragraph{Setup.}
In this subsection, $\tau = \bl^\ba y_{\bu_1} \cdots y_{\bu_D}$ is a term on positions $[w]$ with $D \ge 1$ entries and an answer set of size $r = |\ba| \ge 1$. Let $K$ be the field with $2^r$ elements, choose a basis $(e_p)_{p \in \ba}$ of $K$ over $\F_2$, and put $Q = 2^r - 1$. Define
\[
  \alpha = \sum_{p \in \ba} e_p (1 + \lambda_p), \qquad
  \zeta_i = \sum_{p \in \ba} e_p \bigl(y_{\bu_i} + y_{\bu_i \cup \{p\}}\bigr) \quad (i \in [D]).
\]
These are polynomials with coefficients in $K$. As with designs, we regard such polynomials as functions of binary $\bl$ and $\by$, now with values in $K$. By \Cref{lem:boolean-cube}, applied to each coordinate in the basis $(e_p)$, every such function is a unique $K$-linear combination of monomials $\bl^{\ba'} \by^S$, where $\by^S = \prod_{\bu \in S} y_\bu$; the monomials with nonzero coefficient are its terms. The difference $\Delta$ is defined by the same formula as before, and we call a function \emph{invariant} if $\Delta$ maps it to $0$, that is, if it does not change under the shift $\by \mapsto \by + \bd(\bl)$. Since the shift is a ring homomorphism, sums and products of invariant functions are invariant.

\begin{lemma}\label{lem:row-forms}\leanref{lem:row-forms}
In the setup above, the following hold.
\begin{enumerate}[leftmargin=2em]
  \item $\bl^\ba = 1 + \alpha^Q$.
  \item The function $\alpha$ is invariant, and so is, for every $i \in [D]$,
  \[
    \xi_i := \zeta_i + \alpha\, y_{\bu_i} = \sum_{p \in \ba} e_p \bigl(y_{\bu_i \cup \{p\}} + \lambda_p\, y_{\bu_i}\bigr).
  \]
  \item For every integer $t \ge 0$, $\alpha^{2^t} = \sum_{p \in \ba} e_p^{2^t} (1 + \lambda_p)$ and $\xi_i^{2^t} = \sum_{p \in \ba} e_p^{2^t} \bigl(y_{\bu_i \cup \{p\}} + \lambda_p\, y_{\bu_i}\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), since $(e_p)$ is a basis, $\alpha = 0$ exactly when $\lambda_p = 1$ for all $p \in \ba$, that is, when $\bl^\ba = 1$. Every nonzero $x \in K$ satisfies $x^Q = 1$ (\Cref{lem:char2-fields}), and $0^Q = 0$. Hence $1 + \alpha^Q = \bl^\ba$ at every binary $\bl$.

For~(2), $\alpha$ does not involve $\by$. The formula for $\xi_i$ follows from $y_{\bu_i} + (1 + \lambda_p) y_{\bu_i} = \lambda_p y_{\bu_i}$. Under the shift, $y_{\bu_i \cup \{p\}}$ changes by $\bl^{\bu_i \cup \{p\}} = \lambda_p \bl^{\bu_i}$ (also when $p \in \bu_i$, as $\lambda_p^2 = \lambda_p$), and $\lambda_p y_{\bu_i}$ changes by $\lambda_p \bl^{\bu_i}$. So each $y_{\bu_i \cup \{p\}} + \lambda_p y_{\bu_i}$ is invariant, and so is $\xi_i$.

For~(3), the map $x \mapsto x^2$ is $\F_2$-linear on $K$ (\Cref{lem:char2-fields}), and $c^{2^t} = c$ for $c \in \{0,1\}$.
\end{proof}

Part~(3) is where characteristic~$2$ enters: a power $\alpha^{2^t}$ has degree at most one in $\bl$, and a power $\xi_i^{2^t}$ is a sum of terms with a single entry each, from the row of $\bu_i$. The next lemma expands a homogenized row polynomial around a binary point.

\begin{lemma}\label{lem:homogeneous}\leanref{lem:homogeneous}
Let $P = \sum_\beta c_\beta Z^\beta \in \F_2[Z_1, \dots, Z_D]$ have degree at most $Q$, and let $\bb \in \{0,1\}^D$. For $\beta \in \N^D$, let $\kappa_\beta(\bb)$ be the coefficient of $Z^\beta$ in $P(Z + \bb)$. Then, in the polynomial ring $\F_2[Z_0, Z_1, \dots, Z_D]$,
\begin{equation}\label{eq:homogeneous}
  \sum_\beta c_\beta\, Z_0^{Q - |\beta|} \prod_{i=1}^D (Z_i + b_i Z_0)^{\beta_i}
  = \sum_\beta \kappa_\beta(\bb)\, Z_0^{Q - |\beta|} Z^\beta .
\end{equation}
\end{lemma}

\begin{proof}
The coefficients $c_\beta$ and $\kappa_\beta(\bb)$ vanish unless $|\beta| \le \deg P \le Q$, so all exponents $Q - |\beta|$ in~\eqref{eq:homogeneous} are nonnegative, and both sides are homogeneous of degree~$Q$. Setting $Z_0 = 1$ turns both sides into $P(Z + \bb)$. A homogeneous polynomial of degree~$Q$ is determined by its value at $Z_0 = 1$, because its monomial $Z_0^{Q - |\beta|} Z^\beta$ is determined by $Z^\beta$. Hence the two sides are equal.
\end{proof}

\begin{proposition}[Lowering an answer set]\label{prop:lowering}\leanref{prop:lowering}
Let $\tau = \bl^\ba y_{\bu_1} \cdots y_{\bu_D}$ be a term with $D \ge 1$ entries and an answer set of size $r \ge 1$, let $1 \le h \le r$ be an integer, and let $P$ be a row polynomial of gap~$h$ in $D$ variables with $\deg P \le 2^r - 1$. Then there is a polynomial $G$ over $\F_2$ with $\Delta G = \Delta \tau$ such that every term of $G$
\begin{enumerate}[leftmargin=2em]
  \item has an answer set contained in $\ba$, with at most $r - h$ positions;
  \item has query sets of the form $\bu_i$ or $\bu_i \cup \{p\}$, with $i \in [D]$ and $p \in \ba$;
  \item has at most $D$ entries, or at most the entry degree of $P$ if that is larger.
\end{enumerate}
\end{proposition}

\begin{proof}
Use the setup above for $\tau$, write $P = \sum_\beta c_\beta Z^\beta$, and let $\xi_i = \zeta_i + \alpha y_{\bu_i}$ as in \Cref{lem:row-forms}. Define
\[
  I = \sum_\beta c_\beta\, \alpha^{Q - |\beta|}\, \xi_1^{\beta_1} \cdots \xi_D^{\beta_D}, \qquad \hat G = \tau + I .
\]
The exponents $Q - |\beta|$ are nonnegative because $\deg P \le Q$. By \Cref{lem:row-forms}(2), $I$ is a polynomial in invariant functions, so $\Delta I = 0$ and $\Delta \hat G = \Delta \tau$. We show that every term of $\hat G$ has properties (1)--(3), using two expansions of $I$.

The definition of $I$ gives (2) and~(3). Write each $\beta_i$ as a sum of $\wt(\beta_i)$ distinct powers of two. Then $\xi_i^{\beta_i}$ is the product of the powers $\xi_i^{2^t}$ over these powers $2^t$, and by \Cref{lem:row-forms}(3) each of them is a sum of terms with a single entry, $y_{\bu_i}$ or $y_{\bu_i \cup \{p\}}$ with $p \in \ba$. Hence every term of $c_\beta\, \alpha^{Q - |\beta|} \xi_1^{\beta_1} \cdots \xi_D^{\beta_D}$ has at most $\wt(\beta_1) + \dots + \wt(\beta_D)$ entries, all of this form, and this number is at most the entry degree of $P$. The term $\tau$ has the $D$ entries $y_{\bu_i}$.

For~(1), we expand $I$ around the binary point $\bb = (y_{\bu_1}, \dots, y_{\bu_D})$. Fix binary $\bl$ and $\by$. At this point $\zeta_i + b_i\alpha = \zeta_i + \alpha y_{\bu_i} = \xi_i$, so substituting $Z_0 = \alpha$ and $Z_i = \zeta_i$ in~\eqref{eq:homogeneous} (\Cref{lem:homogeneous}) turns its left side into $I$ and gives $I = \sum_\beta \kappa_\beta(\bb)\, \alpha^{Q - |\beta|} \zeta^\beta$, where $\zeta^\beta = \zeta_1^{\beta_1} \cdots \zeta_D^{\beta_D}$. Since $P$ has gap~$h$, $\kappa_0(\bb) = y_{\bu_1} \cdots y_{\bu_D}$, and $\kappa_\beta(\bb) = 0$ whenever $0 < \wt(|\beta|) < h$. Together with $\tau = (1 + \alpha^Q)\, y_{\bu_1} \cdots y_{\bu_D}$ (\Cref{lem:row-forms}(1)), this gives
\[
  \hat G = y_{\bu_1} \cdots y_{\bu_D} + \sum_{\beta \,:\, \wt(|\beta|) \ge h} \kappa_\beta(\bb)\, \alpha^{Q - |\beta|}\, \zeta^\beta
\]
at every binary point. Here $\kappa_\beta(\bb)$ is a polynomial over $\F_2$ in the entries $y_{\bu_i}$, and $\zeta^\beta$ involves only entries. For $1 \le |\beta| \le Q$, the binary digits of $Q - |\beta|$ are those of $|\beta|$ complemented in $r$ bits, so $\wt(Q - |\beta|) = r - \wt(|\beta|) \le r - h$. Hence $\alpha^{Q - |\beta|}$ is a product of at most $r - h$ powers $\alpha^{2^t}$, each of degree at most one in $(\lambda_p)_{p \in \ba}$ by \Cref{lem:row-forms}(3). So the right side is a $K$-linear combination of monomials $\bl^{\ba'} \by^S$ with $\ba' \subseteq \ba$ and $|\ba'| \le r - h$, and by uniqueness of the representation, so is $\hat G$.

Finally, choose an $\F_2$-linear map $\pi \colon K \to \F_2$ with $\pi(1) = 1$, and put $G = \pi_*\hat G$. Since $\Delta\hat G = \Delta\tau$ has its coefficients in $\F_2$, we have $\Delta G = \Delta\tau$ (\Cref{sec:design-basics}, on coefficients in an extension field). Every term of $G$ is a term of $\hat G$.
\end{proof}

\subsection{One entry per row}\label{sec:row-barrier}

In the proof of \Cref{prop:lowering}, a monomial $Z^\beta$ of $P$ takes $\wt(\beta_i)$ entries from the row of $\bu_i$. For the product $Z_1 \cdots Z_D$, of gap~$1$, every new term takes exactly one entry from each row. The lowerings of \Cref{sec:depir} have this form, because then every coefficient of the design is a sum of products of factors that each depend on a short block of positions, and the servers can tabulate such sums in preprocessing. We now show that such a lowering removes only one position from the answer set when the rows of the term are pairwise disjoint, the query sets gain at most one position each, and one of them misses the answer set. So, under these hypotheses, a lowering of gap $h \ge 2$ must produce a term that takes several entries from one row. We prove a slightly more general statement, in which query sets may gain up to $g$ positions.

The first step is a property of invariant polynomials that take at most one entry from each of several disjoint families of query sets.

\begin{lemma}\label{lem:one-per-row}\leanref{lem:one-per-row}
Let $R_1, \dots, R_D$ be pairwise disjoint families of sets of positions, and let $H$ be a polynomial with $\Delta H = 0$ such that every term of $H$ has all its query sets in $R_1 \cup \dots \cup R_D$, at most one in each $R_i$. Let $H_{[D]}$ be the sum of the terms of $H$ that have a query set in every $R_i$, and let $i_0 \in [D]$. Then replacing every entry $y_\bv$ with $\bv \in R_{i_0}$ by $\bl^\bv$ turns $H_{[D]}$ into the zero function.
\end{lemma}

\begin{proof}
Since the $R_i$ are disjoint, each term of $H$ determines the set $X \subseteq [D]$ of indices $i$ for which it has a query set in $R_i$. Let $H_X$ be the sum of the terms of $H$ with set $X$, and for $W \subseteq X$ let $H_X^W$ be $H_X$ with every entry $y_\bv$, $\bv \in R_i$, $i \in W$, replaced by $\bl^\bv$. Each term of $H_X$ is a polynomial in $\bl$ times one entry $y_{\bv_i}$ with $\bv_i \in R_i$ for each $i \in X$, and the shift adds $\bl^{\bv_i}$ to $y_{\bv_i}$. Multiplying out the product of the shifted entries gives
\[
  H_X\bigl(\bl, \by + \bd(\bl)\bigr) = \sum_{W \subseteq X} H_X^W ,
  \qquad\text{so}\qquad
  0 = \Delta H = \sum_{X \subseteq [D]} \ \sum_{\emptyset \ne W \subseteq X} H_X^W .
\]
Every term of $H_X^W$ has exactly one entry from each $R_i$ with $i \in X \setminus W$ and no other entries. Group the terms on the right by $V = X \setminus W$. Terms in different groups are different monomials, because the group of a term is determined by its entries. Since the representation by monomials is unique (\Cref{lem:boolean-cube}), each group sums to zero: $\sum_{X \supsetneq V} H_X^{X \setminus V} = 0$ for every $V \subseteq [D]$. For $V = [D] \setminus \{i_0\}$ the only such $X$ is $[D]$, so $H_{[D]}^{\{i_0\}} = 0$, as claimed.
\end{proof}

\begin{theorem}[The row-splitting barrier]\label{thm:row-barrier}\leanref{thm:row-barrier}
Let $\tau = \bl^\ba y_{\bu_1} \cdots y_{\bu_D}$ be a term with $D \ge 1$ entries and a nonempty answer set, and let $g \ge 0$ be an integer. For $i \in [D]$, let $R_i = \{\bu_i \cup \bs : \bs \subseteq \ba,\ |\bs| \le g\}$, and suppose that $R_1, \dots, R_D$ are pairwise disjoint.
\begin{enumerate}[leftmargin=2em]
  \item Let $G$ be a polynomial with $\Delta G = \Delta \tau$ such that every query set of every term of $G$ lies in $R_1 \cup \dots \cup R_D$, and no term of $G$ has two query sets in the same $R_i$. Then some term of $G$ has an answer set with at least $|\ba| - g - \min_{i \in [D]} |\bu_i \cap \ba|$ positions.
  \item Suppose that $g = 1$, that some $\bu_i$ is disjoint from $\ba$, and that $h \ge 2$. If $G$ is a polynomial with $\Delta G = \Delta \tau$ whose terms satisfy~(1) and~(2) of \Cref{prop:lowering} for gap~$h$, then some term of $G$ has two entries from the same $R_i$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Let $\ba_i = \bu_i \cap \ba$, and choose $i_0$ with $|\ba_{i_0}|$ smallest. Suppose, for a contradiction, that every term of $G$ has an answer set with at most $|\ba| - g - 1 - |\ba_{i_0}| < |\ba|$ positions. Then $\tau$ is not a term of $G$, so it is a term of $H = G + \tau$, and $\Delta H = 0$. Every term of $H$ has all its query sets in $R_1 \cup \dots \cup R_D$, at most one in each $R_i$; for $\tau$ this holds because $\bu_i \in R_i$. By \Cref{lem:one-per-row}, the function obtained from $H_{[D]}$ by replacing every entry $y_\bv$ with $\bv \in R_{i_0}$ by $\bl^\bv$ is zero.

We evaluate this function at $\lambda_{p'} = 1$ for all $p' \notin \ba$, $y_{\bu_j} = 1$ for all $j \ne i_0$, and all other entries $0$, and obtain a function of $(\lambda_p)_{p \in \ba}$ term by term. The term $\tau$ of $H_{[D]}$ becomes $\bl^\ba \bl^{\bu_{i_0}} \prod_{j \ne i_0} y_{\bu_j}$, which evaluates to $\bl^\ba \bl^{\ba_{i_0}} = \bl^\ba$. A term $\bl^\bb y_{\bv_1} \cdots y_{\bv_D}$ of $G$ in $H_{[D]}$, with $\bv_j \in R_j$, becomes $\bl^\bb \bl^{\bv_{i_0}} \prod_{j \ne i_0} y_{\bv_j}$, which evaluates to $0$ or to $\prod_{p \in (\bb \cup \bv_{i_0}) \cap \ba} \lambda_p$. Since $\bv_{i_0} = \bu_{i_0} \cup \bs$ with $\bs \subseteq \ba$ and $|\bs| \le g$, this product has at most $|\bb| + |\ba_{i_0}| + g \le |\ba| - 1$ factors. So the evaluation is $\bl^\ba$ plus a polynomial of degree less than $|\ba|$, which is not the zero function by \Cref{lem:boolean-cube}. This is a contradiction.

(2) By~(1) and~(2) of \Cref{prop:lowering}, every term of $G$ has at most $|\ba| - h \le |\ba| - 2$ answer positions, and its query sets lie in $R_1 \cup \dots \cup R_D$, since for $g = 1$ the family $R_i$ consists of $\bu_i$ and the sets $\bu_i \cup \{p\}$ with $p \in \ba$. If no term of $G$ had two entries from the same $R_i$, part~(1), with $g = 1$ and $\min_i |\bu_i \cap \ba| = 0$, would give a term with at least $|\ba| - 1$ answer positions.
\end{proof}

For $g = 1$, $R_i$ is the row of $\bu_i$ from \Cref{sec:lowering}. The families $R_i$ are pairwise disjoint whenever every $\bu_i$ has an isolated position, that is, a position outside $\ba$ and outside every other $\bu_{i'}$: every set in $R_i$ contains it, and no set in $R_{i'}$ does. The term $\min_i |\bu_i \cap \ba|$ cannot be dropped. For $D = 1$ and $\bu_1 = \ba$, the polynomial $G = y_\ba$ satisfies the hypotheses of part~(1), since $\Delta y_\ba = \bl^\ba = \Delta(\bl^\ba y_\ba)$, and its only term has no answer positions at all.

\subsection{Stage designs}\label{sec:stages}

We now build designs (\Cref{def:design}) by alternating cycle lifts (\Cref{lem:cycle-lift}) and lowerings. A \emph{pass} applies \Cref{prop:lowering} to every term whose answer set has more than a given number of positions.

\begin{lemma}[One pass]\label{lem:pass}\leanref{lem:pass}
Suppose that row polynomials of slope~$A$ with constant~$c_0$ exist. Let $F$ be a design on $w$ positions with answer cap~$T$ and table degree at most~$d$, where $d \ge 1$, and let $T'$ be an integer with $0 \le T' < T$ and
\begin{equation}\label{eq:pass-allowed}
  A(T - T') + 3\log d + c_0 < T .
\end{equation}
Then there is a design $F'$ on the same positions with answer cap~$T'$ and table degree at most $d + 8(T - T')$, each of whose query sets is either a query set $\bu$ of $F$ or $\bu \cup \{p\}$ for a query set $\bu$ of $F$ and a position $p$. In particular, the query cap of $F'$ exceeds that of $F$ by at most one.
\end{lemma}

We call the passage from $F$ to $F'$ a pass from answer cap $T$ to $T'$.

\begin{proof}
Deleting the terms of $F$ that have no entries leaves a design with the same positions and caps (\Cref{lem:diff-basic}), so we may assume that every term of $F$ has an entry. Let $\tau = \bl^\ba y_{\bu_1} \cdots y_{\bu_D}$ be a term of $F$ with $r = |\ba| > T'$, so $1 \le D \le d$. Put $h = r - T'$, so $1 \le h \le r$ and $h \le T - T'$, and let $P$ be a row polynomial of gap~$h$ in $D$ variables as in \Cref{def:slope}. Since $A \ge 1$, the quantity $A(r - T') - r$ does not decrease as $r$ grows, and $r \le T$, so
\[
  \log \deg P - r \le A(r - T') + 3\log d + c_0 - r \le A(T - T') + 3\log d + c_0 - T < 0 ,
\]
that is, $\deg P \le 2^r - 1$. \Cref{prop:lowering} gives a polynomial $G_\tau$ with $\Delta G_\tau = \Delta \tau$ whose terms have answer sets with at most $r - h = T'$ positions, query sets $\bu_i$ or $\bu_i \cup \{p\}$, and at most $\max\{D, D + 8h\} \le d + 8(T - T')$ entries. Let $F'$ be $F$ with each such $\tau$ replaced by $G_\tau$. Then $\Delta F' = \Delta F = \lambda_1 \cdots \lambda_w$, and every term of $F'$ is either a term of $F$ whose answer set has at most $T'$ positions or a term of some $G_\tau$.
\end{proof}

The simplest schedule lifts once per stage and then lowers the answer cap by at most $j$ per pass.

\begin{theorem}[Stage designs]\label{thm:stages}\leanref{thm:stages}
For every integer $j \ge 0$ there is a design $G_j$ on $w_j = 2^{j+1} - 1$ positions with query cap $k_j = 1 + 64j$, answer cap $T_j = 64(j+1)$ and table degree $d_j$, where $d_0 = 1$ and $d_j = 2d_{j-1} + 512j$ for $j \ge 1$. Moreover, $d_j < 2^{j+11}$ for all $j \ge 0$.
\end{theorem}

\begin{proof}
Dividing the recurrence by $2^j$ gives $d_j / 2^j = 1 + 512 \sum_{l=1}^j l\, 2^{-l} < 1 + 1024 < 2^{11}$, so $d_j < 2^{j+11}$.

We construct $G_j$ by induction on $j$. The design $G_0 = y_{\{1\}}$ on one position (\Cref{lem:seed-design}) has query cap~$1$, answer cap~$0$ and table degree~$1$. Let $j \ge 1$. By \Cref{lem:cycle-lift}, $F_0 = G_{j-1}^\uparrow$ is a design on $2w_{j-1} + 1 = w_j$ positions with query cap $1 + 64(j-1)$, answer cap $2T_{j-1} + 1 = 128j + 1$ and table degree at most $2d_{j-1}$. Put $T^{(i)} = \max\{T_j,\, 128j + 1 - ij\}$ for $i \ge 0$, and let $\nu$ be the least integer with $T^{(\nu)} = T_j$; then $\nu = \lceil (64j - 63)/j \rceil \le 64$. For $i = 1, \dots, \nu$, obtain $F_i$ from $F_{i-1}$ by a pass from answer cap $T^{(i-1)}$ to $T^{(i)}$, using \Cref{lem:pass} with $A = 24$ and $c_0 = 0$ (\Cref{thm:row-poly}). By \Cref{lem:pass} and induction on $i$, the table degree of $F_{i-1}$ is at most $2d_{j-1} + 8(T^{(0)} - T^{(i-1)}) \le 2d_{j-1} + 8(64j - 63) < d_j$. Since $T^{(i-1)} - T^{(i)} \le j$ and $\log d_j < j + 11$,
\[
  24\bigl(T^{(i-1)} - T^{(i)}\bigr) + 3\log d_j < 24j + 3(j + 11) = 27j + 33 < 64(j+1) = T_j \le T^{(i)} < T^{(i-1)} ,
\]
so the pass is allowed. The design $G_j = F_\nu$ has answer cap $T_j$, query cap at most $1 + 64(j-1) + \nu \le 1 + 64j$, and table degree at most $2d_{j-1} + 8(64j - 63) < d_j$.
\end{proof}

We bound the communication of the scheme of a design (\Cref{thm:design-to-pir}) through the sizes of its query sets and answer sets, as follows.

\begin{lemma}\label{lem:cost-cap}\leanref{lem:cost-cap}
Let $w, T \ge 0$ be integers, and let $\cS$ be a family of subsets of $[w]$, each with at most $T$ elements. Then $\cost_2(\cS) \le (1 + 2w)^T$.
\end{lemma}

\begin{proof}
Since $\binom{w}{l} \le w^l \le \binom{T}{l} w^l$ for $0 \le l \le T$,
\[
  \cost_2(\cS) \le \sum_{l=0}^{T} \binom{w}{l} 2^l \le \sum_{l=0}^{T} \binom{T}{l} (2w)^l = (1 + 2w)^T . \qedhere
\]
\end{proof}

\begin{remark}[The constant of the stage designs]\label{rem:explicit-64}
For all sufficiently large $n$ and the least $j$ with $2^{w_j} \ge n$, the scheme of $G_j$ (\Cref{thm:design-to-pir}) has communication $2^{(64 + o(1))(\log\log n)^2}$ by \Cref{lem:cost-cap}, since all query sets and answer sets of $G_j$ have at most $T_j = 64(j+1)$ positions, and $j < \log\log n + 1$ (for $j \ge 1$, the minimality of $j$ gives $2^{j-1} \le w_{j-1} < \log n$).
\end{remark}

\begin{remark}[What the stage induction uses]\label{rem:stage-hypotheses}
Up to the values of its constants, the proof of \Cref{thm:stages} needs only the following property of row polynomials: for all integers $h, D \ge 1$ there is a row polynomial of gap~$h$ in $D$ variables with degree $2^{O(h + \log D)}$ and entry degree $O(D) + 2^{O(h)}$. Given any such family, the same induction with larger constants (in the caps, and in the multiple of~$j$ by which one pass lowers the answer cap) gives designs on $w_j$ positions with query cap and answer cap $O(j)$ and table degree $2^{O(j)}$. As in \Cref{rem:explicit-64}, these give two-server PIR with communication $2^{O((\log\log n)^2)}$.
\end{remark}

\subsection{A schedule for any slope}\label{sec:schedule}

\Cref{thm:stages} keeps the answer sets at $O(j)$ positions throughout. As a result, a pass may remove only about $j$ positions, up to $64$ passes are needed per stage, and the upload is bounded by counting all sets of up to $1 + 64J$ positions, where $J$ is the top stage. We improve the number of passes and the upload bound.

First, only the final design is sent, so the answer sets may be large during the construction. If the answer cap is about $J^2$, a pass can remove a fixed fraction $1/A$ of it (more precisely, of its excess over a threshold $M \approx 3J$), and about $\gamma_A$ passes undo the doubling caused by one lift. A few final passes then bring the answer cap down to about $3J$. Second, a pass at stage~$j$ adds to each query set at most one position, chosen among fewer than $2^{j+1}$, so it multiplies the number of query sets by at most $2^{j+1}$. A lift only moves query sets around the cycle, and counted up to rotation, it multiplies their number by at most the query cap. Summing $j + 1$ over all passes gives about $\frac{\gamma_A}{2} J^2$ for the logarithm of the number of query sets.

\Cref{lem:cap-steps,lem:pass-count} follow the answer caps through the schedule, \Cref{lem:sched-degree} bounds the table degree so that every pass is allowed, \Cref{lem:rotation} counts query sets up to rotation, and \Cref{lem:schedule-designs} builds the designs. \Cref{prop:general-schedule} puts the bounds together.

\paragraph{Setup.}
Throughout this subsection, $A \ge 10$ and $c_0 \ge 0$ are real numbers such that row polynomials of slope~$A$ with constant~$c_0$ exist. Put $\gamma = \gamma_A$, so that $(1 - 1/A)^\gamma = 1/2$. Since $\ln(A/(A-1)) \le 1/(A-1)$, we have $\gamma \ge (A-1)\ln 2 > 6$; also $1 - 1/A \ge 0.9$. Fix an integer $J \ge J_0 := \lceil A + c_0 \rceil + 17$, the top stage, and put
\[
  B = J^2, \qquad M = 3J + c_0 + A + 16, \qquad T_* = \lceil M \rceil, \qquad \phi(T) = \Bigl\lfloor T - \frac{T - M}{A} \Bigr\rfloor .
\]
Here $B$ is the answer cap during the construction, $T_*$ is the final answer cap, and a pass from answer cap $T$ goes to $\phi(T)$. Since $J \ge J_0$, we have $J \ge 27$ and $M + 1 \le 4J$; hence $4M + 2 < 16J \le B$.

\begin{definition}[The schedule]\label{def:schedule}\leanref{def:schedule}
Start with $T = 0$. For $j = 1, \dots, J$ in turn, replace $T$ by $2T + 1$ (the \emph{lift} of stage~$j$); then, while $T > B$, replace $T$ by $\phi(T)$ (the \emph{intermediate passes} of stage~$j$); if $j = J$, then, while $T > T_*$, replace $T$ by $\max\{\phi(T), T_*\}$ (the \emph{final passes}). Let $T_j$ be the value of $T$ at the end of stage~$j$, with $T_0 = 0$; let $\nu_j$ be the number of intermediate passes of stage~$j$ and $\nu_*$ the number of final passes; and put $N_{\ge j} = \nu_j + \nu_{j+1} + \dots + \nu_J$.
\end{definition}

\begin{lemma}\label{lem:cap-steps}\leanref{lem:cap-steps}
Let $T > M$ be an integer. Then $(1 - 1/A)T < \phi(T) < T$ and $\phi(T) - M \le (1 - 1/A)(T - M)$. Moreover, every integer $T' \ge \phi(T)$ satisfies $A(T - T') + M - A < T$.
\end{lemma}

\begin{proof}
Put $\theta = T - (T - M)/A = (1 - 1/A)T + M/A$, so that $\phi(T) = \lfloor \theta \rfloor$ and $\theta - 1 < \phi(T) \le \theta$. Since $T > M$, we have $\theta < T$, and as $T$ is an integer, $\phi(T) < T$. Since $M \ge A$, $\phi(T) > \theta - 1 \ge (1 - 1/A)T$. Next, $\phi(T) - M \le \theta - M = (1 - 1/A)(T - M)$. Finally, $T' \ge \phi(T) > \theta - 1$ gives $A(T - T') < A(T - \theta + 1) = T - M + A$.
\end{proof}

\begin{lemma}\label{lem:pass-count}\leanref{lem:pass-count}
The schedule of \Cref{def:schedule} has the following properties.
\begin{enumerate}[leftmargin=2em]
  \item Every pass goes from an answer cap $T > M$ to an answer cap $T'$ with $0 \le T' < T$ and $A(T - T') + M - A < T$. The schedule is well defined, $T_j \le B$ for $j < J$, and $T_J \le T_*$.
  \item $N_{\ge j} < \gamma\,(J - j + 14)$ for every $j \in [J]$.
  \item $\nu_* < 2\gamma\log J + 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) An intermediate pass starts from some $T > B > M$ and goes to $\phi(T)$. A final pass starts from some $T > T_* \ge M$ and goes to $\max\{\phi(T), T_*\}$, which is less than $T$. In both cases \Cref{lem:cap-steps} gives the claim; note $\phi(T) > (1 - 1/A)T > 0$. Each pass lowers $T$, so every loop of \Cref{def:schedule} ends, and the loop conditions give the bounds on $T_j$.

(2) Let $j_1$ be the first stage with an intermediate pass; if there is none, all $N_{\ge j}$ are $0$. We first show, by induction on $l \ge j_1$, that $T_{l-1} > (B - 1)/2$ and that the intermediate passes of stage~$l$ end with $T > (1 - 1/A)B$. At stage $j_1$ the lift produces $2T_{j_1 - 1} + 1 > B$. Each intermediate pass goes from some $T > B$ to $\phi(T) > (1 - 1/A)T > (1 - 1/A)B$. If a stage $l > j_1$ has no intermediate passes, its cap after the lift is $2T_{l-1} + 1 > T_{l-1}$, and $T_{l-1} > (1 - 1/A)B$ by induction. Since $(1 - 1/A)B > (B-1)/2$, both claims follow.

Now let $j \in [J]$ with $N_{\ge j} > 0$, and let $j' \ge j$ be the first stage from $j$ on with an intermediate pass; then $j' \ge j_1$ and $N_{\ge j} = N_{\ge j'}$. We follow $T - M$ from the end of stage $j' - 1$ to the end of the intermediate passes of stage~$J$. It starts at most $B$ and ends above $(1 - 1/A)B - M > B/2$, as $M < B/4$ and $1 - 1/A \ge 0.9$. Each intermediate pass multiplies it by at most $1 - 1/A$ (\Cref{lem:cap-steps}). The lift of a stage $l \in [j', J]$ maps $T - M$ to $2(T - M) + M + 1$, where $T = T_{l-1}$ satisfies $T - M > (B-1)/2 - M \ge B/4$, as $4M + 2 \le B$; so it multiplies $T - M$ by at most $2 + 4(M + 1)/B \le 2 + 16/J$. All these factors are positive, hence
\[
  \frac{B}{2} < B \Bigl(2 + \frac{16}{J}\Bigr)^{J - j' + 1} (1 - 1/A)^{N_{\ge j}} .
\]
Taking logarithms, and using $\log\bigl(A/(A-1)\bigr) = 1/\gamma$, $\log(2 + 16/J) \le 1 + \frac{8}{J \ln 2} < 1 + \frac{12}{J}$ and $j' \ge j$, we get
\[
  \frac{N_{\ge j}}{\gamma} < 1 + (J - j' + 1)\Bigl(1 + \frac{12}{J}\Bigr) \le J - j + 14 .
\]

(3) The final passes start from some $T \le B$. Suppose that $i \ge 0$ final passes have been made and $T > T_*$ still holds. Then each of these passes went to $\phi(T)$, so $T - M \le (1 - 1/A)^i (B - M) < (1 - 1/A)^i B$ by \Cref{lem:cap-steps}, while $T - M \ge T_* + 1 - M \ge 1$. Hence $(1 - 1/A)^i B > 1$, that is, $i < \gamma \log B = 2\gamma\log J$. A final pass is made only when $T > T_*$, so this applies with $i = \nu_* - 1$, and $\nu_* < 2\gamma\log J + 1$.
\end{proof}

\begin{lemma}\label{lem:sched-degree}\leanref{lem:sched-degree}
Follow the schedule with a number $\bar d$ that starts at $1$, doubles at each lift, and grows by $8(T - T')$ at each pass from $T$ to $T'$. Then $\bar d < 33 \cdot 2^j$ throughout stage~$j$, for every $j \in [J]$. In particular, $3\log \bar d + c_0 < M - A$ throughout.
\end{lemma}

\begin{proof}
Let $\bar d_j$ be the value of $\bar d$ at the end of stage~$j$, so $\bar d_0 = 1$. The passes of stage~$j$ lower the answer cap from $2T_{j-1} + 1$ to $T_j$ in total, so $\bar d_j = 2\bar d_{j-1} + 8(2T_{j-1} + 1 - T_j)$, and $\bar d \le \bar d_j$ during stage~$j$. Dividing by $2^j$,
\[
  \frac{\bar d_j}{2^j} = 1 + 8 \sum_{l=1}^{j} \frac{2T_{l-1} + 1 - T_l}{2^l} .
\]
Let $j_0$ be the first stage with a pass; the summands with $l < j_0$ vanish. If stage $j_0$ has an intermediate pass, then $2^{j_0} - 1 = 2T_{j_0 - 1} + 1 > B$, so $2^{j_0} \ge B + 2$. Every summand with $l \ge j_0$ has numerator at most $2B + 1$, since $T_{l-1} \le B$ (\Cref{lem:pass-count}(1)). Hence $\bar d_j / 2^j < 1 + 8(2B + 1)\, 2^{1 - j_0} \le 1 + 16(2B+1)/(B+2) < 33$. Otherwise $j_0 = J$ and stage~$J$ has only final passes, which lower the answer cap from $2^J - 1$; then $\bar d_J / 2^J < 1 + 8 = 9$. In both cases $\bar d < 33 \cdot 2^j \le 33 \cdot 2^J$, and $3\log 33 < 16$ gives the last claim.
\end{proof}

\paragraph{Query sets up to rotation.}
For an integer $w \ge 1$, we read positions in $[w]$ modulo $w$. A \emph{rotation} of a set $\bs \subseteq [w]$ is a set $\bs + c = \{x + c : x \in \bs\}$ with $c \in \Z$, and the rotations of $\bs$ form its \emph{rotation class}, which has at most $w$ members. For a design $F$ on $w$ positions, let $\rot(F)$ be the number of rotation classes that contain a query set of $F$; then $|\cU(F)| \le w \cdot \rot(F)$. We count rotation classes because the cycle lift places copies of $F$ at all $2w + 1$ rotations, which can multiply $|\cU(F)|$ by $2w + 1$, while it multiplies $\rot(F)$ only by the query cap.

\begin{lemma}\label{lem:rotation}\leanref{lem:rotation}
Let $F$ be a design on $w \ge 1$ positions with query cap~$k$.
\begin{enumerate}[leftmargin=2em]
  \item The cycle lift satisfies $\rot(F^\uparrow) \le \max\{1, k\} \cdot \rot(F)$.
  \item If $F'$ is a design on $[w]$ each of whose query sets is a query set $\bu$ of $F$ or $\bu \cup \{p\}$ with $p \in [w]$, then $\rot(F') \le (w + 1)\, \rot(F)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Recall that $F_p$ is obtained from $F$ by renaming each position $x \in [w]$ as $p + x$, read modulo $2w + 1$. So every query set of $F^\uparrow$ has the form $p + \bu$ for a query set $\bu \subseteq [w]$ of $F$ and some $p$, and it lies in the rotation class modulo $2w + 1$ of $\bu$, viewed as a subset of $[2w + 1]$. It therefore suffices to show the following: if $\mathcal{O}$ is a rotation class modulo $w$ of sets with $s$ elements, then the sets in $\mathcal{O}$, viewed as subsets of $[2w+1]$, lie in at most $\max\{1, s\}$ rotation classes modulo $2w + 1$. For $s = 0$ this is clear; let $s \ge 1$. A set $\{x_1 < \dots < x_s\}$ of integers equals $x_1 + \{0, x_2 - x_1, \dots, x_s - x_1\}$, so its rotation class modulo $2w + 1$ is determined by the differences $x_2 - x_1, \dots, x_s - x_{s-1}$. Going once around the cycle $[w]$, the distances between consecutive elements of a set in $\mathcal{O}$ form the same cyclic sequence $g_1, \dots, g_s$ for all sets in $\mathcal{O}$, up to the starting point. For $\bu = \{x_1 < \dots < x_s\}$ in $\mathcal{O}$, the differences $x_2 - x_1, \dots, x_s - x_{s-1}$ are these distances in cyclic order, except the distance from $x_s$ around to $x_1$. So they are determined by which of the $s$ distances is left out, and there are at most $s$ classes.

(2) Choose a representative in each rotation class that contains a query set of $F$. A query set $\bu$ of $F$ equals $\bu_0 + c$ for the representative $\bu_0$ of its class and some $c$, and then $\bu \cup \{p\} = (\bu_0 \cup \{p - c\}) + c$. So the class of every query set of $F'$ is the class of a representative $\bu_0$ or of $\bu_0 \cup \{x\}$ with $x \in [w]$: at most $w + 1$ classes for each of the $\rot(F)$ representatives.
\end{proof}

\begin{lemma}\label{lem:schedule-designs}\leanref{lem:schedule-designs}
There is a design $G$ on $w_J = 2^{J+1} - 1$ positions with answer cap~$T_*$ and query cap at most $k := 1 + N_{\ge 1} + \nu_*$ such that
\[
  \log \rot(G) \le J \log k + \sum_{j=1}^J (j + 1)\, \nu_j + (J + 1)\, \nu_* .
\]
\end{lemma}

\begin{proof}
Start from the design $y_{\{1\}}$ on one position (\Cref{lem:seed-design}) and follow \Cref{def:schedule}: at each lift, replace the current design by its cycle lift (\Cref{lem:cycle-lift}), and at each pass from $T$ to $T'$, apply \Cref{lem:pass}. We claim that throughout stage~$j$ the current design has $w_j = 2^{j+1} - 1$ positions, answer cap equal to the current value of $T$, and table degree at most the number $\bar d$ of \Cref{lem:sched-degree}. This holds at the start. The cycle lift maps $w_{j-1}$ positions to $w_j$, answer cap $T$ to $2T + 1$, and doubles the table degree. \Cref{lem:pass} keeps the claim at each pass, provided the pass is allowed. It is, because by \Cref{lem:pass-count}(1) and \Cref{lem:sched-degree},
\[
  A(T - T') + 3\log \bar d + c_0 < A(T - T') + M - A < T , \qquad 0 \le T' < T .
\]
Let $G$ be the final design. Its answer cap is $T_J \le T_*$. Its query cap is at most $k$, since $y_{\{1\}}$ has query cap~$1$, lifts keep the query cap, and each of the $N_{\ge 1} + \nu_*$ passes raises it by at most one. Finally, $\rot(y_{\{1\}}) = 1$, the lift of each stage multiplies $\rot$ by at most $k$ (\Cref{lem:rotation}(1)), and each pass of stage~$j$ multiplies it by at most $w_j + 1 = 2^{j+1}$ (\Cref{lem:pass,lem:rotation}(2)). Taking logarithms gives the bound.
\end{proof}

\begin{proposition}[A schedule for any slope]\label{prop:general-schedule}\leanref{prop:general-schedule}
Let $A \ge 10$ and $c_0 \ge 0$ be real numbers such that row polynomials of slope~$A$ with constant~$c_0$ exist. For all sufficiently large $n$ there is a design $G$ on $w \ge \log n$ positions with
\[
  \log\bigl(\cost_2(\cU(G)) + \cost_2(\cA(G))\bigr) \le \frac{\gamma_A}{2}\,(\log\log n)^2 + O_{A,c_0}(\log\log n \cdot \log\log\log n) .
\]
\end{proposition}

\begin{proof}
Let $J$ be the least integer with $J \ge J_0$ and $2^{J+1} - 1 \ge \log n$, with $J_0$ as in the setup. Use the setup with this $J$, and let $G$ be the design of \Cref{lem:schedule-designs}, on $w_J \ge \log n$ positions. Put $x = \log\log n + J_0$. We show that
\begin{equation}\label{eq:schedule-explicit}
  \log\bigl(\cost_2(\cU(G)) + \cost_2(\cA(G))\bigr) \le \frac{\gamma}{2}\, x^2 + 7\gamma\, x \log x + (A + c_0 + 23)(x + 2) + 1 .
\end{equation}
If $J > J_0$, then $2^J - 1 < \log n$, so $2^J < 2\log n$ and $J < \log\log n + 1$; in all cases $J \le x$. As the right side increases with $x$, it suffices to prove~\eqref{eq:schedule-explicit} with $J$ in place of $x$.

We bound the upload. Each rotation class has at most $w_J < 2^{J+1}$ members, and each query set has at most $k$ positions, so $\log \cost_2(\cU(G)) < J + 1 + \log \rot(G) + k$. By \Cref{lem:pass-count}(2),
\[
  \sum_{j=1}^J (j + 1)\, \nu_j = N_{\ge 1} + \sum_{j=1}^J N_{\ge j} < \gamma (J + 13) + \gamma \sum_{j=1}^J (J - j + 14) = \gamma\Bigl(\frac{J^2}{2} + \frac{29J}{2} + 13\Bigr) .
\]
By \Cref{lem:pass-count}(3), $(J + 1)\nu_* < 2\gamma(J + 1)\log J + J + 1$, and $k < 2 + \gamma(J + 13 + 2\log J) \le 2\gamma J$, as $J \ge 27$. With \Cref{lem:schedule-designs} this gives $\log \cost_2(\cU(G)) < \frac{\gamma}{2} J^2 + R$, where
\[
  R = \gamma\Bigl(\frac{29J}{2} + 13\Bigr) + 2\gamma(J + 1)\log J + J \log(2\gamma J) + \bigl(2\gamma J + 2J + 2\bigr) .
\]
We use $J \ge 27$, so that $\log J > 4.7$, $13 \le J/2$ and $J + 1 \le \frac{28}{27} J$, and $\gamma \ge 6$, so that $\log(2\gamma) \le 0.6\gamma$ and $2J + 2 \le \gamma J/2$. Then the four parts of $R$ are less than $3.2$, $2.1$, $0.3$ and $0.6$ times $\gamma J \log J$, respectively, and $R < 7\gamma J \log J$.

We bound the download. Every answer set of $G$ has at most $T_* \le M + 1 = 3J + A + c_0 + 17$ positions. By \Cref{lem:cost-cap}, $\cost_2(\cA(G)) \le (1 + 2w_J)^{T_*} < 2^{(J + 2)T_*}$, so, as $\gamma \ge 6$,
\begin{align*}
  \log \cost_2(\cA(G)) &< (3J + A + c_0 + 17)(J + 2) \le 3J^2 + (A + c_0 + 23)(J + 2) \\
  &\le \frac{\gamma}{2} J^2 + (A + c_0 + 23)(J + 2) .
\end{align*}

Since $\log(X + Y) \le 1 + \max\{\log X, \log Y\}$, the two bounds give~\eqref{eq:schedule-explicit} with $J$ in place of $x$.

For the bound in the statement, let $\log\log n \ge 2$, so that $\log\log\log n \ge 1$ and $x \le J_0 \log\log n$. Expand $\frac{\gamma}{2} x^2 = \frac{\gamma}{2}(\log\log n)^2 + \gamma J_0 \log\log n + \frac{\gamma}{2} J_0^2$ and use $\log x \le \log J_0 + \log\log\log n$; then every other term on the right of~\eqref{eq:schedule-explicit} is $O(\log\log n \cdot \log\log\log n)$, with a constant depending only on $A$ and $c_0$.
\end{proof}

With the row polynomials of \Cref{thm:row-poly}, this gives the designs behind \Cref{thm:main}.

\begin{theorem}[Designs for two-server PIR]\label{thm:main-design}\leanref{thm:main-design}
For all sufficiently large $n$ there is a design $G$ on $w \ge \log n$ positions with
\[
  \log\bigl(\cost_2(\cU(G)) + \cost_2(\cA(G))\bigr) \le \frac{\gamma_{24}}{2}\,(\log\log n)^2 + O(\log\log n \cdot \log\log\log n) .
\]
\end{theorem}

\begin{proof}
By \Cref{thm:row-poly}, row polynomials of slope~$24$ with constant~$0$ exist. Apply \Cref{prop:general-schedule} with $A = 24$ and $c_0 = 0$. Explicitly, then $J_0 = 41$, and~\eqref{eq:schedule-explicit} in its proof bounds the left side by $\frac{\gamma_{24}}{2} x^2 + 7\gamma_{24}\, x \log x + 47(x + 2) + 1$, where $x = \log\log n + 41$.
\end{proof}

\begin{proof}[Proof of \Cref{thm:main}]
Let $G$ be the design of \Cref{thm:main-design}, on $w \ge \log n$ positions. \Cref{thm:design-to-pir}, applied with $q = 2$, $\Us = \cU(G)$ and $\As = \cA(G)$, gives a one-round two-server PIR scheme for databases of $n \le 2^w$ bits with the stated privacy, correctness and linearity, in which each server receives $\cost_2(\cU(G))$ bits and sends $\cost_2(\cA(G))$ bits. So $C = 2\bigl(\cost_2(\cU(G)) + \cost_2(\cA(G))\bigr)$, and $\log C$ is at most one more than the bound of \Cref{thm:main-design}.
\end{proof}

Row polynomials of smaller slope lower the constant by the same argument.

\begin{theorem}[A smaller constant]\label{thm:main-sharp}\leanref{thm:main-sharp}
Let $\Lambda$ be the real number $\Lambda > 2$ with $2^{\Lambda-1}(\Lambda-1)^{\Lambda-1} = \Lambda^\Lambda$, so that $\Lambda = 4.4034\ldots$, and let $A = 7 + \Lambda$. For all sufficiently large $n$ there is a two-server PIR scheme as in \Cref{thm:main} with
\[
  \log C \le \Bigl(\frac{\gamma_A}{2} + o(1)\Bigr)(\log\log n)^2, \qquad \frac{\gamma_A}{2} < 3.777 .
\]
We write $c^* = \gamma_A/2$ for this $A$.
\end{theorem}

The number $\Lambda$ is unique: $(x - 1)\log\bigl(2(x-1)\bigr) - x\log x$ equals $-1$ at $x = 2$, increases on $(2, \infty)$ (its derivative is $\log(2(x-1)/x) > 0$), and tends to infinity. We prove \Cref{thm:main-sharp} in \Cref{sec:finer}. There we construct row polynomials of slope $7 + \Lambda$ with constant~$0$; \Cref{prop:general-schedule} and \Cref{thm:design-to-pir} then give the scheme exactly as in the proof of \Cref{thm:main}.

% Section "Row polynomials" (sec:rowpoly). Drafted by rowpoly, 9 December 2026.
\providecommand{\ev}{\operatorname{ev}}

\section{Row polynomials}\label{sec:rowpoly}

In this section we prove \Cref{thm:row-poly}: for all integers $h, D \ge 1$ there is a row polynomial of gap $h$ in $D$ variables with degree at most $2^{24h} D^3$ and entry degree at most $D + 8h$. Designs and PIR do not appear here. The section is about polynomials over $\F_2$, and it uses larger fields of characteristic two only as a tool. We first explain what has to be built and outline the construction. \Cref{sec:rowpoly-code} then handles fewer than $h$ rows with a binary code, \Cref{sec:rowpoly-words} builds a row polynomial in $D$ variables from a family of words, \Cref{sec:rowpoly-identity} obtains such a family from an interpolation identity over $\F_{2^m}$, \Cref{sec:rowpoly-flags} proves that identity, and \Cref{sec:rowpoly-proof} combines the pieces. Finally, \Cref{sec:finer} gives a finer row polynomial, with a smaller constant in place of $24$.

\paragraph{What a row polynomial must do.}
Let $P(Z_1, \dots, Z_D)$ be a row polynomial of gap $h$ (\Cref{def:row-poly}). The first condition of the definition says that $P$ agrees with the product $Z_1 \cdots Z_D$ on the cube $\{0,1\}^D$. The second says that around every point of the cube, $P$ has no monomial whose total degree has between $1$ and $h - 1$ ones in binary. The lowering of \Cref{prop:lowering} uses $P$ on an answer set $\ba$ with $\deg P < 2^{|\ba|}$, and the number of entries of every term it produces is at most the larger of $D$ and the entry degree of $P$. So we want both the degree and the entry degree to be small.

\paragraph{Why the product is not enough.}
The product $Z_1 \cdots Z_D$ has gap $1$, and its degree and entry degree are $D$. It does not have gap $2$: at $\bb = \mathbf{1}$ its shift $(Z_1 + 1) \cdots (Z_D + 1)$ contains the monomial $Z_1$. No single monomial has gap $2$ either. If $Z^\beta$ agrees with the product on the cube, then $\beta_1 \ge 1$; writing $\beta_1 = 2^j \beta'$ with $\beta'$ odd, the shift $(Z + \mathbf{1})^\beta$ contains the monomial $Z_1^{2^j}$, which comes from $(Z_1 + 1)^{\beta_1} = (Z_1^{2^j} + 1)^{\beta'}$. So for $h \ge 2$ a row polynomial needs several monomials whose low-weight parts cancel.

Powers of two make it possible to arrange this cancellation. In characteristic two, $(Z_i + b)^c = Z_i^c + b$ for every power of two $c$ and every $b \in \{0,1\}$, so a monomial $\prod_{i \in R} Z_i^{c_i}$ whose exponents are powers of two shifts to $\prod_{i \in R} (Z_i^{c_i} + b_i)$. Its monomials are the products $\prod_{i \in S} Z_i^{c_i}$ for $S \subseteq R$, and whether such a product is allowed depends only on the binary weight of the integer $\sum_{i \in S} c_i$. Our row polynomials consist of monomials of this kind, each multiplied by a small polynomial on the few rows that do not receive a power of two.

\paragraph{The construction in three steps.}
\begin{enumerate}[leftmargin=2em]
  \item \emph{Few rows} (\Cref{sec:rowpoly-code}). Let $D \le h - 1$, and take a binary code of length $8h$ with $2^D$ codewords $\mathbf{A}\bb$ ($\bb \in \F_2^D$) and minimum distance $2h - 1$. The Boolean function on $\F_2^{8h}$ that equals $b_1 \cdots b_D$ on the Hamming ball of radius $h - 1$ around $\mathbf{A}\bb$, for every $\bb$, has no monomials of degree between $1$ and $h - 1$ around any codeword. Substituting a combination of the powers $Z_i^{2^j}$ for the $j$-th coordinate turns degree into binary weight. The result is a row polynomial of gap $h$ with degree below $2^{8h}$ and entry degree at most $8h$.
  \item \emph{Many rows from words} (\Cref{sec:rowpoly-words}). A word assigns to every row either a blank or a power of two below $2^m$. For a set $W$ of words we take
  \[
    P = \sum_{\theta \in W} M_{B(\theta)} \prod_{i \notin B(\theta)} Z_i^{2^{8h}\theta_i},
  \]
  where $B(\theta)$ is the set of blank rows of $\theta$ and $M_{B(\theta)}$ is a polynomial of step~1 on these rows. Then $P$ has gap $h$ if $|W|$ is odd, every word has at most $h - 1$ blanks, and for every nonempty set of rows and every assignment of powers of two to them whose sum has binary weight below $h$, an even number of words agree with the assignment. The entry degree of $P$ is at most $D + 8h$, and its degree at most $2^{8h} D\, 2^{m-1}$.
  \item \emph{Words from an interpolation identity} (\Cref{sec:rowpoly-identity,sec:rowpoly-flags}). We obtain $W$ as the support of a function from words to $\F_{2^m}$ that is a sum of products with one factor for each row. With trace duality, the parity conditions of step~2 become one identity about functions $g(t; \sigma_1, \dots, \sigma_D)$ of a point $t \in \F_{2^m}$ and $D$ linear forms $\sigma_i \colon \F_{2^m} \to \F_2$ that are linear in each form and of degree at most $h - 1$ in $t$. The identity writes the value of $g$ at a point where all $D$ forms equal $1$ as the sum of its values at a fixed list of (point, forms) pairs in which at most $h - 1$ forms equal $1$ at the point. Such a list exists once $2^{m/2} \ge 256^{h-1} D$; we construct it by induction on the degree, splitting along a chain of subspaces of the dual space. With $m \approx 16h + 2\log D$, the degree bound of step~2 becomes $2^{24h} D^3$.
\end{enumerate}

\paragraph{Conventions.}
The degree of a polynomial in $Z_1, \dots, Z_D$ is its total degree. We use the following consequence of $(u + v)^2 = u^2 + v^2$ in characteristic two many times: for every power of two $c$ and every $b \in \{0,1\}$,
\begin{equation}\label{eq:pow2-shift}
  (Z_i + b)^c = Z_i^c + b .
\end{equation}

\subsection{Few rows: code polynomials}\label{sec:rowpoly-code}

On at most $h - 1$ rows we build row polynomials of gap $h$ from binary codes of minimum distance $2h - 1$. (We index the coordinates of the codewords $\mathbf{A}\bb$ from $0$, because coordinate $j$ will give the exponent $2^j$. Column $i$ of $\mathbf{A}$ belongs to the row $Z_i$.)

\begin{lemma}[Row polynomials from codes]\label{lem:code-poly}\leanref{lem:code-poly}
Let $h, D, \ell \ge 1$ be integers, and let $\mathbf{A}$ be an $\ell \times D$ matrix over $\F_2$, whose codewords $\mathbf{A}\bb$ have coordinates indexed by $0 \le j < \ell$, such that $\wt(\mathbf{A}\bb) \ge 2h - 1$ for every nonzero $\bb \in \F_2^D$. Then there is a row polynomial of gap $h$ in $D$ variables with degree at most $2^\ell - 1$ and entry degree at most $\ell$.
\end{lemma}

\begin{proof}
For distinct $\bb, \bb' \in \F_2^D$, the codewords $\mathbf{A}\bb$ and $\mathbf{A}\bb'$ are at Hamming distance $\wt(\mathbf{A}(\bb + \bb')) \ge 2h - 1$, so the Hamming balls of radius $h - 1$ around the codewords are pairwise disjoint. Define $g \colon \F_2^\ell \to \F_2$ by $g(\bz) = b_1 \cdots b_D$ if $\bz$ is at distance at most $h - 1$ from $\mathbf{A}\bb$, and $g(\bz) = 0$ if $\bz$ lies in none of these balls. Let $f(\bx) = \sum_R f_R \bx^R$ be the multilinear polynomial in $\bx = (x_0, \dots, x_{\ell-1})$ that represents $g$ (\Cref{lem:boolean-cube}); here $R$ ranges over the subsets of $\{0, \dots, \ell - 1\}$.

We claim that for every $\bb \in \F_2^D$,
\begin{equation}\label{eq:code-shift}
  f(\bx + \mathbf{A}\bb) = b_1 \cdots b_D + \sum_{|R| \ge h} f^{\bb}_R\, \bx^R
\end{equation}
for some coefficients $f^{\bb}_R \in \F_2$. The left side is the multilinear polynomial that represents $\bz \mapsto g(\bz + \mathbf{A}\bb)$. By M\"obius inversion (\Cref{lem:boolean-cube}), its coefficient of $\bx^R$ is $\sum_{R' \subseteq R} g(\mathbf{A}\bb + \mathbf{1}_{R'})$, where $\mathbf{1}_{R'}$ is the indicator vector of $R'$. If $|R| \le h - 1$, every point $\mathbf{A}\bb + \mathbf{1}_{R'}$ lies in the ball around $\mathbf{A}\bb$, so all $2^{|R|}$ terms equal $b_1 \cdots b_D$. The sum is therefore $b_1 \cdots b_D$ for $R = \emptyset$ and $0$ for $0 < |R| < h$. This proves the claim.

Now replace the coordinate $x_j$ by a combination of $2^j$-th powers: let $L_j(Z) = \sum_{i=1}^D A_{j,i} Z_i^{2^j}$ for $0 \le j < \ell$, and $M(Z) = f(L_0(Z), \dots, L_{\ell-1}(Z))$. By \eqref{eq:pow2-shift}, $L_j(Z + \bb) = L_j(Z) + (\mathbf{A}\bb)_j$, so \eqref{eq:code-shift} gives
\[
  M(Z + \bb) = b_1 \cdots b_D + \sum_{|R| \ge h} f^{\bb}_R \prod_{j \in R} L_j(Z).
\]
Expanding $\prod_{j \in R} L_j(Z)$ gives monomials $\prod_{j \in R} Z_{i_j}^{2^j}$ with $i_j \in [D]$. Such a monomial has total degree $\sum_{j \in R} 2^j$, which is positive and has $|R| \ge h$ ones in binary. Hence $M$ has gap $h$.

Every monomial of $M$ is of the form $\prod_{j \in R} Z_{i_j}^{2^j}$ for some $R \subseteq \{0, \dots, \ell - 1\}$, so its degree is at most $\sum_{j < \ell} 2^j = 2^\ell - 1$. The exponent of $Z_i$ in it is $\sum_{j \in R,\, i_j = i} 2^j$, whose binary weight is the number of $j \in R$ with $i_j = i$. Summing over $i$ gives $|R| \le \ell$, so the entry degree of $M$ is at most $\ell$.
\end{proof}

The matrices that \Cref{lem:code-poly} needs exist by the usual union bound for random linear codes (the Gilbert--Varshamov argument).

\begin{lemma}\label{lem:code-matrix}\leanref{lem:code-matrix}
For all integers $h \ge 2$ and $1 \le D \le h - 1$, there is an $8h \times D$ matrix $\mathbf{A}$ over $\F_2$ such that $\wt(\mathbf{A}\bb) \ge 2h - 1$ for every nonzero $\bb \in \F_2^D$.
\end{lemma}

\begin{proof}
Choose $\mathbf{A}$ uniformly at random. For a fixed nonzero $\bb$, the vector $\mathbf{A}\bb$ is uniform on $\F_2^{8h}$, so, multiplying the $i$-th term by $3^{2h-i} \ge 1$,
\[
  \Pr\bigl[\wt(\mathbf{A}\bb) \le 2h - 2\bigr] = 2^{-8h} \sum_{i=0}^{2h-2} \binom{8h}{i} \le 2^{-8h}\, 3^{2h} \Bigl(1 + \frac{1}{3}\Bigr)^{8h} = \Bigl(\frac{256}{729}\Bigr)^h < 2^{-h}.
\]
A union bound over the $2^D - 1 < 2^{h-1}$ nonzero vectors $\bb$ shows that some $\mathbf{A}$ has the property.
\end{proof}

For $h \ge 2$ and $1 \le D \le h - 1$, \Cref{lem:code-poly,lem:code-matrix} with $\ell = 8h$ give a row polynomial of gap $h$ in $D$ variables with degree below $2^{8h}$ and entry degree at most $8h$. Code polynomials are useful only for few rows: the matrix $\mathbf{A}$ is injective, so $\ell \ge D$, and the degree bound $2^\ell - 1$ is at least $2^D - 1$.

\subsection{Many rows: word families}\label{sec:rowpoly-words}

On many rows, each monomial of our row polynomial gives a single power of two to most rows, and a code polynomial to the remaining rows, which we call blanks. The pattern of a monomial is a word.

\begin{definition}[Words and word families]\label{def:hdm-table}\leanref{def:hdm-table}
Let $h, D, m \ge 1$ be integers. A \emph{word} is a vector $\theta = (\theta_1, \dots, \theta_D) \in \{0, 2^0, 2^1, \dots, 2^{m-1}\}^D$; its letters are \emph{blanks} ($\theta_i = 0$) and powers of two below $2^m$. The \emph{blank set} of $\theta$ is $B(\theta) = \{i \in [D] : \theta_i = 0\}$. A \emph{word family of gap $h$} is a set $W$ of such words with the following properties.
\begin{enumerate}[leftmargin=2.8em]
  \item[(T1)] $|W|$ is odd.
  \item[(T2)] Every word in $W$ has at most $h - 1$ blanks.
  \item[(T3)] For every nonempty $S \subseteq [D]$ and all powers of two $c_i < 2^m$ ($i \in S$) with $\wt\bigl(\sum_{i \in S} c_i\bigr) \le h - 1$, the number of words $\theta \in W$ with $\theta_i = c_i$ for all $i \in S$ is even.
\end{enumerate}
\end{definition}

The sum in (T3) is the ordinary sum of integers, with carries. For $h \ge 2$, (T3) with $S = \{i\}$ says that each power of two occurs an even number of times in row $i$, so by (T1) row $i$ is blank in an odd number of words. Blanks therefore cannot be avoided, and this is why we need the code polynomials of \Cref{sec:rowpoly-code}.

For a word $\theta$ and an integer $\ell \ge 0$ we write $Z^{2^\ell\theta} = \prod_{i=1}^D Z_i^{2^\ell\theta_i}$, in which a blank row contributes $Z_i^0 = 1$. The row polynomial built from a word family $W$ will be $\sum_{\theta \in W} M_{B(\theta)}(Z)\, Z^{2^\ell\theta}$, with a code polynomial $M_B$ on the rows of each blank set $B$. If we replace each $M_B(Z + \bb)$ by its constant term $\bb^B$, the shift of this sum becomes the polynomial $Q$ of the next lemma. The lemma shows that $Q$ already satisfies the conditions of gap $h$; it uses (T1) and (T3).

\begin{lemma}\label{lem:words-parity}\leanref{lem:words-parity}
Let $W$ be a word family of gap $h$ with words in $\{0, 2^0, \dots, 2^{m-1}\}^D$, let $\ell \ge 0$ be an integer, and let $\bb \in \{0,1\}^D$. Then the polynomial
\[
  Q(Z) = \sum_{\theta \in W} \bb^{B(\theta)} \prod_{i \notin B(\theta)} \bigl(Z_i^{2^\ell\theta_i} + b_i\bigr)
\]
has constant term $b_1 \cdots b_D$ and no monomial $Z^\beta$ with $0 < \wt(|\beta|) < h$.
\end{lemma}

\begin{proof}
Expanding the product over the rows $i \notin B(\theta)$, and choosing the factor $Z_i^{2^\ell\theta_i}$ for the rows $i$ in a set $S$ and $b_i$ for the other rows outside $B(\theta)$, gives
\[
  Q(Z) = \sum_{\theta \in W} \ \sum_{S \subseteq [D] \setminus B(\theta)} \bb^{[D] \setminus S} \prod_{i \in S} Z_i^{2^\ell\theta_i}.
\]
A set $S \subseteq [D]$ together with powers of two $c_i$ ($i \in S$) gives the monomial $\prod_{i \in S} Z_i^{2^\ell c_i}$, and distinct choices give distinct monomials. The words that contribute to this monomial are those with $\theta_i = c_i$ for all $i \in S$ (for these words, $S$ avoids $B(\theta)$), and each contributes $\bb^{[D] \setminus S}$. So the coefficient of the monomial is $\bb^{[D] \setminus S}$ times the number of such words, modulo $2$. For $S = \emptyset$ this is $|W|\, b_1 \cdots b_D = b_1 \cdots b_D$, by (T1). For $S \neq \emptyset$, the monomial has total degree $2^\ell \sum_{i \in S} c_i$, whose binary weight is $\wt(\sum_{i \in S} c_i) \ge 1$. If this weight is below $h$, the number of words is even by (T3), and the coefficient is $0$.
\end{proof}

\begin{proposition}[Row polynomials from word families]\label{prop:table-to-row}\leanref{prop:table-to-row}
Let $h, D, m \ge 1$ and $\ell \ge 0$ be integers. Suppose that $W$ is a word family of gap $h$ with words in $\{0, 2^0, \dots, 2^{m-1}\}^D$, and that for every integer $D'$ with $1 \le D' \le \min\{h - 1, D\}$ there is a row polynomial $M_{D'}$ of gap $h$ in $D'$ variables with degree at most $2^\ell - 1$ and entry degree at most $\ell$. Then there is a row polynomial $P$ of gap $h$ in $D$ variables with
\[
  \deg P \le 2^\ell D\, 2^{m-1} \qquad \text{and entry degree at most } D + \ell.
\]
\end{proposition}

\begin{proof}
For a set $B = \{i_1 < \dots < i_{D'}\} \subseteq [D]$ with $1 \le D' \le h - 1$, let $M_B(Z) = M_{D'}(Z_{i_1}, \dots, Z_{i_{D'}})$, and let $M_\emptyset = 1$. By (T2), every word $\theta \in W$ has $|B(\theta)| \le h - 1$, so we can define
\[
  P(Z) = \sum_{\theta \in W} M_{B(\theta)}(Z)\, Z^{2^\ell\theta}.
\]

We first show that $P$ has gap $h$. Fix $\bb \in \{0,1\}^D$. Since $M_B$ has gap $h$ and degree below $2^\ell$, we can write $M_B(Z + \bb) = \bb^B + R_B(Z)$, where every monomial of $R_B$ has total degree $v$ with $1 \le v < 2^\ell$ and $\wt(v) \ge h$ (and $R_\emptyset = 0$). For $i \notin B(\theta)$, \eqref{eq:pow2-shift} gives $(Z_i + b_i)^{2^\ell\theta_i} = Z_i^{2^\ell\theta_i} + b_i$. Therefore
\[
  P(Z + \bb) = \sum_{\theta \in W} R_{B(\theta)}(Z) \prod_{i \notin B(\theta)} \bigl(Z_i^{2^\ell\theta_i} + b_i\bigr) + Q(Z),
\]
where $Q$ is the polynomial of \Cref{lem:words-parity}. Each monomial in the first sum is a monomial of some $R_B$, of degree $v < 2^\ell$, times a monomial of degree $2^\ell s$ for some integer $s \ge 0$. The binary digits of $v$ and of $2^\ell s$ occupy disjoint positions, so the degree $v + 2^\ell s$ of the product has binary weight $\wt(v) + \wt(s) \ge h$. So the first sum has no constant term and no monomial $Z^\beta$ with $0 < \wt(|\beta|) < h$. By \Cref{lem:words-parity}, $Q$ has constant term $b_1 \cdots b_D$ and no such monomial either. Hence $P$ has gap $h$.

It remains to bound the degree and the entry degree. Each monomial of $P$ is a monomial of some $M_B$ with $B = B(\theta)$, in the variables $Z_i$ with $i \in B$, times $Z^{2^\ell\theta}$, in which each of the other $D - |B|$ variables has a power of two as its exponent. So its entry degree is at most $\ell + (D - |B|) \le D + \ell$. Its degree is at most $(2^\ell - 1) + 2^\ell (D - |B|) 2^{m-1}$ if $B \ne \emptyset$, and at most $2^\ell D\, 2^{m-1}$ if $B = \emptyset$; in both cases it is at most $2^\ell D\, 2^{m-1}$.
\end{proof}

\subsection{Word families from interpolation identities}\label{sec:rowpoly-identity}

It remains to construct word families of gap $h$. We obtain them over the field $\F_{2^m}$. A family will be the set of words on which a function from words to $\F_{2^m}$, followed by a projection to $\F_2$, takes the value $1$. The function is a sum of products with one factor for each row, so the sums in (T1) and (T3) factor over the rows, and the two conditions become a statement about functions of a point and of linear forms. We first define these functions; \Cref{sec:rowpoly-flags} uses the same definitions.

\begin{definition}[Functions of a point and forms]\label{def:function-class}\leanref{def:function-class}
Let $V$ be a vector space over $\F_2$ of finite dimension $m \ge 0$, and let $V^*$ be its dual space of linear forms $V \to \F_2$. Let $N, k \ge 0$ be integers and $X$ a vector space over $\F_2$. Let $\cF_k(V, N; X)$ be the set of maps $g \colon V \times (V^*)^N \to X$ such that
\begin{enumerate}[leftmargin=2em]
  \item $g(t; \sigma_1, \dots, \sigma_N)$ is $\F_2$-linear in each form $\sigma_i$ when $t$ and the other forms are fixed, and
  \item for fixed $\sigma = (\sigma_1, \dots, \sigma_N)$, the map $t \mapsto g(t; \sigma)$ has degree at most $k$.
\end{enumerate}
Here the degree of a map $V \to X$ is the degree of its multilinear representation in the coordinates of a basis of $V$; by \Cref{lem:boolean-cube} it does not depend on the basis. A form $\mu \in V^*$ \emph{detects} $t \in V$ if $\mu(t) = 1$. In a tuple $\sigma = (\sigma_1, \dots, \sigma_N)$, the index $i$ is the \emph{slot} of $\sigma_i$. A \emph{sum of evaluations} is a finite list $\mathcal{L}$ of pairs $(t; \sigma) \in V \times (V^*)^N$; for a map $g$ we write $\mathcal{L}(g) = \sum_{(t;\sigma) \in \mathcal{L}} g(t;\sigma)$, the sum over the list. We write $\ev(t; \sigma)$ for the list consisting of the single pair $(t; \sigma)$, so that $\ev(t;\sigma)(g) = g(t;\sigma)$, and add lists by concatenation. Two sums of evaluations are \emph{equal on $\cF_k(V, N)$} if they give the same value on every $g \in \cF_k(V, N; X)$, for every $X$.
\end{definition}

\begin{definition}[Interpolation identities]\label{def:hd-identity}\leanref{def:hd-identity}
Let $h, D \ge 1$ be integers, let $V$ be a finite-dimensional vector space over $\F_2$, and let $e \in V$ and $\phi \in V^*$ with $\phi(e) = 1$. An \emph{interpolation identity for $(h, D)$ on $(V, e, \phi)$} is a finite list $\mathcal{L}$ of pairs $(t; \sigma_1, \dots, \sigma_D) \in V \times (V^*)^D$ such that
\begin{enumerate}[leftmargin=2em]
  \item in every pair of $\mathcal{L}$, at most $h - 1$ of the forms $\sigma_1, \dots, \sigma_D$ detect $t$, and
  \item $\ev(e; \phi, \dots, \phi) = \sum_{(t; \sigma) \in \mathcal{L}} \ev(t; \sigma)$ on $\cF_{h-1}(V, D)$.
\end{enumerate}
\end{definition}

In the pair $(e; \phi, \dots, \phi)$, all $D$ forms detect the point. An interpolation identity gives the value at this pair of every function of degree at most $h - 1$ in the point and linear in each form, as a sum of values at pairs in which at most $h - 1$ forms detect the point. For $D \le h - 1$ the single pair $(e; \phi, \dots, \phi)$ is such an identity; the interest is in $D \ge h$.

\paragraph{Setup: letter weights.}
For the rest of this subsection fix $m \ge 1$, regard $\F_{2^m}$ as an $m$-dimensional vector space over $\F_2$, and write $\F_{2^m}^*$ for its dual space. Let $\Tr(z) = \sum_{j=0}^{m-1} z^{2^j}$ be the trace from $\F_{2^m}$ to $\F_2$. By trace duality (\Cref{lem:char2-fields}), every form $\mu \in \F_{2^m}^*$ is the map $z \mapsto \Tr(\hat\mu z)$ for a unique $\hat\mu \in \F_{2^m}$, and $\mu \mapsto \hat\mu$ is $\F_2$-linear. For $t \in \F_{2^m}$ and $\mu \in \F_{2^m}^*$, define the \emph{letter weights}
\[
  q_{t,\mu}(0) = \mu(t), \qquad q_{t,\mu}(2^j) = \bigl(\hat\mu\,(1 + t)\bigr)^{2^j} \quad (0 \le j < m),
\]
which we regard as elements of $\F_{2^m} \supseteq \F_2$. For a pair $(t; \sigma) \in \F_{2^m} \times (\F_{2^m}^*)^D$ and a word $\theta \in \{0, 2^0, \dots, 2^{m-1}\}^D$, let $\omega_{t;\sigma}(\theta) = \prod_{i=1}^D q_{t,\sigma_i}(\theta_i)$.

The weight of a blank is $1$ exactly when the form detects $t$; this will give (T2). The weights of the $m$ powers of two add up to $\Tr(\hat\mu(1 + t)) = \mu(1 + t)$, so all $m + 1$ letter weights add up to $\mu(t) + \mu(1 + t) = \mu(1)$, which does not depend on $t$. The next lemma uses this to compute the sums that occur in (T1) and (T3).

\begin{lemma}\label{lem:word-weights}\leanref{lem:word-weights}
Let $(t; \sigma) \in \F_{2^m} \times (\F_{2^m}^*)^D$, let $S \subseteq [D]$, and let $c_i < 2^m$ ($i \in S$) be powers of two, with $s = \sum_{i \in S} c_i$. Then
\[
  \sum_{\theta :\, \theta_i = c_i \ (i \in S)} \omega_{t;\sigma}(\theta) = g_{S,c}(t; \sigma), \qquad \text{where} \quad g_{S,c}(t; \sigma) = (1 + t)^s \prod_{i \in S} \hat\sigma_i^{\,c_i} \prod_{i \notin S} \sigma_i(1),
\]
and the sum is over all words $\theta \in \{0, 2^0, \dots, 2^{m-1}\}^D$ with $\theta_i = c_i$ for all $i \in S$. Moreover, $g_{S,c} \in \cF_{\wt(s)}(\F_{2^m}, D; \F_{2^m})$.
\end{lemma}

\begin{proof}
Since $\omega_{t;\sigma}(\theta)$ is a product of one factor for each row, the sum factors over the rows:
\[
  \sum_{\theta :\, \theta_i = c_i \ (i \in S)} \omega_{t;\sigma}(\theta) = \prod_{i \in S} q_{t,\sigma_i}(c_i) \prod_{i \notin S} \ \sum_{c \in \{0, 2^0, \dots, 2^{m-1}\}} q_{t,\sigma_i}(c).
\]
For $i \notin S$ the inner sum is $\sigma_i(1)$, as noted before the lemma. For $i \in S$ we have $q_{t,\sigma_i}(c_i) = (\hat\sigma_i(1 + t))^{c_i}$, and the product of these factors is $(1 + t)^s \prod_{i \in S} \hat\sigma_i^{\,c_i}$. This proves the formula.

Each form $\sigma_i$ occurs in exactly one factor of $g_{S,c}$. For $i \in S$ this factor is $\hat\sigma_i^{\,c_i}$, which is $\F_2$-linear in $\sigma_i$ because $\sigma_i \mapsto \hat\sigma_i$ is linear and $z \mapsto z^{c_i}$ is linear for a power of two $c_i$ (\Cref{lem:char2-fields}). For $i \notin S$ the factor $\sigma_i(1)$ is linear in $\sigma_i$. So $g_{S,c}$ is linear in each form. For the degree in $t$, write $s = \sum_{j \in R} 2^j$ with $|R| = \wt(s)$. Then $(1 + t)^s = \prod_{j \in R} (1 + t^{2^j})$ is a product of $\wt(s)$ maps $\F_{2^m} \to \F_{2^m}$ that are affine over $\F_2$. In coordinates each of them has degree at most $1$. The degree of a product of maps is at most the sum of their degrees, since the product of their multilinear representations, with each $x_j^2$ replaced by $x_j$, represents the product. So $t \mapsto g_{S,c}(t; \sigma)$ has degree at most $\wt(s)$.
\end{proof}

\begin{lemma}[Word families from interpolation identities]\label{lem:id-to-table}\leanref{lem:id-to-table}
Let $h, D, m \ge 1$ be integers, and let $\phi \in \F_{2^m}^*$ satisfy $\phi(1) = 1$. If there is an interpolation identity for $(h, D)$ on $(\F_{2^m}, 1, \phi)$, then there is a word family of gap $h$ with words in $\{0, 2^0, \dots, 2^{m-1}\}^D$.
\end{lemma}

\begin{proof}
Let $\mathcal{L}$ be the identity. For every word $\theta$ let $\omega(\theta) = \sum_{(t;\sigma) \in \mathcal{L}} \omega_{t;\sigma}(\theta)$. Fix an $\F_2$-linear map $\pi \colon \F_{2^m} \to \F_2$ with $\pi(1) = 1$, and let $W$ be the set of words $\theta$ with $\pi(\omega(\theta)) = 1$.

For (T2), let $\theta$ have at least $h$ blanks. For every pair $(t; \sigma) \in \mathcal{L}$, the product $\omega_{t;\sigma}(\theta)$ contains the factor $\prod_{i \in B(\theta)} \sigma_i(t)$, which is $0$ because at most $h - 1$ of the forms detect $t$. So $\omega(\theta) = 0$, and $\theta \notin W$.

For (T1) and (T3), let $S \subseteq [D]$ (possibly empty), and let $c_i < 2^m$ ($i \in S$) be powers of two with $\wt(s) \le h - 1$, where $s = \sum_{i \in S} c_i$. By \Cref{lem:word-weights}, $g_{S,c} \in \cF_{h-1}(\F_{2^m}, D; \F_{2^m})$ and
\[
  \sum_{\theta :\, \theta_i = c_i \ (i \in S)} \omega(\theta) = \sum_{(t; \sigma) \in \mathcal{L}} g_{S,c}(t; \sigma) = g_{S,c}(1; \phi, \dots, \phi) = (1 + 1)^s\, \hat\phi^{\,s}\, \phi(1)^{D - |S|},
\]
where the middle equality is the interpolation identity. The right side is $1$ if $S = \emptyset$ (then $s = 0$) and $0$ if $S \neq \emptyset$ (then $s \ge 1$). Applying $\pi$ and reducing modulo $2$, we find that the number of words $\theta \in W$ with $\theta_i = c_i$ for all $i \in S$ is odd if $S = \emptyset$ and even otherwise. For $S = \emptyset$ this is (T1), and for $S \neq \emptyset$ it is (T3).
\end{proof}

\subsection{Interpolation identities from flags}\label{sec:rowpoly-flags}

In this subsection we prove that interpolation identities exist when the dimension is large (\Cref{cor:hd-exists}). We derive this from a more general statement, \Cref{lem:general-interp}, which we prove by induction on the degree. Throughout, $V$ is a vector space over $\F_2$ of dimension $m$.

\paragraph{The idea.}
Let $g \in \cF_k(V, N; X)$ and $\sigma \in (V^*)^N$, and let $w \in V$ be a nonzero vector that is detected by at most one of the forms $\sigma_i$. Then $g(x; \sigma) + g(x + w; \sigma)$, as a function of $x$, has degree at most $k - 1$ and depends only on the class of $x$ modulo $w$, and the forms that do not detect $w$ are forms on the quotient $V/\langle w \rangle$. So such a difference can be handled by induction on the degree (\Cref{lem:quotient-step}). To expand $\ev(x; \rho)$, we write it as $\ev(0; \rho)$ plus the difference $\ev(x; \rho) + \ev(0; \rho)$. The direction $x$ of this difference may be detected by many forms, and we break the difference into differences whose directions are detected by at most one form each.

The tool is a split (\Cref{lem:one-split}). It replaces a difference whose direction is detected by $U \ge 2$ forms by a sum of differences whose directions are detected by at most about $U/\sqrt{2}$ forms. To do so, it perturbs the forms that detect the direction by a new form $\mu$, and it interpolates in the perturbation (\Cref{lem:layer-interp}). Repeated splits give a tree of differences, the split tree, whose leaves have directions detected by at most one form.

The splits change the forms, and the induction on the quotient needs the new forms to be not much more complicated than the old ones. We measure this with a \emph{flag}, a chain of subspaces $0 = E_0 \subset E_1 \subset \dots \subset E_m = V^*$ with $\dim E_j = j$, by counting for each $j$ the forms that lie outside $E_j$. For the original forms these counts are at most $L\, 2^{-j/2}$ for some $L$. A split at level $p$ takes $\mu$ from $E_{p+1}$, so it does not increase the counts for $j > p$. The levels increase along every chain of splits, because the level of a split grows as the number of forms detecting its direction falls. So the count outside $E_j$ can grow only in the last splits of a chain, where few forms change, and at a leaf it is at most $166\, L\, 2^{-j/2}$ (\Cref{lem:chain-inv,lem:leaf-bound}). Passing to the quotient by the direction of a leaf lowers the degree by one, multiplies $L$ by at most $166$, and lowers the dimension by one. Since $166\sqrt{2} < 256$, the condition $256^k L \le 2^{m/2}$ is preserved by this step, and it is the condition under which we prove the identity.

\paragraph{Interpolation on layers.}
We start with a tool on the Boolean cube. The value at $\mathbf{0}$ of a multilinear polynomial is a sum of its values on any $d$ consecutive Hamming layers, up to coefficients of degree at least $d$.

\begin{lemma}\label{lem:layer-interp}\leanref{lem:layer-interp}
Let $r, d \ge 1$ and $u \ge 0$ be integers with $u + d - 1 \le r$. There are a set $\mathcal{Z}$ of vectors $\bz \in \F_2^r$ with $u \le \wt(\bz) \le u + d - 1$ and a family $\cS$ of sets $S \subseteq [r]$ with $|S| \ge d$, both depending only on $(r, d, u)$, such that for every vector space $X$ over $\F_2$ and every multilinear polynomial $f(\bz) = \sum_{S \subseteq [r]} f_S \bz^S$ with coefficients $f_S \in X$,
\[
  f(\mathbf{0}) = \sum_{\bz \in \mathcal{Z}} f(\bz) + \sum_{S \in \cS} f_S .
\]
\end{lemma}

\begin{proof}
Let $g(\bz) = \sum_{|S| < d} f_S \bz^S$ be the part of $f$ of degree below $d$. Let $\bz \in \F_2^r$ with $\wt(\bz) < u$. It has $r - \wt(\bz) \ge r - u + 1 \ge d$ zero coordinates; choose a set $T_{\bz}$ of $d$ of them, depending only on $\bz$, $r$, $d$ and $u$. The restriction of $g$ to the subcube $\{\bz + \mathbf{1}_R : R \subseteq T_{\bz}\}$ has degree below its dimension $d$, so $\sum_{R \subseteq T_{\bz}} g(\bz + \mathbf{1}_R) = 0$ by \Cref{lem:boolean-cube}; that is,
\[
  g(\bz) = \sum_{\emptyset \neq R \subseteq T_{\bz}} g(\bz + \mathbf{1}_R).
\]
The points on the right have weights between $\wt(\bz) + 1$ and $\wt(\bz) + d \le u + d - 1$. By descending induction on $\wt(\bz)$, every value $g(\bz)$ with $\wt(\bz) < u$ is therefore a sum of values of $g$ at points with weights in $[u, u + d - 1]$: we keep the points on the right of weight at least $u$, and expand the others, which have larger weight than $\bz$. Applying this to $\bz = \mathbf{0}$ if $u \ge 1$, and cancelling repeated points in pairs, we get $g(\mathbf{0}) = \sum_{\bz \in \mathcal{Z}} g(\bz)$ for a set $\mathcal{Z}$ of points with weights in $[u, u + d - 1]$ that depends only on $(r, d, u)$. If $u = 0$, take $\mathcal{Z} = \{\mathbf{0}\}$.

Since $d \ge 1$, we have $f(\mathbf{0}) = f_\emptyset = g(\mathbf{0})$. For every $\bz$, $g(\bz) = f(\bz) + \sum f_S$, summed over the sets $S$ with $|S| \ge d$ contained in the support of $\bz$. Hence the lemma holds with $\cS$ the family of sets $S$ with $|S| \ge d$ that are contained in the supports of an odd number of points of $\mathcal{Z}$.
\end{proof}

\paragraph{Flags and splits.}
We now define flags, the profile of a tuple of forms, differences and the parameters of a split.

\begin{definition}[Flags, differences and split parameters]\label{def:dual-flag}\leanref{def:dual-flag}
Let $V$ be a vector space over $\F_2$ of dimension $m \ge 0$.
\begin{itemize}[leftmargin=2em]
  \item A \emph{flag} on $V^*$ is a chain of subspaces $0 = E_0 \subset E_1 \subset \dots \subset E_m = V^*$ with $\dim E_j = j$ for $0 \le j \le m$. For a tuple $\rho = (\rho_1, \dots, \rho_N) \in (V^*)^N$ and $0 \le j \le m$, let $\kappa_j(\rho) = |\{i \in [N] : \rho_i \notin E_j\}|$. The \emph{profile} of $\rho$ is $L(\rho) = \max_{0 \le j \le m} 2^{j/2} \kappa_j(\rho)$, the least $L$ with $\kappa_j(\rho) \le L\, 2^{-j/2}$ for all $j$.
  \item For $x, y \in V$ and $\sigma \in (V^*)^N$, the \emph{difference} $\delta(x, y; \sigma) = \ev(x; \sigma) + \ev(y; \sigma)$ has \emph{direction} $w = x + y$ and \emph{count} $U(x, y; \sigma) = |\{i \in [N] : \sigma_i(w) = 1\}|$, the number of forms that detect its direction.
  \item For an integer $U \ge 2$ and a real number $L > 0$, the \emph{split parameters} are
  \begin{equation}\label{eq:split-params}
    U' = 1 + \Bigl\lfloor \frac{U - 1}{\sqrt{2}} \Bigr\rfloor, \qquad
    a = \Bigl\lfloor \frac{U - 1}{17} \Bigr\rfloor, \qquad
    d = U - U', \qquad
    p = \Bigl\lceil \log_{\sqrt{2}} \frac{17 L}{U - 1} \Bigr\rceil .
  \end{equation}
\end{itemize}
\end{definition}

A split of a difference of count $U$ produces differences of count at most $U'$. It works at level $p$, needs at most $a$ forms outside $E_p$, and uses \Cref{lem:layer-interp} with $d$ layers. The next three lemmas give the arithmetic of the parameters, the choice of the new direction and form, and the split itself.

\begin{lemma}\label{lem:split-arith}\leanref{lem:split-arith}
For every integer $U \ge 2$, the split parameters satisfy $1 \le U' \le U - 1$ (so $d \ge 1$), $U' - 1 \le (U - 1)/\sqrt{2}$, $a < U$, and $3U' \ge 2U + 2a - 1$. In particular, $(d + a) + d - 1 \le U' - a \le U$.
\end{lemma}

\begin{proof}
The first three bounds follow from the definitions, since $U - 1$ is a positive integer and $(U - 1)/\sqrt{2} < U - 1$. For the fourth, $U' > (U - 1)/\sqrt{2}$, because $U' - 1$ is the integer part of $(U - 1)/\sqrt{2}$; with $3/\sqrt{2} > 2 + 2/17$ this gives
\[
  3U' > \frac{3}{\sqrt{2}}(U - 1) > \Bigl(2 + \frac{2}{17}\Bigr)(U - 1) \ge 2(U - 1) + 2a ,
\]
and since both sides are integers, $3U' \ge 2U + 2a - 1$. Substituting $U = U' + d$ gives $(d + a) + d - 1 \le U' - a$, and $U' - a \le U' \le U$.
\end{proof}

\begin{lemma}\label{lem:split-direction}\leanref{lem:split-direction}
Let $(E_j)$ be a flag on $V^*$, let $\sigma \in (V^*)^N$ and $w \in V$, and let $I = \{i \in [N] : \sigma_i(w) = 1\}$. Let $0 \le p \le m - 1$ satisfy $\kappa_p(\sigma) < |I|$. Then there are $v \in V$ and $\mu \in E_{p+1}$ with $\mu(v) = 1$ and $\mu(w) = 0$, such that every form $\sigma_i$ that detects $v$ lies outside $E_p$. In particular, at most $\kappa_p(\sigma)$ of the forms $\sigma_i$ detect $v$.
\end{lemma}

\begin{proof}
For a subspace $E \subseteq V^*$ let $E^\perp = \{u \in V : \eta(u) = 0 \text{ for all } \eta \in E\}$, a subspace of dimension $m - \dim E$. Since $E_{p+1}^\perp$ is a proper subspace of $E_p^\perp$, we can pick $v \in E_p^\perp \setminus E_{p+1}^\perp$, and then $\eta \in E_{p+1}$ with $\eta(v) = 1$. Every form in $E_p$ vanishes at $v$, so the forms that detect $v$ lie outside $E_p$. Since $|I| > \kappa_p(\sigma)$, some $i_0 \in I$ has $\sigma_{i_0} \in E_p$; then $\sigma_{i_0}(w) = 1$ and $\sigma_{i_0}(v) = 0$. Let $\mu = \eta$ if $\eta(w) = 0$, and $\mu = \eta + \sigma_{i_0}$ otherwise. Then $\mu \in E_{p+1}$, $\mu(w) = 0$ and $\mu(v) = \eta(v) = 1$.
\end{proof}

\begin{lemma}\label{lem:one-split}\leanref{lem:one-split}
Let $V$ have dimension $m \ge 1$, with a flag $(E_j)$ on $V^*$. Let $\sigma \in (V^*)^N$ and $x, y \in V$, with direction $w = x + y$ and count $U = U(x, y; \sigma) \ge 2$, and let $I = \{i \in [N] : \sigma_i(w) = 1\}$, so that $|I| = U$. Let $U'$ and $a$ be as in \eqref{eq:split-params}, and let $0 \le p \le m - 1$ satisfy $\kappa_p(\sigma) \le a$. Then there is $\mu \in E_{p+1}$ such that $\delta(x, y; \sigma)$ equals, on $\cF_k(V, N)$ for every $k \ge 0$, a sum of differences $\delta(x', y'; \sigma')$ each of which satisfies
\begin{enumerate}[leftmargin=2em]
  \item $U(x', y'; \sigma') \le U'$, and
  \item $\sigma'_i = \sigma_i$ for $i \notin I$, and $\sigma'_i \in \{\sigma_i,\ \sigma_i + \mu,\ \mu\}$ for $i \in I$.
\end{enumerate}
\end{lemma}

\begin{proof}
As $\kappa_p(\sigma) \le a < U$ (\Cref{lem:split-arith}), \Cref{lem:split-direction} gives $v \in V$ and $\mu \in E_{p+1}$ with $\mu(v) = 1$ and $\mu(w) = 0$ such that at most $a$ forms $\sigma_i$ detect $v$. For $\bz \in \F_2^I$, let $\sigma^{\bz}$ be the tuple with $\sigma^{\bz}_i = \sigma_i + z_i \mu$ for $i \in I$ and $\sigma^{\bz}_i = \sigma_i$ otherwise. For $S \subseteq I$, let $\sigma^{[S]}$ be the tuple with $\sigma^{[S]}_i = \mu$ for $i \in S$ and $\sigma^{[S]}_i = \sigma_i$ otherwise.

Fix $g \in \cF_k(V, N; X)$. Since $g$ is linear in each form, expanding $g(x; \sigma^{\bz})$ and $g(y; \sigma^{\bz})$ slot by slot gives
\[
  f(\bz) := g(x; \sigma^{\bz}) + g(y; \sigma^{\bz}) = \sum_{S \subseteq I} \bz^S\, \delta(x, y; \sigma^{[S]})(g),
\]
a multilinear polynomial in $\bz$ with coefficients in $X$, and $f(\mathbf{0}) = \delta(x, y; \sigma)(g)$. We apply \Cref{lem:layer-interp} to $f$, with the $U$ coordinates of $\bz$, $d = U - U'$ and $u = d + a$; this is allowed because $u + d - 1 \le U$ by \Cref{lem:split-arith}. Writing $\ev(x; \sigma^{\bz}) + \ev(y; \sigma^{\bz}) = \delta(x, x + v; \sigma^{\bz}) + \delta(x + v, y; \sigma^{\bz})$, we obtain
\begin{equation}\label{eq:one-split}
  \delta(x, y; \sigma) = \sum_{S \in \cS} \delta(x, y; \sigma^{[S]}) + \sum_{\bz \in \mathcal{Z}} \Bigl( \delta(x, x + v; \sigma^{\bz}) + \delta(x + v, y; \sigma^{\bz}) \Bigr).
\end{equation}
The sets $\mathcal{Z}$ and $\cS$ depend only on $U$, $d$ and $u$, so \eqref{eq:one-split} holds on $\cF_k(V, N)$ for every $k$. Every tuple on the right satisfies~(2).

It remains to bound the counts. Every $S \in \cS$ has $|S| \ge d$, and every $\bz \in \mathcal{Z}$ has $d + a \le \wt(\bz) \le u + d - 1 \le U' - a$ by \Cref{lem:split-arith}. (The layers lie in the middle of the range of weights because the counts of the last two kinds of differences below grow with $\wt(\bz)$ and with $U - \wt(\bz)$, respectively.)
\begin{itemize}[leftmargin=2em]
  \item $\delta(x, y; \sigma^{[S]})$ has direction $w$. The forms $\sigma^{[S]}_i = \mu$ with $i \in S$ do not detect $w$, and the others are unchanged, so the count is $U - |S| \le U - d = U'$.
  \item $\delta(x, x + v; \sigma^{\bz})$ has direction $v$. For $i \in I$ we have $\sigma^{\bz}_i(v) = \sigma_i(v) + z_i$, and for $i \notin I$, $\sigma^{\bz}_i(v) = \sigma_i(v)$. So a slot whose form detects $v$ has $z_i = 1$ or $\sigma_i(v) = 1$, and the count is at most $\wt(\bz) + a \le U'$.
  \item $\delta(x + v, y; \sigma^{\bz})$ has direction $w + v$. Since $\mu(w + v) = 1$, for $i \in I$ we have $\sigma^{\bz}_i(w + v) = 1 + \sigma_i(v) + z_i$, which is $1$ exactly when $z_i = \sigma_i(v)$; for $i \notin I$, $\sigma^{\bz}_i(w + v) = \sigma_i(v)$. So a slot whose form detects $w + v$ is in $I$ with $z_i = 0$, or has $\sigma_i(v) = 1$, and the count is at most $(U - \wt(\bz)) + a \le U - d = U'$. \qedhere
\end{itemize}
\end{proof}

\paragraph{Split trees.}
Fix a flag $(E_j)$ on $V^*$, a tuple $\rho \in (V^*)^N$ with $L = L(\rho) > 0$, and $x \in V$. The \emph{level} of a difference of count $U \ge 2$ is $p = \lceil \log_{\sqrt{2}} (17L/(U - 1)) \rceil$, the last split parameter in \eqref{eq:split-params}. For every difference of count at least $2$ to which \Cref{lem:one-split} applies at its level, we fix one sum of differences that the lemma gives. A \emph{chain} from $\delta(x, 0; \rho)$ is a sequence $\delta_0 = \delta(x, 0; \rho), \delta_1, \dots, \delta_r$ of differences, with tuples $\sigma^{(s)}$, counts $U_s$ and (for $U_s \ge 2$) levels $p_s$, such that for each $s < r$ we have $U_s \ge 2$ and $\delta_{s+1}$ is one of the differences in the sum fixed for $\delta_s$. Along a chain, $U_{s+1} \le U'_s$, so $U_{s+1} - 1 \le (U_s - 1)/\sqrt{2}$ by \Cref{lem:split-arith}. The next lemma shows that \Cref{lem:one-split} applies to the last difference of a chain whenever its count is at least $2$. So we can form the \emph{split tree} of $\delta(x, 0; \rho)$: its root is $\delta(x, 0; \rho)$, and the children of a node of count at least $2$ are the differences in the sum fixed for it. Its paths from the root are chains, and its leaves have count at most $1$.

\begin{lemma}\label{lem:chain-inv}\leanref{lem:chain-inv}
Let $k \ge 1$, let $V$ have dimension $m \ge 0$ with a flag $(E_j)$ on $V^*$, and let $\rho \in (V^*)^N$ satisfy $L = L(\rho) > 0$ and $256^k L \le 2^{m/2}$. Let $\delta_0, \dots, \delta_r$ be a chain from $\delta(x, 0; \rho)$, with tuples $\sigma^{(s)}$, counts $U_s$ and levels $p_s$. Then for every $s \in \{0, \dots, r\}$ with $U_s \ge 2$:
\begin{enumerate}[leftmargin=2em]
  \item $1 \le p_s \le m - 7$, and $p_{s'} < p_s$ for all $s' < s$;
  \item for every $i \in [N]$, either $\sigma^{(s)}_i \in E_{p_s}$ or $\sigma^{(s)}_i - \rho_i \in E_{p_s}$;
  \item $\kappa_{p_s}(\sigma^{(s)}) \le a_s = \lfloor (U_s - 1)/17 \rfloor$, so \Cref{lem:one-split} applies to $\delta_s$ at level $p_s$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), note that $U_s \le U_0 \le \kappa_0(\rho) \le L$, since a form that detects $x$ is nonzero. Hence $17L/(U_s - 1) > 17$, and $p_s \ge 1$. On the other side, $U_s - 1 \ge 1$ and $256^k L \le 2^{m/2}$ with $k \ge 1$ give $17L/(U_s - 1) \le 17L \le (17/256)\, 2^{m/2}$; since $\log_{\sqrt{2}}(17/256) < -7$, we get $p_s \le m - 7$. Since $U_{s'+1} - 1 \le (U_{s'} - 1)/\sqrt{2}$, the argument of the logarithm in the level grows by a factor of at least $\sqrt{2}$ from $s'$ to $s' + 1$, so $p_{s'+1} \ge p_{s'} + 1$. This proves (1).

We prove (2) by induction on $s$. For $s = 0$ it holds because $\sigma^{(0)} = \rho$. For the step from $s$ to $s + 1$, \Cref{lem:one-split} gives $\sigma^{(s+1)}_i \in \{\sigma^{(s)}_i,\ \sigma^{(s)}_i + \mu,\ \mu\}$ for some $\mu \in E_{p_s + 1}$, and $E_{p_s} \subseteq E_{p_s + 1} \subseteq E_{p_{s+1}}$ by (1). If $\sigma^{(s+1)}_i = \mu$, it lies in $E_{p_{s+1}}$. Otherwise $\sigma^{(s+1)}_i$ differs from $\sigma^{(s)}_i$ by $0$ or $\mu$, both in $E_{p_{s+1}}$; so if $\sigma^{(s)}_i$ (or $\sigma^{(s)}_i - \rho_i$) lies in $E_{p_s}$, then $\sigma^{(s+1)}_i$ (or $\sigma^{(s+1)}_i - \rho_i$) lies in $E_{p_{s+1}}$.

For (3), let $\sigma^{(s)}_i \notin E_{p_s}$. By (2), $\sigma^{(s)}_i - \rho_i \in E_{p_s}$, so $\rho_i \notin E_{p_s}$. Hence $\kappa_{p_s}(\sigma^{(s)}) \le \kappa_{p_s}(\rho) \le L\, 2^{-p_s/2} \le (U_s - 1)/17$, where the last step is the definition of $p_s$. Since $\kappa_{p_s}(\sigma^{(s)})$ is an integer, it is at most $a_s$. Together with $p_s \le m - 1$ from (1), this is the hypothesis of \Cref{lem:one-split}.
\end{proof}

\begin{lemma}\label{lem:leaf-bound}\leanref{lem:leaf-bound}
Under the hypotheses of \Cref{lem:chain-inv}, let $\delta_0, \dots, \delta_r$ be a chain from $\delta(x, 0; \rho)$ that ends at a difference $\delta_r = \delta(x', y'; \sigma)$ of count at most $1$. Then $\kappa_j(\sigma) < 166\, L\, 2^{-j/2}$ for all $0 \le j \le m$.
\end{lemma}

\begin{proof}
Fix $j$. The split from $\delta_s$ to $\delta_{s+1}$ changes at most $U_s$ forms, and it replaces each of them by its sum with $\mu$ or by $\mu$, for some $\mu \in E_{p_s + 1}$. If $p_s + 1 \le j$, then $\mu \in E_j$, so a form in $E_j$ stays in $E_j$, and the count $\kappa_j$ does not increase. Hence
\[
  \kappa_j(\sigma) \le \kappa_j(\rho) + \sum_{s < r,\ p_s \ge j} U_s .
\]
By \Cref{lem:chain-inv}(1) the levels increase along the chain, so the steps with $p_s \ge j$ form a final segment $s_0 \le s < r$. If this segment is empty, then $\kappa_j(\sigma) \le \kappa_j(\rho) \le L\, 2^{-j/2}$. Otherwise, since $p_{s_0}$ is defined as a ceiling, $2^{(p_{s_0} - 1)/2} < 17L/(U_{s_0} - 1)$, so $U_{s_0} - 1 < 17\sqrt{2}\, L\, 2^{-j/2}$ as $p_{s_0} \ge j$. For $s \ge s_0$ we have $U_s - 1 \le (U_{s_0} - 1)\, 2^{-(s - s_0)/2}$, and $U_s \le 2(U_s - 1)$ because $U_s \ge 2$. Summing the geometric series and using $\kappa_j(\rho) \le L\, 2^{-j/2}$,
\begin{align*}
  \kappa_j(\sigma) &\le L\, 2^{-j/2} + 2(U_{s_0} - 1) \sum_{i \ge 0} 2^{-i/2}
  < \Bigl(1 + \frac{34\sqrt{2}}{1 - 1/\sqrt{2}}\Bigr) L\, 2^{-j/2} \\
  &= \bigl(1 + 68(\sqrt{2} + 1)\bigr) L\, 2^{-j/2} < 166\, L\, 2^{-j/2}. \qedhere
\end{align*}
\end{proof}

\begin{lemma}\label{lem:split-tree}\leanref{lem:split-tree}
Let $V$ have dimension $m$ with a flag $(E_j)$ on $V^*$, let $\rho \in (V^*)^N$ satisfy $L = L(\rho) > 0$ and $256 L \le 2^{m/2}$, and let $x \in V$. Then $\delta(x, 0; \rho)$ equals, on $\cF_k(V, N)$ for every $k \ge 0$, a sum of differences $\delta(x', y'; \sigma)$ of count at most $1$ with $\kappa_j(\sigma) < 166\, L\, 2^{-j/2}$ for all $0 \le j \le m$.
\end{lemma}

\begin{proof}
We build the split tree of $\delta(x, 0; \rho)$. Whenever the tree built so far has a leaf of count at least $2$, the path from the root to it is a chain, so by \Cref{lem:chain-inv} (with $k = 1$) \Cref{lem:one-split} applies to this leaf at its level, and we give it as children the differences in the sum fixed for it. Counts decrease strictly along chains, so every chain has length at most $U(x, 0; \rho)$, and the process stops with a finite tree whose leaves have count at most $1$. By \Cref{lem:one-split}, every node equals the sum of its children on $\cF_k(V, N)$ for every $k$, so the root equals the sum of the leaves. Every leaf satisfies the bound of \Cref{lem:leaf-bound}.
\end{proof}

\paragraph{The induction step.}
At a leaf of the split tree, at most one form detects the direction $w$, and we pass to the quotient $V/\langle w \rangle$. Its dual space is $w^\perp = \{\mu \in V^* : \mu(w) = 0\}$, a hyperplane in $V^*$. The next two lemmas restrict the flag to this hyperplane and carry out the passage to the quotient.

\begin{lemma}\label{lem:flag-restrict}\leanref{lem:flag-restrict}
Let $\dim V = m \ge 1$, let $(E_j)$ be a flag on $V^*$, and let $w \in V$ be nonzero. For $0 \le j \le m - 1$, let $E'_j = E_j$ if $E_j \subseteq w^\perp$, and $E'_j = E_{j+1} \cap w^\perp$ otherwise. Then $(E'_j)_{0 \le j \le m-1}$ is a flag on $w^\perp$, and $E'_j = E_{j+1} \cap w^\perp$ whenever $E_{j+1} \not\subseteq w^\perp$. Moreover, $E_j \cap w^\perp \subseteq E'_j$ for all $0 \le j \le m - 1$. Consequently, for every tuple $\tau$ of forms in $w^\perp$, the counts $c'_j$ with respect to $(E'_j)$ satisfy $c'_j(\tau) \le \kappa_j(\tau)$ for $0 \le j \le m - 1$.
\end{lemma}

\begin{proof}
If $E_j \not\subseteq w^\perp$, then $E_{j+1} \not\subseteq w^\perp$, so $E'_j$ is the intersection of $E_{j+1}$ with a hyperplane that does not contain it, and $\dim E'_j = j$. If $E_j \subseteq w^\perp$ but $E_{j+1} \not\subseteq w^\perp$, then $E_{j+1} \cap w^\perp$ has dimension $j$ and contains $E_j$, so it equals $E_j = E'_j$. This proves that $E'_j = E_{j+1} \cap w^\perp$ whenever $E_{j+1} \not\subseteq w^\perp$, and that in all cases $E'_j \subseteq w^\perp$ and $\dim E'_j = j$. The spaces increase: for $0 \le j \le m - 2$, if $E_{j+1} \subseteq w^\perp$, then $E'_j = E_j \subseteq E_{j+1} = E'_{j+1}$; otherwise also $E_{j+2} \not\subseteq w^\perp$, and $E'_j = E_{j+1} \cap w^\perp \subseteq E_{j+2} \cap w^\perp = E'_{j+1}$. Since $\dim w^\perp = m - 1$, we get $E'_{m-1} = w^\perp$, so $(E'_j)$ is a flag on $w^\perp$. Finally, $E_j \cap w^\perp$ equals $E_j = E'_j$ if $E_j \subseteq w^\perp$, and is contained in $E_{j+1} \cap w^\perp = E'_j$ otherwise. A form of $\tau$ outside $E'_j$ is therefore outside $E_j$, which gives $c'_j(\tau) \le \kappa_j(\tau)$.
\end{proof}

\begin{lemma}\label{lem:quotient-step}\leanref{lem:quotient-step}
Let $k \ge 1$, and let $\delta(x', y'; \sigma)$, with $\sigma \in (V^*)^N$, be a difference with nonzero direction $w$ and count at most $1$. Let $I' = \{i \in [N] : \sigma_i(w) = 0\}$ and $\bar V = V/\langle w \rangle$, and identify the dual space of $\bar V$ with $w^\perp$, so that $\sigma_{I'} = (\sigma_i)_{i \in I'}$ is a tuple of forms on $\bar V$. Suppose that $\ev(\bar x'; \sigma_{I'})$, where $\bar x'$ is the image of $x'$, equals on $\cF_{k-1}(\bar V, |I'|)$ a sum of evaluations in each of which at most $k - 1$ forms detect the point. Then $\delta(x', y'; \sigma)$ equals on $\cF_k(V, N)$ a sum of evaluations in each of which at most $k$ forms detect the point.
\end{lemma}

\begin{proof}
Since the count is at most $1$, at most one slot $i_0$ lies outside $I'$; if there is none, ignore $i_0$ below. For $\tau \in (w^\perp)^{I'}$, write $(\tau, \sigma_{i_0})$ for the tuple with $\tau_i$ in slot $i \in I'$ and $\sigma_{i_0}$ in slot $i_0$. Given $g \in \cF_k(V, N; X)$, define
\[
  \bar g(\bar t; \tau) = g(t; \tau, \sigma_{i_0}) + g(t + w; \tau, \sigma_{i_0}),
\]
where $t \in V$ is any preimage of $\bar t \in \bar V$. Replacing $t$ by $t + w$ swaps the two terms, so $\bar g$ is well defined, and it is linear in each $\tau_i$. To bound its degree, choose a basis $v_1, \dots, v_m$ of $V$ with $v_m = w$. In these coordinates $g(t; \tau, \sigma_{i_0}) = A(t_1, \dots, t_{m-1}) + t_m B(t_1, \dots, t_{m-1})$ with $\deg B \le k - 1$, and adding $w$ flips $t_m$; so $\bar g$ is $B$ in the coordinates of the basis $\bar v_1, \dots, \bar v_{m-1}$ of $\bar V$. Hence $\bar g \in \cF_{k-1}(\bar V, |I'|; X)$. Also $\bar g(\bar x'; \sigma_{I'}) = \delta(x', y'; \sigma)(g)$, because $y' = x' + w$.

By the hypothesis applied to $\bar g$, $\delta(x', y'; \sigma)(g) = \sum \bar g(\bar s; \tau)$, summed over a list of pairs $(\bar s; \tau)$ that does not depend on $g$. Choosing a preimage $s$ of each $\bar s$, this is the value at $g$ of the sum of evaluations $\sum \bigl( \ev(s; \tau, \sigma_{i_0}) + \ev(s + w; \tau, \sigma_{i_0}) \bigr)$. Each $\tau_i$ vanishes at $w$, so it detects $s$, and $s + w$, exactly when it detects $\bar s$ as a form on $\bar V$; at most $k - 1$ of them do. Together with slot $i_0$, at most $k$ forms detect the point in each evaluation.
\end{proof}

\begin{lemma}[Interpolation identities from flags]\label{lem:general-interp}\leanref{lem:general-interp}
Let $k, m, N \ge 0$ be integers, let $V$ be a vector space over $\F_2$ of dimension $m$ with a flag $(E_j)$ on $V^*$, and let $\rho \in (V^*)^N$ satisfy $256^k L(\rho) \le 2^{m/2}$. Then for every $x \in V$, $\ev(x; \rho)$ equals on $\cF_k(V, N)$ a sum of evaluations $\ev(t; \sigma)$ in each of which at most $k$ of the forms $\sigma_1, \dots, \sigma_N$ detect $t$.
\end{lemma}

\begin{proof}
We use induction on $k$, for all $m$, $N$, $V$, flags, $\rho$ and $x$ at once. If $k = 0$, every $g \in \cF_0(V, N; X)$ is constant in $t$, so $\ev(x; \rho) = \ev(0; \rho)$ on $\cF_0(V, N)$, and no form detects $0$.

Let $k \ge 1$. Since $\ev(x; \rho) = \ev(0; \rho) + \delta(x, 0; \rho)$ and no form detects $0$, it suffices to expand $\delta(x, 0; \rho)$. If $L(\rho) = 0$, every $\rho_i$ is $0$, and $\delta(x, 0; \rho)$ itself is a difference of count $0$ with $\kappa_j(\rho) = 0$ for all $j$. If $L(\rho) > 0$, \Cref{lem:split-tree} applies, since $256 L(\rho) \le 256^k L(\rho) \le 2^{m/2}$; it writes $\delta(x, 0; \rho)$ on $\cF_k(V, N)$ as a sum of differences of count at most $1$ with $\kappa_j(\sigma) < 166\, L(\rho)\, 2^{-j/2}$. So it suffices to expand a single difference $\delta(x', y'; \sigma)$ of count at most $1$ with $\kappa_j(\sigma) \le 166\, L(\rho)\, 2^{-j/2}$ for all $j$.

If its direction $w$ is $0$, the difference is $0$. Otherwise $m \ge 1$. Let $I'$, $\bar V$ and $\sigma_{I'}$ be as in \Cref{lem:quotient-step}, and give the dual space $w^\perp$ of $\bar V$ the flag $(E'_j)$ of \Cref{lem:flag-restrict}. The forms in $\sigma_{I'}$ lie in $w^\perp$, so $c'_j(\sigma_{I'}) \le \kappa_j(\sigma_{I'}) \le \kappa_j(\sigma) \le 166\, L(\rho)\, 2^{-j/2}$ for $0 \le j \le m - 1$. Hence the profile $L'(\sigma_{I'})$ with respect to $(E'_j)$ is at most $166\, L(\rho)$, and
\begin{align*}
  256^{k-1} L'(\sigma_{I'}) &\le 166 \cdot 256^{k-1} L(\rho) && \text{(as $L'(\sigma_{I'}) \le 166\, L(\rho)$)} \\
  &\le \frac{166}{256}\, 2^{m/2} && \text{(by the hypothesis $256^k L(\rho) \le 2^{m/2}$)} \\
  &= \frac{166\sqrt{2}}{256}\, 2^{(m-1)/2} < 2^{(m-1)/2} .
\end{align*}
By the induction hypothesis for $k - 1$, applied to $\bar V$ of dimension $m - 1$ with the flag $(E'_j)$, the tuple $\sigma_{I'}$ and the point $\bar x'$, the evaluation $\ev(\bar x'; \sigma_{I'})$ equals on $\cF_{k-1}(\bar V, |I'|)$ a sum of evaluations in each of which at most $k - 1$ forms detect the point. \Cref{lem:quotient-step} turns this into an expansion of $\delta(x', y'; \sigma)$ on $\cF_k(V, N)$ in which at most $k$ forms detect the point in each evaluation.
\end{proof}

\begin{corollary}\label{cor:hd-exists}\leanref{cor:hd-exists}
Let $h, D, m \ge 1$ be integers with $2^{m/2} \ge 256^{h-1} D$. Then for every $m$-dimensional vector space $V$ over $\F_2$, every $e \in V$ and every $\phi \in V^*$ with $\phi(e) = 1$, there is an interpolation identity for $(h, D)$ on $(V, e, \phi)$.
\end{corollary}

\begin{proof}
Choose a flag $(E_j)$ on $V^*$ with $E_1 = \{0, \phi\}$, and let $\rho = (\phi, \dots, \phi) \in (V^*)^D$. Then $\kappa_0(\rho) = D$ and $\kappa_j(\rho) = 0$ for $j \ge 1$, so $L(\rho) = D$ and $256^{h-1} L(\rho) \le 2^{m/2}$. \Cref{lem:general-interp} with $k = h - 1$ and $x = e$ expresses $\ev(e; \phi, \dots, \phi)$ on $\cF_{h-1}(V, D)$ as a sum of evaluations in each of which at most $h - 1$ forms detect the point. This list is an interpolation identity for $(h, D)$ on $(V, e, \phi)$.
\end{proof}

\subsection{Assembling the row polynomial}\label{sec:rowpoly-proof}

We now combine the three steps.

\begin{proof}[Proof of \Cref{thm:row-poly}]
Let $m = \max\{1,\ 16(h - 1) + \lceil 2\log D \rceil\}$. Then $m/2 \ge 8(h - 1) + \log D$, that is, $2^{m/2} \ge 256^{h-1} D$. Let $\phi$ be a linear form on $\F_{2^m}$ with $\phi(1) = 1$; it exists because $1 \neq 0$. By \Cref{cor:hd-exists} there is an interpolation identity for $(h, D)$ on $(\F_{2^m}, 1, \phi)$, and by \Cref{lem:id-to-table} there is a word family $W$ of gap $h$ with words in $\{0, 2^0, \dots, 2^{m-1}\}^D$. Let $\ell = 8h$. If $h \ge 2$, \Cref{lem:code-matrix,lem:code-poly} give, for every $1 \le D' \le h - 1$, a row polynomial of gap $h$ in $D'$ variables with degree at most $2^{8h} - 1$ and entry degree at most $8h$; if $h = 1$, no such polynomials are needed. \Cref{prop:table-to-row} now gives a row polynomial $P$ of gap $h$ in $D$ variables with entry degree at most $D + 8h$ and $\deg P \le 2^{8h} D\, 2^{m-1}$. In both cases of the definition of $m$, $m - 1 \le 16(h - 1) + 2\log D$, so $2^{m-1} \le 2^{16(h-1)} D^2$ and
\[
  \deg P \le 2^{8h + 16(h-1)} D^3 = 2^{24h - 16} D^3 \le 2^{24h} D^3. \qedhere
\]
\end{proof}

% Subsection "A finer row polynomial" (sec:finer). Drafted by finer, 9 December 2026.
\providecommand{\ev}{\operatorname{ev}}

\subsection{A finer row polynomial}\label{sec:finer}

The row polynomials of \Cref{thm:row-poly} have $\log \deg P \le 24h + 3\log D$. Of the coefficient $24$ of $h$, the code polynomials on fewer than $h$ rows (\Cref{lem:code-poly,lem:code-matrix}) contribute $8$, and the dimension $m$ of the field in \Cref{cor:hd-exists} contributes $16$. Both parts can be improved. The code polynomial becomes an adaptive procedure that reads one bit from each of about $(\Lambda+1)h$ copies of its input. The split tree of \Cref{sec:rowpoly-flags} is reorganized so that a round of splits followed by a quotient uses six levels of the flag instead of about sixteen, and the field then needs dimension only about $6h + 2\log D$. Together they replace $24$ by $7 + \Lambda$. Throughout this subsection, $\Lambda$ is the number of \Cref{thm:main-sharp}, the real number $\Lambda > 2$ with
\begin{equation}\label{eq:finer-c}
  2^{\Lambda-1}(\Lambda-1)^{\Lambda-1} = \Lambda^\Lambda .
\end{equation}
The logarithm of the ratio of the two sides is $\psi(\Lambda)$, where $\psi(x) = (x - 1)\log\bigl(2(x - 1)\bigr) - x\log x$. This function increases on $(2, \infty)$ (as noted after \Cref{thm:main-sharp}), and $\psi(5) = 12 - 5\log 5 > 0$; so $2 < \Lambda < 5$ (numerically, $\Lambda = 4.403497\ldots$). The main result of this subsection is the following theorem.

\begin{theorem}\label{thm:row-poly-finer}\leanref{thm:row-poly-finer}
For all integers $h, D \ge 1$ there is a row polynomial $P$ of gap~$h$ in $D$ variables with
\[
  \log \deg P \le (7 + \Lambda)h + 3\log D
\]
and entry degree at most $D + 8h$. In other words, row polynomials of slope $7 + \Lambda$ with constant $0$ exist (\Cref{def:slope}).
\end{theorem}

The proof follows that of \Cref{thm:row-poly} and changes two of its inputs. \Cref{sec:finer-small} constructs the row polynomials on fewer than $h$ rows that \Cref{prop:table-to-row} needs, in place of \Cref{lem:code-poly,lem:code-matrix}. \Cref{sec:finer-split} constructs interpolation identities (\Cref{def:hd-identity}) in smaller dimension, in place of \Cref{cor:hd-exists}. \Cref{sec:finer-proof} assembles them with \Cref{prop:table-to-row,lem:id-to-table}, unchanged, and proves \Cref{thm:main-sharp}.

\subsubsection{Small rows from an adaptive procedure}\label{sec:finer-small}

The polynomial of \Cref{lem:code-poly} is $f(L_0(Z), \dots, L_{\ell-1}(Z))$, where $f$ is a multilinear polynomial in $\ell$ variables and $L_j(Z) = \sum_i A_{j,i} Z_i^{2^j}$. If we replace each power $Z_i^{2^j}$ by a separate variable $X_{j,i}$, the $j$-th variable of $f$ reads one bit, a parity, of the $j$-th copy $(X_{j,1}, \dots, X_{j,D})$ of the input. By~\eqref{eq:pow2-shift}, translating $Z$ by $\bb$ translates every copy by $\bb$, and the gap condition follows if the polynomial in the copies still computes $b_1 \cdots b_D$ when up to $h - 1$ copies are replaced by other vectors (\Cref{lem:copies-to-row}). The code polynomial achieves this by reading a fixed bit from each copy, which needs a code of distance $2h - 1$. Reading the copies one at a time, and choosing the bit read from a copy according to the bits read before, needs only a code of distance $h$ and $h - 1$ further copies (\Cref{lem:adaptive-tree}); and random codes of dimension less than $h$ and distance $h$ exist at length $\lceil \Lambda h \rceil$ (\Cref{lem:distance-matrix}).

We use the following conventions. For integers $\ell, D \ge 1$, consider the variables $X_{j,i}$ with $0 \le j < \ell$ and $i \in [D]$; the variables $X_{j,1}, \dots, X_{j,D}$ form \emph{block}~$j$. For vectors $\bv_0, \dots, \bv_{\ell-1} \in \F_2^D$, we write $F(\bv_0, \dots, \bv_{\ell-1})$ for the value of a polynomial $F$ at $X_{j,i} = (\bv_j)_i$, and we call $\bv_j$ the $j$-th copy. We say that $F$ has \emph{degree at most one in each block} if every monomial of $F$ has total degree at most one in the variables of each block.

\begin{lemma}\label{lem:copies-to-row}\leanref{lem:copies-to-row}
Let $h, D, \ell \ge 1$, and let $F$ be a polynomial over $\F_2$ in the variables $X_{j,i}$ that has degree at most one in each block. Suppose that
\begin{equation}\label{eq:finer-robust}
  F(\bv_0, \dots, \bv_{\ell-1}) = b_1 \cdots b_D \quad \text{whenever } \bb \in \F_2^D \text{ and } \bv_j \ne \bb \text{ for at most } h - 1 \text{ indices } j.
\end{equation}
Then $P(Z_1, \dots, Z_D) = F\bigl((Z_i^{2^j})_{j,i}\bigr)$ is a row polynomial of gap~$h$ in $D$ variables with degree at most $2^\ell - 1$ and entry degree at most $\ell$.
\end{lemma}

\begin{proof}
Fix $\bb \in \F_2^D$ and let $G$ be the polynomial obtained from $F$ by substituting $X_{j,i} + b_i$ for every variable $X_{j,i}$. Substitution turns a monomial of degree at most one in each block into a sum of such monomials, so $G$ also has degree at most one in each block; in particular, $G$ is multilinear. We claim that the constant term of $G$ is $b_1 \cdots b_D$ and that every other monomial of $G$ contains variables of at least $h$ blocks. Let $R \subseteq \{0, \dots, \ell - 1\}$ with $|R| \le h - 1$, and let $G_R$ be obtained from $G$ by setting the variables of the blocks outside $R$ to zero. Then $G_R$ consists of the monomials of $G$ all of whose variables lie in blocks indexed by $R$. At every binary point, $G_R$ takes the value of $F$ at an array whose copies outside $R$ equal $\bb$, which is $b_1 \cdots b_D$ by~\eqref{eq:finer-robust}. By the uniqueness in \Cref{lem:boolean-cube}, $G_R$ is the constant polynomial $b_1 \cdots b_D$. For $R = \emptyset$ this gives the constant term of $G$; and a nonconstant monomial of $G$ with variables in fewer than $h$ blocks would be a nonconstant monomial of $G_R$, where $R$ is the set of its blocks. This proves the claim.

By~\eqref{eq:pow2-shift}, $(Z_i + b_i)^{2^j} = Z_i^{2^j} + b_i$, so $P(Z + \bb) = G\bigl((Z_i^{2^j})_{j,i}\bigr)$. A monomial of $G$ with variables $X_{j, i_j}$ for $j$ in a set $R$ of blocks becomes $\prod_{j \in R} Z_{i_j}^{2^j}$, whose total degree $\sum_{j \in R} 2^j$ has binary weight $|R|$. By the claim, the constant term of $P(Z + \bb)$ is $b_1 \cdots b_D$, and every monomial $Z^\beta$ of $P(Z + \bb)$ with $|\beta| > 0$ has $\wt(|\beta|) \ge h$; so $P$ is a row polynomial of gap~$h$. For $\bb = 0$ the same computation shows that every monomial of $P$ has total degree at most $\sum_{j < \ell} 2^j = 2^\ell - 1$, and that in such a monomial the exponent $\beta_i = \sum_{j \in R,\, i_j = i} 2^j$ of $Z_i$ has binary weight $|\{j \in R : i_j = i\}|$. Hence $\sum_i \wt(\beta_i) = |R| \le \ell$.
\end{proof}

The procedure of the next lemma looks for a check, a row of a code matrix, on which the input is nonzero. It asks for the parity of the current check until it receives a $0$, and then moves to the next check; it declares the input nonzero after $h$ answers $1$. A corrupted copy can mislead one question, and misleading the procedure needs $h$ wrong answers.

\begin{lemma}\label{lem:adaptive-tree}\leanref{lem:adaptive-tree}
Let $h \ge 2$ and $D \ge 1$, and let $\mathbf{B}$ be a matrix over $\F_2$ with $\ell_0$ rows and $D$ columns such that $\wt(\mathbf{B}\bz) \ge h$ for every nonzero $\bz \in \F_2^D$. Then for $\ell = \ell_0 + h - 1$ there is a polynomial $F$ in the variables $X_{j,i}$ ($0 \le j < \ell$, $i \in [D]$) that has degree at most one in each block and satisfies~\eqref{eq:finer-robust}.
\end{lemma}

\begin{proof}
Consider the following procedure, which reads an array $(\bv_0, \dots, \bv_{\ell-1})$ of vectors in $\F_2^D$, one vector per step, and outputs a bit. It keeps a current check $\mathbf{r}^\top$ (a row of $\mathbf{B}$), initially the first row of $\mathbf{B}$, and a counter, initially $0$. At step $j$ it computes the bit $\langle \mathbf{r}, \bv_j + \mathbf{1}_{[D]} \rangle$. If the bit is $0$, the next row of $\mathbf{B}$ becomes the current check; if it is $1$, the counter increases by one. The procedure stops with output $0$ when the counter reaches $h$, and with output $1$ when it reads a bit $0$ at the last row. Each step advances the check or increases the counter, so the procedure stops after at most $(\ell_0 - 1) + (h - 1) + 1 = \ell$ steps.

The output is given by a polynomial $F$ that has degree at most one in each block. Indeed, by downward induction on $j$, the output of the procedure started at step $j$ in any state that it can reach at step $j$ is such a polynomial in the blocks $j, \dots, \ell - 1$. At $j = \ell$ every such state is a stopping state, by the count above. If the procedure stops at once, the output is constant; otherwise it equals $F_0 + a_j \cdot (F_0 + F_1)$, where $a_j$ is the affine function of block $j$ computed at step $j$, and $F_0$ and $F_1$ are the outputs of the procedure started at step $j + 1$ in the states reached after reading $0$ and~$1$, which involve only the blocks after~$j$.

It remains to check~\eqref{eq:finer-robust}. Let $\bb \in \F_2^D$, suppose that $\bv_j \ne \bb$ for at most $h - 1$ indices $j$, and put $\bz = \bb + \mathbf{1}_{[D]}$, so that $b_1 \cdots b_D = 1$ exactly when $\bz = 0$. Call a step \emph{misleading} if the bit it reads differs from $\langle \mathbf{r}, \bz \rangle$, the bit it would read from a copy equal to $\bb$. A misleading step reads a copy different from $\bb$, so at most $h - 1$ steps are misleading. If $\bz = 0$, every bit $1$ comes from a misleading step, so the counter never reaches $h$ and the output is $1$. If $\bz \ne 0$, then $\langle \mathbf{r}, \bz \rangle = 1$ for at least $h$ rows $\mathbf{r}^\top$ of $\mathbf{B}$. The output $1$ requires reading a bit $0$ at each of these rows, each time at a misleading step, and different rows are read at different steps. So the output is $0$.
\end{proof}

\begin{lemma}\label{lem:distance-matrix}\leanref{lem:distance-matrix}
Let $h \ge 2$ and $1 \le D \le h - 1$, and put $\ell_0 = \lceil \Lambda h \rceil$. There is a matrix $\mathbf{B}$ over $\F_2$ with $\ell_0$ rows and $D$ columns such that $\wt(\mathbf{B}\bz) \ge h$ for every nonzero $\bz \in \F_2^D$.
\end{lemma}

\begin{proof}
Choose the entries of $\mathbf{B}$ independently and uniformly at random, and fix a nonzero $\bz \in \F_2^D$. Then $\mathbf{B}\bz$ is uniform on $\F_2^{\ell_0}$, so for every $0 < x \le 1$, using $x^{i - h + 1} \ge 1$ for $i \le h - 1$,
\[
  \Pr\bigl[\wt(\mathbf{B}\bz) \le h - 1\bigr] = 2^{-\ell_0} \sum_{i=0}^{h-1} \binom{\ell_0}{i}
  \le 2^{-\ell_0} \sum_{i=0}^{\ell_0} \binom{\ell_0}{i} x^{i - h + 1}
  = x^{1-h} \Bigl(\frac{1 + x}{2}\Bigr)^{\ell_0}.
\]
Take $x = 1/(\Lambda-1)$, which lies in $(0, 1)$ because $\Lambda > 2$. Then $(1 + x)/2 = \Lambda/(2(\Lambda-1)) < 1$ and $\ell_0 \ge \Lambda h$, so
\[
  \Pr\bigl[\wt(\mathbf{B}\bz) \le h - 1\bigr] \le x \cdot x^{-h} \Bigl(\frac{\Lambda}{2(\Lambda-1)}\Bigr)^{\Lambda h}
  = x \Bigl(\frac{\Lambda^\Lambda}{2^\Lambda (\Lambda-1)^{\Lambda-1}}\Bigr)^{h} = x\, 2^{-h} \qquad \text{(by \eqref{eq:finer-c})}.
\]
There are $2^D - 1 < 2^{h-1}$ nonzero vectors $\bz$, so by the union bound the probability that $\wt(\mathbf{B}\bz) \le h - 1$ for some nonzero $\bz$ is less than $x/2 < 1$.
\end{proof}

Equation~\eqref{eq:finer-c} says that $H(1/\Lambda) = 1 - 1/\Lambda$, where $H$ is the binary entropy function. So $\lceil \Lambda h \rceil$ is, up to lower-order terms, the length at which the Gilbert--Varshamov bound gives linear codes whose dimension and distance both equal~$h$; this is where the constant $\Lambda$ comes from.

\begin{lemma}\label{lem:small-rows}\leanref{lem:small-rows}
Let $h \ge 2$, $1 \le D \le h - 1$, and $\ell = \lceil \Lambda h \rceil + h - 1$. There is a row polynomial of gap~$h$ in $D$ variables with degree at most $2^\ell - 1$ and entry degree at most $\ell$. Moreover, $\ell < (\Lambda + 1)h$.
\end{lemma}

\begin{proof}
Take the matrix of \Cref{lem:distance-matrix}, the polynomial $F$ that \Cref{lem:adaptive-tree} gives for it, and apply \Cref{lem:copies-to-row} to $F$. Finally, $\ell < \Lambda h + 1 + h - 1 = (\Lambda+1)h$.
\end{proof}

\subsubsection{A finer split tree}\label{sec:finer-split}

We now lower the dimension $m$ of the field $\F_{2^m}$ to which \Cref{lem:id-to-table} is applied. The proof of \Cref{thm:row-poly} takes $m$ about $16(h - 1) + 2\log D$, as \Cref{cor:hd-exists} requires; we show that $m$ about $6(h-1) + 2\log D$ suffices (\Cref{cor:finer-identity}). We keep the structure of \Cref{sec:rowpoly-flags}: write $\ev(x; \rho) = \ev(0; \rho) + \delta(x, 0; \rho)$, split $\delta(x, 0; \rho)$ repeatedly into differences of smaller count, and at each leaf, of count at most one, pass to the quotient by its direction (\Cref{lem:quotient-step}), which lowers the degree by one. Three things change.
\begin{enumerate}[leftmargin=2em]
  \item A split uses a single layer of a cube of dimension $2d - 1$, with $d$ a power of two (\Cref{lem:shell}), in place of the consecutive layers of \Cref{lem:layer-interp}. It changes at most $d$ slots, and its children have count at most about $\max\{d, U - d\}$. So two levels of the flag halve the count, as before, but fewer forms change.
  \item The new direction $v$ of a split is chosen so that as few forms as possible detect it, and the slots whose forms detect both $w$ and $v$ are left unchanged (\Cref{lem:finer-direction,lem:finer-split}, in place of \Cref{lem:split-direction,lem:one-split}).
  \item The profile $L(\rho)$ of \Cref{def:dual-flag} is replaced by weighted counts at each level, with two bounds according to the parity of the level (\Cref{def:admissible}). A form outside $E_{j+1}$ counts one half at level $j$, and once a split at level $j$ or higher has occurred, only the slots whose forms detect its direction can still leave $E_j$ (\Cref{lem:finer-leaf}). So a round of splits raises the bounds by five levels, and with the quotient a round uses six dimensions (\Cref{lem:finer-chain,lem:finer-tree,lem:finer-quotient}, in place of \Cref{lem:chain-inv,lem:leaf-bound,lem:split-tree}).
\end{enumerate}
\Cref{lem:quotient-step} and the flag of \Cref{lem:flag-restrict} are used unchanged, and \Cref{lem:finer-interp} assembles the parts in place of \Cref{lem:general-interp}.

\paragraph{Setup.}
Throughout this part, $V$ is a vector space over $\F_2$ of dimension $m$, with a flag $(E_j)_{0 \le j \le m}$ on $V^*$, and we use the notions of \Cref{def:function-class,def:dual-flag}: the classes $\cF_k(V, N; X)$, sums of evaluations and their equality on $\cF_k(V, N)$, forms that detect a vector, differences $\delta(x, y; \sigma)$ with their direction and count, and the counts $\kappa_j(\sigma)$. For a subspace $E \subseteq V^*$ we write $E^\perp = \{u \in V : \xi(u) = 0 \text{ for all } \xi \in E\}$; then $\dim E^\perp = m - \dim E$, and a form vanishes on $E^\perp$ exactly when it lies in $E$. For $0 \le j \le m - 1$, the \emph{contribution} of a form $\xi \in V^*$ at level $j$ is
\[
  \chi_j(\xi) = \begin{cases} 0 & \text{if } \xi \in E_j, \\ 1 & \text{if } \xi \in E_{j+1} \setminus E_j, \\ \tfrac12 & \text{if } \xi \notin E_{j+1}, \end{cases}
\]
and $\chi_m(\xi) = 0$. The \emph{weighted count} of a tuple $\sigma \in (V^*)^N$ at level $j$ is $\chi_j(\sigma) = \sum_{i \in [N]} \chi_j(\sigma_i)$. Thus $\chi_j(\sigma) = \kappa_j(\sigma) - \frac12 \kappa_{j+1}(\sigma)$, where $\kappa_{m+1} = 0$. Whether $\xi \in E_j$, and the contribution $\chi_j(\xi)$, do not change when an element of $E_j$ is added to $\xi$. The weighted count at level $p$ is the average, over the vectors $v \in E_p^\perp \setminus E_{p+1}^\perp$, of the number of slots whose forms detect $v$ (see the proof of \Cref{lem:finer-direction}); this is why it bounds the counts of the children of a split at level $p$.

\begin{definition}[Admissible tuples]\label{def:admissible}\leanref{def:admissible}
For an integer $i$, let $\Xi(i) = \frac{5}{36} \cdot 2^{i/2}$ if $i$ is even and $\Xi(i) = \frac{2}{9} \cdot 2^{(i-1)/2}$ if $i$ is odd. For an integer $\nu$, a tuple $\sigma \in (V^*)^N$ is \emph{$\nu$-admissible} if $\chi_j(\sigma) \le \Xi(\nu - j)$ for all $0 \le j \le m$.
\end{definition}

The values $36\,\Xi(i)$ for $i = 0, 1, 2, 3, 4, \dots$ are $5, 8, 10, 16, 20, \dots$; so $\Xi$ is nondecreasing and $\Xi(i + 2) = 2\Xi(i)$. The two constants $\frac{5}{36}$ and $\frac{2}{9}$ are chosen so that the bounds return after five levels (\Cref{lem:finer-tree}). For example, if $E_1 = \{0, \phi\}$, then the tuple $(\phi, \dots, \phi)$ with $D$ slots has $\chi_0 = D$ and $\chi_j = 0$ for $j \ge 1$, so it is $\nu$-admissible for every even $\nu \ge 2\log(36D/5)$.

\begin{lemma}\label{lem:admissible-counts}\leanref{lem:admissible-counts}
Let $\rho \in (V^*)^N$ be $\nu$-admissible, let $0 \le j \le m$, and put $i = \nu - j$. Then $\kappa_j(\rho) \le \frac{2}{9} \cdot 2^{i/2}$ if $i$ is even, and $\kappa_j(\rho) \le \frac{1}{6} \cdot 2^{(i+1)/2}$ if $i$ is odd.
\end{lemma}

\begin{proof}
Since $\kappa_j = \chi_j + \frac12 \kappa_{j+1}$ and $\kappa_{m+1} = 0$, we have $\kappa_j(\rho) = \sum_{t = 0}^{m - j} 2^{-t} \chi_{j+t}(\rho) \le \sum_{t \ge 0} 2^{-t} \Xi(i - t)$. Group the terms in consecutive pairs, for $t$ and $t + 1$ with $t$ even. Since $\Xi(i - t - 2) = \frac12 \Xi(i - t)$, each pair is $\frac18$ of the previous one, so $\kappa_j(\rho) \le \frac{8}{7}\bigl(\Xi(i) + \frac12 \Xi(i-1)\bigr)$. For even $i$ this is $\frac87 \bigl(\frac{5}{36} + \frac{1}{18}\bigr) 2^{i/2} = \frac29 \cdot 2^{i/2}$, and for odd $i$ it is $\frac87 \bigl(\frac29 + \frac{5}{72}\bigr) 2^{(i-1)/2} = \frac13 \cdot 2^{(i-1)/2} = \frac16 \cdot 2^{(i+1)/2}$.
\end{proof}

\begin{lemma}\label{lem:shell}\leanref{lem:shell}
Let $d$ be a power of two and $r \ge d$ an integer. There are a set $\mathcal{Z} \subseteq \F_2^r$ and a family $\cS$ of $d$-element subsets of $[r]$ such that every $\bz \in \mathcal{Z}$ satisfies $\wt(\bz) \le d$ and $r - \wt(\bz) \le \max\{d, r - d\}$, and such that for every vector space $X$ over $\F_2$ and every multilinear polynomial $f(\bz) = \sum_{S \subseteq [r]} f_S \bz^S$ with coefficients $f_S \in X$,
\[
  f(\mathbf{0}) = \sum_{\bz \in \mathcal{Z}} f(\bz) + \sum_{S \in \cS} f_S .
\]
\end{lemma}

\begin{proof}
First let $r = 2d - 1$, let $\mathcal{Z}$ be the set of points of weight $d$, and let $\cS$ consist of all $d$-element sets. Since $f(\bz) = \sum_{S \subseteq \operatorname{supp}(\bz)} f_S$,
\[
  \sum_{\wt(\bz) = d} f(\bz) = \sum_{S \subseteq [r]} \binom{2d - 1 - |S|}{d - |S|} f_S ,
\]
where $\binom{a}{b} = 0$ for $b < 0$. In $\F_2[Y]$ we have $(1 + Y)^a = \prod_t (1 + Y^{2^t})^{a_t}$, where $a = \sum_t a_t 2^t$ is the binary expansion of $a$; hence $\binom{a}{b}$ is odd exactly when every binary digit of $b$ is a binary digit of $a$ (Lucas's theorem). For $S = \emptyset$ the coefficient $\binom{2d-1}{d}$ is odd, because $2d - 1$ has every binary digit below $2d$. For $|S| = d$ it is $1$, and for $|S| > d$ it is $0$. For $0 < |S| < d$, let $2^q$ be the lowest binary digit of $s = |S|$. Since $d$ is a power of two larger than $s$, $2^q$ is also the lowest binary digit of $d - s$; but it is not a digit of $2d - 1 - s$, whose digits are the digits of $2d - 1$ that are not digits of $s$. So the coefficient is even. Since $f(\mathbf{0}) = f_\emptyset$, this proves the identity.

If $r > 2d - 1$, apply this case to the restriction of $f$ to the points supported on $[2d - 1]$, whose coefficients are the $f_S$ with $S \subseteq [2d-1]$. The points used have weight $d$, and $r - d \ge d$. If $d \le r < 2d - 1$, apply it to the polynomial $(\bz, \bz') \mapsto f(\bz)$ in the coordinates of $\bz \in \F_2^r$ and $\bz' \in \F_2^{2d-1-r}$, whose coefficients are $f_S$ for $S \subseteq [r]$ and $0$ for the sets that meet the added coordinates. A point of weight $d$ in $\F_2^{2d-1}$ gives a point $\bz \in \F_2^r$ with $r - d + 1 \le \wt(\bz) \le d$, so $r - \wt(\bz) \le d - 1$; we let $\mathcal{Z}$ consist of the points $\bz$ obtained an odd number of times.
\end{proof}

\begin{lemma}\label{lem:finer-direction}\leanref{lem:finer-direction}
Let $0 \le p \le m - 1$ and $\sigma \in (V^*)^N$. Some $v \in E_p^\perp \setminus E_{p+1}^\perp$ is detected by at most $\chi_p(\sigma)$ of the forms $\sigma_1, \dots, \sigma_N$.
\end{lemma}

\begin{proof}
Let $\cB = E_p^\perp \setminus E_{p+1}^\perp$, which is nonempty because $\dim E_{p+1}^\perp < \dim E_p^\perp$, and choose $\eta \in E_{p+1} \setminus E_p$. Since $E_{p+1}$ is spanned by $E_p$ and $\eta$, the set $\cB$ consists of the $u \in E_p^\perp$ with $\eta(u) = 1$; it is a coset of $E_{p+1}^\perp$. A form in $E_p$ detects no element of $\cB$. A form in $E_{p+1} \setminus E_p$ is $\eta$ plus an element of $E_p$, so it detects every element of $\cB$. A form $\xi \notin E_{p+1}$ does not vanish on $E_{p+1}^\perp$, so it detects exactly half of the elements of the coset $\cB$. Hence the average over $u \in \cB$ of the number of slots whose forms detect $u$ is $\chi_p(\sigma)$, and some $u \in \cB$ is detected by at most this number of slots.
\end{proof}

\begin{lemma}\label{lem:finer-split}\leanref{lem:finer-split}
Let $0 \le p \le m - 1$, let $\delta(x, y; \sigma)$ be a difference with direction $w$ and count $U$, and let $I$ be the set of slots whose forms detect $w$. Let $d$ be a power of two with $U \ge d + \chi_p(\sigma)$, and suppose that $\sigma_i \in E_p$ for some $i \in I$. Then there are $v \in E_p^\perp$ and $\mu \in E_{p+1}$ such that, on $\cF_k(V, N)$ for every $k \ge 0$, $\delta(x, y; \sigma)$ equals a sum of differences $\delta(x', y'; \sigma')$, each with the following properties:
\begin{enumerate}[leftmargin=2em]
  \item its direction is $w$, $v$ or $w + v$, and its count is at most $\max\{d, U - d\} + \chi_p(\sigma)$;
  \item the tuples $\sigma'$ and $\sigma$ differ in at most $d$ slots, all in $I$;
  \item in each slot $i$ where they differ, $\sigma'_i \in \{\mu, \sigma_i + \mu\}$ and $\sigma'_i \notin E_p$.
\end{enumerate}
\end{lemma}

\begin{proof}
By \Cref{lem:finer-direction} there is $v \in E_p^\perp \setminus E_{p+1}^\perp$ that is detected by at most $\chi_p(\sigma)$ slots of $\sigma$, and since $v \notin E_{p+1}^\perp$, there is $\eta \in E_{p+1}$ with $\eta(v) = 1$. Let $I_1 = \{i \in I : \sigma_i(v) = 1\}$, let $I_0 = I \setminus I_1$, and let $i_0 \in I$ with $\sigma_{i_0} \in E_p$; then $\sigma_{i_0}(v) = 0$, so $i_0 \in I_0$. Put $\mu = \eta$ if $\eta(w) = 0$ and $\mu = \eta + \sigma_{i_0}$ otherwise. Then $\mu \in E_{p+1}$, $\mu(w) = 0$, and $\mu(v) = \eta(v) = 1$. Since $|I_1| \le \chi_p(\sigma)$, the set $I_0$ has $r \ge U - \chi_p(\sigma) \ge d$ elements. For $\bz \in \F_2^{I_0}$, let $\sigma^{\bz}$ be $\sigma$ with $\sigma_i$ replaced by $\sigma_i + z_i \mu$ for $i \in I_0$; for $S \subseteq I_0$, let $\sigma^{[S]}$ be $\sigma$ with $\sigma_i$ replaced by $\mu$ for $i \in S$. For $g \in \cF_k(V, N; X)$, linearity in each slot gives
\[
  \delta(x, y; \sigma^{\bz})(g) = \sum_{S \subseteq I_0} \bz^S\, \delta(x, y; \sigma^{[S]})(g),
\]
a multilinear function of $\bz$ whose value at $\mathbf{0}$ is $\delta(x, y; \sigma)(g)$. \Cref{lem:shell} in the $r$ variables $z_i$ ($i \in I_0$), followed by $\delta(x, y; \sigma^{\bz}) = \delta(x, x + v; \sigma^{\bz}) + \delta(x + v, y; \sigma^{\bz})$, gives on $\cF_k(V, N)$
\[
  \delta(x, y; \sigma) = \sum_{S \in \cS} \delta(x, y; \sigma^{[S]}) + \sum_{\bz \in \mathcal{Z}} \bigl( \delta(x, x + v; \sigma^{\bz}) + \delta(x + v, y; \sigma^{\bz}) \bigr).
\]

These differences change $\sigma$ in the slots of a set $S$ with $|S| = d$ or of the support of a point $\bz$ with $\wt(\bz) \le d$, all in $I_0 \subseteq I$. A changed form is $\mu$ or $\sigma_i + \mu$ with $\sigma_i(v) = 0$, so it detects $v \in E_p^\perp$ and is not in $E_p$. This proves~(2) and~(3).

For~(1), let $a$ be the number of slots outside $I$ whose forms detect $v$, so that $|I_1| + a \le \chi_p(\sigma)$. The difference $\delta(x, y; \sigma^{[S]})$ has direction $w$, and $\mu(w) = 0$, so its count is $U - d$. The difference $\delta(x, x + v; \sigma^{\bz})$ has direction $v$, which is detected by the slots $i \in I_0$ with $z_i = 1$, by the slots of $I_1$ and by $a$ slots outside $I$; its count is at most $d + \chi_p(\sigma)$. The difference $\delta(x + v, y; \sigma^{\bz})$ has direction $w + v$. For $i \in I_0$ we have $\sigma^{\bz}_i(w + v) = 1 + z_i$, for $i \in I_1$ we have $\sigma_i(w + v) = 0$, and outside $I$, $\sigma_i(w + v) = \sigma_i(v)$. So its count is $r - \wt(\bz) + a$, which by \Cref{lem:shell} is at most $\max\{d, r - d\} + a \le \max\{d, U - d\} + \chi_p(\sigma)$, as $r = U - |I_1|$.
\end{proof}

For every difference and every $p$ and $d$ that satisfy the hypotheses of \Cref{lem:finer-split}, we fix one sum of differences that the lemma gives. In this part, a \emph{split tree} of a difference $\delta(x, y; \rho)$ is a finite rooted tree whose nodes are differences, with root $\delta(x, y; \rho)$, in which the children of each node that is not a leaf are, for some $p$ and $d$ that satisfy the hypotheses of \Cref{lem:finer-split}, the differences in the sum fixed for the node and for $p$ and $d$; we say that this node is split at level $p$ with power $d$. On $\cF_k(V, N)$, the root equals the sum of the leaves. The next lemma tracks the weighted counts down a split tree. A split at level $p$ changes forms only by elements of $E_{p+1}$, so splits at levels below $j$ do not increase the weighted count at level $j$. Once a split at level at least $j$ has occurred, the slots that can still change are those that detect its direction, and a changed form contributes at most $\frac12$ at level $j$, except right after a split at level exactly $j$.

\begin{lemma}\label{lem:finer-leaf}\leanref{lem:finer-leaf}
Consider a split tree of a difference with tuple $\rho$, and a node of it with tuple $\sigma$. Let $0 \le j \le m$.
\begin{enumerate}[leftmargin=2em]
  \item If every split on the path from the root to the node is at a level less than $j$, then $\kappa_j(\sigma) \le \kappa_j(\rho)$ and $\chi_j(\sigma) \le \chi_j(\rho)$.
  \item Suppose that the levels strictly increase along every path from the root, that the node is a leaf, and that some split on its path is at level at least $j$. If the first such split is at level $p$ with power $d$, at a node of count $U$, then
  \[
    \chi_j(\sigma) \le \chi_j(\rho) + \frac{U}{2} + \frac{d}{2}\, \mathbf{1}[p = j].
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By \Cref{lem:finer-split}(3), a split at level $p < j$ changes a form only by adding or substituting an element $\mu$ of $E_{p+1} \subseteq E_j$. Adding an element of $E_j$ changes neither membership in $E_j$ nor the contribution at level $j$; substituting $\mu$ gives a form in $E_j$, whose contribution is $0$. So no slot's contribution to $\kappa_j$ or to $\chi_j$ increases. The same argument shows that a form outside $E_j$ after such splits was outside $E_j$ in $\rho$ and has the same contribution at level $j$ as in $\rho$.

(2) Call the first split on the path at level at least $j$ the split $s$, and let $\sigma^{(s)}$ and $w$ be the tuple and the direction of the node where it is made; later splits on the path are at levels greater than $p$. We first show that a slot $i$ with $\sigma^{(s)}_i \in E_j$ and $\sigma^{(s)}_i(w) = 0$ keeps the form $\xi = \sigma^{(s)}_i$ down to the leaf. Suppose that at some node at or below $s$ the slot has the form $\xi$ and $\xi$ does not detect the direction $w'$ of the node. The split at that node is at some level $p' \ge j$; by \Cref{lem:finer-split}(2) it does not change the slot, and by \Cref{lem:finer-split}(1) each child has direction $w'$, $v'$ or $w' + v'$, where $v' \in E_{p'}^\perp \subseteq E_j^\perp$. So $\xi$ detects none of them, and the claim follows by induction down the path.

Next, consider a slot that is changed at $s$ or later, and the last split that changes it, at level $p' \ge j$. By \Cref{lem:finer-split}(3), the new form is not in $E_{p'}$. If $p' > j$, it is not in $E_{j+1}$, and its contribution at level $j$ is $\frac12$. If $p' = j$, then this split is $s$, as the levels increase, and $p = j$. Call a slot \emph{exceptional} if $p = j$ and the slot is changed at $s$ and never again. So the final contribution of a slot changed at $s$ or later is at most $1$ if it is exceptional and at most $\frac12$ otherwise; by \Cref{lem:finer-split}(2), at most $d$ slots are exceptional, and none if $p > j$.

We now compare the contribution of each slot $i$ at the leaf with that in $\rho$. If $\sigma^{(s)}_i \in E_j$ and $\sigma^{(s)}_i(w) = 0$, the final form lies in $E_j$, so there is no increase. If $\sigma^{(s)}_i \in E_j$ and $\sigma^{(s)}_i(w) = 1$, which holds for at most $U$ slots, the increase is at most $\frac12$, plus $\frac12$ if the slot is exceptional. If $\sigma^{(s)}_i \notin E_j$, then by~(1) its contribution at $s$ equals that of $\rho_i$, which is at least $\frac12$; so the increase is at most $\frac12$ if the slot is exceptional and $0$ otherwise. Summing over the slots gives the bound.
\end{proof}

The next lemma fixes the level and the power in each split. A count $U$ with $M/2 < U \le M$ is split at a level $p$ with $\nu - p = 2\log M$ when $U$ is large in this range, and with $\nu - p = 2\log M - 1$ otherwise. The two cases use the two bounds of \Cref{def:admissible}, and the threshold $\frac{23}{36}M$ between them is the bound on the counts of the children in the first case.

\begin{lemma}\label{lem:finer-chain}\leanref{lem:finer-chain}
Let $\nu$ be an integer with $\nu \le m + 1$, let $\rho \in (V^*)^N$ be $\nu$-admissible, and let $x \in V$. Starting from $\delta(x, 0; \rho)$, split every difference of count $U \ge 2$ as follows, and leave every difference of count at most one as a leaf. Let $M$ be the power of two with $M/2 < U \le M$. If $36U > 23M$, split at level $p = \nu - 2\log M$ with power $d = M/2$; otherwise, split at level $p = \nu - 2\log M + 1$ with power $d = M/4$. In both cases $M = 2^{\lceil (\nu - p)/2 \rceil}$. This rule always satisfies the hypotheses of \Cref{lem:finer-split} and gives a split tree whose leaves have count at most one, and in which the levels strictly increase along every path.
\end{lemma}

\begin{proof}
Consider a node of count $U \ge 2$, with $M$, $p$ and $d$ given by the rule, and suppose that all splits above it are at levels less than $p$; we verify this assumption below. By \Cref{lem:finer-leaf}(1) and admissibility, the tuple $\sigma$ of the node satisfies $\chi_p(\sigma) \le \Xi(\nu - p)$ and $\kappa_p(\sigma) \le \kappa_p(\rho)$.

In the first case, $\nu - p = 2\log M$, so $\chi_p(\sigma) \le \frac{5}{36}M$ and, by \Cref{lem:admissible-counts}, $\kappa_p(\sigma) \le \frac{2}{9}M$. Hence $U > \frac{23}{36}M > \kappa_p(\sigma)$, so the form of some slot detecting the direction lies in $E_p$; and $U > \frac{23}{36}M = d + \frac{5}{36}M \ge d + \chi_p(\sigma)$. By \Cref{lem:finer-split}(1) and $U - d \le M/2$, every child has count at most $\frac{M}{2} + \frac{5}{36}M = \frac{23}{36}M < U$. In the second case, $M \ge 8$ (for $M \le 4$ no integer $U$ satisfies $M/2 < U \le \frac{23}{36}M$), so $d = M/4$ is a power of two; and $\nu - p = 2\log M - 1$, so $\chi_p(\sigma) \le \frac19 M$ and $\kappa_p(\sigma) \le \frac16 M$. Hence $U > \frac{M}{2} > \kappa_p(\sigma)$ and $U > \frac{M}{2} > d + \chi_p(\sigma)$, and every child has count at most $\max\{\frac{M}{4}, \frac{23}{36}M - \frac{M}{4}\} + \frac{M}{9} = \frac{M}{2} < U$.

A child of count at least two of a split in the first case either has count larger than $M/2$, and is then split in the second case with the same $M$, at level $p + 1$; or it has count at most $M/2$, and is then split with a power of two $M' \le M/2$ in place of $M$, at level at least $p + 2$. A child of a split in the second case has count at most $M/2$ and is split at level at least $\nu - 2\log(M/2) = p + 1$. So the levels strictly increase along every path, which justifies the assumption above, by induction on the depth.

It remains to check that $0 \le p \le m - 1$. At the root, $U \le \kappa_0(\rho)$, and by \Cref{lem:admissible-counts}, $2\kappa_0(\rho)$ is at most $\frac{4}{9} \cdot 2^{\nu/2}$ or at most $\frac{1}{3} \cdot 2^{(\nu+1)/2}$, in both cases less than $2^{\nu/2}$. So $M < 2U < 2^{\nu/2}$, and the level of the root is at least $\nu - 2\log M > 0$; later levels are larger. In the first case $M \ge 2$ gives $p \le \nu - 2 \le m - 1$, and in the second case $M \ge 8$ gives $p \le \nu - 5$. Since counts strictly decrease from a node to its children, the tree is finite, and its leaves have count at most one.
\end{proof}

\begin{lemma}\label{lem:finer-tree}\leanref{lem:finer-tree}
Let $\nu$ be an integer with $\nu \le m + 1$, let $\rho \in (V^*)^N$ be $\nu$-admissible, and let $x \in V$. Then, on $\cF_k(V, N)$ for every $k \ge 0$, $\delta(x, 0; \rho)$ equals a sum of differences of count at most one whose tuples are $(\nu + 5)$-admissible.
\end{lemma}

\begin{proof}
Take the split tree of \Cref{lem:finer-chain}; its root is the sum of its leaves, which have count at most one. Let $\sigma$ be the tuple of a leaf, let $0 \le j \le m$, and put $i = \nu - j$ and $Q = 2^{\lfloor i/2 \rfloor}$. Then $\Xi(i) = \frac{5}{36}Q$ and $\Xi(i + 5) = \frac{32}{36}Q$ if $i$ is even, and $\Xi(i) = \frac{8}{36}Q$ and $\Xi(i + 5) = \frac{40}{36}Q$ if $i$ is odd. We show that $\chi_j(\sigma) \le \Xi(i + 5)$.

If every split on the path to the leaf is at a level less than $j$, then $\chi_j(\sigma) \le \chi_j(\rho) \le \Xi(i) \le \Xi(i + 5)$ by \Cref{lem:finer-leaf}(1). Otherwise, let the first split at level at least $j$ be at level $p$ with power $d$, at a node of count $U$; by \Cref{lem:finer-leaf}(2), $\chi_j(\sigma) \le \Xi(i) + \frac{U}{2} + \frac{d}{2}\mathbf{1}[p = j]$. Every split at level $p$ has $U \le M = 2^{\lceil (\nu - p)/2 \rceil}$.
\begin{itemize}[leftmargin=2em]
  \item If $p = j$ and $i$ is even, the split is in the first case of \Cref{lem:finer-chain} with $M = Q$, so $U \le Q$ and $d = Q/2$, and $\chi_j(\sigma) \le \bigl(\frac{5}{36} + \frac{18}{36} + \frac{9}{36}\bigr)Q = \frac{32}{36}Q$.
  \item If $p = j$ and $i$ is odd, the split is in the second case with $M = 2Q$, so $U \le \frac{23}{36} \cdot 2Q$ and $d = Q/2$, and $\chi_j(\sigma) \le \bigl(\frac{8}{36} + \frac{23}{36} + \frac{9}{36}\bigr)Q = \frac{40}{36}Q$.
  \item If $p > j$, then $U \le 2^{\lceil (i - 1)/2 \rceil} = Q$, and $\chi_j(\sigma) \le \bigl(\frac{8}{36} + \frac{18}{36}\bigr) Q < \frac{32}{36}Q$.
\end{itemize}
In each case $\chi_j(\sigma) \le \Xi(i + 5)$.
\end{proof}

At a leaf with nonzero direction $w$, we pass to the quotient $V/\langle w \rangle$, whose dual space is $w^\perp = \{\xi \in V^* : \xi(w) = 0\}$, with the flag of \Cref{lem:flag-restrict}. This flag preserves admissibility.

\begin{lemma}\label{lem:finer-quotient}\leanref{lem:finer-quotient}
Let $m \ge 1$, let $w \in V$ be nonzero, and let $(E'_j)_{0 \le j \le m - 1}$ be the flag on $w^\perp$ of \Cref{lem:flag-restrict}. Let $\sigma \in (V^*)^N$ be $\nu$-admissible, and let $\sigma_{I'}$ be the tuple of the forms $\sigma_i$ with $\sigma_i(w) = 0$. Then $\sigma_{I'}$ is $\nu$-admissible for the flag $(E'_j)$.
\end{lemma}

\begin{proof}
Let $\xi \in w^\perp$ and $0 \le j \le m - 2$. If $E_{j+1} \subseteq w^\perp$, then also $E_j \subseteq w^\perp$, so $E'_j = E_j$ and $E'_{j+1} = E_{j+1}$ by the definition in \Cref{lem:flag-restrict}, and the contribution of $\xi$ at level $j$ for the flag $(E'_j)$ is $\chi_j(\xi)$. Otherwise also $E_{j+2} \not\subseteq w^\perp$, so $E'_j = E_{j+1} \cap w^\perp$ and $E'_{j+1} = E_{j+2} \cap w^\perp$ by \Cref{lem:flag-restrict}; as $\xi \in w^\perp$, its contribution at level $j$ for $(E'_j)$ is $\chi_{j+1}(\xi)$. At level $m - 1$ the contribution is $0$. Dropping slots does not increase weighted counts, so the weighted count of $\sigma_{I'}$ at level $j$ for $(E'_j)$ is at most $\chi_j(\sigma) \le \Xi(\nu - j)$ or at most $\chi_{j+1}(\sigma) \le \Xi(\nu - j - 1) \le \Xi(\nu - j)$, since $\Xi$ is nondecreasing.
\end{proof}

\begin{lemma}\label{lem:finer-interp}\leanref{lem:finer-interp}
Let $k \ge 0$ and $\nu$ be integers, let $\rho \in (V^*)^N$ be $\nu$-admissible, and suppose that $m \ge \nu + 6k - 7$ if $k \ge 1$. Then for every $x \in V$, $\ev(x; \rho)$ equals on $\cF_k(V, N)$ a sum of evaluations $\ev(t; \sigma)$ in each of which at most $k$ of the forms $\sigma_1, \dots, \sigma_N$ detect $t$.
\end{lemma}

\begin{proof}
We use induction on $k$, for all $m$, $N$, $V$, flags, $\nu$, $\rho$ and $x$ at once. For $k = 0$, every $g \in \cF_0(V, N; X)$ is constant in $t$, so $\ev(x; \rho) = \ev(0; \rho)$ on $\cF_0(V, N)$, and no form detects $0$.

Let $k \ge 1$. Since $\ev(x; \rho) = \ev(0; \rho) + \delta(x, 0; \rho)$ and no form detects $0$, it suffices to expand $\delta(x, 0; \rho)$. As $m \ge \nu - 1$, \Cref{lem:finer-tree} writes $\delta(x, 0; \rho)$ on $\cF_k(V, N)$ as a sum of differences $\delta(x', y'; \sigma)$ of count at most one with $\sigma$ $(\nu + 5)$-admissible. A difference with direction $0$ is $0$. Fix one with direction $w \ne 0$; then $m \ge 1$. Let $I'$, $\bar V = V/\langle w \rangle$ and $\sigma_{I'}$ be as in \Cref{lem:quotient-step}, and give the dual space $w^\perp$ of $\bar V$ the flag of \Cref{lem:flag-restrict}. By \Cref{lem:finer-quotient}, $\sigma_{I'}$ is $(\nu + 5)$-admissible, and $\dim \bar V = m - 1 \ge (\nu + 5) + 6(k - 1) - 7$. By the induction hypothesis for $k - 1$, $\ev(\bar x'; \sigma_{I'})$ equals on $\cF_{k-1}(\bar V, |I'|)$ a sum of evaluations in each of which at most $k - 1$ forms detect the point. \Cref{lem:quotient-step} turns this into an expansion of $\delta(x', y'; \sigma)$ on $\cF_k(V, N)$ in which at most $k$ forms detect the point in each evaluation.
\end{proof}

\begin{corollary}\label{cor:finer-identity}\leanref{cor:finer-identity}
Let $h \ge 2$ and $D \ge 1$, put $\nu_0 = 2\lceil \log(36D/5) \rceil$, and let $m \ge \nu_0 + 6h - 13$. Then for every vector space $V$ of dimension $m$ over $\F_2$, every $e \in V$ and every $\phi \in V^*$ with $\phi(e) = 1$, there is an interpolation identity for $(h, D)$ on $(V, e, \phi)$. For $m = \nu_0 + 6h - 13$ we have $m - 1 < 6h - 6 + 2\log D$.
\end{corollary}

\begin{proof}
Choose a flag on $V^*$ with $E_1 = \{0, \phi\}$. The tuple $\rho = (\phi, \dots, \phi)$ with $D$ slots has $\chi_0(\rho) = D \le \frac{5}{36} \cdot 2^{\nu_0/2} = \Xi(\nu_0)$ and $\chi_j(\rho) = 0$ for $j \ge 1$, so it is $\nu_0$-admissible. \Cref{lem:finer-interp} with $k = h - 1$ and $x = e$ applies, since $m \ge \nu_0 + 6(h-1) - 7$. It writes $\ev(e; \phi, \dots, \phi)$ on $\cF_{h-1}(V, D)$ as a sum of evaluations in each of which at most $h - 1$ forms detect the point, which is an interpolation identity for $(h, D)$ on $(V, e, \phi)$. Finally, $\nu_0 < 2\log(36D/5) + 2 < 2\log D + 7.7$, so $m - 1 = \nu_0 + 6h - 14 < 6h - 6 + 2\log D$.
\end{proof}

\subsubsection{Assembling the parts}\label{sec:finer-proof}

\begin{proof}[Proof of \Cref{thm:row-poly-finer}]
For $h = 1$, the product $Z_1 \cdots Z_D$ is a row polynomial of gap one with degree and entry degree $D$. Let $h \ge 2$, put $\nu_0 = 2\lceil \log(36D/5) \rceil$, $m = \nu_0 + 6h - 13$ and $\ell = \lceil \Lambda h \rceil + h - 1$, and let $\phi$ be a linear form on $\F_{2^m}$ with $\phi(1) = 1$. By \Cref{cor:finer-identity} there is an interpolation identity for $(h, D)$ on $(\F_{2^m}, 1, \phi)$, and by \Cref{lem:id-to-table} there is a word family of gap $h$ with words in $\{0, 2^0, \dots, 2^{m-1}\}^D$. By \Cref{lem:small-rows}, for every $1 \le D' \le \min\{h - 1, D\}$ there is a row polynomial of gap~$h$ in $D'$ variables with degree at most $2^\ell - 1$ and entry degree at most $\ell$. \Cref{prop:table-to-row} combines them into a row polynomial $P$ of gap~$h$ in $D$ variables with entry degree at most $D + \ell < D + (\Lambda+1)h < D + 8h$ and $\deg P \le 2^\ell D\, 2^{m-1}$. By \Cref{lem:small-rows,cor:finer-identity},
\[
  \log \deg P \le \ell + \log D + (m - 1) < (\Lambda + 1)h + \log D + 6h - 6 + 2\log D < (7 + \Lambda)h + 3\log D . \qedhere
\]
\end{proof}

\begin{remark}[Where the coefficients come from]
The coefficient $7 + \Lambda$ of $h$ is the sum of $\Lambda + 1$, the number of copies per unit of $h$ that the procedure of \Cref{lem:adaptive-tree} reads, and $6$, the growth of the field dimension per unit of degree in \Cref{lem:finer-interp}: five levels of the flag for a round of splits (\Cref{lem:finer-tree}) and one dimension for the quotient. The term $3\log D$ is the same as in \Cref{thm:row-poly}: one $\log D$ comes from the $D$ rows of a word in \Cref{prop:table-to-row}, and $2\log D$ from the starting level $\nu_0$.
\end{remark}

\begin{proof}[Proof of \Cref{thm:main-sharp}]
Let $A = 7 + \Lambda$. The function $\psi$ defined after~\eqref{eq:finer-c} increases on $(2, \infty)$, and $\psi(4.403497) < 0 < \psi(4.403498)$, so $4.403497 < \Lambda < 4.403498$; in particular, $A \ge 10$. By \Cref{thm:row-poly-finer}, row polynomials of slope~$A$ with constant~$0$ exist. So \Cref{prop:general-schedule} applies with $c_0 = 0$. The proof of \Cref{thm:main}, with the design of \Cref{prop:general-schedule} in place of that of \Cref{thm:main-design}, gives a two-server scheme as in \Cref{thm:main} in which $\log C$ is at most one more than the bound of \Cref{prop:general-schedule}; so $\log C \le \frac{\gamma_A}{2}(\log\log n)^2 + O(\log\log n \cdot \log\log\log n)$. Finally,
\[
  \frac{\gamma_A}{2} = \frac{1}{2\log\bigl((7 + \Lambda)/(6 + \Lambda)\bigr)} ,
\]
and since $\gamma_A = 1/\log(A/(A-1))$ increases with $A$, evaluating it at $A = 11.403497$ and $A = 11.403498$ gives $3.776213 < \gamma_A/2 < 3.776215$. In particular, $\gamma_A/2 < 3.777$.
\end{proof}

\providecommand{\bmu}{\bm{\mu}}
\providecommand{\bc}{\mathbf{c}}
\providecommand{\br}{\mathbf{r}}

\section{More servers}\label{sec:multiserver}

In this section, we show that more than two servers give much lower communication. Both constructions view the database as a polynomial on the Boolean cube and lower its degree level by level. At each level, a server receives a table that may be shifted by the monomials of the target, and it applies a design, or a one-sided step, to the polynomial it holds. The result is a polynomial of lower degree, which further servers retrieve in the same way.

\Cref{sec:ms-setup} fixes the notation that both constructions use. \Cref{sec:answer-recursion} then uses the designs of \Cref{sec:main}. Each level doubles the number of servers and divides the degree by a constant, and with $s \le \log n$ servers the communication is $2^{O((\log\log n)^2/\log s)}$ (\Cref{cor:s-servers-all}). \Cref{sec:one-sided} replaces designs by one-sided steps, in which only one of the two servers of a level keeps a polynomial. The servers then form a path, and $O(\log\log n)$ servers reach communication $O(\log^2 n\,(\log\log n)^2)$ (\Cref{thm:loglog-servers}).

\subsection{Setup}\label{sec:ms-setup}

\paragraph{The database as a polynomial.}
Throughout this section, $w \ge 1$ is an integer with $n \le 2^w$. We identify $[n]$ with a subset of $\{0,1\}^w$, so that a target is a vector $i \in \{0,1\}^w$, and we extend $\DB$ by zeros to $\{0,1\}^w$. By \Cref{lem:boolean-cube}, there is a unique multilinear polynomial
\[
  g_\DB(\bx) = \sum_{\bs \subseteq [w]} c_\bs \bx^\bs, \qquad \bx^\bs = \prod_{p \in \bs} x_p,
\]
with $g_\DB(i) = \DB_i$ for every $i \in \{0,1\}^w$, and its coefficients $c_\bs = \sum_{\bs' \subseteq \bs} \DB_{\mathbf{1}_{\bs'}}$ are $\F_2$-linear in $\DB$. The \emph{degree} of a function on $\{0,1\}^w$ is the degree of its multilinear polynomial.

\paragraph{Tables.}
For an integer $k \ge 1$, let $\cP_k = \{\bu \subseteq [w] : |\bu| \le k\}$, the empty set included, so that $|\cP_k| = \sum_{l=0}^{k} \binom{w}{l} \le (w+1)^k$. A \emph{table} is a vector $Y \in \F_2^{\cP_k}$. For $\bx \in \{0,1\}^w$, the \emph{monomial table} $\bmu(\bx) \in \F_2^{\cP_k}$ has entries $\bmu(\bx)_\bu = \bx^\bu$. It plays the role of the shift $\bd(\bl)$ of \Cref{def:design}: a server that receives $Y + \bmu(i)$ for a uniform table $Y$ learns nothing about the target $i$.

\paragraph{Placing a monomial on a design.}
To apply a design on $[w']$, for an integer $w' \ge 1$, to a monomial $\bx^\bs$ with $|\bs| \le w'$, we place the variables of $\bx^\bs$ on some of the $w'$ positions and set the other positions to $1$, as if the record agreed with the target there. For every set $\bs \subseteq [w]$ with $|\bs| \le w'$, we fix an injection $\varphi_\bs \colon \bs \to [w']$, and for $\bu \subseteq [w']$ we write $\varphi_\bs^{-1}(\bu) = \{p \in \bs : \varphi_\bs(p) \in \bu\}$, a set of at most $|\bu|$ positions. For $\bx \in \{0,1\}^w$ and a table $Y \in \F_2^{\cP_k}$, let $\bl_\bs(\bx) \in \{0,1\}^{w'}$ be the vector whose coordinate at $\varphi_\bs(p)$ is $x_p$ for each $p \in \bs$ and whose other coordinates are $1$, and let $\by_\bs(Y)$ have the entry $Y_{\varphi_\bs^{-1}(\bu)}$ at $\bu \subseteq [w']$ if $|\bu| \le k$, and $0$ otherwise.

\begin{lemma}\label{lem:placing}\leanref{lem:placing}
Let $\bs \subseteq [w]$ with $|\bs| \le w'$, let $\bx \in \{0,1\}^w$, and let $Y \in \F_2^{\cP_k}$ be a table.
\begin{enumerate}[leftmargin=2em]
  \item For every $\ba \subseteq [w']$, $\bl_\bs(\bx)^\ba = \bx^{\varphi_\bs^{-1}(\ba)}$, a monomial of degree at most $|\ba|$ in $\bx$. In particular, $\bl_\bs(\bx)^{[w']} = \bx^\bs$.
  \item The entries $\by_\bs(Y + \bmu(\bx))$ and $\by_\bs(Y) + \bd(\bl_\bs(\bx))$ agree at every set of at most $k$ positions.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), the coordinates of $\bl_\bs(\bx)$ outside $\varphi_\bs(\bs)$ are $1$, so $\bl_\bs(\bx)^\ba$ is the product of the variables $x_p$ over the positions $p \in \bs$ with $\varphi_\bs(p) \in \ba$, that is, over $\varphi_\bs^{-1}(\ba)$. For $\ba = [w']$ this set is $\bs$. For~(2), let $|\bu| \le k$. Then $\varphi_\bs^{-1}(\bu) \in \cP_k$, and
\[
  \by_\bs\bigl(Y + \bmu(\bx)\bigr)_\bu = Y_{\varphi_\bs^{-1}(\bu)} + \bx^{\varphi_\bs^{-1}(\bu)} = \by_\bs(Y)_\bu + \bl_\bs(\bx)^\bu
\]
by~(1), and $\bl_\bs(\bx)^\bu = \bd(\bl_\bs(\bx))_\bu$.
\end{proof}

\subsection{Answer recursion}\label{sec:answer-recursion}

Let $F$ be a design and $Y$ a table. For each monomial $\bx^\bs$ of the database polynomial, a server that holds $Y$ can evaluate $F$ at the placed entries $\by_\bs(Y)$; as a function of the placed agreement vector $\bl_\bs(\bx)$, the result has degree at most the answer cap of $F$. Summed over the monomials, this gives a polynomial $g_Y$ of low degree, and since $F$ is a design, $g_Y$ and $g_{Y + \bmu(i)}$ add up to the database polynomial at the target (\Cref{lem:one-step-deg}). The two servers that hold $Y$ and $Y + \bmu(i)$ then act as databases for two further servers each (\Cref{prop:binary-recursion}). \Cref{lem:Eh-designs,lem:chain-x0} build designs whose answer caps decrease fast enough, and \Cref{thm:s-servers} combines the two parts.

\begin{lemma}[One level of answer recursion]\label{lem:one-step-deg}\leanref{lem:one-step-deg}
Let $k \ge 1$ and $T \ge 0$ be integers, and let $F$ be a design on $[w']$ with query cap $k$ and answer cap $T$. For a multilinear polynomial $g(\bx) = \sum_{|\bs| \le w'} c_\bs \bx^\bs$ on $\{0,1\}^w$ of degree at most $w'$ and a table $Y \in \F_2^{\cP_k}$, let
\[
  g_Y(\bx) = \sum_{|\bs| \le w'} c_\bs\, F\bigl(\bl_\bs(\bx), \by_\bs(Y)\bigr).
\]
\begin{enumerate}[leftmargin=2em]
  \item $g_Y$ has degree at most $T$, and for fixed $Y$ its coefficients are $\F_2$-linear functions of the coefficients of $g$.
  \item For every table $Y$ and every $\bx \in \{0,1\}^w$,
  \begin{equation}\label{eq:one-step-deg}
    g_Y(\bx) + g_{Y + \bmu(\bx)}(\bx) = g(\bx).
  \end{equation}
\end{enumerate}
Consequently, every polynomial obtained from $g_\DB$ by repeating the map $g \mapsto g_Y$, with fixed tables and designs, has coefficients that are $\F_2$-linear in $\DB$.
\end{lemma}

\begin{proof}
Write $F = \sum_\ba \bl^\ba f_\ba(\by)$. By \Cref{lem:placing}(1),
\[
  F\bigl(\bl_\bs(\bx), \by_\bs(Y)\bigr) = \sum_{\ba} \bx^{\varphi_\bs^{-1}(\ba)}\, f_\ba\bigl(\by_\bs(Y)\bigr).
\]
Each value $f_\ba(\by_\bs(Y)) \in \F_2$ depends only on $Y$, and each monomial $\bx^{\varphi_\bs^{-1}(\ba)}$ has degree at most $|\ba| \le T$. Multiplying by $c_\bs$ and summing over $\bs$ proves~(1).

For~(2), fix $\bs$ and write $\bl = \bl_\bs(\bx)$. By \Cref{lem:placing}(2), the entries $\by_\bs(Y + \bmu(\bx))$ and $\by_\bs(Y) + \bd(\bl)$ agree at every set of at most $k$ positions, hence at every query set of $F$. Since $F$ depends only on the entries at its query sets,
\[
  F\bigl(\bl, \by_\bs(Y)\bigr) + F\bigl(\bl, \by_\bs(Y + \bmu(\bx))\bigr)
  = (\Delta F)\bigl(\bl, \by_\bs(Y)\bigr)
  = \bl^{[w']} = \bx^\bs,
\]
where the last two steps use that $F$ is a design and \Cref{lem:placing}(1). Multiplying by $c_\bs$ and summing over $\bs$ gives~\eqref{eq:one-step-deg}. The last claim follows from~(1) by induction on the number of steps, since the coefficients of $g_\DB$ are $\F_2$-linear in $\DB$.
\end{proof}

\begin{proposition}[Answer recursion]\label{prop:binary-recursion}\leanref{prop:binary-recursion}
Let $w, k, R \ge 1$ be integers, and let $w = T_0, T_1, \dots, T_R = 0$ be nonnegative integers. Suppose that for each $\ell \in [R]$ there is a design $F_\ell$ on at least $T_{\ell-1}$ positions with query cap $k$ and answer cap $T_\ell$. Then for every $n \le 2^w$ there is a correct, private and linear PIR scheme for $n$ records with $2^R$ servers, indexed by $\bb \in \{0,1\}^R$, in which the client outputs the sum of the answers. On a target $i$, server $\bb = (b_1, \dots, b_R)$ receives $(Y_\ell + b_\ell \bmu(i))_{\ell \in [R]}$ for independent uniform tables $Y_1, \dots, Y_R \in \F_2^{\cP_k}$, so its query is uniformly distributed on $(\F_2^{\cP_k})^R$, and all servers use the same answer algorithm. Each server receives $R|\cP_k| \le R(w+1)^k$ bits and returns one bit.
\end{proposition}

\begin{proof}
Let $w'_\ell \ge T_{\ell-1}$ be the number of positions of $F_\ell$. For tables $Y_1, \dots, Y_\ell \in \F_2^{\cP_k}$, let $g_\DB[\,] = g_\DB$ and $g_\DB[Y_1, \dots, Y_\ell] = (g_\DB[Y_1, \dots, Y_{\ell-1}])_{Y_\ell}$, where $g \mapsto g_{Y_\ell}$ is the map of \Cref{lem:one-step-deg} for $F_\ell$. By induction on $\ell$, the polynomial $g_\DB[Y_1, \dots, Y_\ell]$ has degree at most $T_\ell \le w'_{\ell+1}$, so the next step is defined. In particular, $g_\DB[Y_1, \dots, Y_R]$ has degree at most $T_R = 0$: it is a constant in $\F_2$.

\textbf{Query.} On a target $i \in \{0,1\}^w$, the client draws independent uniform tables $Y_1, \dots, Y_R \in \F_2^{\cP_k}$ and sends server $\bb = (b_1, \dots, b_R)$ the tuple $\qu_\bb = (Y_\ell + b_\ell \bmu(i))_{\ell \in [R]}$.

\textbf{Answer.} On a query $(Y'_1, \dots, Y'_R)$, a server returns the constant $g_\DB[Y'_1, \dots, Y'_R] \in \F_2$.

\textbf{Reconstruction.} The client outputs the sum of the $2^R$ answers.

Privacy is immediate: for every server $\bb$ and every target $i$, the map $(Y_\ell)_{\ell} \mapsto \qu_\bb$ is a translation of $(\F_2^{\cP_k})^R$, so $\qu_\bb$ is uniform. We now show correctness. We claim that for every $0 \le \ell \le R$,
\[
  \sum_{\bb \in \{0,1\}^\ell} g_\DB\bigl[Y_1 + b_1\bmu(i), \dots, Y_\ell + b_\ell\bmu(i)\bigr](i) = \DB_i.
\]
For $\ell = 0$ this is $g_\DB(i) = \DB_i$. For $\ell \ge 1$, group the vectors $\bb \in \{0,1\}^\ell$ by $(b_1, \dots, b_{\ell-1})$, and for a group let $g' = g_\DB[Y_1 + b_1\bmu(i), \dots, Y_{\ell-1} + b_{\ell-1}\bmu(i)]$. By~\eqref{eq:one-step-deg}, the two summands of the group add up to $g'_{Y_\ell}(i) + g'_{Y_\ell + \bmu(i)}(i) = g'(i)$, so the sum equals the sum for $\ell - 1$. This proves the claim. For $\ell = R$ the summands are the answers of the servers, so the client outputs $\DB_i$.

Each server receives $R$ tables of $|\cP_k|$ bits and returns one bit, which is $\F_2$-linear in $\DB$ by \Cref{lem:one-step-deg}.
\end{proof}

To build designs whose answer caps decrease fast, we start from lifted seed designs (\Cref{cor:lifted-seed}) and apply many passes (\Cref{lem:pass}). With the row polynomials of \Cref{thm:row-poly}, a pass can multiply the answer cap by about $23/24$, and it increases the query cap by at most one.

\begin{lemma}\label{lem:Eh-designs}\leanref{lem:Eh-designs}
Let $c \ge 4$ and $x \ge 4$ be integers. There is a design on $2^x - 1$ positions with query cap $17c - 36$ and an answer cap $T$ with
\begin{equation}\label{eq:Eh-bound}
  T + 1 \le 3x + 25 + 2^{x - c - 1}.
\end{equation}
\end{lemma}

\begin{proof}
Let $\nu = 17(c - 3)$. By \Cref{cor:lifted-seed}, the $(x-4)$-fold lift of the seed design $y_{[15]}$ is a design on $16 \cdot 2^{x-4} - 1 = 2^x - 1$ positions with query cap $15$, answer cap $T'_0 = 2^{x-4} - 1$ and table degree $d'_0 = 2^{x-4}$. For $i = 1, \dots, \nu$, define
\[
  T'_i = \min\Bigl\{ T'_{i-1},\ \Bigl\lceil \frac{23\,T'_{i-1} + 3x + 1}{24} \Bigr\rceil \Bigr\},
  \qquad d'_i = d'_{i-1} + 8(T'_{i-1} - T'_i).
\]
Then $0 \le T'_i \le T'_{i-1}$ and $d'_i = d'_0 + 8(T'_0 - T'_i) < 9 \cdot 2^{x-4} < 2^x$. We claim that for $i = 0, \dots, \nu$ there is a design on $2^x - 1$ positions with query cap $15 + i$, answer cap $T'_i$ and table degree at most $d'_i$. For $i = 0$ this is the lifted seed design. For $i \ge 1$, either $T'_i = T'_{i-1}$, and we keep the design for $i - 1$, or $T'_i < T'_{i-1}$ and $24T'_i \ge 23T'_{i-1} + 3x + 1$. In the second case, $\log d'_{i-1} < x$ gives
\[
  24\,(T'_{i-1} - T'_i) + 3\log d'_{i-1} \le (T'_{i-1} - 3x - 1) + 3\log d'_{i-1} < T'_{i-1},
\]
so \Cref{lem:pass}, for row polynomials of slope~$24$ with constant~$0$ (\Cref{thm:row-poly}), gives a pass from answer cap $T'_{i-1}$ to $T'_i$. It increases the query cap by at most one and the table degree to at most $d'_{i-1} + 8(T'_{i-1} - T'_i) = d'_i$. This proves the claim.

It remains to bound $T'_\nu$. Put $\theta = 3x + 24$. Rounding up a multiple of $1/24$ adds at most $23/24$, so $T'_i \le (23T'_{i-1} + \theta)/24$, that is, $T'_i - \theta \le \frac{23}{24}(T'_{i-1} - \theta)$. Hence
\[
  T'_\nu \le \theta + \Bigl(\frac{23}{24}\Bigr)^{\nu} \max\{T'_0 - \theta, 0\} \le \theta + \Bigl(\frac{23}{24}\Bigr)^{\nu} 2^{x-4}.
\]
A direct calculation gives $(23/24)^{17} < 1/2$, so $(23/24)^\nu < 2^{-(c-3)}$. Therefore $T'_\nu + 1 < 3x + 25 + 2^{x - c - 1}$, and the design for $l = \nu$ has query cap $15 + \nu = 17c - 36$.
\end{proof}

The next lemma chains these designs. A design of \Cref{lem:Eh-designs} lowers the logarithm of the degree by $c$ as long as the term $2^{x-c-1}$ dominates; at the end, a few seed designs and lifted seed designs reach degree $0$.

\begin{lemma}\label{lem:chain-x0}\leanref{lem:chain-x0}
Let $c \ge 4$ and $x_0 \ge 1$ be integers, and let $k = 17c - 36$. There are an integer $R$ with $1 \le R \le x_0/c + 4$, integers $x_0 > x_1 > \dots > x_R = 0$, and for each $\ell \in [R]$ a design $F_\ell$ on at least $2^{x_{\ell-1}} - 1$ positions with query cap $k$ and answer cap $2^{x_\ell} - 1$.
\end{lemma}

\begin{proof}
Let $\eta = \lceil \log c \rceil$, $X = c + 8 + \eta$ and $e = \lfloor \log(k+1) \rfloor$, so that $c \le 2^\eta < 2c$, $\eta \le c$ and $2^e - 1 \le k$. For every integer $x \ge 1$, we define an integer $0 \le x' < x$ and a design on at least $2^x - 1$ positions with query cap at most $k$ and answer cap $2^{x'} - 1$.

The main case is $x \ge X$, where the term $2^{x-c-1}$ dominates in~\eqref{eq:Eh-bound}. There we take the design of \Cref{lem:Eh-designs} and put $x' = x - c$. At $x = X$, $2^{x-c-1} = 2^{7+\eta} \ge 128c > 6c + 49 \ge 3X + 25$, since $2^\eta \ge c \ge \eta$. When $x$ grows by $1$, the left side doubles and the right side grows by $3$. So $2^{x-c-1} \ge 3x + 25$ for all $x \ge X$, and~\eqref{eq:Eh-bound} gives $T + 1 \le 2^{x-c}$.

The remaining cases finish the chain. If $8 + \eta < x < X$, the design of \Cref{lem:Eh-designs} has $T + 1 \le 2^{8+\eta}$, by~\eqref{eq:Eh-bound}, since for $x < X$ both $2^{x-c-1}$ and $3x + 25$ are less than $2^{7+\eta}$, and we put $x' = 8 + \eta$. If $x \le 8 + \eta$, we take the seed design $y_{[2^e-1]}$ (\Cref{lem:seed-design}) and put $x' = 0$ when $x \le e$; otherwise we take its $(x-e)$-fold lift (\Cref{cor:lifted-seed}), on $2^x - 1$ positions with answer cap $2^{x-e} - 1$, and put $x' = x - e$.

Starting from $x_0$, the map $x \mapsto x'$ reaches $0$; let $R$ be the number of steps. The steps from $x \ge X$ lower $x$ by $c$, so if $x_0 \ge X$ there are at most $(x_0 - X)/c + 1$ of them. At most one step starts strictly between $8 + \eta$ and $X$, since it leads to $8 + \eta$. Since $k + 1 \ge 8c > 2^{\eta+2}$, we have $e \ge \eta + 2$ and $3e \ge 8 + \eta$, so at most three steps start from $x \le 8 + \eta$. As $X > c$, this gives $R \le x_0/c + 4$.
\end{proof}

\begin{theorem}[More servers, less communication]\label{thm:s-servers}\leanref{thm:s-servers}
Let $n \ge 2$, let $c \ge 4$ be an integer, and let $x_0 \ge 1$ be the least integer with $2^{x_0} - 1 \ge \log n$, so that $\log\log n < x_0 \le \log\log n + 2$. There are an integer $R$ with $1 \le R \le x_0/c + 4$ and a correct, private and linear PIR scheme for $n$ records with $2^R$ servers, in which the client outputs the sum of the answers, and every server receives at most $R \cdot 2^{(17c - 36)x_0}$ bits and returns one bit. In particular, for all sufficiently large $n$, there are $O((\log n)^{1/c})$ servers, and the communication is $O_c((\log n)^{17c - 36 + 1/c}\log\log n)$.
\end{theorem}

\begin{proof}
As $2^{x_0} > \log n$, we have $x_0 > \log\log n$. The minimality of $x_0$ gives $2^{x_0} \le 4\log n$, that is, $x_0 \le \log\log n + 2$: this is clear for $x_0 = 1$, as $\log n \ge 1$, and for $x_0 \ge 2$ it follows from $2^{x_0 - 1} - 1 < \log n$. Take $R$, $x_1, \dots, x_R$ and $F_1, \dots, F_R$ from \Cref{lem:chain-x0}, and apply \Cref{prop:binary-recursion} with $w = 2^{x_0} - 1$, $k = 17c - 36$ and $T_\ell = 2^{x_\ell} - 1$; here $n \le 2^w$ because $w \ge \log n$. Every server receives $R|\cP_k| \le R(w+1)^k = R \cdot 2^{kx_0}$ bits, there are $2^R \le 2^{4 + x_0/c} \le 16(4\log n)^{1/c}$ servers, and the communication is at most $2^R(R \cdot 2^{kx_0} + 1)$ with $R = O(\log\log n)$ and $2^{kx_0} \le (4\log n)^k$, which gives the last claim.
\end{proof}

\begin{corollary}[Communication for a given number of servers]\label{cor:s-servers-tradeoff}\leanref{cor:s-servers-tradeoff}
Let $n \ge 2$, and let $x_0$ be as in \Cref{thm:s-servers}. For every integer $R_0$ with $8 \le R_0 \le x_0$, there is a correct, private and linear PIR scheme for $n$ records with at most $2^{R_0}$ servers whose communication $C$ satisfies
\[
  \log C \le 70\,\frac{x_0^2}{R_0}.
\]
For all sufficiently large $n$ and all such $R_0$, this gives $\log C = O((\log\log n)^2/R_0)$, where the constant in $O(\cdot)$ is absolute; in particular, it does not depend on $R_0$.
\end{corollary}

\begin{proof}
Let $c = \max\{4, \lceil x_0/(R_0 - 4) \rceil\}$ and $k = 17c - 36$. Then $x_0/c \le R_0 - 4$, so the scheme of \Cref{thm:s-servers} has $2^R$ servers with $R \le R_0$. As $R_0 - 4 \ge R_0/2$ and $x_0/R_0 \ge 1$, we have $\lceil x_0/(R_0 - 4) \rceil \le 2x_0/R_0 + 1 \le 3x_0/R_0$ and $4 \le 4x_0/R_0$, so $c \le 4x_0/R_0$. The communication is
\[
  C = 2^R\bigl(R|\cP_k| + 1\bigr) \le 2^{R_0} \cdot 2R_0 \cdot 2^{17cx_0},
\]
and $\log(2R_0) \le R_0 \le x_0^2/R_0$. Hence
\[
  \log C \le 2R_0 + 17cx_0 \le 2\,\frac{x_0^2}{R_0} + 68\,\frac{x_0^2}{R_0} = 70\,\frac{x_0^2}{R_0}.
\]
The last claim follows from $x_0 \le \log\log n + 2$ (\Cref{thm:s-servers}), as $(\log\log n + 2)^2 \le 4(\log\log n)^2$ for $n \ge 16$.
\end{proof}

The recursion helps only for many servers; for few servers, the two-server scheme of \Cref{thm:main} is better. Together they give a bound for every number of servers.

\begin{corollary}[Any number of servers]\label{cor:s-servers-all}\leanref{cor:s-servers-all}
For all sufficiently large $n$ and every integer $s \ge 2$, there is a correct, private and linear $s$-server PIR scheme for $n$ records with communication $2^{O((\log\log n)^2/\log\min\{s,\, \log n\})}$, where the constant in $O(\cdot)$ is absolute; in particular, it does not depend on $s$.
\end{corollary}

\begin{proof}
Let $x_0$ be as in \Cref{thm:s-servers}, so that $\log\log n < x_0 \le \log\log n + 2$, and let $R_0 = \min\{\lfloor \log s \rfloor, x_0\}$. Servers that the scheme does not use receive and return nothing.

If $R_0 \ge 8$, we use the scheme of \Cref{cor:s-servers-tradeoff}, which has at most $2^{R_0} \le s$ servers. Since $\lfloor \log s \rfloor \ge \frac12 \log s$ and $x_0 > \log\log n$, we have $R_0 \ge \frac12\log\min\{s, \log n\}$, so $\log C \le 70\,x_0^2/R_0 \le 140\,x_0^2/\log\min\{s, \log n\}$. As $x_0 \le \log\log n + 2$, this is $O((\log\log n)^2/\log\min\{s, \log n\})$ with an absolute constant.

If $R_0 \le 7$, then $s < 256$ or $\log n \le 2^{x_0} - 1 < 128$. Either way $1 \le \log\min\{s, \log n\} \le 8$, and the two-server scheme of \Cref{thm:main}, whose communication is $2^{O((\log\log n)^2)}$, has the required communication.
\end{proof}

\subsection{One-sided steps}\label{sec:one-sided}

In \Cref{prop:binary-recursion}, both servers of a level hold a polynomial of positive degree, so the number of servers doubles at every level. We now treat the two servers of a level differently. The server that holds the shifted table computes a single bit from the entries at sets of at most two positions; only the server that holds the unshifted table keeps a polynomial, of degree about $7/8$ of the previous one (\Cref{prop:onesided-78}). The servers then form a path rather than a tree. \Cref{lem:even-centre-code,lem:centre-shift} construct the step of \Cref{prop:onesided-78}; \Cref{lem:onesided-level,lem:onesided-chain} apply such steps to the database polynomial, and \Cref{thm:loglog-servers} gives the scheme.

For an integer $w' \ge 1$, let $\cQ_{w'} = \{\bu \subseteq [w'] : 1 \le |\bu| \le 2\}$. In this subsection, entries are indexed by $\cQ_{w'}$: a \emph{quadratic table} on $[w']$ is a vector $\by \in \F_2^{\cQ_{w'}}$, and for $\bl \in \{0,1\}^{w'}$ the shift $\bd(\bl) \in \F_2^{\cQ_{w'}}$ has entries $\bd(\bl)_\bu = \bl^\bu$, as in \Cref{def:design}.

\begin{definition}[One-sided step]\label{def:onesided}\leanref{def:onesided}
Let $w' \ge 1$ and $T \ge 0$ be integers. A \emph{one-sided step} on $[w']$ with \emph{answer cap} $T$ is a function $f \colon \F_2^{\cQ_{w'}} \to \F_2$ such that for every quadratic table $\by$, the function $\bl \mapsto f(\by + \bd(\bl)) + \bl^{[w']}$ on $\{0,1\}^{w'}$ has degree at most $T$.
\end{definition}

\begin{remark}[One-sided steps and designs]\label{rem:onesided-pair}
If $f$ is a one-sided step on $[w']$ with answer cap $T$, then the functions $F_0(\bl, \by) = f(\by + \bd(\bl)) + \bl^{[w']}$ and $F_1(\bl, \by) = f(\by)$ satisfy
\[
  F_0(\bl, \by) + F_1\bigl(\bl, \by + \bd(\bl)\bigr) = \bl^{[w']},
\]
and their degrees in $\bl$ are at most $T$ and $0$. A design is the case $F_0 = F_1$ of this identity. A one-sided step is thus an asymmetric design: the server that holds the shifted table needs no answer sets, and only the other server keeps a polynomial in $\bl$.
\end{remark}

\begin{lemma}[Elementary one-sided steps]\label{lem:elementary-onesided}\leanref{lem:elementary-onesided}
\leavevmode
\begin{enumerate}[leftmargin=2em]
  \item For every $w' \ge 1$, $f(\by) = \prod_{p \in [w']} y_{\{p\}}$ is a one-sided step on $[w']$ with answer cap $w' - 1$.
  \item For $w' \in \{1, 2\}$, $f(\by) = y_{[w']}$ is a one-sided step on $[w']$ with answer cap $0$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), expanding the product gives
\[
  f\bigl(\by + \bd(\bl)\bigr) = \prod_{p \in [w']}\bigl(y_{\{p\}} + \lambda_p\bigr) = \bl^{[w']} + \sum_{\emptyset \ne \br \subseteq [w']} \bl^{[w'] \setminus \br} \prod_{p \in \br} y_{\{p\}},
\]
and every term of the sum has degree at most $w' - 1$ in $\bl$. For~(2), $[w'] \in \cQ_{w'}$, so $f(\by + \bd(\bl)) + \bl^{[w']} = y_{[w']}$, which does not depend on $\bl$.
\end{proof}

\paragraph{Centre sets.}
To lower the degree by a constant fraction in one step, we fix integers $h \ge 1$ and $w' \ge 8h$, and we single out the position $1 \in [w']$. A \emph{centre set} is a set $\bc \subseteq [w']$ with $1 \in \bc$ and $|\bc| \le h$. Its complement $[w'] \setminus \bc$ has at least $w' - h \ge 7h$ positions. Let $\mathbf{B}_* \in \F_2^{([w'] \setminus \bc) \times \bc}$ be the matrix all of whose rows are $\mathbf{e}_1^\top$, where $\mathbf{e}_1 \in \F_2^{\bc}$ is the unit vector at the position $1$. The step of \Cref{prop:onesided-78} links each position $q \in [w'] \setminus \bc$ to the positions $p \in \bc$ through the entries $y_{\{q,p\}}$, combined by the rows of matrices close to $\mathbf{B}_*$, which we choose first. For $\bv \ne 0$, the matrices $\mathbf{B}(\bv)$ of \Cref{lem:even-centre-code} map every nonzero vector to one of weight at least $h$. In \Cref{lem:centre-shift} this forces $\bl_\bc = \mathbf{1}$ in every term of high degree.

\begin{lemma}\label{lem:even-centre-code}\leanref{lem:even-centre-code}
Let $\bc$ be a centre set. There are matrices $\mathbf{A}_1, \dots, \mathbf{A}_h \in \F_2^{([w'] \setminus \bc) \times \bc}$, each of whose rows has even weight, such that for every nonzero $\bv \in \F_2^h$ the matrix $\mathbf{B}(\bv) = \mathbf{B}_* + \sum_{l=1}^h v_l \mathbf{A}_l$ satisfies
\[
  \wt\bigl(\mathbf{B}(\bv)\bx\bigr) \ge h \qquad \text{for every nonzero } \bx \in \F_2^{\bc}.
\]
\end{lemma}

\begin{proof}
Every row of $\mathbf{B}(\bv)$ has odd weight, so $\mathbf{B}(\bv)\mathbf{1} = \mathbf{1} \in \F_2^{[w'] \setminus \bc}$, which has weight $w' - |\bc| \ge h$. If $|\bc| = 1$, then $\mathbf{1}$ is the only nonzero vector of $\F_2^{\bc}$, and $\mathbf{A}_l = 0$ will do. So let $|\bc| \ge 2$ and $N = w' - |\bc| \ge 7h$. We choose all rows of $\mathbf{A}_1, \dots, \mathbf{A}_h$ independently and uniformly among the vectors of even weight in $\F_2^{\bc}$, and show that the matrices have the property with positive probability.

Fix $\bv \ne 0$. For each $q \in [w'] \setminus \bc$, row $q$ of $\sum_l v_l \mathbf{A}_l$ is a nonempty sum of independent uniform vectors of even weight, so it is uniform among the vectors of even weight, and the rows are independent. Hence the rows of $\mathbf{B}(\bv)$ are independent and uniform among the vectors of odd weight. Now fix $\bx \in \F_2^{\bc} \setminus \{0, \mathbf{1}\}$, and pick $p, p' \in \bc$ with $x_p = 1$ and $x_{p'} = 0$. Adding $\mathbf{e}_p + \mathbf{e}_{p'}$ is a bijection of the set of vectors of odd weight that changes the inner product with $\bx$, so each coordinate of $\mathbf{B}(\bv)\bx$ is a uniform bit, and $\mathbf{B}(\bv)\bx$ is uniform on $\F_2^{[w'] \setminus \bc}$. Therefore
\[
  \Pr\bigl[\wt(\mathbf{B}(\bv)\bx) < h\bigr] = 2^{-N}\sum_{j=0}^{h-1}\binom{N}{j} \le 2^{-N}\, 4^{h-1}\sum_{j=0}^{N}\binom{N}{j}4^{-j} = 4^{h-1}\Bigl(\frac{5}{8}\Bigr)^N.
\]
There are $(2^h - 1)(2^{|\bc|} - 2) < 4^h$ pairs $(\bv, \bx)$ with $\bv \ne 0$ and $\bx \notin \{0, \mathbf{1}\}$. By the union bound and $N \ge 7h$, the probability that some pair fails is at most $4^h \cdot 4^{h-1}(5/8)^{7h} = \frac14\bigl(16(5/8)^7\bigr)^h < 1$, since $16(5/8)^7 < 0.6$.
\end{proof}

For each centre set $\bc$, we fix matrices as in \Cref{lem:even-centre-code} and write $\mathbf{B}^{\bc}(\bv)$ for $\mathbf{B}(\bv)$. \Cref{lem:centre-shift} shows that, for the function $f_\bc$ defined next, $f_\bc(\by + \bd(\bl))$ is, up to terms of degree at most $w' - h$ in $\bl$, a sum over small sets $\br$ of $\bl^{[w'] \setminus \br} \prod_{q \in \br} y_{\{q,1\}}$. \Cref{prop:onesided-78} sums the $f_\bc$ over centre sets so that only $\br = \emptyset$ remains. For $\bv \in \F_2^h$ and $q \in [w'] \setminus \bc$, let $\psi^{\bc,\bv}_q$ be the linear form on quadratic tables
\[
  \psi^{\bc,\bv}_q(\by) = \sum_{p \in \bc} \mathbf{B}^{\bc}(\bv)_{qp}\, y_{\{q,p\}},
\]
and let
\begin{equation}\label{eq:fC-def}
  f_{\bc}(\by) = \sum_{\bv \in \F_2^h \setminus \{0\}}\ \prod_{q \in [w'] \setminus \bc} \psi^{\bc,\bv}_q(\by).
\end{equation}

\begin{lemma}\label{lem:centre-shift}\leanref{lem:centre-shift}
Let $\bc$ be a centre set. For every quadratic table $\by$ and every $\bl \in \{0,1\}^{w'}$,
\begin{equation}\label{eq:centre-shift}
  f_{\bc}\bigl(\by + \bd(\bl)\bigr) = \sum_{\br \subseteq [w'] \setminus \bc,\ |\br| < h} \bl^{[w'] \setminus \br} \prod_{q \in \br} y_{\{q,1\}} + \rho_{\bc}(\bl, \by),
\end{equation}
where for every fixed $\by$ the function $\bl \mapsto \rho_{\bc}(\bl, \by)$ has degree at most $w' - h$.
\end{lemma}

\begin{proof}
Fix $\bv \ne 0$, write $\mathbf{B} = \mathbf{B}^{\bc}(\bv)$ and $\psi_q = \psi^{\bc,\bv}_q$, and let $\bl_{\bc} \in \F_2^{\bc}$ be the restriction of $\bl$ to $\bc$. Since $\bd(\bl)_{\{q,p\}} = \lambda_q\lambda_p$, we have $\psi_q(\by + \bd(\bl)) = \psi_q(\by) + \lambda_q (\mathbf{B}\bl_{\bc})_q$. Expanding the product over $q \in [w'] \setminus \bc$ according to the set $\br$ of factors in which $\psi_q(\by)$ is chosen gives
\[
  \prod_{q \in [w'] \setminus \bc}\psi_q\bigl(\by + \bd(\bl)\bigr) = \sum_{\br \subseteq [w'] \setminus \bc} \Bigl(\prod_{q \in \br}\psi_q(\by)\Bigr)\pi_{\br}(\bl),
  \qquad \pi_{\br}(\bl) = \prod_{q \in [w'] \setminus (\bc \cup \br)}\lambda_q(\mathbf{B}\bl_{\bc})_q.
\]
The function $\pi_{\br}$ does not depend on $\lambda_q$ for $q \in \br$, so it has degree at most $w' - |\br|$. The summands with $|\br| \ge h$ therefore have degree at most $w' - h$ in $\bl$, and we put them into $\rho_{\bc}$.

Now let $|\br| < h$. We claim that $\pi_{\br}(\bl) = \bl^{[w'] \setminus \br}$. Indeed, $\pi_{\br}(\bl) = 1$ if and only if $\lambda_q = 1$ and $(\mathbf{B}\bl_{\bc})_q = 1$ for all $q \in [w'] \setminus (\bc \cup \br)$. As $\mathbf{B}\mathbf{1} = \mathbf{1}$, the second condition says that $\mathbf{B}(\bl_{\bc} + \mathbf{1})$ vanishes outside $\br$. Then its weight is at most $|\br| < h$, which forces $\bl_{\bc} = \mathbf{1}$ by \Cref{lem:even-centre-code}; conversely, $\bl_{\bc} = \mathbf{1}$ gives $\mathbf{B}\bl_{\bc} = \mathbf{1}$. So $\pi_{\br}(\bl) = 1$ exactly when $\lambda_p = 1$ for all $p \in [w'] \setminus \br$. This proves the claim; in particular, $\pi_\br$ does not depend on $\bv$.

Finally, let $|\br| < h$. Each entry of $\mathbf{B}^{\bc}(\bv)$ is an affine function of $\bv$, so $\prod_{q \in \br}\psi^{\bc,\bv}_q(\by)$ is a polynomial of degree at most $|\br| < h$ in $\bv \in \F_2^h$. By \Cref{lem:boolean-cube}(1), its sum over all $\bv \in \F_2^h$ is $0$, so its sum over $\bv \ne 0$ equals its value at $\bv = 0$. There $\mathbf{B}^{\bc}(0) = \mathbf{B}_*$ and $\psi^{\bc,0}_q(\by) = y_{\{q,1\}}$. Summing the expansion over $\bv \ne 0$ therefore gives~\eqref{eq:centre-shift}.
\end{proof}

\begin{proposition}[One-sided step removing one eighth of the degree]\label{prop:onesided-78}\leanref{prop:onesided-78}
Let $h \ge 1$ and $w' \ge 8h$ be integers. There is a one-sided step on $[w']$ with answer cap $w' - h$ that depends only on the entries $y_\bu$ with $|\bu| = 2$.
\end{proposition}

\begin{proof}
Each $f_\bc$ also yields the terms with $\br \ne \emptyset$ in~\eqref{eq:centre-shift}. We sum over nested pairs of centre sets so that these terms cancel modulo~$2$. Let $E = [w'] \setminus \{1\}$. For every $\bs' \subseteq E$ with $|\bs'| < h$, the set $\{1\} \cup \bs'$ is a centre set. Define
\[
  f(\by) = \sum_{\bs \subseteq E,\ |\bs| < h}\ \sum_{\bs' \subseteq \bs} f_{\{1\} \cup \bs'}(\by).
\]
By~\eqref{eq:fC-def}, $f$ depends only on entries $y_{\{q,p\}}$ with $q \ne p$. By \Cref{lem:centre-shift}, up to a function of degree at most $w' - h$ in $\bl$, $f(\by + \bd(\bl))$ equals
\[
  \sum_{\br \subseteq E,\ |\br| < h} \epsilon_{\br}\, \bl^{[w'] \setminus \br} \prod_{q \in \br} y_{\{q,1\}},
\]
where $\epsilon_{\br} \in \F_2$ is the parity of the number of pairs $(\bs, \bs')$ with $\bs' \subseteq \bs \subseteq E$, $|\bs| < h$ and $\br \subseteq [w'] \setminus (\{1\} \cup \bs')$, that is, $\br \cap \bs' = \emptyset$. For a fixed $\bs$, the number of sets $\bs' \subseteq \bs$ disjoint from $\br$ is $2^{|\bs \setminus \br|}$, which is odd if and only if $\bs \subseteq \br$. All $2^{|\br|}$ subsets of $\br$ have fewer than $h$ elements, so $\epsilon_{\br} = 2^{|\br|} \bmod 2$, which is $1$ for $\br = \emptyset$ and $0$ otherwise. Hence $f(\by + \bd(\bl)) + \bl^{[w']}$ has degree at most $w' - h$ in $\bl$ for every $\by$.
\end{proof}

We now apply one-sided steps to the database polynomial. We use tables on $\cP_2$ and the placement of monomials fixed in \Cref{sec:ms-setup}, with $k = 2$.

\begin{lemma}[One level of a one-sided recursion]\label{lem:onesided-level}\leanref{lem:onesided-level}
Let $f$ be a one-sided step on $[w']$ with answer cap $T$. For a multilinear polynomial $g(\bx) = \sum_{|\bs| \le w'} c_\bs \bx^\bs$ on $\{0,1\}^w$ of degree at most $w'$ and a table $Y \in \F_2^{\cP_2}$, let
\[
  \kappa(g, Y) = \sum_{|\bs| \le w'} c_\bs\, f\bigl(\by_\bs(Y)\bigr) \in \F_2,
  \qquad
  g_Y(\bx) = \sum_{|\bs| \le w'} c_\bs \Bigl( f\bigl(\by_\bs(Y) + \bd(\bl_\bs(\bx))\bigr) + \bx^\bs \Bigr),
\]
where $\by_\bs(Y)$ and $\bd(\bl_\bs(\bx))$ are restricted to $\cQ_{w'}$. Then $g_Y$ has degree at most $T$; for fixed $Y$, both $\kappa(g, Y)$ and the coefficients of $g_Y$ are $\F_2$-linear functions of the coefficients of $g$; and for every table $Y$ and every $\bx \in \{0,1\}^w$,
\begin{equation}\label{eq:onesided-level}
  g_Y(\bx) + \kappa\bigl(g, Y + \bmu(\bx)\bigr) = g(\bx).
\end{equation}
\end{lemma}

\begin{proof}
Fix $\bs$ and $Y$. By \Cref{def:onesided}, the function $\bl \mapsto f(\by_\bs(Y) + \bd(\bl)) + \bl^{[w']}$ has degree at most $T$. The map $\bx \mapsto \bl_\bs(\bx)$ sets each coordinate to a variable $x_p$ or to $1$, so substituting it does not increase the degree (\Cref{lem:boolean-cube}(2)), and $\bl_\bs(\bx)^{[w']} = \bx^\bs$ by \Cref{lem:placing}(1). Hence the summand of $\bs$ in $g_Y$ has degree at most $T$, and so does $g_Y$. Both $\kappa(g, Y)$ and $g_Y$ are sums of the coefficients $c_\bs$ with factors that do not depend on $g$, so they are linear in the coefficients of $g$. Finally, by \Cref{lem:placing}(2) with $k = 2$, the entries $\by_\bs(Y + \bmu(\bx))$ and $\by_\bs(Y) + \bd(\bl_\bs(\bx))$ agree on $\cQ_{w'}$. So the summands of $\bs$ in $g_Y(\bx)$ and in $\kappa(g, Y + \bmu(\bx))$ add up to $c_\bs\bx^\bs$, and summing over $\bs$ gives~\eqref{eq:onesided-level}.
\end{proof}

\begin{lemma}\label{lem:onesided-chain}\leanref{lem:onesided-chain}
For every integer $w \ge 1$, there are integers $R \ge 1$ and $w = T_0 > T_1 > \dots > T_R = 0$ with $R \le \lceil \log_{8/7} w \rceil + 6$, and for each $\ell \in [R]$ a one-sided step $f_\ell$ on $[T_{\ell-1}]$ with answer cap $T_\ell$.
\end{lemma}

\begin{proof}
For an integer $T \ge 1$, we define $T' < T$ and a one-sided step on $[T]$ with answer cap $T'$ as follows. If $T \ge 8$, let $T' = T - \lfloor T/8 \rfloor$ and use \Cref{prop:onesided-78} with $h = \lfloor T/8 \rfloor$. If $3 \le T \le 7$, let $T' = T - 1$ and use \Cref{lem:elementary-onesided}(1). If $T \in \{1, 2\}$, let $T' = 0$ and use \Cref{lem:elementary-onesided}(2). Starting from $T_0 = w$, we iterate $T \mapsto T'$ until we reach $0$.

For $T \ge 8$ we have $T' = \lceil 7T/8 \rceil \le (7T + 7)/8$, that is, $T' - 7 \le \frac78(T - 7)$. So if the first $e$ steps all start from values at least $8$, the value after them is at most $7 + (7/8)^e(w - 7)$, which is less than $8$ for $e = \lceil \log_{8/7} w \rceil$. Hence at most $\lceil \log_{8/7} w \rceil$ steps start from a value at least $8$. From a value at most $7$, at most $5$ steps lead to $2$, and one more step leads to $0$.
\end{proof}

\begin{theorem}[$O(\log\log n)$ servers]\label{thm:loglog-servers}\leanref{thm:loglog-servers}
Let $n \ge 2$, $w = \lceil \log n \rceil$, $R_{\max} = \lceil \log_{8/7} w \rceil + 6$ and $N_w = 1 + w + \binom{w}{2}$. There are an integer $R$ with $1 \le R \le R_{\max}$ and a correct, private and linear PIR scheme for $n$ records with $R + 1$ servers, in which the client outputs the sum of the answers, server $\ell \in [R]$ receives $\ell N_w$ bits, server $R + 1$ receives $RN_w$ bits, and every server returns one bit. For all sufficiently large $n$, its communication is $O(\log^2 n\,(\log\log n)^2)$.
\end{theorem}

\begin{proof}
Take $R$, $T_0, \dots, T_R$ and $f_1, \dots, f_R$ from \Cref{lem:onesided-chain}, and note that $|\cP_2| = N_w$. For tables $Y_1, \dots, Y_R \in \F_2^{\cP_2}$, let $g_0 = g_\DB$ and $g_\ell = (g_{\ell-1})_{Y_\ell}$, where $g \mapsto g_Y$ is the map of \Cref{lem:onesided-level} for $f_\ell$. By induction, $g_\ell$ has degree at most $T_\ell$, the number of positions of $f_{\ell+1}$, so each step is defined, and $g_R$ is a constant. Moreover, $g_\ell$ depends only on $\DB$ and $Y_1, \dots, Y_\ell$.

\textbf{Query.} On a target $i \in \{0,1\}^w$, the client draws independent uniform tables $Y_1, \dots, Y_R \in \F_2^{\cP_2}$. It sends $\qu_\ell = (Y_1, \dots, Y_{\ell-1}, Y_\ell + \bmu(i))$ to server $\ell \in [R]$, and $\qu_{R+1} = (Y_1, \dots, Y_R)$ to server $R + 1$.

\textbf{Answer.} Server $\ell \in [R]$ computes $g_{\ell-1}$ from the first $\ell - 1$ tables of its query and returns $\kappa(g_{\ell-1}, Y')$, where $Y'$ is the last table of its query and $\kappa$ is as in \Cref{lem:onesided-level} for $f_\ell$. Server $R + 1$ returns the constant $g_R$.

\textbf{Reconstruction.} The client outputs the sum of the $R + 1$ answers.

Privacy is immediate: for every target, the query of server $\ell \le R$ consists of $\ell$ independent uniform tables, and the query of server $R + 1$ does not depend on the target. For correctness, \eqref{eq:onesided-level} gives $\kappa(g_{\ell-1}, Y_\ell + \bmu(i)) = g_{\ell-1}(i) + g_\ell(i)$, so the sum of the answers is
\[
  \sum_{\ell=1}^{R}\bigl(g_{\ell-1}(i) + g_\ell(i)\bigr) + g_R = g_0(i) = \DB_i.
\]
Server $\ell \le R$ receives $\ell N_w$ bits, server $R + 1$ receives $RN_w$ bits, and each returns one bit, so the communication is at most $(R+1)(RN_w + 1) \le (R_{\max}+1)(R_{\max}N_w + 1)$, with $N_w = O(\log^2 n)$ and $R_{\max} = O(\log\log n)$. By \Cref{lem:onesided-level} and the linearity of $g_\DB$ in $\DB$, every answer is $\F_2$-linear in $\DB$.
\end{proof}

\section{Privacy against \texorpdfstring{$t$}{t} servers}\label{sec:t-private}

In this section, we construct $t$-private PIR schemes with $t + 1$ servers, the smallest number possible (\Cref{lem:min-servers}), and communication $2^{O_t((\log\log n)^{r+1})}$, where $r = \lceil \log(t+1) \rceil$ (\Cref{thm:t-private}). We follow the self-retrievable PIR construction of Barkol, Ishai and Weinreb~\cite[Section~3.2, Theorem~3.10]{BIW10}, which, applied to two-server schemes, places the servers at the leaves of a binary tree; we allow different child schemes at each node. A two-server scheme runs at the root, and the answer of each of its two servers is retrieved by the subtree below it, as if that answer were a database (\Cref{prop:fork}).

In our trees, the scheme at every internal node is the scheme of a design (\Cref{thm:design-to-pir}). \Cref{lem:rep-ordering} writes each answer bit of such a scheme as a product task over a larger alphabet, which the scheme of the next design can retrieve. \Cref{lem:subtree-scheme} and \Cref{prop:tree-scheme} build the scheme on a whole tree, and \Cref{thm:t-private} instantiates it with the stage designs of \Cref{thm:stages}.

\subsection{The server tree}\label{sec:server-tree}

\begin{proposition}[Fork composition; cf.~\cite{BIW10}]\label{prop:fork}\leanref{prop:fork}
Let $\Pi$ be a private two-server scheme (\Cref{def:pir}) for a task $f \colon \cX \times \cC \to \cB$, with answer algorithms $\Answer_1$ and $\Answer_2$. For $b \in \{1, 2\}$, let $\Pi_b$ be an $(s_b - 1)$-private $s_b$-server scheme for the task $f_b(\DB, \qu) = \Answer_b^{\DB}(\qu)$, whose targets are the queries of server $b$ of $\Pi$. Then there is an $(s_1 + s_2 - 1)$-private $(s_1 + s_2)$-server scheme for $f$ whose servers are the servers of $\Pi_1$ and $\Pi_2$, with their query lengths, answer lengths and answer algorithms. It is correct if $\Pi$, $\Pi_1$ and $\Pi_2$ are correct.
\end{proposition}

\begin{proof}
Let $\Omega$, $\Omega_1$ and $\Omega_2$ be the seed sets of $\Pi$, $\Pi_1$ and $\Pi_2$. The client runs the query algorithm of $\Pi$ on the target, obtaining $(\st, \qu_1, \qu_2)$, and for $b \in \{1, 2\}$ runs that of $\Pi_b$ on the target $\qu_b$ with fresh randomness, obtaining a state $\st_b$ and the queries of the servers of $\Pi_b$; every server answers as in its scheme; and the client recovers $\Answer_b^{\DB}(\qu_b)$ with the reconstruction of $\Pi_b$, and then the value of $f$ at the target with that of $\Pi$. The state is $(\st, \st_1, \st_2)$, and the seed is $(\omega, \omega_1, \omega_2)$, drawn uniformly from $\Omega \times \Omega_1 \times \Omega_2$.

If $\Pi$, $\Pi_1$ and $\Pi_2$ are correct, then for every seed the client recovers $\Answer_1^{\DB}(\qu_1)$ and $\Answer_2^{\DB}(\qu_2)$, and from them the value of $f$ at the target, so the scheme is correct.

For privacy, a set of at most $s_1 + s_2 - 1$ servers contains at most $s_b - 1$ servers of $\Pi_b$ for some $b$. Given $(\qu_1, \qu_2)$, its queries in $\Pi_1$ and $\Pi_2$ are independent, and its queries in $\Pi_b$ have a distribution that does not depend on $\qu_b$, as $\Pi_b$ is $(s_b - 1)$-private; by the privacy of $\Pi$, the distribution of $\qu_{3-b}$ does not depend on the target. Hence the queries of the set are distributed as an independent pair: its queries in $\Pi_b$, with a fixed distribution, and its queries in $\Pi_{3-b}$, which are obtained from $\qu_{3-b}$ with fresh randomness. Neither depends on the target.

This is the composition of~\cite[Section~3.2]{BIW10} at one node. Their privacy proof (Claims~3.7--3.9 and Theorem~3.10) uses only that the nodes have independent randomness and private schemes.
\end{proof}

A child may have a single server: the one-server scheme that sends the target itself as the query, and answers with $\Answer_b$, is a correct $0$-private scheme for $f_b$. With it, server $b$ of $\Pi$ becomes a server of the composed scheme.

\begin{definition}[Server trees and level data]\label{def:tree-data}\leanref{def:tree-data}
A \emph{binary tree} is a leaf or a node with a left and a right subtree; the root has depth $0$. For every $s \ge 2$ there is a binary tree with $s$ leaves and depth at most $\lceil \log s \rceil$ whose root is not a leaf. (Split the leaves into parts of sizes $\lceil s/2 \rceil$ and $\lfloor s/2 \rfloor$ and recurse.)

Let $r \ge 1$. \emph{Level data} of depth $r$ consist of a \emph{root alphabet} $\Sigma_0$ with $q_0 \ge 2$ letters and, for each level $0 \le \ell < r$, a design $F_\ell$ on $[w_{(\ell)}]$ with dictionaries $\Us_{(\ell)} \supseteq \cU(F_\ell)$ and $\As_{(\ell)} \supseteq \cA(F_\ell)$ and an integer $d_{(\ell)} \ge 1$, such that every term of $F_\ell$ has between $1$ and $d_{(\ell)}$ entries, and $d_{(\ell-1)} \le w_{(\ell)}$ for $1 \le \ell < r$. We write the level in parentheses, as in $w_{(\ell)}$, because $w_j$, $k_j$ and $d_j$ are the parameters of the stage designs, and level $\ell$ will use stage $j_\ell$. They define alphabets $\Sigma_\ell$ with $q_\ell$ letters and numbers $U_\ell, V_\ell, M_\ell$ by
\[
  \Sigma_{\ell+1} = \Gamma_\ell = \bigl\{(\bu, \gamma) : \bu \in \Us_{(\ell)},\ \gamma \in \Sigma_\ell^{\bu}\bigr\}, \qquad q_\ell = |\Sigma_\ell|,
\]
\begin{equation}\label{eq:tree-counts}
  U_\ell = \cost_{q_\ell}\bigl(\Us_{(\ell)}\bigr) = q_{\ell+1}, \qquad V_\ell = \cost_{q_\ell}\bigl(\As_{(\ell)}\bigr), \qquad M_\ell = V_0 V_1 \cdots V_{\ell-1}.
\end{equation}
For an alphabet $\Sigma$, a dictionary $\Us$ and a table family $Y = (Y_\bu)_{\bu \in \Us}$ as in \Cref{sec:design-to-pir}, the \emph{selector} of $Y$ is the function $\tau_Y \colon \Gamma \to \{0,1\}$ with $\tau_Y((\bu, \gamma)) = Y_\bu(\gamma)$, where $\Gamma = \{(\bu, \gamma) : \bu \in \Us,\ \gamma \in \Sigma^{\bu}\}$.
\end{definition}

In the scheme of a design, an answer bit is a sum over records $z$ of $\xi_z f_\ba(Y[z])$. The next lemma writes it as a product task over the alphabet $\Gamma$, so that a further design can retrieve it. The terms of $f_\ba$ have different numbers of entries, while a product task has a fixed arity, so we pad every term to $d$ entries by repeating its first entry; this does not change its value on binary entries, since $y^2 = y$.

\begin{lemma}[Padding by repetition]\label{lem:rep-ordering}\leanref{lem:rep-ordering}
Let $F = \sum_\ba \bl^\ba f_\ba(\by)$ be a design on $[w]$ with dictionaries $\Us \supseteq \cU(F)$ and $\As \supseteq \cA(F)$, and let $d \ge 1$ be such that every term of $F$ has between $1$ and $d$ entries. For a term $\bl^\ba y_{\bu_1} \cdots y_{\bu_e}$ of $F$, with $1 \le e \le d$ and the query sets in a fixed order, let $W = (\bu_1, \dots, \bu_e, \bu_1, \dots, \bu_1) \in (\Us)^d$, in which $\bu_1$ appears $d - e + 1$ times. For $\ba \in \As$ and $W \in (\Us)^d$, let $\varphi_\ba(W) \in \F_2$ be the parity of the number of terms of $F$ with answer set $\ba$ that give $W$.
\begin{enumerate}[leftmargin=2em]
  \item For every binary $\by$ and every $\ba \in \As$, $\sum_{W \in (\Us)^d}\varphi_\ba(W)\prod_{p \in [d]} y_{W_p} = f_\ba(\by)$.
  \item Let $\Sigma$ be an alphabet, $\Gamma = \{(\bu, \gamma) : \bu \in \Us,\ \gamma \in \Sigma^{\bu}\}$, $\ba \in \As$ and $\gamma \in \Sigma^{\ba}$. For an array $\xi \in \{0,1\}^{\Sigma^w}$, define $\xi'_{\ba,\gamma} \in \{0,1\}^{\Gamma^d}$ by
  \[
    \xi'_{\ba,\gamma}(g) = \sum_{z \in \Sigma^w :\, z_\ba = \gamma} \xi_z \sum_{W \in (\Us)^d :\, (W_p, z_{W_p})_{p \in [d]} = g} \varphi_\ba(W) \qquad (g \in \Gamma^d).
  \]
  Then $\xi \mapsto \xi'_{\ba,\gamma}$ is $\F_2$-linear, and for every table family $Y$,
  \[
    \Ans(\xi, Y)_{\ba,\gamma} = \sum_{g \in \Gamma^d} \xi'_{\ba,\gamma}(g) \prod_{p \in [d]} \tau_Y(g_p).
  \]
  That is, each answer bit of the scheme of $F$ is the value of the one-component product task $(\Gamma, d, \xi \mapsto \xi'_{\ba,\gamma})$, with the arrays $\xi$ as databases, at the target whose $d$ selectors all equal $\tau_Y$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), let $\by$ be binary. Then $y_{\bu_1}^{d-e+1} = y_{\bu_1}$, so the tuple $W$ of a term gives $\prod_{p \in [d]} y_{W_p} = y_{\bu_1} \cdots y_{\bu_e}$, the product of the entries of the term. Summing over the terms of $F$ with answer set $\ba$ gives $f_\ba(\by)$.

For~(2), each coordinate of $\xi'_{\ba,\gamma}$ is a sum of coordinates of $\xi$, so the map $\xi \mapsto \xi'_{\ba,\gamma}$ is linear. For a record $z \in \Sigma^w$, the entries $Y[z]$ are binary, and $Y[z]_\bu = Y_\bu(z_\bu) = \tau_Y((\bu, z_\bu))$ for $\bu \in \Us$. By~(1),
\[
  f_\ba(Y[z]) = \sum_{W \in (\Us)^d} \varphi_\ba(W) \prod_{p \in [d]} \tau_Y\bigl((W_p, z_{W_p})\bigr).
\]
Multiplying by $\xi_z$, summing over the records $z$ with $z_\ba = \gamma$, and grouping the pairs $(z, W)$ by $g = (W_p, z_{W_p})_{p \in [d]} \in \Gamma^d$ gives the formula for $\Ans(\xi, Y)_{\ba,\gamma} = \sum_{z :\, z_\ba = \gamma} \xi_z f_\ba(Y[z])$.
\end{proof}

We now build the scheme on a tree by induction on its height. The root runs the scheme of $F_0$; a child that is a leaf answers as one of its two servers, and a child that is a node retrieves the answer of one of its servers with the product tasks of \Cref{lem:rep-ordering}, over the alphabet $\Sigma_1$ and with the design $F_1$, and so on. For the induction, the root of a subtree may be at any level: a binary tree $\cT$ is \emph{placed at level} $\ell$ if a node at depth $e$ of $\cT$ is at level $\ell + e$.

\begin{lemma}\label{lem:subtree-scheme}\leanref{lem:subtree-scheme}
Let level data of depth $r$ be given, let $0 \le \ell < r$, and let $\cT$ be a binary tree with $s$ leaves, placed at level $\ell$, whose root is not a leaf and whose leaves are at level at most $r$. For every product task $(\Sigma_\ell, D, (\xi_\kappa)_{\kappa \in I})$ with $D \le w_{(\ell)}$, there is a correct $(s-1)$-private scheme on the leaves of $\cT$ with $\F_2$-linear reconstruction, in which a leaf at level $\ell' + 1$ receives $|I|(M_{\ell'}/M_\ell)U_{\ell'}$ bits and returns $|I|(M_{\ell'}/M_\ell)V_{\ell'}$ bits. It answers as a server of the scheme of $F_{\ell'}$ (\Cref{thm:design-to-pir}) over $\Sigma_{\ell'}$ with $|I|M_{\ell'}/M_\ell$ components, whose arrays are images of $(\xi_\kappa(\DB))_{\kappa \in I}$ under $\F_2$-linear maps.
\end{lemma}

\begin{proof}
We use induction on the height of $\cT$. By \Cref{thm:design-to-pir} for $F_\ell$ over $\Sigma_\ell$, the product task has a correct private two-server scheme $\Pi$ with $\F_2$-linear reconstruction, in which each server receives $|I|U_\ell$ bits and returns $|I|V_\ell$ bits that are $\F_2$-linear in the arrays. For $b \in \{1, 2\}$, let $\cT_b$ be the subtree at the $b$-th child of the root; we construct a scheme $\Pi_b$ for the answer task of server $b$ of $\Pi$ on the leaves of $\cT_b$.

If $\cT_b$ is a leaf, let $\Pi_b$ be the one-server scheme in which the leaf answers as server $b$ of $\Pi$. The leaf is at level $\ell + 1$, and it has the stated lengths and answers.

Otherwise, $\cT_b$ is placed at level $\ell + 1$, and $\ell + 1 < r$ because $\cT_b$ has a leaf below its root. By \Cref{lem:rep-ordering}, the answer of server $b$ of $\Pi$ to a query $(Y'_\kappa)_{\kappa \in I}$ is the value of a product task over $\Gamma_\ell = \Sigma_{\ell+1}$ of arity $d_{(\ell)} \le w_{(\ell+1)}$, with $|I|V_\ell$ components $(\kappa, \ba, \gamma)$ whose arrays are images of $(\xi_\kappa(\DB))_\kappa$ under $\F_2$-linear maps, at the target whose selectors for the component $(\kappa, \ba, \gamma)$ all equal $\tau_{Y'_\kappa}$. By induction, this task has a scheme $\Pi'_b$ on the leaves of $\cT_b$ as in the lemma. Let $\Pi_b$ be $\Pi'_b$ with the map $(Y'_\kappa)_\kappa \mapsto (\tau_{Y'_\kappa})_\kappa$ applied to the target before the query algorithm. Then $\Pi_b$ is a correct scheme for the answer task of server $b$, with the privacy, the lengths and the linear reconstruction of $\Pi'_b$. Since $M_{\ell+1} = M_\ell V_\ell$, a leaf of $\cT_b$ at level $\ell' + 1$ receives $|I|V_\ell(M_{\ell'}/M_{\ell+1})U_{\ell'} = |I|(M_{\ell'}/M_\ell)U_{\ell'}$ bits; the same identity gives the number of bits it returns and its number of components. Its arrays are images of $(\xi_\kappa(\DB))_\kappa$ under compositions of $\F_2$-linear maps.

\Cref{prop:fork} combines $\Pi$, $\Pi_1$ and $\Pi_2$ into a correct $(s-1)$-private scheme on the leaves of $\cT$, with the lengths and answers of $\Pi_1$ and $\Pi_2$. Its reconstruction applies the linear reconstructions of $\Pi_1$ and $\Pi_2$ and then the linear reconstruction of $\Pi$, so it is $\F_2$-linear.
\end{proof}

\begin{proposition}[Server tree]\label{prop:tree-scheme}\leanref{prop:tree-scheme}
Let level data of depth $r$ be given as in \Cref{def:tree-data}, let $\cT$ be a binary tree with $s$ leaves whose root is not a leaf and whose leaves have depth at most $r$, and let $(\Sigma_0, D, \xi)$ be a one-component product task with $D \le w_{(0)}$. There is a correct $(s-1)$-private scheme for $(\Sigma_0, D, \xi)$ whose servers are the leaves of $\cT$; that is, it is correct for every seed, and private against every set of leaves that misses a leaf. Moreover:
\begin{enumerate}[leftmargin=2em]
  \item A leaf of depth $\ell + 1$ ($0 \le \ell < r$) receives $M_\ell U_\ell$ bits and returns $M_\ell V_\ell$ bits. It answers as a server of the scheme of $F_\ell$ (\Cref{thm:design-to-pir}) over $\Sigma_\ell$ with $M_\ell$ components, whose arrays are images of $\xi(\DB)$ under $\F_2$-linear maps.
  \item The reconstruction is $\F_2$-linear: for every state there are vectors $\mathbf{c}_b$, one for each leaf $b$, such that the output is $\sum_b \langle \mathbf{c}_b, \ans_b\rangle$.
\end{enumerate}
\end{proposition}

\begin{proof}
This is \Cref{lem:subtree-scheme} with $\ell = 0$ and $|I| = 1$, as $M_0 = 1$.
\end{proof}

\begin{remark}\label{rem:three-leaf}
On the tree whose root has a leaf as its left child and a node with two leaves as its right child, the output of the scheme of \Cref{prop:tree-scheme} is $\langle \mathbf{z}_1, \ans_1\rangle + \langle \mathbf{z}_2, \ans_2\rangle + \langle \mathbf{z}_2, \ans_3\rangle$, where $\ans_1$ is the answer of the leaf of depth $1$, $\ans_2$ and $\ans_3$ are the answers of the leaves of depth $2$, $\mathbf{z}_1$ depends only on the target, and $\mathbf{z}_2$ depends only on the target and the seed of the scheme at the root. Indeed, the scheme at the root is the scheme of $F_0$, and its reconstruction outputs $\langle \ans'_1 + \ans'_2, \sel(\tau)\rangle$, where $\tau$ is the padded target and $\ans'_1$, $\ans'_2$ are the answers of its two servers (\Cref{thm:design-to-pir}). Here $\ans'_1 = \ans_1$. The right child runs the scheme of $F_1$, with one component for each coordinate of $\ans'_2$ and with selectors given by the query of server~$2$ at the root; by \Cref{thm:design-to-pir}(2), $\ans'_2 = \mathbf{L}(\ans_2 + \ans_3)$ for a matrix $\mathbf{L}$ over $\F_2$ determined by that query, which depends only on the target and the seed at the root. Hence the output is $\langle \mathbf{z}_1, \ans_1\rangle + \langle \mathbf{z}_2, \ans_2 + \ans_3\rangle$ with $\mathbf{z}_1 = \sel(\tau)$ and $\mathbf{z}_2 = \mathbf{L}^{\top}\sel(\tau)$.
\end{remark}

\subsection{Privacy against \texorpdfstring{$t$}{t} servers with stage designs}\label{sec:t-private-stages}

We now instantiate the server tree with the stage designs $G_j$ of \Cref{thm:stages}, on $w_j = 2^{j+1} - 1$ positions with query cap $k_j = 1 + 64j$, answer cap $T_j = 64(j+1)$ and table degree $d_j < 2^{j+11}$. The stages used at consecutive levels of the tree are ten apart, so that the table degree at one level is at most the number of positions at the next.

\paragraph{The stage level data.}
Let $n \ge 2$ and $t \ge 1$ be integers, let $r = \lceil \log(t+1) \rceil$, and let $J \ge 0$ be the least integer with $2^{J+1} - 1 \ge \log n$. Then $J < \log\log n + 1$. (This is clear for $J = 0$; if $J \ge 1$, then $1 \le 2^J - 1 < \log n$, so $2^J < 2\log n$.) For $0 \le \ell < r$, let $j_\ell = J + 10\ell$, and let $F_\ell$ be $G_{j_\ell}$ with the terms that have no entries deleted. Level data need at least one entry in every term, and the result is again a design (\Cref{lem:diff-basic}(1)). The \emph{stage level data} of depth $r$ are these designs, with
\[
  \Us_{(\ell)} = \bigl\{\bu \subseteq [w_{j_\ell}] : |\bu| \le k_{j_\ell}\bigr\}, \qquad \As_{(\ell)} = \bigl\{\ba \subseteq [w_{j_\ell}] : |\ba| \le T_{j_\ell}\bigr\}, \qquad d_{(\ell)} = d_{j_\ell},
\]
and root alphabet $\Sigma_0 = \{0,1\}$. Let $\theta = j_{r-1} + 1 = J + 10r - 9$.

\begin{lemma}\label{lem:stage-level-data}\leanref{lem:stage-level-data}
The stage level data are level data of depth $r$, and for every $0 \le \ell < r$,
\[
  \log\bigl(M_\ell(U_\ell + V_\ell)\bigr) \le (\theta + 1)(64\theta + 1)^{\ell+1}.
\]
\end{lemma}

\begin{proof}
By \Cref{thm:stages} and \Cref{lem:diff-basic}(1), $F_\ell$ is a design on $[w_{j_\ell}]$ in which every term has between $1$ and $d_{j_\ell}$ entries, every query set has at most $k_{j_\ell}$ positions, and every answer set has at most $T_{j_\ell}$ positions; so $\cU(F_\ell) \subseteq \Us_{(\ell)}$ and $\cA(F_\ell) \subseteq \As_{(\ell)}$. For $1 \le \ell < r$, we have $d_{(\ell-1)} < 2^{j_{\ell-1} + 11} = 2^{j_\ell + 1}$, so $d_{(\ell-1)} \le w_{j_\ell} = w_{(\ell)}$. Hence these are level data.

For the counts, let $j, K \ge 0$ and $q \ge 1$ be integers. Since $\binom{w_j}{l} \le w_j^l \le \binom{K}{l} w_j^l$ for $l \le \min\{w_j, K\}$,
\[
  \sum_{l=0}^{\min\{w_j, K\}} \binom{w_j}{l} q^l \le \sum_{l=0}^{K} \binom{K}{l} (w_j q)^l = (1 + w_j q)^K \le \bigl(2^{j+1} q\bigr)^K.
\]
Put $x_\ell = \log q_\ell$, so $x_0 = 1$. With $j = j_\ell$, $q = q_\ell$ and $K = k_{j_\ell}$ or $K = T_{j_\ell}$, this gives
\[
  x_{\ell+1} = \log U_\ell \le k_{j_\ell}(x_\ell + j_\ell + 1), \qquad \log V_\ell \le T_{j_\ell}(x_\ell + j_\ell + 1).
\]
As $j_\ell \le j_{r-1} = \theta - 1$, we have $j_\ell + 1 \le \theta$ and $k_{j_\ell} \le T_{j_\ell} = 64(j_\ell + 1) \le 64\theta$. Let $Z_\ell = x_\ell + \theta$. Then $\log U_\ell$ and $\log V_\ell$ are at most $64\theta Z_\ell$, and $Z_{\ell+1} \le (64\theta + 1)Z_\ell$ with $Z_0 = \theta + 1$, so $Z_\ell \le (\theta + 1)(64\theta + 1)^\ell$. Hence
\begin{align*}
  \log\bigl(M_\ell(U_\ell + V_\ell)\bigr)
  &\le \log V_0 + \dots + \log V_{\ell-1} + 1 + \max\{\log U_\ell, \log V_\ell\} \\
  &\le 1 + 64\theta\,(Z_0 + \dots + Z_\ell) \le 1 + (\theta + 1)\bigl((64\theta + 1)^{\ell+1} - 1\bigr),
\end{align*}
which is at most $(\theta + 1)(64\theta + 1)^{\ell+1}$, as $\theta \ge 1$.
\end{proof}

\begin{theorem}[Privacy against $t$ servers]\label{thm:t-private}\leanref{thm:t-private}
For every integer $t \ge 1$ there is a constant $K_t$ such that, for all sufficiently large $n$, there is a correct, $t$-private and linear $(t+1)$-server PIR scheme for $n$ records with communication at most $2^{K_t (\log\log n)^{r+1}}$, where $r = \lceil \log(t+1) \rceil$. One is the scheme of \Cref{prop:tree-scheme} on a binary tree with $t + 1$ leaves and depth at most $r$, with the stage level data of depth $r$; in it a server of depth $\ell + 1$ receives $M_\ell U_\ell$ bits and returns $M_\ell V_\ell$ bits. This scheme is correct, $t$-private and linear for every $n \ge 2$.
\end{theorem}

\begin{proof}
By \Cref{lem:stage-level-data}, the stage level data are level data of depth $r$. As $w_{(0)} = w_J \ge \log n$, we identify $[n]$ with a subset of $\{0,1\}^{w_J}$, and PIR becomes the one-component product task $(\{0,1\}, w_J, \xi)$ in which $\xi(\DB)$ is the database extended by zeros (\Cref{def:product-task}). A binary tree with $t + 1 \ge 2$ leaves and depth at most $r$ exists by \Cref{def:tree-data}. So \Cref{prop:tree-scheme} gives a correct $t$-private scheme with the stated lengths and $\F_2$-linear reconstruction, whose answers are $\F_2$-linear in $\xi(\DB)$ and hence in $\DB$.

The communication $C$ is the sum of $M_\ell(U_\ell + V_\ell)$ over the at most $2^r$ leaves, where $\ell + 1$ is the depth of the leaf. By \Cref{lem:stage-level-data}, $\log C \le r + (\theta + 1)(64\theta + 1)^r$. Since $64\theta + 1 < 64(\theta + 1)$ and $\theta + 1 = J + 10r - 8 < \log\log n + 10r$, we get $\log C < r + 64^r(\log\log n + 10r)^{r+1}$. For $n \ge 4$, $\log\log n \ge 1$, so $\log\log n + 10r \le (1 + 10r)\log\log n$, and $\log C < K_t (\log\log n)^{r+1}$ with $K_t = r + 64^r(1 + 10r)^{r+1}$.
\end{proof}

% Section "Doubly-efficient PIR" (label sec:depir). Drafted by `depir', 9 December 2026.
% Source: research digest of 9 December 2026 (gap-one lowering), audited with no essential findings.
% Running times (sec:depir-time): notes/depir-ram-time.tex, Parts B and C, checked in notes/check-depir-ram-time.md.
\providecommand{\poly}{\operatorname{poly}}

\section{Doubly-efficient PIR}\label{sec:depir}

In this section, we give schemes in which every server first stores a string $\DB'$ computed from the database alone, and then answers each query by reading a few bits of $\DB'$ and adding them with a fixed circuit of XOR gates. As in \Cref{def:xor-probe}, we count the stored bits, the probes and the gates. We also bound the running times on a word RAM (\Cref{def:word-ram}): each server computes its probe addresses and its answer in time $O_{t,\varepsilon}(n^\varepsilon)$, for large $n$ the client runs in time $O_{t,\varepsilon}(C(\log\log n)^2)$, where $C$ is the communication, and $\DB'$ is computed from the database in polynomial time. \Cref{sec:depir-two} treats two servers (\Cref{thm:depir-two}), \Cref{sec:depir-t} treats privacy against $t$ servers with $t+1$ servers (\Cref{thm:depir-t,cor:probe-only}), and \Cref{sec:depir-time} proves the bounds on the running times, also for servers that answer from the database without preprocessing (\Cref{cor:depir-no-prep}).

All designs in this section are built with lowerings of gap one, in which every new term takes exactly one entry from each row. This form lets us write every coefficient of a design as a sum of products of factors that each depend on a short block of positions (\Cref{sec:truncation}), and such sums can be tabulated. A lowering of gap one removes one position from an answer set and adds one position to each query set, so our stage $j$ uses $j-1$ lowerings, the query cap after $J$ stages is about $J^2/2$, and the communication of our scheme is $2^{\Theta((\log\log n)^3)}$ (\Cref{rem:depir-two-constant}) rather than $2^{O((\log\log n)^2)}$. By \Cref{thm:row-barrier}, no lowering in which every new term takes at most one entry from each row, and every query set gains at most one position, does better on a term whose rows are pairwise disjoint and which has a query set disjoint from its answer set. These hypotheses hold for every term lowered at stage~$2$ of the construction below, but not for every term lowered later: from stage~$3$ on, some lowered terms have all their query sets meeting the answer set. Later work reaches the exponent~$2$ by other means (\Cref{sec:concurrent}).

\subsection{Two servers}\label{sec:depir-two}

The main result of this subsection is the following theorem.

\begin{theorem}[Two-server doubly-efficient PIR]\label{thm:depir-two}\leanref{thm:depir-two}
For every $0 < \varepsilon \le 1$ there is an exponent $\alpha(\varepsilon) = 2^{O(\log^3(2/\varepsilon))}$ such that for all sufficiently large $n$ there is a two-server PIR scheme (\Cref{def:pir}) for $n$-bit databases, perfectly private against each server and always correct, in which each server receives and sends together $2^{O((\log\log n)^3)}$ bits, with storage $O_\varepsilon(n^{\alpha(\varepsilon)})$, and $O_\varepsilon(n^{\varepsilon})$ probes and XOR gates per answer. On a word RAM (\Cref{def:word-ram}), each server computes its answer from $\DB'$ and its query in time $O_\varepsilon(n^\varepsilon)$, the client runs in time $2^{O((\log\log n)^3)}$, and the preprocessing takes time $O_\varepsilon(n^{\alpha(\varepsilon)} \log n)$. The constants in the two bounds $2^{O((\log\log n)^3)}$ do not depend on $\varepsilon$.
\end{theorem}

The queries and answers are those of the scheme of one design, the Lagrange tower at stage about $\log\log n$ (\Cref{cor:lagrange-tower}), and by \Cref{rem:depir-two-constant} the communication is $2^{(1/2 + o(1))(\log\log n)^3}$. The storage exponent $\alpha(\varepsilon)$ grows quickly as $\varepsilon \to 0$.

We prove \Cref{thm:depir-two} in four steps. In \Cref{sec:lagrange-tower} we build the Lagrange tower $(H_j)_{j \ge 0}$, lowering at stage $j$ every answer set of more than $j$ positions with gap one. In \Cref{sec:lowering-interp} we evaluate such a lowering at points of a small field (\Cref{lem:lowering-interp}). In \Cref{sec:truncation} we write each coefficient of $H_j$ as a sum of products of factors that each depend on one short block of positions (\Cref{prop:truncation}). In \Cref{sec:depir-two-proof} we reduce each factor to a short summary of the query (\Cref{lem:block-summary}) and tabulate the answers (\Cref{lem:tabulated-answer}). \Cref{sec:depir-time} bounds the running times.

\subsubsection{The Lagrange tower}\label{sec:lagrange-tower}

We first record the form of a lowering with the row polynomial $Z_1 \cdots Z_D$, which has gap one (\Cref{def:row-poly}). We use the setup of \Cref{sec:lowering} for a term $\tau = \bl^\ba y_{\bu_1} \cdots y_{\bu_D}$: the field $K$ with $2^{|\ba|}$ elements, a basis $(e_p)_{p \in \ba}$ of $K$, $Q = 2^{|\ba|} - 1$, and
\[
  \alpha = \sum_{p \in \ba} e_p (1 + \lambda_p), \qquad
  \zeta_i = \sum_{p \in \ba} e_p \bigl(y_{\bu_i} + y_{\bu_i \cup \{p\}}\bigr) \quad (i \in [D]).
\]
We fix the basis and the projection as follows. For each $m$ we fix one generator of the multiplicative group of $\F_{2^m}$, and every lowering whose answer set has $m$ positions uses its power basis. Let $p_1 < \dots < p_{|\ba|}$ be the positions in $\ba$, let $\theta$ be the fixed generator of the multiplicative group of $K$, and put $e_{p_1} = 1$, $e_{p_2} = \theta$, \dots, $e_{p_{|\ba|}} = \theta^{|\ba| - 1}$; this is a basis by \Cref{lem:char2-fields}(1). Let $\pi \colon K \to \F_2$ be the coordinate of $e_{p_1} = 1$ in this basis, so that $\pi(1) = 1$. Recall from \Cref{sec:row-barrier} that a query set $\bu_i$ of $\tau$ has an \emph{isolated position} if some position of $\bu_i$ lies outside $\ba$ and outside every other query set of $\tau$, and that the \emph{row} of $\bu_i$ consists of the entries $y_{\bu_i}$ and $y_{\bu_i \cup \{p\}}$ for $p \in \ba$.

\begin{lemma}\label{lem:gap-one}\leanref{lem:gap-one}
Let $\tau = \bl^\ba y_{\bu_1} \cdots y_{\bu_D}$ be a term with $|\ba| \ge 1$ and $1 \le D \le 2^{|\ba|} - 1$, in which every query set has an isolated position. Let
\[
  \hat G = \bl^\ba y_{\bu_1} \cdots y_{\bu_D} + \alpha^{Q - D} \prod_{i \in [D]} \bigl(\zeta_i + \alpha\, y_{\bu_i}\bigr),
\]
regarded, as in \Cref{sec:lowering}, as a $K$-linear combination of monomials $\bl^{\ba'} \by^S$, and let $G = \pi_* \hat G$. Then $\Delta G = \Delta \tau$, and every term of $G$ has the form $\bl^\bb y_{\bv_1} \cdots y_{\bv_D}$, where $\bb \subsetneq \ba$ and $\bv_i$ is $\bu_i$ or $\bu_i \cup \{p\}$ for some $p \in \ba$, for each $i \in [D]$. An isolated position of $\bu_i$ in $\tau$ is an isolated position of $\bv_i$ in this term.
\end{lemma}

\begin{proof}
For $P = Z_1 \cdots Z_D$, the polynomial $I$ in the proof of \Cref{prop:lowering} is $\alpha^{Q-D} \prod_i (\zeta_i + \alpha y_{\bu_i})$, so $G$ is the polynomial constructed there with $h = 1$, for our choice of basis and of $\pi$. The product $Z_1 \cdots Z_D$ is a row polynomial of gap one and degree $D \le 2^{|\ba|} - 1$ (\Cref{sec:row-poly-def}). Hence $\Delta G = \Delta \tau$, and every term of $G$ has an answer set contained in $\ba$ with at most $|\ba| - 1$ positions.

As noted after \Cref{thm:row-barrier}, the rows of $\tau$ are pairwise disjoint, because every query set has an isolated position. By \Cref{lem:row-forms}(2), $\zeta_i + \alpha y_{\bu_i} = \sum_{p \in \ba} e_p (y_{\bu_i \cup \{p\}} + \lambda_p y_{\bu_i})$ is a sum of products of a polynomial in $\bl$ with one entry from the row of $\bu_i$. Multiplying out $\alpha^{Q-D} \prod_i (\zeta_i + \alpha y_{\bu_i})$ therefore gives a $K$-linear combination of monomials $\bl^{\ba'} y_{\bv_1} \cdots y_{\bv_D}$ with $\ba' \subseteq \ba$ and $\bv_i$ in the row of $\bu_i$, after replacing $\lambda_p^2$ by $\lambda_p$; since the rows are disjoint, these monomials have $D$ distinct entries. The term $\tau$ has the same form, with $\bv_i = \bu_i$. By the uniqueness in \Cref{lem:boolean-cube}, every term of $\hat G$, and hence of $G$, has this form.

Finally, an isolated position $o_i$ of $\bu_i$ lies in $\bu_i \subseteq \bv_i$, but not in $\bb \subseteq \ba$, nor in $\bv_{i'} \subseteq \bu_{i'} \cup \ba$ for $i' \ne i$.
\end{proof}

\begin{definition}[Lagrange tower]\label{def:lagrange-tower}\leanref{def:lagrange-tower}
For $j \ge 0$ put $w_j = 2^{j+1} - 1$ and $k_j = 1 + \binom{j}{2}$. Let $H_0 = y_{\{1\}}$ be the seed design on $[w_0] = [1]$ (\Cref{lem:seed-design}). For $j \ge 1$, start from the cycle lift $H_{j-1}^\uparrow$, a polynomial on $[w_j]$, and perform the \emph{lowering steps} $\ell = 2j - 1, 2j - 2, \dots, j + 1$, in this order: in step $\ell$, replace every term whose answer set has exactly $\ell$ positions by the polynomial $G$ of \Cref{lem:gap-one}, and keep the other terms. The result is $H_j$, and we write $H_j = \sum_{\bb} \bl^\bb f_{j,\bb}(\by)$. The sequence $H_0, H_1, \dots$ is the \emph{Lagrange tower}.
\end{definition}

The name refers to the Lagrange interpolation identity (\Cref{lem:interp-functional}) with which we evaluate these designs. For $j = 1$ there are no lowering steps, and $H_1 = \lambda_1 y_{\{2\}} y_{\{3\}} + \lambda_2 y_{\{3\}} y_{\{1\}} + \lambda_3 y_{\{1\}} y_{\{2\}}$ is the lifted seed design of \Cref{cor:lifted-seed}.

\begin{lemma}\label{lem:tower}\leanref{lem:tower}
For every $j \ge 0$, $H_j$ is a design (\Cref{def:design}) on $[w_j]$ with query cap $k_j$ and answer cap $j$. Every term of $H_j$, and of every polynomial obtained during the construction of $H_j$ from $H_{j-1}^\uparrow$, has exactly $2^j$ entries, and each of its query sets has an isolated position. In particular, every coefficient $f_{j,\bb}$ is a sum of products of $2^j$ distinct entries.
\end{lemma}

\begin{proof}
We use induction on $j$. The seed design $H_0$ has the single term $y_{\{1\}}$, with one entry, answer set $\emptyset$ and query set $\{1\}$; the position $1$ is isolated, and the query cap is $1 = k_0$.

Let $j \ge 1$ and $w = w_{j-1}$. By \Cref{lem:cycle-lift}, $H_{j-1}^\uparrow$ is a design on $[w_j]$ with query cap $k_{j-1}$ and answer cap $2(j-1) + 1 = 2j - 1$, and each of its terms is $\lambda_p$ times a term of the copy of $H_{j-1}$ on the block $B_p$ times a term of the copy on $B_{p+w}$. The query sets of $H_{j-1}$ are nonempty, because they have isolated positions, so such a product has $2^{j-1} + 2^{j-1} = 2^j$ entries. An isolated position of a query set of the first factor lies in $B_p$, so it is neither the pivot $p$ nor in $B_{p+w}$, and within $B_p$ it avoids the answer set and the other query sets of the first factor. So it is isolated in the product; the same holds for the second factor.

Consider step $\ell$, where $j + 1 \le \ell \le 2j - 1$. Every term with an answer set of $\ell$ positions has $D = 2^j \le 2^\ell - 1$ entries, each with an isolated position, so \Cref{lem:gap-one} applies to it. Replacing a term $\tau$ by $G$ does not change the difference, since $\Delta G = \Delta\tau$, so the result is again a design. The new terms have answer sets of fewer than $\ell$ positions and $2^j$ entries with isolated positions, and each of their query sets has at most one position more than the query set it comes from. Collecting equal monomials only deletes terms. After the last step, every answer set has at most $j$ positions, and every query set has gained at most one position in each of the $j - 1$ steps, so the query cap is at most $k_{j-1} + j - 1 = 1 + \binom{j-1}{2} + (j - 1) = k_j$.
\end{proof}

\begin{corollary}[Communication of the Lagrange tower]\label{cor:lagrange-tower}\leanref{cor:lagrange-tower}
Let $J = \lceil \log(1 + \log n) \rceil - 1$. Then $w_J \ge \log n$, and the scheme of $H_J$ (\Cref{thm:design-to-pir}), with the dictionaries $\Us$ and $\As$ of all subsets of $[w_J]$ with at most $k_J$ and at most $J$ positions, respectively, is a two-server PIR scheme for $n$ records in which each server receives and sends together at most $2^{(J^3 + J^2)/2 + 3}$ bits. For all sufficiently large $n$, this is $2^{O((\log\log n)^3)}$.
\end{corollary}

\begin{proof}
By the choice of $J$, $2^J < 1 + \log n \le 2^{J+1}$. Hence $w_J = 2^{J+1} - 1 \ge \log n$, and $J < \log(1 + \log n) \le 1 + \log\log n$, as $n \ge 2$. By \Cref{lem:tower,thm:design-to-pir}, the scheme of $H_J$ is a PIR scheme for $n \le 2^{w_J}$ records in which each server receives $\cost_2(\Us)$ bits and sends $\cost_2(\As)$ bits.

A set of at most $k$ positions in $[w]$ is determined by the list of its elements in increasing order, padded to length $k$ with a symbol outside $[w]$, so there are at most $(w + 1)^k$ such sets. We have $w_J + 1 = 2^{J+1}$ and $J \le k_J$, since $k_J - J = (J - 1)(J - 2)/2 \ge 0$. Hence
\[
  \cost_2(\Us) + \cost_2(\As)
  \le 2^{(J+1)k_J} 2^{k_J} + 2^{(J+1)J} 2^J
  \le 2^{1 + (J+2)k_J}
  = 2^{(J^3 + J^2)/2 + 3},
\]
and $J < 1 + \log\log n$.
\end{proof}

\begin{remark}[The leading constant]\label{rem:depir-two-constant}
The scheme of \Cref{thm:depir-two} has the same queries and answers as the scheme of $H_J$ in \Cref{cor:lagrange-tower}, and for all sufficiently large $n$ its per-server communication is $2^{(1/2 + o(1))(\log\log n)^3}$. The upper bound follows from the bound $2^{(J^3 + J^2)/2 + 3}$ in the proof of \Cref{cor:lagrange-tower} and $J < 1 + \log\log n$. For the lower bound, $k_J \le w_J$ and $\binom{w}{k} \ge (w/k)^k$, so the query alone has at least $2^{k_J}\binom{w_J}{k_J} \ge (2w_J/k_J)^{k_J}$ bits. Since $w_J \ge 2^J$, $J(J-1)/2 < k_J \le J^2$ and $J \ge \log(1 + \log n) - 1 \ge \log\log n - 1$, this is $2^{J^3/2 - O(J^2 \log J)} = 2^{(1/2 - o(1))(\log\log n)^3}$.
\end{remark}

\subsubsection{Evaluating a lowering by interpolation}\label{sec:lowering-interp}

The coefficients $f_{j,\bb}$ are polynomials over $\F_2$ in the entries, and to split them into products of short factors we evaluate them at points over finite fields. An \emph{entry vector} over a field $E \supseteq \F_2$ on a set $B$ of positions is a vector $\by = (y_\bu)_{\bu \subseteq B} \in E^{2^B}$. Entry vectors are column vectors, and we write the linear maps between them as matrices, in bold capitals, so that $\mathbf{M}\by$ is the image of $\by$. Over $\F_2$ the value of a coefficient does not depend on the polynomial that represents it, but over a larger field it does, since there $y^2 \ne y$. We therefore evaluate $f_{j,\bb}$ at $\by$ as the multilinear polynomial of \Cref{lem:tower}, a sum of products of distinct entries.

In a lowering, a polynomial is first written with coefficients in $K$ and then projected by $\pi_*$. The projection of a product is not the product of the projections of its factors. The following identity writes the projection instead as a combination of values of the same product at points of another field $E$, which may be smaller than $K$ and need not contain it.

\begin{lemma}\label{lem:interp-functional}\leanref{lem:interp-functional}
Let $K$ and $E$ be fields of characteristic two, let $\theta \in K$, let $\psi \colon K \to \F_2$ be $\F_2$-linear, and let $\Xi \subseteq E$ be a set of $N$ elements. For $x \in \Xi$, let $L_x(X) = \prod_{x' \in \Xi \setminus \{x\}} (X - x')/(x - x')$ and
\[
  a^\psi_x = \sum_{i=0}^{N-1} \psi(\theta^i)\, [X^i] L_x(X) \in E,
\]
where $[X^i]$ denotes the coefficient of $X^i$. Then for every polynomial $g$ over $\F_2$ in a variable $X$ and further variables $\by$, of degree less than $N$ in $X$,
\[
  \psi_*\bigl(g(\theta, \by)\bigr) = \sum_{x \in \Xi} a^\psi_x\, g(x, \by)
\]
as polynomials in $\by$ over $E$, where $\psi_*$ applies $\psi$ to every coefficient.
\end{lemma}

\begin{proof}
It suffices to treat each coefficient of a monomial in $\by$, that is, $g = \sum_{i < N} g_i X^i \in \F_2[X]$. By Lagrange interpolation in $E[X]$ (\Cref{lem:char2-fields}), $g_i = \sum_{x \in \Xi} g(x)\, [X^i] L_x(X)$, and $\psi(g(\theta)) = \sum_{i < N} g_i\, \psi(\theta^i)$ because $\psi$ is $\F_2$-linear and $g_i \in \F_2$. Substituting the first identity into the second gives $\psi(g(\theta)) = \sum_{x \in \Xi} a^\psi_x\, g(x)$.
\end{proof}

\paragraph{Stage fields.}
For $j \ge 1$, let $m_j = 4(j + 1)$, let $E_j = \F_{2^{m_j}}$, let $\theta_j$ generate the multiplicative group of $E_j$, and let $\pi_j \colon E_j \to \F_2$ be the coordinate of $1$ in the basis $1, \theta_j, \dots, \theta_j^{m_j - 1}$ (\Cref{lem:char2-fields}(1)). We take $m_j = 4(j+1)$ so that, for $j \ge 2$, $E_{j-1}$ has at least $2^{2j+2}$ elements, enough interpolation points for \Cref{lem:lowering-interp,lem:two-children}. Every element of $E_j$ is $P(\theta_j)$ for a unique polynomial $P \in \F_2[X]$ of degree less than $m_j$. We never embed one stage field in another; we pass between them only through \Cref{lem:interp-functional}.

The next lemma evaluates one lowering step of stage $j$ at entry vectors over $E_j$. It is the only place where the explicit form of $\hat G$ in \Cref{lem:gap-one} is used.

\begin{lemma}\label{lem:lowering-interp}\leanref{lem:lowering-interp}
Let $j \ge 2$ and $j + 1 \le \ell \le 2j - 1$. Let $F = \sum_\bb \bl^\bb f_\bb$ be the polynomial before step $\ell$ of stage $j$ in \Cref{def:lagrange-tower}, and $F' = \sum_\bb \bl^\bb f'_\bb$ the polynomial after it. There is a set $\Xi_\ell \subseteq E_j$ of $1 + (2^j + 1)(\ell - 1) \le 4j\,2^j \le 2^{2j+1}$ elements with the following property. For every set $\bb$ with $|\bb| < \ell$ there are weights $\omega_{\ba,\bs,x} \in E_j$ and $E_j$-linear maps $\mathbf{M}_{\ba,\bs,x}$ on entry vectors over $E_j$ on $[w_j]$, for $\ba \supsetneq \bb$ with $|\ba| = \ell$, $\bs \subseteq \bb$ and $x \in \Xi_\ell$, such that for every entry vector $\by$ over $E_j$ on $[w_j]$,
\[
  f'_\bb(\by) = f_\bb(\by) + \sum_{\ba, \bs, x} \omega_{\ba,\bs,x}\, f_\ba(\mathbf{M}_{\ba,\bs,x}\by),
\]
and every coordinate $(\mathbf{M}_{\ba,\bs,x}\by)_\bu$ is an $E_j$-linear combination of $y_\bu$ and the entries $y_{\bu \cup \{p\}}$ with $p \in \ba$.
\end{lemma}

\begin{proof}
Put $D = 2^j$, and let $\Xi_\ell \subseteq E_j$ be any set of $1 + (D + 1)(\ell - 1)$ elements; this is possible because $D + 1 \le 2^{j+1}$ and $\ell - 1 \le 2j - 2$, so that $|\Xi_\ell| \le 1 + 2^{j+1}(2j - 2) < 4j\,2^j$, and $4j\,2^j \le 2^{2j+1} < |E_j|$ as $j \le 2^{j-1}$. Step $\ell$ keeps the terms with answer set $\bb$ and replaces the terms with answer sets of $\ell$ positions, so $f'_\bb = f_\bb + \sum_\ba g_{\ba,\bb}$, where $g_{\ba,\bb}$ is the coefficient of $\bl^\bb$ in the sum of the lowerings of the terms with answer set $\ba$. Fix such an $\ba$, and use the notation of \Cref{lem:gap-one} for $\ba$ ($K$, $\theta$, $e_p$, $Q$, $\alpha$ and $\pi$).

For $\bl \in \{0,1\}^\ba$, let $\mathbf{M}_{\bl}$ be the $K$-linear map on entry vectors with $(\mathbf{M}_{\bl} \by)_\bu = \sum_{p \in \ba} e_p (y_{\bu \cup \{p\}} + \lambda_p y_\bu)$. By \Cref{lem:tower}, every term $\bl^\ba y_{\bu_1} \cdots y_{\bu_D}$ of $F$ with answer set $\ba$ satisfies the hypotheses of \Cref{lem:gap-one}, and by \Cref{lem:row-forms}(2) its polynomial $\hat G$ is $\bl^\ba \prod_i y_{\bu_i} + \alpha^{Q-D} \prod_i (\mathbf{M}_{\bl} \by)_{\bu_i}$. Summing over these terms, the lowerings add up to $\pi_* \hat G_\ba$, where
\[
  \hat G_\ba = \bl^\ba f_\ba(\by) + \alpha^{Q - D} f_\ba(\mathbf{M}_{\bl} \by).
\]
The rows of each term are disjoint (proof of \Cref{lem:gap-one}), so $f_\ba(\mathbf{M}_{\bl} \by)$ is a combination of products of distinct entries, without any reduction.

By \Cref{lem:boolean-cube}, applied in the variables $\lambda_p$, $p \in \ba$, with values in the polynomials in $\by$ over $K$, the coefficient of $\bl^\bb$ in $\hat G_\ba$ is $\sum_{\bs \subseteq \bb} \hat G_\ba(\mathbf{1}_\bs, \by)$. For $\bs \subseteq \bb \subsetneq \ba$, we have $\bl^\ba = 0$ at $\bl = \mathbf{1}_\bs$, and $\alpha$ takes the value $\alpha_\bs = \sum_{p \in \ba \setminus \bs} e_p \ne 0$ there. Writing $\mathbf{M}_\bs$ for $\mathbf{M}_{\bl}$ at $\bl = \mathbf{1}_\bs$, we get
\[
  g_{\ba,\bb}(\by) = \pi_*\Bigl(\sum_{\bs \subseteq \bb} \alpha_\bs^{Q - D} f_\ba(\mathbf{M}_\bs \by)\Bigr).
\]

Now we interpolate. Every element of $K$ is $P(\theta)$ for a unique $P \in \F_2[X]$ of degree less than $\ell$. Let $S_\bs(X)$ be the polynomial for $\alpha_\bs^{Q-D}$, and let $\mathbf{M}_\bs(X)$ be the map obtained from $\mathbf{M}_\bs$ by replacing each coefficient by its polynomial. Then $S_\bs(X) f_\ba(\mathbf{M}_\bs(X) \by)$ is a polynomial over $\F_2$ of degree at most $(\ell - 1) + D(\ell - 1) < |\Xi_\ell|$ in $X$, because $f_\ba$ is a sum of products of $D$ entries, and its value at $X = \theta$ is $\alpha_\bs^{Q-D} f_\ba(\mathbf{M}_\bs \by)$. By \Cref{lem:interp-functional} with $\psi = \pi$ and $E = E_j$, there are weights $a^\pi_x \in E_j$ such that
\[
  \pi_*\bigl(\alpha_\bs^{Q-D} f_\ba(\mathbf{M}_\bs \by)\bigr) = \sum_{x \in \Xi_\ell} a^\pi_x S_\bs(x)\, f_\ba\bigl(\mathbf{M}_\bs(x) \by\bigr)
\]
as polynomials in $\by$ over $E_j$. Put $\omega_{\ba,\bs,x} = a^\pi_x S_\bs(x)$ and $\mathbf{M}_{\ba,\bs,x} = \mathbf{M}_\bs(x)$. Summing over $\bs$ and $\ba$ gives the claimed identity of polynomials, and hence of their values at every entry vector over $E_j$. The coordinate $(\mathbf{M}_\bs(x)\by)_\bu$ involves only $y_\bu$ and the entries $y_{\bu \cup \{p\}}$ with $p \in \ba$.
\end{proof}

\subsubsection{Truncating the tower}\label{sec:truncation}

We now unwind the tower from a stage $j$ down to a fixed stage $j_* < j$, the \emph{truncation stage}. For a bijection $\phi \colon [w'] \to B$ onto a set $B \subseteq [w_j]$ and an entry vector $\by$ on $[w_j]$, let $\by \circ \phi = (y_{\phi(\bu)})_{\bu \subseteq [w']}$, an entry vector on $[w']$. In the cycle lift of a design on $[w]$, the copy $F_p = \phi_p F$ of a polynomial $F = \sum_{\ba'} \bl^{\ba'} f_{\ba'}$ has the coefficient $f_{\ba'}(\by \circ \phi_p)$ at $\bl^{\phi_p(\ba')}$. \Cref{lem:stage-expansion} follows one stage of the construction and writes $f_{j,\bb}$ as a sum of products of two coefficients of $H_{j-1}$, evaluated at linear images of $\by$. \Cref{lem:two-children} applies an $\F_2$-linear functional to such a product, splits it into a product of two functionals, and moves each factor to the field $E_{j-1}$. Repeating this from stage $j$ down to $j_*$ gives \Cref{prop:truncation}.

\begin{lemma}\label{lem:stage-expansion}\leanref{lem:stage-expansion}
Let $j \ge 1$ and $w = w_{j-1}$. There is a finite set $\cB_j$ with $\log |\cB_j| \le (j + 1) + 8j(j - 1)$ and, for each $\beta \in \cB_j$, a pivot $p_\beta \in [w_j]$, sets $\ba'_\beta, \ba''_\beta \subseteq [w]$ of at most $j - 1$ positions, a set $\bb_\beta$ of at most $j$ positions contained in
\[
  \ba_\beta = \{p_\beta\} \cup \phi_{p_\beta}(\ba'_\beta) \cup \phi_{p_\beta + w}(\ba''_\beta),
\]
a weight $\omega_\beta \in E_j$, and an $E_j$-linear map $\mathbf{M}_\beta$ on entry vectors over $E_j$ on $[w_j]$, such that every coordinate $(\mathbf{M}_\beta \by)_\bu$ is a linear combination of entries $y_{\bu \cup \bv}$ with $\bv \subseteq \ba_\beta$, and for every set $\bb$ and every entry vector $\by$ over $E_j$ on $[w_j]$,
\[
  f_{j,\bb}(\by) = \sum_{\beta \in \cB_j :\, \bb_\beta = \bb} \omega_\beta\, f_{j-1,\ba'_\beta}\bigl((\mathbf{M}_\beta \by) \circ \phi_{p_\beta}\bigr)\, f_{j-1,\ba''_\beta}\bigl((\mathbf{M}_\beta \by) \circ \phi_{p_\beta + w}\bigr).
\]
\end{lemma}

\begin{proof}
Since $\{p\}$, $B_p$ and $B_{p+w}$ are disjoint, the coefficient of $\bl^\bb$ in $H_{j-1}^\uparrow$ is the sum of $f_{j-1,\ba'}(\by \circ \phi_p)\, f_{j-1,\ba''}(\by \circ \phi_{p+w})$ over all triples $(p, \ba', \ba'')$, with $\ba', \ba''$ of at most $j - 1$ positions (\Cref{lem:tower}), for which $\{p\} \cup \phi_p(\ba') \cup \phi_{p+w}(\ba'') = \bb$. The two factors involve entries on disjoint blocks, so each product is a sum of products of distinct entries. For $j = 1$ there are no lowering steps, and this proves the lemma with $\omega_\beta = 1$, $\mathbf{M}_\beta$ the identity and $\bb_\beta = \ba_\beta = \{p_\beta\}$, as $\ba'_\beta = \ba''_\beta = \emptyset$.

For $j \ge 2$ we follow each triple through the lowering steps. A label $\beta \in \cB_j$ consists of a triple $(p, \ba', \ba'')$ and, for each step $\ell = 2j - 1, \dots, j + 1$, either the word ``keep'' or a triple $(\bb', \bs, x)$ with $\bs \subseteq \bb'$ and $x \in \Xi_\ell$. Along the steps the label has a current answer set, which starts as $\ba_\beta$ and becomes $\bb'$ at each step with a triple. We keep only the labels in which, at each step $\ell$ with a triple, the current answer set $\ba$ has exactly $\ell$ positions and $\bb' \subsetneq \ba$, and at each step with ``keep'' the current answer set has fewer than $\ell$ positions. Let $\bb_\beta$ be the final answer set, let $\omega_\beta$ be the product of the weights $\omega_{\ba,\bs,x}$ of \Cref{lem:lowering-interp} over the steps with a triple, and let $\mathbf{M}_\beta$ be the composition of their maps $\mathbf{M}_{\ba,\bs,x}$, the map of the last step applied first.

We claim that after each step, the coefficient of every $\bl^\bb$ is the sum, over the prefixes of labels that end at that step whose current answer set is $\bb$, of the expressions in the lemma. This holds after the lift. If it holds before step $\ell$, then \Cref{lem:lowering-interp} expresses each new coefficient through the old coefficients $f_\bb$ and $f_\ba$, the latter at the points $\mathbf{M}_{\ba,\bs,x}\by$; since the claim holds at every entry vector over $E_j$, we may substitute it at these points. This proves the claim, and after the last step it is the lemma. At the last step, $\ell = j + 1$, the current answer set either has fewer than $j + 1$ positions and is kept, or becomes a proper subset of a set of $j + 1$ positions; so $|\bb_\beta| \le j$.

Each map $\mathbf{M}_{\ba,\bs,x}$ moves an entry $y_\bu$ only to entries $y_{\bu \cup \{p\}}$ with $p$ in the current answer set, which is contained in $\ba_\beta$, so the composition $\mathbf{M}_\beta$ has the stated form. For the count, there are $w_j < 2^{j+1}$ pivots and, by the count in \Cref{cor:lagrange-tower}, at most $(w + 1)^{j-1} = 2^{j(j-1)}$ choices for each of $\ba'$ and $\ba''$. As $|\ba_\beta| \le 2j - 1$, each of the $j - 1$ steps has at most $1 + 2^{2j-1} 2^{2j-1} 2^{2j+1} \le 2^{6j}$ choices. Hence $\log|\cB_j| \le (j + 1) + 2j(j - 1) + 6j(j - 1)$.
\end{proof}

\begin{lemma}\label{lem:two-children}\leanref{lem:two-children}
Let $j \ge 2$, let $w = w_{j-1}$, and let $\psi \colon E_j \to \F_2$ be $\F_2$-linear. There is a finite set $\cC_j$, which does not depend on $\psi$, with $\log|\cC_j| \le 40j^2$, and for each $\rho \in \cC_j$ there are a label $\beta = \beta_\rho \in \cB_j$, with $p = p_\beta$, $\F_2$-linear functionals $\psi'_\rho, \psi''_\rho \colon E_{j-1} \to \F_2$, and $\F_2$-linear maps $\mathbf{M}'_\rho, \mathbf{M}''_\rho$ from entry vectors over $E_j$ on $[w_j]$ to entry vectors over $E_{j-1}$ on $[w]$, with the following properties: the coordinate $(\mathbf{M}'_\rho\by)_\bu$ depends only on the entries $y_{\phi_p(\bu) \cup \bv}$ with $\bv \subseteq \ba_\beta$, the coordinate $(\mathbf{M}''_\rho\by)_\bu$ depends only on the entries $y_{\phi_{p+w}(\bu) \cup \bv}$ with $\bv \subseteq \ba_\beta$, and for every set $\bb$ and every entry vector $\by$ over $E_j$ on $[w_j]$,
\[
  \psi\bigl(f_{j,\bb}(\by)\bigr) = \sum_{\rho \in \cC_j :\, \bb_{\beta_\rho} = \bb} \psi'_\rho\bigl(f_{j-1,\ba'_{\beta_\rho}}(\mathbf{M}'_\rho \by)\bigr)\, \psi''_\rho\bigl(f_{j-1,\ba''_{\beta_\rho}}(\mathbf{M}''_\rho \by)\bigr).
\]
\end{lemma}

\begin{proof}
First we split each product of \Cref{lem:stage-expansion}. Fix $\beta \in \cB_j$, write $g'$ and $g''$ for its two factors $f_{j-1,\ba'_\beta}((\mathbf{M}_\beta\by) \circ \phi_p)$ and $f_{j-1,\ba''_\beta}((\mathbf{M}_\beta\by) \circ \phi_{p+w})$, and let $\chi_1, \dots, \chi_{m_j}$ be the coordinate functionals of the basis $1, \theta_j, \dots, \theta_j^{m_j - 1}$ of $E_j$ over $\F_2$, with $\chi_i$ the coefficient of $\theta_j^{i-1}$. Then $g' = \sum_i \chi_i(g')\, \theta_j^{i-1}$, and since $\chi_i(g') \in \F_2$ and $\psi$ is $\F_2$-linear,
\[
  \psi(\omega_\beta g' g'') = \sum_{i \in [m_j]} \chi_i(g')\, \psi_{\beta,i}(g''),
  \qquad\text{where } \psi_{\beta,i}(c) = \psi(\omega_\beta \theta_j^{i-1} c).
\]
By \Cref{lem:stage-expansion}, $\psi(f_{j,\bb}(\by))$ is the sum of these expressions over the labels $\beta$ with $\bb_\beta = \bb$.

Next we move each factor to $E_{j-1}$. Let $f$ be a coefficient of $H_{j-1}$, and let $\by'$ be an entry vector over $E_j$ on $[w]$. Write $y'_\bu = P_\bu(\theta_j)$ with $P_\bu \in \F_2[X]$ of degree less than $m_j$. By \Cref{lem:tower}, $f$ is a sum of products of $2^{j-1}$ entries, so $f((P_\bu(X))_\bu)$ is a polynomial over $\F_2$ of degree at most $2^{j-1}(m_j - 1)$. Let $\Xi' \subseteq E_{j-1}$ be a set of $1 + 2^{j-1}(m_j - 1) = 1 + 2^{j-1}(4j + 3) \le 2^{2j+2} \le |E_{j-1}|$ elements. For $x \in \Xi'$, let $R_x \by'$ be the entry vector over $E_{j-1}$ with coordinates $P_\bu(x)$; the map $R_x$ is $\F_2$-linear and acts on each coordinate separately. \Cref{lem:interp-functional}, with $K = E_j$, $\theta = \theta_j$, $E = E_{j-1}$ and the functional $\chi_i$, gives weights $a^{\chi_i}_x \in E_{j-1}$ with $\chi_i(f(\by')) = \sum_{x \in \Xi'} a^{\chi_i}_x f(R_x \by')$. The left side lies in $\F_2$, and $\pi_{j-1}$ is $\F_2$-linear and fixes $0$ and $1$, so
\[
  \chi_i\bigl(f(\by')\bigr) = \sum_{x \in \Xi'} \pi_{j-1}\bigl(a^{\chi_i}_x\, f(R_x \by')\bigr).
\]
Likewise, the functional $\psi_{\beta,i}$ gives weights $a^{\psi_{\beta,i}}_x \in E_{j-1}$ and the same identity with $\psi_{\beta,i}$ in place of $\chi_i$.

Apply these identities to $\chi_i(g')$, with $\by' = (\mathbf{M}_\beta\by) \circ \phi_p$, and to $\psi_{\beta,i}(g'')$, with $\by' = (\mathbf{M}_\beta\by) \circ \phi_{p+w}$, and multiply out. The labels are $\rho = (\beta, i, x', x'')$ with $x', x'' \in \Xi'$, and
\begin{align*}
  \mathbf{M}'_\rho \by &= R_{x'}\bigl((\mathbf{M}_\beta\by) \circ \phi_p\bigr), &
  \psi'_\rho(c) &= \pi_{j-1}(a^{\chi_i}_{x'} c), \\
  \mathbf{M}''_\rho \by &= R_{x''}\bigl((\mathbf{M}_\beta\by) \circ \phi_{p+w}\bigr), &
  \psi''_\rho(c) &= \pi_{j-1}(a^{\psi_{\beta,i}}_{x''} c).
\end{align*}
These maps are $\F_2$-linear, and since $R_x$ acts coordinatewise, their supports follow from those of $\mathbf{M}_\beta$ in \Cref{lem:stage-expansion}. Finally, $|\cC_j| \le |\cB_j|\, m_j\, |\Xi'|^2$ and $m_j = 4(j + 1) \le 2^{j+3}$, so $\log|\cC_j| \le (j + 1) + 8j(j - 1) + (j + 3) + 2(2j + 2) = 8j^2 - 2j + 8 \le 40j^2$.
\end{proof}

\begin{proposition}\label{prop:truncation}\leanref{prop:truncation}
Let $1 \le j_* < j$, let $d = 2^{j - j_*}$, and let $\psi \colon E_j \to \F_2$ be $\F_2$-linear. There is a finite set $\cP$ of \emph{path labels}, which does not depend on $\psi$, with $\log|\cP| \le c_{\mathrm{tr}} d$, where $c_{\mathrm{tr}} = c_{\mathrm{tr}}(j_*) = O(j_*^2)$ depends only on $j_*$, and for each $\eta \in \cP$ there are:
\begin{enumerate}[leftmargin=2em]
  \item a set $\bb_\eta$ of at most $j$ positions and a set $\bv_\eta \supseteq \bb_\eta$ of at most $(2j_* + 3)d$ positions;
  \item pairwise disjoint sets $B_{\eta,1}, \dots, B_{\eta,d} \subseteq [w_j]$ of $w_{j_*}$ positions each, the \emph{terminal blocks}, with bijections $\phi_{\eta,\nu} \colon [w_{j_*}] \to B_{\eta,\nu}$, such that $\bv_\eta$ and the terminal blocks together cover $[w_j]$;
  \item for each $\nu \in [d]$, a set $\ba_{\eta,\nu} \subseteq [w_{j_*}]$, an $\F_2$-linear functional $\psi_{\eta,\nu} \colon E_{j_*} \to \F_2$, and an $\F_2$-linear map $\mathbf{M}_{\eta,\nu}$ from entry vectors over $E_j$ on $[w_j]$ to entry vectors over $E_{j_*}$ on $[w_{j_*}]$, whose coordinate $(\mathbf{M}_{\eta,\nu}\by)_\bu$ depends only on the entries $y_{\phi_{\eta,\nu}(\bu) \cup \bv}$ with $\bv \subseteq \bv_\eta$;
\end{enumerate}
such that for every set $\bb$ and every entry vector $\by$ over $E_j$ on $[w_j]$,
\begin{equation}\label{eq:truncation}
  \psi\bigl(f_{j,\bb}(\by)\bigr) = \sum_{\eta \in \cP :\, \bb_\eta = \bb}\ \prod_{\nu \in [d]} \psi_{\eta,\nu}\bigl(f_{j_*,\ba_{\eta,\nu}}(\mathbf{M}_{\eta,\nu} \by)\bigr).
\end{equation}
For $\psi = \pi_j$ and a binary entry vector $\by$, the left side is $f_{j,\bb}(\by)$.
\end{proposition}

\begin{proof}
We prove, by induction on $j - j_*$, the statement with the bounds
\[
  \log|\cP| \le \sum_{j' = j_* + 1}^{j} 2^{j - j'}\, 40 j'^2
  \qquad\text{and}\qquad
  |\bv_\eta| \le \sum_{j' = j_* + 1}^{j} 2^{j - j'} (2j' - 1),
\]
and evaluate the sums at the end. Let $w = w_{j-1}$. For $j = j_* + 1$, \Cref{lem:two-children} gives the statement, with $\cP = \cC_j$; for $\rho \in \cC_j$ and $\beta = \beta_\rho$, we take $\bb_\rho = \bb_\beta$, $\bv_\rho = \ba_\beta$ (of at most $2j - 1$ positions), the terminal blocks $B_p$ and $B_{p+w}$ with the bijections $\phi_p$ and $\phi_{p+w}$, where $p = p_\beta \in \ba_\beta$, and the maps $\mathbf{M}'_\rho$ and $\mathbf{M}''_\rho$.

Let $j > j_* + 1$, and let $\cP'$ be the set of path labels from stage $j - 1$ to $j_*$, with $d/2$ terminal blocks. Apply \Cref{lem:two-children} at stage $j$, and then the induction hypothesis to each of the two factors, with the functionals $\psi'_\rho$ and $\psi''_\rho$ and the entry vectors $\mathbf{M}'_\rho\by$ and $\mathbf{M}''_\rho\by$; this is possible because $\cP'$ does not depend on the functional. Multiplying out gives~\eqref{eq:truncation} with the path labels $\eta = (\rho, \eta', \eta'')$, where $\rho \in \cC_j$, $\eta', \eta'' \in \cP'$, $\bb_{\eta'} = \ba'_{\beta_\rho}$ and $\bb_{\eta''} = \ba''_{\beta_\rho}$. With $\beta = \beta_\rho$ and $p = p_\beta$, put $\bb_\eta = \bb_\beta$ and $\bv_\eta = \ba_\beta \cup \phi_p(\bv_{\eta'}) \cup \phi_{p+w}(\bv_{\eta''})$. The terminal blocks of $\eta$ are the images under $\phi_p$ of those of $\eta'$ and the images under $\phi_{p+w}$ of those of $\eta''$, with the composed bijections, and the maps are the products $\mathbf{M}_{\eta',\nu}\mathbf{M}'_\rho$ and $\mathbf{M}_{\eta'',\nu}\mathbf{M}''_\rho$.

These have the required properties. The blocks of $\eta'$ and $\bv_{\eta'}$ cover $[w]$, so their images under $\phi_p$ cover $B_p$; likewise for $B_{p+w}$, and $p \in \ba_\beta \subseteq \bv_\eta$, so the blocks and $\bv_\eta$ cover $[w_j]$. The coordinate $(\mathbf{M}_{\eta',\nu} \mathbf{M}'_\rho \by)_\bu$ depends only on the coordinates $(\mathbf{M}'_\rho\by)_{\bu'}$ with $\bu' = \phi_{\eta',\nu}(\bu) \cup \bv'$, $\bv' \subseteq \bv_{\eta'}$, and these depend only on the entries $y_{\phi_p(\bu') \cup \bv}$ with $\bv \subseteq \ba_\beta$. Here $\phi_p(\bu') \cup \bv = \phi_p(\phi_{\eta',\nu}(\bu)) \cup \phi_p(\bv') \cup \bv$, and $\phi_p(\bv') \cup \bv \subseteq \bv_\eta$. The two bounds follow from $\log|\cP| \le 40j^2 + 2\max\log|\cP'|$ and $|\bv_\eta| \le (2j - 1) + |\bv_{\eta'}| + |\bv_{\eta''}|$.

With $i = j' - j_*$, so that $2^{j - j'} = d\,2^{-i}$, and with $\sum_{i \ge 1} 2^{-i} = 1$, $\sum_{i \ge 1} i\,2^{-i} = 2$ and $\sum_{i \ge 1} i^2\, 2^{-i} = 6$, a direct calculation bounds the two sums by $c_{\mathrm{tr}} d$ and $(2j_* + 3)d$, where
\[
  c_{\mathrm{tr}} = 40(j_*^2 + 4j_* + 6).
\]
In the case $j = j_* + 1$ and in the induction step, $\bb_\eta = \bb_\beta$ for a label $\beta \in \cB_j$, so $|\bb_\eta| \le j$ by \Cref{lem:stage-expansion}. Finally, for binary $\by$, $f_{j,\bb}(\by) \in \F_2$, and $\pi_j$ fixes $0$ and $1$.
\end{proof}

\subsubsection{Block summaries and the two-server scheme}\label{sec:depir-two-proof}

In this subsection, $1 \le j_* < j$, and $d$, $c_{\mathrm{tr}}$, $\cP$ and the data of each path label are as in \Cref{prop:truncation} with $\psi = \pi_j$. We consider the scheme of $H_j$ (\Cref{thm:design-to-pir}) over an alphabet $\Sigma$ with $q \ge 2$ letters, with the dictionaries $\Us$ and $\As$ of all subsets of $[w_j]$ with at most $k_j$ and at most $j$ positions, respectively; \Cref{sec:depir-t} uses alphabets with $q > 2$. For a table family $Y$ we put $Y_\bs = 0$ for $\bs \notin \Us$, so that $Y[z]_\bs = Y_\bs(z_\bs)$ for all $\bs$. For a record $z \in \Sigma^{w_j}$ and a bijection $\phi \colon [w'] \to B$, let $z \circ \phi \in \Sigma^{w'}$ be the word with letters $z_{\phi(r)}$, $r \in [w']$. Put
\[
  \mu(q) = m_{j_*} (w_{j_*} + 1)^{k_{j_*}} q^{k_{j_*}}.
\]
Fix a path label $\eta$ and a word $\gamma \in \Sigma^{\bv_\eta}$. A word on a set $\bs$ of positions is \emph{consistent} if it agrees with $\gamma$ on $\bs \cap \bv_\eta$. On the records $z$ with $z_{\bv_\eta} = \gamma$, the next lemma makes each factor in~\eqref{eq:truncation} a function of a short string computed from the query alone, the block summary, and of the letters of $z$ in one terminal block.

\begin{lemma}\label{lem:block-summary}\leanref{lem:block-summary}
Let $\eta \in \cP$, $\gamma \in \Sigma^{\bv_\eta}$ and $\nu \in [d]$. There are an $\F_2$-linear map $Y \mapsto \mathbf{h}_{\eta,\gamma,\nu}(Y)$ from table families to $\{0,1\}^{\mu(q)}$, the \emph{block summary}, and a function $\Phi_{\eta,\gamma,\nu} \colon \{0,1\}^{\mu(q)} \times \Sigma^{w_{j_*}} \to \F_2$, such that:
\begin{enumerate}[leftmargin=2em]
  \item for every table family $Y$ and every record $z$ with $z_{\bv_\eta} = \gamma$,
  \[
    \psi_{\eta,\nu}\bigl(f_{j_*,\ba_{\eta,\nu}}(\mathbf{M}_{\eta,\nu} Y[z])\bigr) = \Phi_{\eta,\gamma,\nu}\bigl(\mathbf{h}_{\eta,\gamma,\nu}(Y),\, z \circ \phi_{\eta,\nu}\bigr);
  \]
  \item $\Phi_{\eta,\gamma,\nu}(\mathbf{h}, \sigma) = 0$ whenever the word on $B_{\eta,\nu}$ with the letters $\sigma$ is not consistent;
  \item for every $\sigma \in \Sigma^{w_{j_*}}$, the function $Y \mapsto \Phi_{\eta,\gamma,\nu}(\mathbf{h}_{\eta,\gamma,\nu}(Y), \sigma)$ is a polynomial of degree at most $2^{j_*}$ in the bits of $Y$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $\phi = \phi_{\eta,\nu}$, $\mathbf{M} = \mathbf{M}_{\eta,\nu}$ and $f = f_{j_*,\ba_{\eta,\nu}}$. For binary $\by$, the coordinate $(\mathbf{M}\by)_\bu$ is an $\F_2$-linear function of the entries $y_{\phi(\bu) \cup \bv}$ with $\bv \subseteq \bv_\eta$ (\Cref{prop:truncation}), so $(\mathbf{M}\by)_\bu = \sum_{\bv \subseteq \bv_\eta} c_{\bu,\bv}\, y_{\phi(\bu) \cup \bv}$ with $c_{\bu,\bv} \in E_{j_*}$. A consistent word $\varsigma$ on $\phi(\bu)$ extends, for each $\bv \subseteq \bv_\eta$, to a unique word $\varsigma_\bv$ on $\phi(\bu) \cup \bv$ that agrees with $\gamma$ on $\bv$. For a set $\bu \subseteq [w_{j_*}]$ with at most $k_{j_*}$ positions and a word $\sigma' \in \Sigma^\bu$, let $\varsigma$ be the word on $\phi(\bu)$ with the letters $\sigma'$, and put
\[
  h_\bu(\sigma') = \sum_{\bv \subseteq \bv_\eta} c_{\bu,\bv}\, Y_{\phi(\bu) \cup \bv}(\varsigma_\bv) \in E_{j_*}
\]
if $\varsigma$ is consistent, and $h_\bu(\sigma') = 0$ otherwise. The block summary $\mathbf{h}_{\eta,\gamma,\nu}(Y)$ lists the coordinates over $\F_2$ of all the values $h_\bu(\sigma')$, padded with zeros. It is $\F_2$-linear in $Y$, and it has at most $m_{j_*} \sum_{|\bu| \le k_{j_*}} q^{|\bu|} \le \mu(q)$ bits, by the count of sets in \Cref{cor:lagrange-tower}.

If the word on $B_{\eta,\nu}$ with the letters $\sigma$ is consistent, let $\Phi_{\eta,\gamma,\nu}(\mathbf{h}, \sigma) = \psi_{\eta,\nu}(f(\by[\sigma]))$, where $\by[\sigma]_\bu = h_\bu(\sigma_\bu)$ for $|\bu| \le k_{j_*}$ and $\by[\sigma]_\bu = 0$ otherwise, with $\sigma_\bu$ the restriction of $\sigma$ to $\bu$ and $h_\bu$ read from $\mathbf{h}$; otherwise let it be $0$. This gives~(2). For~(1), let $z_{\bv_\eta} = \gamma$ and $\sigma = z \circ \phi$. The word $z_{\phi(\bu)}$ is consistent and $z_{\phi(\bu) \cup \bv}$ is its extension that agrees with $\gamma$ on $\bv$, so $(\mathbf{M} Y[z])_\bu = h_\bu(\sigma_\bu)$ for every $\bu$ with at most $k_{j_*}$ positions. As $f$ involves only entries $y_\bu$ with $|\bu| \le k_{j_*}$ (\Cref{lem:tower}), (1) follows.

For~(3), fix $\sigma$ such that the word on $B_{\eta,\nu}$ is consistent. Each $\by[\sigma]_\bu$ is an $E_{j_*}$-valued $\F_2$-linear function of $Y$. In coordinates over a basis of $E_{j_*}$, multiplication is $\F_2$-bilinear, so every coordinate of a product of $2^{j_*}$ such functions is a polynomial of degree at most $2^{j_*}$ in the bits of $Y$. By \Cref{lem:tower}, $f$ is a sum of such products, and $\psi_{\eta,\nu}$ is $\F_2$-linear.
\end{proof}

We now tabulate the answers. For an array $\hat\xi \in \{0,1\}^{\Sigma^{w_j}}$, let $\DB'_{\hat\xi}$ be the string with the following bit for every path label $\eta \in \cP$, every word $\gamma \in \Sigma^{\bv_\eta}$, and all $\mathbf{h}_1, \dots, \mathbf{h}_d \in \{0,1\}^{\mu(q)}$:
\[
  \DB'_{\hat\xi}[\eta, \gamma, \mathbf{h}_1, \dots, \mathbf{h}_d] = \sum_{z :\, z_{\bv_\eta} = \gamma} \hat\xi_z \prod_{\nu \in [d]} \Phi_{\eta,\gamma,\nu}\bigl(\mathbf{h}_\nu,\, z \circ \phi_{\eta,\nu}\bigr).
\]
The answer to a table family $Y$ is a sum of bits of $\DB'_{\hat\xi}$ read at the block summaries of $Y$:

\begin{lemma}\label{lem:tabulated-answer}\leanref{lem:tabulated-answer}
Let $\hat\xi \in \{0,1\}^{\Sigma^{w_j}}$.
\begin{enumerate}[leftmargin=2em]
  \item For every table family $Y$, every $\bb \in \As$ and every $\gamma_0 \in \Sigma^\bb$,
  \[
    \Ans(\hat\xi, Y)_{\bb,\gamma_0} = \sum_{\eta :\, \bb_\eta = \bb}\ \sum_{\gamma \in \Sigma^{\bv_\eta} :\, \gamma_\bb = \gamma_0} \DB'_{\hat\xi}\bigl[\eta, \gamma, \mathbf{h}_{\eta,\gamma,1}(Y), \dots, \mathbf{h}_{\eta,\gamma,d}(Y)\bigr].
  \]
  \item There are at most $2^{(c_{\mathrm{tr}} + (2j_* + 3)\log q)d}$ pairs $(\eta, \gamma)$ with $\eta \in \cP$ and $\gamma \in \Sigma^{\bv_\eta}$, and $\DB'_{\hat\xi}$ has $2^{d\mu(q)}$ bits for each of them. The bits of $\DB'_{\hat\xi}$ depend only on $\hat\xi$, and the positions read in~(1), one for each pair, depend only on $Y$. Each pair $(\eta, \gamma)$ occurs in~(1) for exactly one coordinate, $(\bb_\eta, \gamma_{\bb_\eta})$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By the definition of the answer (\Cref{sec:design-to-pir}), by~\eqref{eq:truncation} at the binary entry vectors $Y[z]$, and by \Cref{lem:block-summary}(1),
\begin{align*}
  \Ans(\hat\xi, Y)_{\bb,\gamma_0}
  &= \sum_{z :\, z_\bb = \gamma_0} \hat\xi_z\, f_{j,\bb}(Y[z])
   = \sum_{z :\, z_\bb = \gamma_0} \hat\xi_z \sum_{\eta :\, \bb_\eta = \bb}\ \prod_{\nu \in [d]} \psi_{\eta,\nu}\bigl(f_{j_*,\ba_{\eta,\nu}}(\mathbf{M}_{\eta,\nu} Y[z])\bigr) \\
  &= \sum_{\eta :\, \bb_\eta = \bb}\ \sum_{\gamma :\, \gamma_\bb = \gamma_0}\ \sum_{z :\, z_{\bv_\eta} = \gamma} \hat\xi_z \prod_{\nu \in [d]} \Phi_{\eta,\gamma,\nu}\bigl(\mathbf{h}_{\eta,\gamma,\nu}(Y),\, z \circ \phi_{\eta,\nu}\bigr),
\end{align*}
where we split the records according to their letters $\gamma$ on $\bv_\eta \supseteq \bb$. The inner sum is the bit of $\DB'_{\hat\xi}$ at $(\eta, \gamma, \mathbf{h}_{\eta,\gamma,1}(Y), \dots, \mathbf{h}_{\eta,\gamma,d}(Y))$.

(2) By \Cref{prop:truncation}, $|\cP| \le 2^{c_{\mathrm{tr}} d}$ and $|\bv_\eta| \le (2j_* + 3)d$, which bounds the number of pairs. The bits of $\DB'_{\hat\xi}$ are determined by $\hat\xi$ and the fixed functions $\Phi_{\eta,\gamma,\nu}$, and the block summaries by $Y$. By \Cref{prop:truncation}, $|\bb_\eta| \le j$, so every set $\bb_\eta$ lies in $\As$, and each pair $(\eta, \gamma)$ occurs in~(1) for exactly one coordinate, $(\bb_\eta, \gamma_{\bb_\eta})$. Hence each bit of $\Ans(\hat\xi, Y)$ is the sum of the bits read for a fixed set of pairs, and these sets are disjoint. So a fixed circuit of at most as many XOR gates as pairs computes $\Ans(\hat\xi, Y)$ from the bits read.
\end{proof}

\paragraph{The scheme.}
Let $0 < \varepsilon \le 1$, and let $j_* \ge 1$ be the least integer with
\begin{equation}\label{eq:depir-two-stage}
  c_{\mathrm{tr}} + 2j_* + 3 \le \varepsilon\, 2^{j_*}, \qquad\text{where } c_{\mathrm{tr}} = c_{\mathrm{tr}}(j_*) \text{ is as in \Cref{prop:truncation}};
\end{equation}
it exists because the left side is $O(j_*^2)$. Let $J$ be as in \Cref{cor:lagrange-tower}. If $J \le j_*$, we use the scheme of $H_J$ from \Cref{cor:lagrange-tower} and store its answers to all queries (see the proof below). If $J > j_*$, we take $j = J$ and $\Sigma = \{0,1\}$ in \Cref{prop:truncation,lem:block-summary,lem:tabulated-answer}, so that $d = 2^{J - j_*}$ and $q = 2$. Records are words in $\{0,1\}^{w_J}$, and $\xi \in \{0,1\}^{\{0,1\}^{w_J}}$ is the database extended by zeros, as in \Cref{thm:design-to-pir}.

\textbf{Preprocessing.} Store the string $\DB' = \DB'_\xi$ of \Cref{lem:tabulated-answer}.

\textbf{Query and reconstruction.} As in the scheme of $H_J$.

\textbf{Answer.} On a table family $Y$, read, for each pair $(\eta, \gamma)$ with $\eta \in \cP$ and $\gamma \in \{0,1\}^{\bv_\eta}$, the bit
\[
  \DB'\bigl[\eta, \gamma, \mathbf{h}_{\eta,\gamma,1}(Y), \dots, \mathbf{h}_{\eta,\gamma,d}(Y)\bigr].
\] For each $\bb \in \As$ and $\gamma_0 \in \{0,1\}^\bb$, output the sum of the bits read for the pairs $(\eta, \gamma)$ with $\bb_\eta = \bb$ and $\gamma_\bb = \gamma_0$.

\begin{proof}[Proof of \Cref{thm:depir-two}]
Let $J > j_*$. By \Cref{lem:tabulated-answer}(1), the output for $(\bb, \gamma_0)$ is the bit $\Ans(\xi, Y)_{\bb,\gamma_0}$ of the scheme of $H_J$. So the scheme has the same queries and answers as the scheme of $H_J$, and by \Cref{cor:lagrange-tower} it is a correct and private PIR scheme in which each server receives and sends together $2^{O((\log\log n)^3)}$ bits, with a constant that does not depend on $\varepsilon$.

By \Cref{lem:tabulated-answer}(2), each server reads one bit for each pair, and as each pair occurs in~(1) for exactly one coordinate, it adds them with a fixed XOR circuit (\Cref{def:xor-probe}) with at most as many gates as probes. The number of probes is the number of pairs, at most $2^{(c_{\mathrm{tr}} + 2j_* + 3)d}$. Since $2^J < 1 + \log n$, we have $d < (1 + \log n)\, 2^{-j_*}$, and by~\eqref{eq:depir-two-stage} there are fewer than $2^{\varepsilon(1 + \log n)} = (2n)^\varepsilon$ probes. By \Cref{lem:tabulated-answer}(2), the storage is at most $2^{(c_{\mathrm{tr}} + 2j_* + 3)d}\, 2^{d\mu(2)}$, also in the layout of \Cref{sec:depir-time}, and this is less than $(2n)^{\alpha(\varepsilon)}$ for
\[
  \alpha(\varepsilon) = \varepsilon + 2^{-j_*}\mu(2) = \varepsilon + 4(j_* + 1)\, 2^{(j_* + 2)k_{j_*} - j_*},
\]
as $m_{j_*} = 4(j_* + 1)$ and $w_{j_*} + 1 = 2^{j_* + 1}$. With $j$ in place of $j_*$, the left side of~\eqref{eq:depir-two-stage} is $O(j^2)$, so it is at most $2^{j/2} \le \varepsilon\, 2^{j}$ for every $j$ that is at least an absolute constant and at least $2\log(1/\varepsilon)$. Hence $j_* = O(\log(2/\varepsilon))$, and since $k_{j_*} \le j_*^2$, $\log \alpha(\varepsilon) = O(j_*^3) = O(\log^3(2/\varepsilon))$.

If $J \le j_*$, then $\log n < 2^{J+1} \le 2^{j_* + 1}$, so for fixed $\varepsilon$ there are finitely many such $n$. For them, each server of the scheme of $H_J$ stores its answer to every query and reads one stored bit for each bit of its answer, with no gates. So the scheme is defined for every $n \ge 2$, and for these $n$ its storage, probes and gates are $O_\varepsilon(1)$.

The running times are proved in \Cref{sec:depir-time}: by \Cref{lem:depir-two-time,lem:client-time}, and by \Cref{lem:preprocess-time} with $|\DB'| = O_\varepsilon(n^{\alpha(\varepsilon)})$; the bound of \Cref{lem:client-time}(1) is $2^{O((\log\log n)^3)}$, with a constant that does not depend on $\varepsilon$, as $J < 1 + \log\log n$.
\end{proof}

\begin{remark}[The exponent for $\varepsilon = 1$]\label{rem:alpha-one}
For $\varepsilon = 1$, \eqref{eq:depir-two-stage} gives $j_* = 14$, as $c_{\mathrm{tr}}(14) + 31 = 10351 \le 2^{14}$ and $c_{\mathrm{tr}}(j) + 2j + 3 > 2^{j}$ for $j \le 13$. With $k_{14} = 92$, the formula for $\alpha(\varepsilon)$ in the proof of \Cref{thm:depir-two} gives $\alpha(1) = 1 + 60 \cdot 2^{1458} < 2^{1464}$.
\end{remark}

\begin{remark}[Concrete costs]\label{rem:concrete-costs}
Our results are asymptotic, and the concrete costs of our constructions are galactic. Besides the storage exponent of \Cref{rem:alpha-one}, the communication bounds take effect only for very large~$n$. Ignoring the $o(1)$ terms, the communication $2^{(\log\log n)^3/2}$ of \Cref{thm:depir-two} (\Cref{rem:depir-two-constant}) crosses below $n$ at $\log n \approx 256$, and below $n^{1/2}$, which is less than the online server work of the earlier two-server schemes with preprocessing~\cite{BIM00,HR26a}, at $\log n \approx 982$. Likewise, the bound $2^{c^*(\log\log n)^2}$ of \Cref{thm:main-sharp}, with $c^* < 3.777$, crosses below $n$ at $\log n \approx 234$, and below $n^{1/3}$, the order of the communication of the two-server scheme of~\cite{CGKS98}, at $\log n \approx 1180$.
\end{remark}

\subsection{Privacy against \texorpdfstring{$t$}{t} servers}\label{sec:depir-t}

The main result of this subsection is the following theorem.

\begin{theorem}[$t$-private doubly-efficient PIR]\label{thm:depir-t}\leanref{thm:depir-t}
Let $t \ge 1$ be an integer, $r = \lceil \log(t+1) \rceil$, and $\varepsilon > 0$. There is an exponent $\alpha$, depending only on $t$ and $\varepsilon$, such that for all sufficiently large $n$ there is a one-round PIR scheme for $n$-bit databases with $t + 1$ servers, perfectly $t$-private and always correct, with total communication $2^{O_{t,\varepsilon}((\log\log n)^{2r+1})}$, storage $O_{t,\varepsilon}(n^\alpha)$, and $O_{t,\varepsilon}(n^\varepsilon)$ probes and XOR gates per answer. On a word RAM (\Cref{def:word-ram}), each server computes its answer from $\DB'$ and its query in time $O_{t,\varepsilon}(n^\varepsilon)$, the client runs in time $2^{O_{t,\varepsilon}((\log\log n)^{2r+1})}$, and the preprocessing takes time $O_{t,\varepsilon}(n^\alpha \log n)$.
\end{theorem}

For $t = 1$ we have $r = 1$, and the theorem follows from \Cref{thm:depir-two}. The constant in the exponent of the communication depends on $\varepsilon$. A bound in which it does not, with exponent $3r$ in place of $2r + 1$, holds for the same schemes:

\begin{remark}[A bound uniform in $\varepsilon$]\label{rem:depir-t-uniform}
For all $n \ge 4$, the schemes in the proof of \Cref{thm:depir-t} have total communication $2^{O_t((\log\log n)^{3r})}$, where the constant in $O_t(\cdot)$ does not depend on $\varepsilon$. We prove this after the theorem.
\end{remark}

We use the server tree of \Cref{sec:t-private}: a two-server scheme at the root, and for each of its two servers a subtree of servers that retrieves the answer of that server privately, as if the answer were a database (\Cref{prop:fork}). A server of a subtree must therefore compute an answer of its parent, a sum over records of values of the coefficients $f_{j,\bb}$, with few probes. By \Cref{prop:truncation,lem:block-summary}, each bit of such an answer is a sum of values of product tasks (\Cref{def:product-task}) over the alphabet of words on a terminal block, with one component for each path label $\eta$ and each word $\gamma$ on $\bv_\eta$, and with selectors given by block summaries. There are $n^{O(\varepsilon)}$ such components, too many to send a separate mask for each. All their selectors, however, are polynomials of low degree in one short string, the query of the parent. So one mask in the space of coefficients of these polynomials hides all of them, and the answers can be compressed to the coefficients of the polynomial that the client evaluates (\Cref{lem:joint-mask}).

The proof of \Cref{thm:depir-t} follows that of \Cref{thm:depir-two}, with these changes. The scheme at each internal node is the masked scheme, a two-server scheme for tasks whose selectors are polynomials in a short target, and in \Cref{lem:joint-mask} we show that it needs only one mask. In \Cref{lem:child-task} we show, with \Cref{lem:tabulated-answer}, that the answer of a server of the masked scheme is again such a task, over the alphabet of words on a terminal block, and in \Cref{lem:leaf-table} a leaf computes it from the strings of \Cref{lem:tabulated-answer}. In \Cref{lem:depir-tree,lem:depir-counts} we assemble the tree and bound its costs; for small $n$ we use \Cref{thm:t-private}. \Cref{sec:depir-time} bounds the running times.

\paragraph{Tasks with polynomial selectors.}
Let $(\Sigma, D, (\xi_\kappa)_{\kappa \in I})$ be a product task with $q \ge 2$ letters, let $N \ge 1$ and $e \ge 1$ be integers, and let $\tau(\bx) = (\tau_{\kappa,p}(\bx))_{\kappa \in I,\, p \in [D]}$, for $\bx \in \F_2^N$, be targets such that for all $\kappa$, $p$ and $\gamma \in \Sigma$, the bit $\tau_{\kappa,p}(\bx)(\gamma)$ is a polynomial of degree at most $e$ in $\bx$. Let $R \ge 1$, and fix coefficients $c_{o,\kappa} \in \F_2$ for $o \in [R]$ and $\kappa \in I$. The \emph{task with target length $N$, selector degree $e$ and $R$ outputs} has the targets $\bx \in \F_2^N$ and the value
\[
  \Bigl( \sum_{\kappa \in I} c_{o,\kappa}\, f(\DB, \tau(\bx))_\kappa \Bigr)_{o \in [R]},
\]
where $f$ is the task function of \Cref{def:product-task}. PIR is the case of one component, $\Sigma = \{0,1\}$, $N = D$, the point selectors $\tau_p(\bx)(\gamma) = \mathbf{1}[\gamma = x_p] = 1 + \gamma + x_p$ (so $e = 1$), and $R = 1$.

\paragraph{The masked scheme.}
Let $H$ be a design on $[w]$ with query cap $k$ and answer cap $T$, let $\Us$ and $\As$ be the families of all subsets of $[w]$ with at most $k$ and at most $T$ positions, respectively, and suppose that $D \le w$. We pad as in \Cref{thm:design-to-pir}: the arrays become $\hat\xi_\kappa(\DB) \in \{0,1\}^{\Sigma^w}$, the selectors at the positions $p > D$ are the constants $\mathbf{1}[\gamma = \diamond]$, and $\tau_\kappa(\bx) = (\tau_{\kappa,p}(\bx))_{p \in [w]}$. Let $\cS_k$ and $\cS_T$ be the families of subsets of $[N]$ with at most $ek$ and at most $eT$ elements, respectively. Every bit of the shift $\bd(\tau_\kappa(\bx))$ is a product of at most $k$ selector values, so it is a polynomial of degree at most $ek$ in $\bx$. By \Cref{lem:boolean-cube}, there are table families $\bd_{\bs,\kappa}$, for $\bs \in \cS_k$ and $\kappa \in I$, with $\bd(\tau_\kappa(\bx)) = \sum_{\bs \in \cS_k} \bx^\bs \bd_{\bs,\kappa}$ for all $\bx$. Likewise, for $o \in [R]$, $\kappa \in I$, $\ba \in \As$ and $\gamma \in \Sigma^\ba$, the \emph{decoding weight} $V_{o,\kappa,\ba,\gamma}(\bx) = c_{o,\kappa} \prod_{p \in \ba} \tau_{\kappa,p}(\bx)(\gamma_p)$ has degree at most $eT$, and we write $V_{o,\kappa,\ba,\gamma}(\bx) = \sum_{\bs \in \cS_T} \bx^\bs\, V_{o,\kappa,\ba,\gamma,\bs}$ with coefficients in $\F_2$.

\textbf{Query.} On a target $\bx$, the client draws a uniform $\boldsymbol\omega \in \F_2^{\cS_k}$, sends $\boldsymbol\omega$ to the first server and $\boldsymbol\omega + (\bx^\bs)_{\bs \in \cS_k}$ to the second, and keeps $\bx$.

\textbf{Answer.} On a query $\bx' \in \F_2^{\cS_k}$, a server forms the table families $Y_\kappa(\bx') = \sum_{\bs \in \cS_k} x'_\bs\, \bd_{\bs,\kappa}$ and returns the bits
\[
  A_{o,\bs}(\DB, \bx') = \sum_{\kappa \in I}\ \sum_{\ba \in \As}\ \sum_{\gamma \in \Sigma^\ba} V_{o,\kappa,\ba,\gamma,\bs}\, \Ans\bigl(\hat\xi_\kappa(\DB), Y_\kappa(\bx')\bigr)_{\ba,\gamma}
  \qquad (o \in [R],\ \bs \in \cS_T).
\]

\textbf{Reconstruction.} On the answers $(A^{(1)}_{o,\bs})$ and $(A^{(2)}_{o,\bs})$, the client outputs $\bigl(\sum_{\bs \in \cS_T} \bx^\bs (A^{(1)}_{o,\bs} + A^{(2)}_{o,\bs})\bigr)_{o \in [R]}$.

\begin{lemma}\label{lem:joint-mask}\leanref{lem:joint-mask}
The masked scheme above is a two-server scheme for the task with target length $N$, selector degree $e$ and $R$ outputs. It is correct for every seed, and for every target, the query of each server is uniform on $\F_2^{\cS_k}$; in particular, it is private. Each server receives at most $(1 + N)^{ek}$ bits and sends at most $R(1 + N)^{eT}$ bits, which do not depend on $|I|$ or $q$, and its answer is $\F_2$-linear in the arrays $(\xi_\kappa(\DB))_{\kappa \in I}$.
\end{lemma}

\begin{proof}
\emph{Correctness.} Since $\bx' \mapsto Y_\kappa(\bx')$ is $\F_2$-linear, the second server's table families are $Y_\kappa(\boldsymbol\omega) + \bd(\tau_\kappa(\bx))$, where $Y_\kappa(\boldsymbol\omega)$ are the first server's. Fix $o \in [R]$. Expanding $V_{o,\kappa,\ba,\gamma}(\bx)$, the output for $o$ is
\begin{align*}
  &\sum_{\kappa, \ba, \gamma} V_{o,\kappa,\ba,\gamma}(\bx) \bigl(\Ans(\hat\xi_\kappa, Y_\kappa(\boldsymbol\omega)) + \Ans(\hat\xi_\kappa, Y_\kappa(\boldsymbol\omega) + \bd(\tau_\kappa(\bx)))\bigr)_{\ba,\gamma} \\
  &\qquad = \sum_{\kappa \in I} c_{o,\kappa} \bigl\langle \Ans(\hat\xi_\kappa, Y_\kappa(\boldsymbol\omega)) + \Ans(\hat\xi_\kappa, Y_\kappa(\boldsymbol\omega) + \bd(\tau_\kappa(\bx))),\ \sel(\tau_\kappa(\bx)) \bigr\rangle,
\end{align*}
with $\hat\xi_\kappa = \hat\xi_\kappa(\DB)$. The proof of correctness in \Cref{thm:design-to-pir} holds for every choice of the table families, and shows that each inner product is $f(\DB, \tau(\bx))_\kappa$. So the output is the value of the task. The table families $Y_\kappa(\boldsymbol\omega)$ of different components are not independent; correctness does not need this.

\emph{Privacy.} The first query $\boldsymbol\omega$ is uniform, and so is the second, since adding the fixed vector $(\bx^\bs)_{\bs \in \cS_k}$ is a bijection of $\F_2^{\cS_k}$.

\emph{Lengths and linearity.} As in \Cref{cor:lagrange-tower}, a family of sets of at most $K$ elements of $[N]$ has at most $(1 + N)^K$ members, so $|\cS_k| \le (1 + N)^{ek}$ and $|\cS_T| \le (1 + N)^{eT}$. The answer is linear because $\Ans$ is linear in the array and the padding is linear.
\end{proof}

\paragraph{The task of a child.}
We now show that the answer of a server in the masked scheme with $H = H_j$ is again a task with polynomial selectors, over a larger alphabet and with selector degree $2^{j_*}$. Let $1 \le j_* < j$ and $d = 2^{j - j_*}$. We use the notation of \Cref{sec:depir-two-proof} for $H_j$, $\psi = \pi_j$ and the alphabet $\Sigma$ of the task; with $H = H_j$, the dictionaries $\Us$ and $\As$ of the masked scheme are those of \Cref{sec:depir-two-proof}.

\begin{lemma}\label{lem:child-task}\leanref{lem:child-task}
Consider the masked scheme of \Cref{lem:joint-mask} with $H = H_j$ (so $k = k_j$ and $T = j$), for a task with an alphabet $\Sigma$ of $q$ letters, components $I$, target length $N$, selector degree $e$ and $R$ outputs. There is a task with the alphabet $\Sigma^{w_{j_*}}$, arity $d$, a set $I'$ of at most $|I|\, 2^{(c_{\mathrm{tr}} + (2j_* + 3)\log q)d}$ components, target length $|\cS_k|$, selector degree $2^{j_*}$ and $|\cS_T| R$ outputs, whose value at every target $\bx' \in \F_2^{\cS_k}$ is the answer $(A_{o,\bs}(\DB, \bx'))_{o,\bs}$ of a server on the query $\bx'$. Its arrays are $\F_2$-linear functions of the arrays $(\xi_\kappa(\DB))_{\kappa \in I}$.
\end{lemma}

\begin{proof}
The components are the triples $(\kappa, \eta, \gamma)$ with $\kappa \in I$, $\eta \in \cP$ and $\gamma \in \Sigma^{\bv_\eta}$; by \Cref{lem:tabulated-answer}(2) there are at most $|I|\, 2^{(c_{\mathrm{tr}} + (2j_* + 3)\log q)d}$ of them. A letter of the new alphabet is a word $\sigma \in \Sigma^{w_{j_*}}$. The array of $(\kappa, \eta, \gamma)$ has, at $(\sigma_1, \dots, \sigma_d)$, the sum of $\hat\xi_\kappa(\DB)_z$ over the records $z$ with $z_{\bv_\eta} = \gamma$ and $z \circ \phi_{\eta,\nu} = \sigma_\nu$ for all $\nu \in [d]$. (Since $\bv_\eta$ and the terminal blocks cover $[w_j]$, there is at most one such record.) Its selector at the block $\nu$ maps $\sigma$ to $\Phi_{\eta,\gamma,\nu}(\mathbf{h}_{\eta,\gamma,\nu}(Y_\kappa(\bx')), \sigma)$. As $\bx' \mapsto Y_\kappa(\bx')$ is $\F_2$-linear, \Cref{lem:block-summary}(3) shows that this is a polynomial of degree at most $2^{j_*}$ in $\bx'$, for every letter $\sigma$.

By \Cref{def:product-task}, the value of the component $(\kappa, \eta, \gamma)$ at $\bx'$ is
\[
  \sum_{z :\, z_{\bv_\eta} = \gamma} \hat\xi_\kappa(\DB)_z \prod_{\nu \in [d]} \Phi_{\eta,\gamma,\nu}\bigl(\mathbf{h}_{\eta,\gamma,\nu}(Y_\kappa(\bx')),\, z \circ \phi_{\eta,\nu}\bigr),
\]
because each such record $z$ appears in the array exactly at the letters $\sigma_\nu = z \circ \phi_{\eta,\nu}$. This is the bit of $\DB'_{\hat\xi_\kappa(\DB)}$ at $(\eta, \gamma, \mathbf{h}_{\eta,\gamma,1}(Y_\kappa(\bx')), \dots, \mathbf{h}_{\eta,\gamma,d}(Y_\kappa(\bx')))$. We substitute \Cref{lem:tabulated-answer}(1), for the array $\hat\xi_\kappa(\DB)$ and the table family $Y_\kappa(\bx')$, into the definition of $A_{o,\bs}$; as each pair $(\eta, \gamma)$ occurs there for exactly one coordinate, $(\bb_\eta, \gamma_{\bb_\eta})$, by \Cref{lem:tabulated-answer}(2), we get
\[
  A_{o,\bs}(\DB, \bx') = \sum_{(\kappa, \eta, \gamma) \in I'} V_{o,\kappa,\bb_\eta,\gamma_{\bb_\eta},\bs} \cdot \bigl(\text{value of } (\kappa, \eta, \gamma) \text{ at } \bx'\bigr),
\]
and the outputs $(o, \bs)$ of the new task have the coefficients $V_{o,\kappa,\bb_\eta,\gamma_{\bb_\eta},\bs}$. The arrays are sums of coordinates of the padded arrays, which are linear in $(\xi_\kappa(\DB))_{\kappa \in I}$.
\end{proof}

At a leaf of the tree, a server computes this answer from the strings of \Cref{lem:tabulated-answer}.

\begin{lemma}\label{lem:leaf-table}\leanref{lem:leaf-table}
In the setting of \Cref{lem:child-task}, there is a scheme with preprocessing in which a server, on a query $\bx'$, outputs $(A_{o,\bs}(\DB, \bx'))_{o,\bs}$ by reading and applying a fixed XOR circuit (\Cref{def:xor-probe}), with storage at most $|I'|\, 2^{d\mu(q)}$, with $|I'|$ probes, and with at most $|\cS_T| R\, |I'|$ XOR gates.
\end{lemma}

\begin{proof}
The server stores the strings $\DB'_{\hat\xi_\kappa(\DB)}$ of \Cref{lem:tabulated-answer} for $\kappa \in I$, which have $|I'|\, 2^{d\mu(q)}$ bits together, by \Cref{lem:tabulated-answer}(2). On a query $\bx'$, it reads, for each component $(\kappa, \eta, \gamma) \in I'$, the bit of $\DB'_{\hat\xi_\kappa(\DB)}$ at $(\eta, \gamma, \mathbf{h}_{\eta,\gamma,1}(Y_\kappa(\bx')), \dots, \mathbf{h}_{\eta,\gamma,d}(Y_\kappa(\bx')))$. By the proof of \Cref{lem:child-task}, this bit is the value of the component at $\bx'$, and each output $A_{o,\bs}$ is the sum of the bits read for a fixed set of components, which takes at most $|I'|$ gates. By \Cref{lem:tabulated-answer}(2), the stored bits depend only on the database, and the addresses only on $\bx'$.
\end{proof}

\paragraph{The scheme.}
Let $t \ge 2$ and $\varepsilon' = \min\{1, \varepsilon\}$, and let $j_* \ge 1$ be the least integer with
\begin{equation}\label{eq:depir-t-stage}
  r\bigl(c_{\mathrm{tr}} + 2^r(2j_* + 3)\bigr) \le (\varepsilon'/8)\, 2^{j_*}, \qquad\text{where } c_{\mathrm{tr}} = c_{\mathrm{tr}}(j_*) \text{ is as in \Cref{prop:truncation}}.
\end{equation}
Let $J$ be as in \Cref{cor:lagrange-tower}, and suppose that $J > r j_*$. Fix a tree with $t + 1$ leaves and depth at most $r$ in which every internal node has two children (\Cref{def:tree-data}). A node at depth $\ell$ uses the design $H_{j_\ell}$, where $j_\ell = J - \ell j_*$; since $J > r j_*$, we have $j_\ell > j_*$ for $\ell < r$. Every internal node $v$ has a task with polynomial selectors, defined from the root down.
\begin{itemize}[leftmargin=2em]
  \item The task of the root is PIR: records are words in $\{0,1\}^{w_J}$, the array is the database extended by zeros, and the target $\bx = i \in \F_2^{w_J}$ has the point selectors.
  \item An internal node $v$ at depth $\ell$ runs the masked scheme of \Cref{lem:joint-mask} with $H = H_{j_\ell}$ on its task, with its own seed; the seeds of all internal nodes are independent. For $b \in \{1,2\}$, the $b$th child of $v$ is given the query $\bx'_b$ of server $b$ of this scheme. If the child is a leaf, it returns the answer of server $b$ on $\bx'_b$, computed as in \Cref{lem:leaf-table}. If the child is an internal node, its task is the task of \Cref{lem:child-task} for the masked scheme at $v$, and its target is $\bx'_b$.
\end{itemize}
The client computes all queries before sending any, so the scheme has one round. It reconstructs from the leaves upwards: the reconstruction of the masked scheme at $v$, applied to the outputs of the two children of $v$, gives the value of the task of $v$.

Define $q_\ell$, $N_\ell$, $R_\ell$ and $I_\ell$ for $0 \le \ell \le r$ by $q_0 = 2$, $N_0 = w_J$, $R_0 = 1$, $I_0 = 1$, and, with $d_\ell = 2^{j_\ell - j_*}$,
\[
  q_{\ell+1} = q_\ell^{w_{j_*}}, \quad
  N_{\ell+1} = (1 + N_\ell)^{2^{j_*} k_J}, \quad
  R_{\ell+1} = R_\ell (1 + N_\ell)^{2^{j_*} J}, \quad
  I_{\ell+1} = I_\ell\, 2^{(c_{\mathrm{tr}} + (2j_* + 3)\log q_\ell) d_\ell}.
\]

\begin{lemma}\label{lem:depir-tree}\leanref{lem:depir-tree}
Let $t \ge 2$ and $J > r j_*$. The scheme above is correct for every seed and $t$-private. A leaf at depth $\ell + 1 \le r$ receives at most $N_{\ell+1}$ bits and sends at most $R_{\ell+1}$ bits, and it has storage at most $I_{\ell+1} 2^{d_\ell \mu(q_\ell)}$, at most $I_{\ell+1}$ probes and at most $R_{\ell+1} I_{\ell+1}$ XOR gates.
\end{lemma}

\begin{proof}
First, by induction on $\ell$, the task of an internal node at depth $\ell$ has $q_\ell$ letters, target length at most $N_\ell$, selector degree at most $2^{j_*}$, at most $R_\ell$ outputs and at most $I_\ell$ components, and its arity is at most $w_{j_\ell}$. For the root this holds with selector degree $1$ and arity $w_J$. For the masked scheme at depth $\ell$, \Cref{lem:joint-mask} with $k = k_{j_\ell} \le k_J$, $T = j_\ell \le J$ and $e \le 2^{j_*}$ bounds the query length by $N_{\ell+1}$ and the answer length by $R_{\ell+1}$, and \Cref{lem:child-task} gives the task of a child, with $q_\ell^{w_{j_*}}$ letters, at most $I_{\ell+1}$ components and arity $d_\ell = 2^{j_{\ell+1}} \le w_{j_{\ell+1}}$. The costs of a leaf then follow from \Cref{lem:leaf-table}.

Correctness and privacy follow as in the proof of \Cref{lem:subtree-scheme}, by induction on the height of an internal node $v$ with $s_v$ leaves below it and \Cref{prop:fork}, with two changes: the scheme at $v$ is the masked scheme of \Cref{lem:joint-mask}, which is correct and private for the task of $v$, in place of the scheme of \Cref{thm:design-to-pir}; and the value of the task of an internal child at its target $\bx'_b$ is the answer of server $b$ of this scheme by \Cref{lem:child-task}, in place of \Cref{lem:rep-ordering}. So the subtree of $v$ is a correct, $(s_v - 1)$-private scheme for the task of $v$, and at the root $s_v = t + 1$ and the task is PIR.
\end{proof}

\begin{lemma}\label{lem:depir-counts}\leanref{lem:depir-counts}
For $0 \le \ell \le r$,
\[
  \log(1 + N_\ell) \le 2^{(j_* + 1)\ell + 1} J^{2\ell + 1}
  \qquad\text{and}\qquad
  \log R_\ell \le \ell\, 2^{(j_* + 1)\ell} J^{2\ell},
\]
and for $0 \le \ell < r$, $\log I_{\ell+1} \le r\, 2^{J - j_*} \bigl(c_{\mathrm{tr}} + 2^r(2j_* + 3)\bigr)$.
\end{lemma}

\begin{proof}
Put $X_\ell = \log(1 + N_\ell)$. Then $X_0 = J + 1 \le 2J$, and since $k_J \le J^2$, the recursion gives $X_{\ell+1} \le 1 + 2^{j_*} J^2 X_\ell \le 2^{j_* + 1} J^2 X_\ell$ and $\log R_{\ell+1} = \log R_\ell + 2^{j_*} J X_\ell$; the first two bounds follow by induction on $\ell$. For the third, $\log q_h = w_{j_*}^h < 2^{h(j_* + 1)}$ and $d_h = 2^{J - j_*} 2^{-h j_*}$, so each of the $\ell + 1 \le r$ summands $\bigl(c_{\mathrm{tr}} + (2j_* + 3)\log q_h\bigr) d_h$ of $\log I_{\ell+1}$ is at most $2^{J - j_*}\bigl(c_{\mathrm{tr}} + 2^r(2j_* + 3)\bigr)$.
\end{proof}

\begin{proof}[Proof of \Cref{thm:depir-t}]
For $t = 1$, \Cref{thm:depir-two} with $\min\{1, \varepsilon\}$ gives the theorem. Let $t \ge 2$, and let $\varepsilon'$ and $j_*$ be as in~\eqref{eq:depir-t-stage}. Put $c_0 = r + 1 + (r + 2) 2^{(j_* + 1)r}$. As $n \to \infty$, $J \to \infty$ and $J^{2r} 2^{-J} \to 0$, so there is $n_0$, depending only on $t$ and $\varepsilon$, such that for all $n \ge n_0$: (i) $J > r j_*$; (ii) $r\, 2^{(j_* + 1)r} J^{2r} \le (\varepsilon'/4)(2^J - 1)$; and (iii) $c_0 J^{2r+1} \le J^{3r}$, which uses $2r + 1 < 3r$ and is needed only for \Cref{rem:depir-t-uniform}. Recall that $J < 1 + \log\log n$ and $2^J < 1 + \log n$ (proof of \Cref{cor:lagrange-tower}).

Let $n$ satisfy (i)--(iii), as every $n \ge n_0$ does, and take the scheme of \Cref{lem:depir-tree}; it is correct and $t$-private. By \Cref{lem:depir-tree,lem:depir-counts}, a leaf at depth $\ell + 1 \le r$ sends and receives at most $N_{\ell+1} + R_{\ell+1} \le 2^{1 + (r + 2) 2^{(j_* + 1)r} J^{2r+1}}$ bits, so the at most $2^r$ leaves together communicate at most $2^{c_0 J^{2r+1}}$ bits, which is $2^{O_{t,\varepsilon}((\log\log n)^{2r+1})}$. The other costs of a leaf follow from the same two lemmas, with $2^J < 1 + \log n$ and $d_\ell \le 2^{J - j_*}$: by~\eqref{eq:depir-t-stage} it has at most $(2n)^{\varepsilon'/8}$ probes; by~(ii), $R_{\ell+1} \le n^{\varepsilon'/4}$, so it has at most $2n^\varepsilon$ XOR gates; and as $q_\ell \le q_{r-1} = 2^{w_{j_*}^{r-1}}$, its storage is at most $(2n)^{\alpha}$ with $\alpha = 1 + 2^{-j_*} \mu(2^{w_{j_*}^{r-1}})$. We let $\DB'$ be the concatenation of the stored strings of all leaves, which multiplies the storage by at most $t + 1$.

For the finitely many other $n$, all smaller than $n_0$, we use the scheme of \Cref{thm:t-private}, which is correct and $t$-private for every $n \ge 2$, and every server stores its answers to all its queries; it reads one stored bit for each bit of its answer and uses no gates. So the scheme is defined for every $n \ge 2$, and for these $n$ its storage, probes and gates are $O_{t,\varepsilon}(1)$.

The running times are proved in \Cref{sec:depir-time}; for $t = 1$, they are those of \Cref{thm:depir-two}. Let $t \ge 2$, and let $n$ satisfy (i)--(iii). A leaf at depth $\ell + 1 \le r$ has $I_{\ell+1} \le (2n)^{\varepsilon'/8}$, so by \Cref{lem:depir-t-time} it answers in $(2n)^{\varepsilon'/8} 2^{O_{t,\varepsilon}(J^{2r+1})} = O_{t,\varepsilon}(n^\varepsilon)$ steps, as $J < 1 + \log\log n$. The client takes $O(t\, 2^{j_*} J^2 \cdot 2^{c_0 J^{2r+1}}) = 2^{O_{t,\varepsilon}((\log\log n)^{2r+1})}$ steps by \Cref{lem:client-time}(2) and the bound on the communication above, and the preprocessing takes $O_{t,\varepsilon}(n^\alpha \log n)$ steps by \Cref{lem:preprocess-time}, as $|\DB'| \le (t + 1)(2n)^\alpha$. For the other $n$, each server reads its stored answer at a position computed from its query, and the client and the preprocessing are finite computations with the objects fixed in item~4 of the conventions of \Cref{sec:depir-time}; so all three take $O_{t,\varepsilon}(1)$ steps.
\end{proof}

\begin{proof}[Proof of \Cref{rem:depir-t-uniform}]
Let $n \ge 4$, so that $\log\log n \ge 1$ and $J < 1 + \log\log n \le 2\log\log n$. For $t = 1$, $3r = 3$, and the scheme of \Cref{thm:depir-two} has total communication at most $2^{(J^3 + J^2)/2 + 4}$ (\Cref{cor:lagrange-tower}), for every $\varepsilon$. Let $t \ge 2$. If $n$ fails one of the conditions (i)--(iii) in the proof of \Cref{thm:depir-t}, the scheme of \Cref{thm:t-private} has total communication less than $2^{K_t (\log\log n)^{r+1}} \le 2^{K_t (\log\log n)^{3r}}$ (proof of \Cref{thm:t-private}). If $n$ satisfies (i)--(iii), the scheme of \Cref{lem:depir-tree} has total communication at most $2^{c_0 J^{2r+1}} \le 2^{J^{3r}}$ by~(iii). None of these bounds depends on $\varepsilon$.
\end{proof}

Finally, a server can return the bits it reads instead of their sums. This gives schemes in which, after preprocessing, the servers only compute the addresses to read and return the bits stored there, without combining them; their communication grows to $O(n^\varepsilon)$.

\begin{corollary}[Servers that only read]\label{cor:probe-only}\leanref{cor:probe-only}
For every integer $t \ge 1$ and real $\varepsilon > 0$, there is an exponent $\alpha$, depending only on $t$ and $\varepsilon$, such that for every $n \ge 2$ there is a one-round PIR scheme for $n$-bit databases with $t + 1$ servers, perfectly $t$-private and always correct, in which every server only reads (\Cref{def:raw-probe}), with storage $O_{t,\varepsilon}(n^\alpha)$, $O_{t,\varepsilon}(n^\varepsilon)$ probes per server, and total communication $O_{t,\varepsilon}(n^\varepsilon)$.
\end{corollary}

\begin{proof}
Take the scheme of the proof of \Cref{thm:depir-t} for $t$ and $\varepsilon$, which is defined for every $n \ge 2$, and let each server return the bits it reads, in the order of its addresses, instead of the outputs of its circuit. The circuit is fixed and known to the client, which computes the original answers from these bits and then reconstructs as before. The queries do not change, so the scheme is still correct and $t$-private, and the storage does not change. The answer of each server has as many bits as it has probes, $O_{t,\varepsilon}(n^\varepsilon)$. For all sufficiently large $n$, the queries have total length $2^{O_{t,\varepsilon}((\log\log n)^{2r+1})} = n^{o(1)}$, and for each of the finitely many other $n$ their length is a constant; so the total communication is $O_{t,\varepsilon}(n^\varepsilon)$.
\end{proof}

\subsection{Running times}\label{sec:depir-time}

In this subsection, we bound the running times of the schemes of \Cref{thm:depir-two,thm:depir-t} on a word RAM (\Cref{def:word-ram}). The algorithms follow the constructions in the proofs of \Cref{sec:depir-two,sec:depir-t}, and we cite those proofs where we use their details. Each server answers in time $O_{t,\varepsilon}(n^\varepsilon)$, including the time to compute its addresses and the wiring of its circuit; for large $n$, the client runs in time $O_{t,\varepsilon}(C J^2)$, where $C$ is the communication and $J < 1 + \log\log n$, and uses neither the designs nor the selectors; and the preprocessing takes time $O_{t,\varepsilon}(|\DB'| \log n)$. Without preprocessing, a server given $\DB$ can instead compute each bit it would have read, and it answers in time $O_{t,\varepsilon}(n^{1+\varepsilon})$ (\Cref{cor:depir-no-prep}).

The addresses of a server are block summaries. By its definition in the proof of \Cref{lem:block-summary}, a coordinate of a block summary is a sum over the $2^{|\bv_\eta|}$ sets $\bv \subseteq \bv_\eta$, too many to add up one by one. \Cref{lem:summary-time} shows that it is one coordinate of $\mathbf{M}_{\eta,\nu}$ at one binary entry vector, and \Cref{lem:maps-time} evaluates such a coordinate through the maps of which $\mathbf{M}_{\eta,\nu}$ is composed, in $2^{O(j^2 \log j)}$ steps. \Cref{lem:labels-time,lem:functionals-time} compute the other data of a path label. \Cref{lem:depir-two-time} bounds the time of the servers of \Cref{thm:depir-two}, and \Cref{lem:selector-data,lem:depir-t-time} that of the servers of \Cref{thm:depir-t}, which must also compute the selectors of their parent's task. \Cref{lem:client-time} bounds the time of the clients, and \Cref{lem:tabulate,lem:preprocess-time} that of the preprocessing. Finally, \Cref{lem:depir-no-prep-time,lem:depir-no-prep-t-time} bound the time of servers that receive $\DB$ in place of $\DB'$.

\paragraph{Conventions.}
Some objects in \Cref{sec:depir-two,sec:depir-t} were chosen arbitrarily: the generators of the lowerings (one for each field size), the nodes, the orders and the other objects fixed below. The results there hold for every choice of them. On a word RAM (\Cref{def:word-ram}) the parties compute these objects separately, so they must make the same choices. We fix them as follows.
\begin{enumerate}[leftmargin=2em]
  \item \emph{Fields.} Each field $\F_{2^m}$ in \Cref{sec:depir-two,sec:depir-t}, that is, each field $K$ of \Cref{lem:gap-one} and each stage field $E_j$, is $\F_2[X]/(g)$ with the generator $X$, where $g$ is the least primitive polynomial of degree $m$, comparing coefficient vectors as binary numbers. An element of $E_j$ is stored as the coefficient vector of the polynomial $P$ of degree less than $m_j$ with $P(\theta_j)$ equal to it; so $\pi_j$ is its constant coefficient. The sets $\Xi_\ell$ and $\Xi'$ consist of the elements whose coefficient vectors are the binary expansions of the first $|\Xi_\ell|$, respectively $|\Xi'|$, nonnegative integers.
  \item \emph{Records and letters.} The index $i \in [n]$ is the word in $\{0,1\}^{w_J}$ whose letter at position $p$ is the binary digit of $i - 1$ of weight $2^{p-1}$. Since $i - 1 < n \le 2^W$ for the word length $W$ (\Cref{def:word-ram}), the letters of $i$ at the positions $p > W$ are $0$, and a party reads the letter at a position $p \le W$ with a shift by $p - 1 < W$ positions; likewise, a word $z \in \{0,1\}^{w_J}$ is the word of an index exactly when $z_p = 0$ for all $p > W$ and $\sum_{p \le \min\{W, w_J\}} z_p 2^{p-1} < n$. A letter of the alphabet $\Sigma^{w_{j_*}}$ of \Cref{lem:child-task} is stored as the concatenation of its $w_{j_*}$ letters, and the letter $\diamond$ of every alphabet is the one whose bits are all $0$.
  \item \emph{Orders.} Sets of positions, and subsets of $[N]$ for an integer $N$, are ordered by size and then colexicographically. A word $\gamma$ on a set $\{p_1 < \dots < p_s\}$ comes at the place $\gamma_{p_1} + \gamma_{p_2} q + \dots + \gamma_{p_s} q^{s-1}$, with letters read as numbers in $[0, q)$. Table families, answers $\Ans(\xi, Y)$, block summaries (with the coordinates of each element of $E_{j_*}$), queries $\bx' \in \F_2^{\cS_k}$ of the masked scheme and its answers $(A_{o,\bs})$, ordered by $o$ and then by $\bs$, are bit strings in these orders, and the coordinates of the target of the task of \Cref{lem:child-task} are numbered in the order of $\cS_k$. The terminal blocks of a path label $(\rho, \eta', \eta'')$ are those of $\eta'$, followed by those of $\eta''$. The tree of \Cref{sec:depir-t} is the tree of \Cref{def:tree-data} in which, at every node with $s$ leaves below it, the left subtree has $\lceil s/2 \rceil$ leaves and the right subtree $\lfloor s/2 \rfloor$; its leaves are numbered from left to right, and server $b$ is leaf $b$.
  \item \emph{Constants and small $n$.} The stage $j_*$ of~\eqref{eq:depir-two-stage} or~\eqref{eq:depir-t-stage} depends only on $t$ and $\varepsilon$, and the algorithms store it as a constant. In the proof of \Cref{thm:depir-t}, conditions (i)--(iii) depend only on $J$, $t$ and $\varepsilon$, and only finitely many values of $J$ fail one of them; the algorithms store this finite set of values. They use the scheme of \Cref{lem:depir-tree} for every $n$ that satisfies (i)--(iii), and the scheme of \Cref{thm:t-private} for the other $n$, all of which are smaller than $n_0$. For these finitely many $n$, the construction of \Cref{thm:t-private} makes arbitrary choices (its designs, and the bases and projections of their lowerings); we fix one choice for each such $n$, and the algorithms store these finitely many objects as constants.
\end{enumerate}

\paragraph{Memory and addresses.}
The layout of $\DB'$ is fixed in the paragraph before \Cref{lem:depir-two-time}. Bit strings, such as $\DB'$, the queries and the answers, are stored packed in consecutive words, and a bit at a computed position is read or written in $O(1)$ steps, using division with remainder by the word length $W$, which every party receives (\Cref{def:word-ram}). Every address that a server or the preprocessing uses, in $\DB$, in $\DB'$, in the messages or in its working memory, is $O_{t,\varepsilon}(n + |\DB'|)$, which is polynomial in $n$ by \Cref{thm:depir-two,thm:depir-t}, and every address that the client uses is polynomial in the communication $C$. So in \Cref{def:word-ram}, $B(n)$ is polynomial in $n$, and our bounds hold for every word length that the definition allows, in particular for words of $O_{t,\varepsilon}(\log n)$ bits.

\paragraph{Field arithmetic.}
We write $\poly(j)$ for a quantity at most $c j^{c}$, for an absolute constant $c$. An operation in $E_j$, or in a field $K$ of degree at most $2j - 1$, takes $\poly(j)$ steps; inverses are powers. The defining polynomials of all these fields are found in $2^{O(j)}$ steps by testing the candidates $g$ in increasing order: $g$ is primitive exactly when $X^{2^m - 1} = 1$ and $X^0, \dots, X^{2^m - 2}$ are distinct modulo $g$, since then every nonzero residue is a power of the unit $X$; a primitive polynomial exists by \Cref{lem:char2-fields}(1).

\paragraph{Orders.}
The place of a set, a word or an entry in the orders of item~3 of the conventions is computed from a table of binomial coefficients in $O(s)$ steps for a set of $s$ elements.

\begin{lemma}\label{lem:labels-time}\leanref{lem:labels-time}
Let $1 \le j_* < j$, let $d = 2^{j - j_*}$, and put $\operatorname{len}(j) = \sum_{j' = j_* + 1}^{j} 2^{j - j'} (8j'^2 - 2j' + 8)$. There is an injective map $\eta \mapsto \operatorname{code}(\eta)$ from the path labels of \Cref{prop:truncation} to strings of $\operatorname{len}(j) \le (c_{\mathrm{tr}}/5 + 6) d$ bits with the following property. Given a string of $\operatorname{len}(j)$ bits, one can decide on a word RAM whether it is $\operatorname{code}(\eta)$ for a path label $\eta$, and if so list, in $w_j \poly(j)$ steps, the \emph{data} of $\eta$: the labels $\rho$ of which $\eta$ is made, at their places in the recursion of \Cref{prop:truncation}, with the current answer set at each step of $\beta_\rho$; the sets $\bb_\eta$, $\bv_\eta$ and $\ba_{\eta,\nu}$; and the values $\phi_{\eta,\nu}(r)$, for all $\nu \in [d]$ and $r \in [w_{j_*}]$.
\end{lemma}

\begin{proof}
Let $\rho = (\beta, i, x', x'') \in \cC_j$ (\Cref{lem:two-children}), where $\beta \in \cB_j$ is a triple $(p, \ba', \ba'')$ with an entry for each step $\ell$ (proof of \Cref{lem:stage-expansion}). The code of $\rho$ has the following fields, in this order.
\begin{itemize}[leftmargin=2em]
  \item The pivot: $p - 1$, in $j + 1$ bits.
  \item The sets $\ba'$ and $\ba''$: each as the list of its elements in increasing order, padded with zeros to $j - 1$ numbers of $j$ bits each, as $w_{j-1} < 2^j$; $2j(j - 1)$ bits.
  \item The steps: $6j$ bits for each of the $j - 1$ steps, namely one bit for ``keep'', and for a triple $(\bb', \bs, x)$ the indicator vectors of $\bb'$ and $\bs$ on the positions of the current answer set in increasing order, of $2j - 1$ bits each, and the index of $x$ in $\Xi_\ell$, of $2j + 1$ bits.
  \item The index $i$: $i - 1$, in $j + 3$ bits.
  \item The points: the indices of $x'$ and $x''$ in $\Xi'$, of $2j + 2$ bits each.
\end{itemize}
All unused bits are $0$. These are $8j^2 - 2j + 8$ bits, as counted in the proof of \Cref{lem:two-children}. For $j > j_* + 1$, the code of $\eta = (\rho, \eta', \eta'')$ is the concatenation of the codes of $\rho$, $\eta'$ and $\eta''$, so its length is $\operatorname{len}(j)$. Since $8j'^2 - 2j' + 8 \le 8j'^2 + 6$ and $\sum_{j'} 2^{j - j'} < d$, the calculation at the end of the proof of \Cref{prop:truncation}, with $8$ in place of $40$, gives $\operatorname{len}(j) \le 8(j_*^2 + 4j_* + 6)d + 6d = (c_{\mathrm{tr}}/5 + 6)d$.

To decode a code of $\rho$, we read its fields in order and keep the current answer set, which starts as $\ba_\beta = \{p\} \cup \phi_p(\ba') \cup \phi_{p+w}(\ba'')$ with $w = w_{j-1}$. The string is a code exactly when $p \le w_j$; the two lists are increasing and then zero; at every step with a triple, the current answer set has $\ell$ positions, $\bb'$ is a proper subset of it and $\bs \subseteq \bb'$; at every step with ``keep'', the current answer set has fewer than $\ell$ positions; $i \le m_j$; the indices are smaller than $|\Xi_\ell|$ and $|\Xi'|$; and all unused bits are $0$. These are the conditions of \Cref{lem:stage-expansion,lem:two-children}; checking them takes $\poly(j)$ steps. A code of $(\rho, \eta', \eta'')$ is decoded recursively, with the further conditions $\bb_{\eta'} = \ba'_\beta$ and $\bb_{\eta''} = \ba''_\beta$.

The data follow the recursion in the proof of \Cref{prop:truncation}: $\bb_\eta = \bb_\beta$, $\bv_\eta = \ba_\beta \cup \phi_p(\bv_{\eta'}) \cup \phi_{p+w}(\bv_{\eta''})$, and for $\nu \le d/2$, $\phi_{\eta,\nu} = \phi_p \circ \phi_{\eta',\nu}$ and $\ba_{\eta,\nu} = \ba_{\eta',\nu}$, and likewise with $\phi_{p+w}$ and $\eta''$ at $\nu - d/2$ for $\nu > d/2$. For $j = j_* + 1$, the two blocks are $B_p$ and $B_{p+w}$, with the maps $\phi_p$ and $\phi_{p+w}$ and the sets $\ba'_\beta$ and $\ba''_\beta$. The recursion visits the $d - 1$ labels $\rho$ of $\eta$, each in $\poly(j)$ steps besides the unions, which take $\poly(j)$ steps per position of $\bv_\eta$ and level. Each of the $d\, w_{j_*} < 2 w_j$ values $\phi_{\eta,\nu}(r)$ is a composition of $j - j_*$ maps $r \mapsto p + r$ modulo $2w + 1$.
\end{proof}

\begin{lemma}\label{lem:maps-time}\leanref{lem:maps-time}
Let $1 \le j_* < j$, let $\eta$ be a path label, given by its data (\Cref{lem:labels-time}), let $\nu \in [d]$, and let $\bu \subseteq [w_{j_*}]$ have at most $k_{j_*}$ positions. Let $\by_1, \dots, \by_N$ be entry vectors over $E_j$ on $[w_j]$, given by a procedure that returns $(y_{1,\bs}, \dots, y_{N,\bs})$ for a set $\bs$. Then the coordinates $(\mathbf{M}_{\eta,\nu}\by_1)_\bu, \dots, (\mathbf{M}_{\eta,\nu}\by_N)_\bu$ can be computed with at most $(2j)^{j^2/2}$ calls of the procedure, at sets of at most $2j^2$ positions, and $N (2j)^{j^2/2} \poly(j)$ further steps, after $2^{O(j)}$ steps that depend only on $j$ and $j_*$.
\end{lemma}

\begin{proof}
By the proofs of \Cref{prop:truncation,lem:two-children}, $\mathbf{M}_{\eta,\nu}$ is the product of the matrices $\mathbf{M}'_\rho$ or $\mathbf{M}''_\rho$ of the labels $\rho$ on the path from $\eta$ to the block $\nu$. Here $\mathbf{M}'_\rho\by = R_{x'}((\mathbf{M}_\beta \by) \circ \phi_p)$ and $\mathbf{M}''_\rho\by = R_{x''}((\mathbf{M}_\beta \by) \circ \phi_{p+w})$, and by the proof of \Cref{lem:stage-expansion}, $\mathbf{M}_\beta$ is the product of the matrices $\mathbf{M}_{\ba,\bs,x}$ of the steps of $\beta$ with a triple. So $\mathbf{M}_{\eta,\nu}$ is a composition of maps of three kinds.
\begin{enumerate}[leftmargin=2em]
  \item[(a)] By the proof of \Cref{lem:lowering-interp}, with $e_{p_i} = \theta^{i-1}$ and $\lambda_p = \mathbf{1}[p \in \bs]$,
  \[
    (\mathbf{M}_{\ba,\bs,x}\by)_\bu = \sum_{i=1}^{|\ba|} x^{i-1} \bigl( y_{\bu \cup \{p_i\}} + \mathbf{1}[p_i \in \bs]\, y_\bu \bigr),
  \]
  where $p_1 < \dots < p_{|\ba|}$ are the positions of $\ba$. This coordinate depends on at most $|\ba| + 1 \le 2j'$ coordinates of $\by$, at stage $j'$.
  \item[(b)] The coordinate $\bu$ of $\by \circ \phi$ is the coordinate $\phi(\bu)$ of $\by$.
  \item[(c)] The coordinate $\bu$ of $R_x\by$ is the value at $x$ of the polynomial whose coefficients are the bits of the coordinate $\bu$ of $\by$ (item~1 of the conventions); Horner's rule computes it in $\poly(j)$ steps.
\end{enumerate}
A label of stage $j'$ contributes at most $j' - 1$ maps of kind~(a) and one map of each of the kinds (b) and~(c), so there are at most $j^2$ maps.

We compute a coordinate of a composition $A \circ A'$ from the coordinates of $A'\by_1, \dots, A'\by_N$ on which it depends, recursively, and call the procedure for the coordinates of $\by_1, \dots, \by_N$. The recursion tree has at most $\prod_{j' = j_* + 1}^{j} (2j')^{j' - 1} \le (2j)^{j^2/2}$ leaves, which are the calls, and at most $j^2$ times as many inner nodes. Each map of kind~(a) adds at most one position to a set, so all sets have at most $k_{j_*} + j^2 \le 2j^2$ positions. At an inner node we do $\poly(j)$ operations on such sets and $N \poly(j)$ operations in the stage fields. The $2^{O(j)}$ steps at the start find the defining polynomials of $E_{j_*}, \dots, E_j$.
\end{proof}

\begin{lemma}\label{lem:functionals-time}\leanref{lem:functionals-time}
Let $1 \le j_* < j$, let $\eta$ be a path label with $\psi = \pi_j$ in \Cref{prop:truncation}, given by its data (\Cref{lem:labels-time}), and let $\nu \in [d]$. The element $\zeta \in E_{j_*}$ with $\psi_{\eta,\nu}(c) = \pi_{j_*}(\zeta c)$ for all $c \in E_{j_*}$ exists and can be computed in $4^{j} \poly(j)$ steps, after the $2^{O(j)}$ steps that find the defining polynomials of $E_{j_*}, \dots, E_j$ and of the fields of degree at most $2j - 1$.
\end{lemma}

\begin{proof}
By the proof of \Cref{prop:truncation}, $\psi_{\eta,\nu}$ is obtained from $\pi_j$ by following the labels $\rho$ on the path from $\eta$ to the block $\nu$, and replacing the current functional by $\psi'_\rho$ or $\psi''_\rho$ of \Cref{lem:two-children}. Each functional on the way has the form $c \mapsto \pi_{j'}(\zeta c)$, at the start with $\zeta = 1$. At a label $\rho = (\beta, i, x', x'')$ of stage $j'$, by the proof of \Cref{lem:two-children}, the next functional is $c \mapsto \pi_{j'-1}(\zeta' c)$ with $\zeta' = a^\varphi_x$, where $(\varphi, x)$ is $(\chi_i, x')$ or $(\psi_{\beta,i}, x'')$, $\chi_i$ is the coefficient of $\theta_{j'}^{i-1}$ and $\psi_{\beta,i}(c) = \pi_{j'}(\zeta\, \omega_\beta\, \theta_{j'}^{i-1} c)$. By \Cref{lem:interp-functional},
\[
  a^\varphi_x = \sum_{l < |\Xi'|} \varphi(\theta_{j'}^l)\, [X^l] L_x(X),
\]
and the coefficients of $L_x(X) = \prod_{x_0 \in \Xi' \setminus \{x\}} (X - x_0)/(x - x_0)$ take $O(|\Xi'|^2)$ operations in $E_{j'-1}$. By the proofs of \Cref{lem:stage-expansion,lem:lowering-interp}, $\omega_\beta$ is the product, over the steps of $\beta$ with a triple $(\bb', \bs, x)$ for the current answer set $\ba$, of $a^\pi_x S_\bs(x)$. Here $a^\pi_x$ is computed in the same way, with $\pi$, the generator $\theta$ of $K$ and $\Xi_\ell$, and $S_\bs(x)$ is the value at $x$ of the polynomial of $\alpha_\bs^{Q - D}$, which is computed in $K$ by repeated squaring. As $|\Xi'| = 1 + 2^{j'-1}(4j' + 3) \le 4j' 2^{j'}$ (proof of \Cref{lem:two-children}) and $|\Xi_\ell| \le 4j' 2^{j'}$ (\Cref{lem:lowering-interp} at stage $j'$), a label of stage $j'$ takes $4^{j'} \poly(j')$ steps, and the at most $j - j_*$ labels on the path take $4^j \poly(j)$ steps.
\end{proof}

\begin{lemma}\label{lem:summary-time}\leanref{lem:summary-time}
In the setting of \Cref{lem:block-summary}, let $\phi = \phi_{\eta,\nu}$.
\begin{enumerate}[leftmargin=2em]
  \item Let $\bu \subseteq [w_{j_*}]$ have at most $k_{j_*}$ positions, and let $\sigma' \in \Sigma^\bu$ be such that the word $\varsigma$ on $\phi(\bu)$ with the letters $\sigma'$ is consistent. Let $\hat z \in \Sigma^{w_j}$ be the record that agrees with $\varsigma$ on $\phi(\bu)$ and with $\gamma$ on $\bv_\eta$, and has the letter $\diamond$ at the other positions. Then for every table family $Y$,
  \[
    h_\bu(\sigma') = \bigl( \mathbf{M}_{\eta,\nu}\, Y[\hat z] \bigr)_\bu .
  \]
  \item Let $N$ table families be given by a procedure that returns their entries at a given set $\bs \in \Us$ and word in $\Sigma^\bs$. Given the data of $\eta$ (\Cref{lem:labels-time}), $\gamma$ and $\nu$, the block summaries $\mathbf{h}_{\eta,\gamma,\nu}$ of the $N$ table families can be computed with at most $\mu(q)(2j)^{j^2/2}$ calls and $N \mu(q)^2 (2j)^{j^2/2} \poly(j)$ further steps, after $O(w_j \log q)$ steps for $(\eta, \gamma)$ and the $2^{O(j)}$ steps of \Cref{lem:maps-time}.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The record $\hat z$ exists because $\varsigma$ is consistent. For binary $\by$, $(\mathbf{M}_{\eta,\nu}\by)_\bu = \sum_{\bv \subseteq \bv_\eta} c_{\bu,\bv}\, y_{\phi(\bu) \cup \bv}$ with the coefficients $c_{\bu,\bv}$ of the proof of \Cref{lem:block-summary}. For $\bv \subseteq \bv_\eta$, the word $\hat z_{\phi(\bu) \cup \bv}$ agrees with $\varsigma$ on $\phi(\bu)$ and with $\gamma$ on $\bv$, so it is $\varsigma_\bv$, and $Y[\hat z]_{\phi(\bu) \cup \bv} = Y_{\phi(\bu) \cup \bv}(\varsigma_\bv)$, where $Y_\bs = 0$ for $\bs \notin \Us$. Substituting $\by = Y[\hat z]$ gives the definition of $h_\bu(\sigma')$. (In particular, $h_\bu(\sigma')$ does not depend on the choice of the coefficients $c_{\bu,\bv}$, which are not unique.)

(2) We first store the word on $[w_j]$ that agrees with $\gamma$ on $\bv_\eta$ and is $\diamond$ elsewhere. For each of the at most $\mu(q)/m_{j_*}$ pairs $(\bu, \sigma')$, we check whether $\varsigma$ is consistent; if it is not, $h_\bu(\sigma') = 0$. If it is, we write the letters of $\varsigma$ at $\phi(\bu)$, which gives $\hat z$, and apply \Cref{lem:maps-time} to the binary entry vectors $Y_1[\hat z], \dots, Y_N[\hat z]$, with the procedure that returns $0$ at a set $\bs$ of more than $k_j$ positions and otherwise calls the given procedure at $\bs$ and $\hat z_\bs$. Reading $\hat z_\bs$ takes $O(j^2 \log q)$ steps, and $\log q \le \mu(q)$. Finally we write the coordinates of the values $h_\bu(\sigma')$ in the order of the block summary.
\end{proof}

\paragraph{Selector data.}
Whenever we consider the scheme of \Cref{thm:depir-t} below, $t \ge 2$, $j_*$ is as in~\eqref{eq:depir-t-stage}, and $n$ satisfies conditions (i)--(iii) of its proof, so that the scheme of \Cref{lem:depir-tree} is used. For an internal node $v$ at depth $\ell$, we write $\Sigma_v$, $I_v$, $N_v$, $e_v$ and $R_v$ for the alphabet, the components, the target length, the selector degree ($1$ at the root and $2^{j_*}$ otherwise) and the number of outputs of its task, $\tau^v_{\kappa,p}$ for its selectors, padded to $[w_{j_\ell}]$ as in the masked scheme, and $c^v_{o,\kappa}$ for its coefficients. We write $\cS^v_k$, $\cS^v_T$, $\bd^v_{\bs,\kappa}$ and $V^v_{o,\kappa,\ba,\gamma,\bs}$ for the objects of the masked scheme at $v$, which uses $H_{j_\ell}$. By the proof of \Cref{lem:depir-tree}, $N_v \le N_\ell$, $|\cS^v_k| \le N_{\ell+1}$ and $R_v |\cS^v_T| \le R_{\ell+1}$.

A component of a child of $v$ is a triple $(\kappa, \eta, \gamma)$ with $\kappa \in I_v$; its code is the concatenation of the code of $\kappa$, of $\operatorname{code}(\eta)$ (\Cref{lem:labels-time} with $j = j_\ell$) padded with zeros to $c_{\mathrm{tr}} d_\ell$ bits, and of $\gamma$ padded with zeros to $(2j_* + 3) d_\ell \log q_\ell$ bits. The component of the root has the empty code. So a code of a component of a child of $v$ has exactly $\log I_{\ell+1}$ bits.

The \emph{selector data} of $\kappa \in I_v$ are the coefficients of the multilinear polynomials (\Cref{lem:boolean-cube}) of the maps $\bx \mapsto \tau^v_{\kappa,p}(\bx)(\sigma)$ on $\F_2^{N_v}$, for all $p \in [w_{j_\ell}]$ and $\sigma \in \Sigma_v$, together with the coefficients $c^v_{o,\kappa}$ for $o \in [R_v]$.

\begin{lemma}\label{lem:selector-data}\leanref{lem:selector-data}
Let $v$ be an internal node at depth $\ell$. Given the code of a component $\kappa \in I_v$, its selector data can be computed in $2^{O_{t,\varepsilon}(J^{2\ell+1})}$ steps.
\end{lemma}

\begin{proof}
We use induction on $\ell$. At the root, $\tau_p(\bx)(\sigma) = 1 + \sigma + x_p$ and the coefficient is $1$. Let $\ell \ge 1$, let $v$ be a child of a node $u$ at depth $\ell - 1$, and let $(\kappa, \eta, \gamma) \in I_v$. We compute the selector data of $\kappa \in I_u$ by induction, and then follow the proof of \Cref{lem:child-task}. The places of subsets of $[N_u]$ are read from a table of binomial coefficients with at most $N_u 2^{j_*} J^2$ entries, and the coefficients of polynomials in the target are collected in arrays indexed by $\cS^u_k$ or $\cS^u_T$.

\emph{Entries.} For $\bu \in \Us$ and $\varsigma \in \Sigma_u^\bu$, the bits $(\bd^u_{\bs,\kappa})_\bu(\varsigma)$, $\bs \in \cS^u_k$, are the coefficients of the multilinear polynomial of $\prod_{p \in \bu} \tau^u_{\kappa,p}(\bx)(\varsigma_p)$, as a function of the target $\bx \in \F_2^{N_u}$ of $u$, by the uniqueness in \Cref{lem:boolean-cube}. We multiply the at most $k_J$ factors, taken from the selector data, and reduce each partial product to a multilinear polynomial. It has degree at most $e_u k_J$, so this takes $O(J^4 2^{j_*} N_\ell^2)$ steps.

\emph{Selectors.} The selector of $v$ at a padding position is $\mathbf{1}[\sigma = \diamond]$. At $\nu \in [d_{\ell-1}]$, it maps a letter $\sigma$ to $\Phi_{\eta,\gamma,\nu}(\mathbf{h}_{\eta,\gamma,\nu}(Y_\kappa(\bx')), \sigma)$, where $\bx' \in \F_2^{\cS^u_k}$ is the target of $v$ and $Y_\kappa(\bx') = \sum_{\bs} x'_\bs \bd^u_{\bs,\kappa}$. As the block summary is $\F_2$-linear, each of its values is $h_\bu(\sigma') = \sum_\bs x'_\bs\, a_{\bu,\sigma',\bs}$, where $a_{\bu,\sigma',\bs} \in E_{j_*}$ is the value for the table family $\bd^u_{\bs,\kappa}$; \Cref{lem:summary-time} computes these for all $\bs$ at once from the entries above. If the word on $B_{\eta,\nu}$ with the letters $\sigma$ is not consistent, the selector is $0$. Otherwise it is $\psi_{\eta,\nu}(f_{j_*,\ba_{\eta,\nu}}(\by[\sigma]))$, where $\by[\sigma]_\bu$ is the linear form for $(\bu, \sigma_\bu)$ (proof of \Cref{lem:block-summary}). We multiply out each product of $2^{j_*}$ entries in $f_{j_*,\ba_{\eta,\nu}}$, replace $(x'_\bs)^2$ by $x'_\bs$, and apply $\psi_{\eta,\nu}$ (\Cref{lem:functionals-time}) to every coefficient; as $\psi_{\eta,\nu}$ is $\F_2$-linear and $\bx'$ is binary, this gives the multilinear polynomial. The coefficients of $H_{j_*}$ are computed once from \Cref{def:lagrange-tower}, in $O_{t,\varepsilon}(1)$ steps.

\emph{Coefficients.} By the proof of \Cref{lem:child-task}, $c^v_{(o,\bs),(\kappa,\eta,\gamma)} = V^u_{o,\kappa,\bb_\eta,\gamma_{\bb_\eta},\bs}$, the coefficient of $\bx^\bs$ in $c^u_{o,\kappa} \prod_{p \in \bb_\eta} \tau^u_{\kappa,p}(\bx)(\gamma_p)$. We compute the product of at most $J$ selectors once and multiply it by each $c^u_{o,\kappa}$.

Every quantity in these steps is at most $(2J)^{J^2/2}$, $4^J$, a constant depending on $t$ and $\varepsilon$, or $(N_\ell + R_\ell)^{2^{j_*} + 2}$, and the steps are bounded by a product of a constant number of them. By \Cref{lem:depir-counts}, $\log(N_\ell + R_\ell) = O_{t,\varepsilon}(J^{2\ell + 1})$. So the selector data of $(\kappa, \eta, \gamma)$ take $2^{O_{t,\varepsilon}(J^{2\ell-1})} + 2^{O_{t,\varepsilon}(J^{2\ell+1})}$ steps.
\end{proof}

\paragraph{Layouts.}
Let $1 \le j_* < j$, and use the notation of \Cref{sec:depir-two-proof} for an alphabet $\Sigma$ of $q$ letters, where $q$ is a power of two and each letter is stored in $\log q$ bits. For $\hat\xi \in \{0,1\}^{\Sigma^{w_j}}$, the bit $\DB'_{\hat\xi}[\eta, \gamma, \mathbf{h}_1, \dots, \mathbf{h}_d]$ is at the position whose binary expansion is $\operatorname{code}(\eta)$ padded with zeros to $c_{\mathrm{tr}} d$ bits, followed by $\gamma$ padded with zeros to $(2j_* + 3)d\log q$ bits and by $\mathbf{h}_1, \dots, \mathbf{h}_d$; all other bits are $0$. Here each field, and each query, is read as a binary number whose first bit has weight $1$ and is padded at its high end, and the fields fill the binary expansion of the position from its most significant bit down. This is possible, as $\operatorname{len}(j) \le (c_{\mathrm{tr}}/5 + 6)d \le c_{\mathrm{tr}} d$ (\Cref{lem:labels-time}) and $|\bv_\eta| \le (2j_* + 3)d$, and $\DB'_{\hat\xi}$ has $2^{(c_{\mathrm{tr}} + (2j_* + 3)\log q)d}\, 2^{d\mu(q)}$ bits. In the scheme of \Cref{thm:depir-two}, $\DB' = \DB'_\xi$ if $J > j_*$; if $J \le j_*$, $\DB'$ lists the answers to all queries, in the order of the queries read as binary numbers. In the scheme of \Cref{lem:depir-tree}, the stored string of a leaf at depth $\ell + 1$, a child of $u$, has the bit $\DB'_{\hat\xi_\kappa(\DB)}[\eta, \gamma, \mathbf{h}_1, \dots, \mathbf{h}_{d_\ell}]$, with $j = j_\ell$ and $\Sigma = \Sigma_u$, at the position whose binary expansion is the code of the component $(\kappa, \eta, \gamma)$ of a child of $u$ followed by $\mathbf{h}_1, \dots, \mathbf{h}_{d_\ell}$, and $0$ elsewhere; it has $I_{\ell+1} 2^{d_\ell \mu(q_\ell)}$ bits. The string $\DB'$ is the concatenation of the stored strings of the leaves, in their order. For the finitely many $n$ for which the proof of \Cref{thm:depir-t} uses the scheme of \Cref{thm:t-private}, $\DB'$ is the concatenation, in the order of the servers, of the tables in which each server lists its answers to all its queries, in the order of the queries read as binary numbers.

\begin{lemma}\label{lem:depir-two-time}\leanref{lem:depir-two-time}
Let $0 < \varepsilon \le 1$. In the scheme of \Cref{thm:depir-two}, with the layout of $\DB'$ given above, each server answers in time $O_\varepsilon(n^\varepsilon)$.
\end{lemma}

\begin{proof}
If $J \le j_*$, the server reads the $|\ans|$ bits from position $\qu \cdot |\ans|$ on, in $O_\varepsilon(1)$ steps, as $n < 2^{2^{j_* + 1}}$.

Let $J > j_*$. On a query $Y$, the server sets its answer to $0$. For every string of $\operatorname{len}(J)$ bits, it decides whether the string is $\operatorname{code}(\eta)$ for a path label $\eta$, and if so computes the data of $\eta$ (\Cref{lem:labels-time}). For every path label $\eta$ and every $\gamma \in \{0,1\}^{\bv_\eta}$, it computes $\mathbf{h}_{\eta,\gamma,\nu}(Y)$ for all $\nu \in [d]$ (\Cref{lem:summary-time} with $N = 1$, and the procedure that reads an entry of $Y$ from the query, in $O(J^2)$ steps as $k_J \le J^2$), reads the bit of $\DB' = \DB'_\xi$ at these summaries, and adds it to the coordinate $(\bb_\eta, \gamma_{\bb_\eta})$ of the answer. By \Cref{lem:tabulated-answer}(1), the result is $\Ans(\xi, Y)$, the answer of the server.

We count the steps. Setting the answer to $0$ and building the tables of the conventions take $2^{O(J^2)}$ steps, as $|\ans| \le 2^{J^2 + 2J}$ by the proof of \Cref{cor:lagrange-tower}; so do the $2^{O(J)}$ steps at the start of \Cref{lem:summary-time}. There are $2^{\operatorname{len}(J)}$ strings and, as the code is injective, at most $2^{\operatorname{len}(J) + (2j_* + 3)d}$ pairs $(\eta, \gamma)$. By \Cref{lem:labels-time,lem:summary-time}, each string and each pair takes at most $w_J\, d\, \mu(2)^2 (2J)^{J^2/2} \poly(J)$ steps, including the address, where $w_J < 2^{j_* + 1} d$. As $c_{\mathrm{tr}} \ge 440$, \Cref{lem:labels-time} and~\eqref{eq:depir-two-stage} give
\[
  \operatorname{len}(J) + (2j_* + 3)d \le (c_{\mathrm{tr}}/5 + 2j_* + 9)\, d \le (c_{\mathrm{tr}} + 2j_* + 3)\, d - d \le \varepsilon\, 2^{J} - d < \varepsilon (1 + \log n) - d,
\]
so there are fewer than $(2n)^\varepsilon 2^{-d}$ strings and fewer than $(2n)^\varepsilon 2^{-d}$ pairs. A string or a pair takes $\mu(2)^2\, 2^{O(J^2 \log J)}$ steps, and this is $O_\varepsilon(2^d)$, since $\mu(2)$ depends only on $j_*$ and $J = j_* + \log d$. So the strings and pairs take $O_\varepsilon(n^\varepsilon)$ steps in total, and so do the first steps, as $J < 1 + \log\log n$.
\end{proof}

\begin{lemma}\label{lem:depir-t-time}\leanref{lem:depir-t-time}
With the layout of $\DB'$ given before \Cref{lem:depir-two-time}, a leaf at depth $\ell + 1$ of the scheme of \Cref{lem:depir-tree} answers in $I_{\ell+1} 2^{O_{t,\varepsilon}(J^{2\ell+3})}$ steps.
\end{lemma}

\begin{proof}
Let the leaf be a child of $u$, at depth $\ell$, and put $d = d_\ell$. On a query $\bx'$, the leaf sets its answer to $0$ and, for every string of $\log I_{\ell+1}$ bits, decides whether it is the code of a component $(\kappa, \eta, \gamma)$ of a child of $u$, using \Cref{lem:labels-time} for each level. If it is, the leaf computes the selector data of $\kappa$ (\Cref{lem:selector-data}) and the summaries $\mathbf{h}_{\eta,\gamma,\nu}(Y_\kappa(\bx'))$ for $\nu \in [d]$ (\Cref{lem:summary-time} with $N = 1$, where an entry $Y_\kappa(\bx')_\bu(\varsigma) = \sum_\bs x'_\bs (\bd^u_{\bs,\kappa})_\bu(\varsigma)$ is computed as in the proof of \Cref{lem:selector-data}). It reads the bit of its stored string at the code of $(\kappa, \eta, \gamma)$ followed by these summaries, which is the bit of $\DB'_{\hat\xi_\kappa(\DB)}$ at $(\eta, \gamma, \mathbf{h}_{\eta,\gamma,1}(Y_\kappa(\bx')), \dots, \mathbf{h}_{\eta,\gamma,d}(Y_\kappa(\bx')))$. If the bit is $1$, it adds the vector $(V^u_{o,\kappa,\bb_\eta,\gamma_{\bb_\eta},\bs})_{o,\bs}$, computed as in the proof of \Cref{lem:selector-data}, to its answer. By the proofs of \Cref{lem:child-task,lem:leaf-table}, the result is the answer $(A_{o,\bs}(\DB, \bx'))_{o,\bs}$ of the leaf. Finding the start of its stored string in $\DB'$ takes $O(t)$ steps.

By \Cref{lem:selector-data} and its proof, including the table of binomial coefficients and the arrays used there, a string takes $2^{O_{t,\varepsilon}(J^{2\ell+1})} + 2^{O(J^2 \log J)} (N_{\ell+1} + R_{\ell+1})^{O(1)} O_{t,\varepsilon}(1)$ steps, as $q_\ell$ and $\mu(q_\ell)$ depend only on $t$ and $\varepsilon$. This is $2^{O_{t,\varepsilon}(J^{2\ell+3})}$ by \Cref{lem:depir-counts}, and there are $I_{\ell+1}$ strings.
\end{proof}

\begin{lemma}\label{lem:client-time}\leanref{lem:client-time}
\leavevmode
\begin{enumerate}[leftmargin=2em]
  \item In the scheme of \Cref{thm:depir-two}, the client runs in time $O(C k_J)$, where $C \le 2^{(J^3 + J^2)/2 + 4}$ is the communication. The client does not depend on $\varepsilon$.
  \item In the scheme of \Cref{lem:depir-tree}, the client runs in time $O(t\, 2^{j_*} J^2 C)$, where $C$ is the communication.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The queries and answers are those of the scheme of $H_J$ with the dictionaries of all sets of at most $k_J$ and at most $J$ positions (proof of \Cref{thm:depir-two}), and its client is the client of \Cref{thm:design-to-pir} for PIR. It draws a uniform table family $Y$ as $\cost_2(\Us)$ random bits, sends $Y$ to the first server and $Y$ with the entry at $i_\bu$ of each table $Y_\bu$ flipped to the second, and outputs the sum, over $\ba \in \As$, of the coordinates $(\ba, i_\ba)$ of both answers. We go through $\Us$ and $\As$ in order, keeping the place of the current table; the next set and the word $i_\bu$ (item~2 of the conventions) take $O(k_J)$ steps. So the client takes $O(\cost_2(\Us) + (|\Us| + |\As|) k_J) = O(C k_J)$ steps, and $C \le 2^{(J^3 + J^2)/2 + 4}$ by \Cref{cor:lagrange-tower}.

(2) For each internal node $v$, from the root down, the client knows the target $\bx_v$ of the task of $v$: $i \in \F_2^{w_J}$ at the root, and the query of the masked scheme at the parent of $v$ otherwise. It draws $\boldsymbol\omega_v \in \F_2^{\cS^v_k}$ as random bits and computes $\boldsymbol\omega_v + (\bx_v^\bs)_{\bs \in \cS^v_k}$, going through $\cS^v_k$ in order; each set has at most $e_v k_J \le 2^{j_*} J^2$ elements. Reconstruction goes from the leaves up: at $v$, the client computes $\bigl(\sum_{\bs \in \cS^v_T} \bx_v^\bs (A^{(1)}_{o,\bs} + A^{(2)}_{o,\bs})\bigr)_{o \in [R_v]}$ from the outputs of the two children of $v$, as in the masked scheme. This uses only $\bx_v$ and the families $\cS^v_k$ and $\cS^v_T$, which are determined by $N_v$, $e_v$, $k_{j_\ell}$ and $j_\ell$. As $\cS^v_T \subseteq \cS^v_k$, the node $v$ takes $O(2^{j_*} J^2 (|\cS^v_k| + R_v |\cS^v_T|))$ steps. Here $|\cS^v_k|$ is the length of the query, or target, of each child of $v$, and $R_v |\cS^v_T|$ the length of its answer, or value. These lengths do not decrease from an internal node to its children, since $\cS_k$ contains all singletons and $\cS_T$ contains $\emptyset$. So they are at most the lengths at some leaf, hence at most $C$, and there are $t$ internal nodes.
\end{proof}

The proof shows more: in~(1) the client does not use the design $H_J$, and in~(2) it uses neither the designs nor the selectors and coefficients of the tasks.

\begin{lemma}\label{lem:tabulate}\leanref{lem:tabulate}
Let $d \ge 1$, let $\Sigma'$ be a set of $q'$ letters with $1 \le q' \le 2^\mu$, and let $A \colon \Sigma'^d \to \F_2$ and $\Phi_1, \dots, \Phi_d \colon \{0,1\}^\mu \times \Sigma' \to \F_2$ be given as tables. The table of the map
\[
  (\mathbf{h}_1, \dots, \mathbf{h}_d) \mapsto \sum_{\sigma \in \Sigma'^d} A(\sigma) \prod_{\nu \in [d]} \Phi_\nu(\mathbf{h}_\nu, \sigma_\nu)
\]
on $(\{0,1\}^\mu)^d$ can be computed in $O(d\, q'\, 2^{\mu d})$ steps.
\end{lemma}

\begin{proof}
For $0 \le \nu' \le d$, let $A_{\nu'}(\mathbf{h}_1, \dots, \mathbf{h}_{\nu'}, \sigma_{\nu'+1}, \dots, \sigma_d)$ be the sum of $A(\sigma) \prod_{\nu \le \nu'} \Phi_\nu(\mathbf{h}_\nu, \sigma_\nu)$ over $\sigma_1, \dots, \sigma_{\nu'}$. Then $A_0 = A$, $A_d$ is the required table, and
\[
  A_{\nu'}(\mathbf{h}_1, \dots, \mathbf{h}_{\nu'}, \sigma_{\nu'+1}, \dots, \sigma_d) = \sum_{\sigma_{\nu'} \in \Sigma'} \Phi_{\nu'}(\mathbf{h}_{\nu'}, \sigma_{\nu'})\, A_{\nu'-1}(\mathbf{h}_1, \dots, \mathbf{h}_{\nu'-1}, \sigma_{\nu'}, \dots, \sigma_d).
\]
The table of $A_{\nu'}$ has $2^{\mu\nu'} q'^{d - \nu'} \le 2^{\mu d}$ entries, and each is a sum of $q'$ products.
\end{proof}

\begin{lemma}\label{lem:preprocess-time}\leanref{lem:preprocess-time}
The preprocessing of the scheme of \Cref{thm:depir-two} takes time $O_\varepsilon(|\DB'| \log n)$, and that of the scheme of \Cref{thm:depir-t} takes time $O_{t,\varepsilon}(|\DB'| \log n)$, in the layouts given before \Cref{lem:depir-two-time}.
\end{lemma}

\begin{proof}
For the finitely many $n$ with $J \le j_*$, or, for $t \ge 2$, with $n$ not satisfying (i)--(iii), there are finitely many databases, and the preprocessing takes $O_{t,\varepsilon}(1)$ steps. Otherwise, we first compute the coefficients of $H_{j_*}$, the defining polynomials of the fields and the tables of the conventions, in $2^{O(J)}$ steps. Consider a leaf at depth $\ell + 1$, a child of $u$, and put $d = d_\ell$ and $\mu = \mu(q_\ell)$. In its layout, its stored string consists of regions of $2^{\mu d}$ bits, one for each string of $\log I_{\ell+1}$ bits, and a region is $0$ unless its string is the code of a component $(\kappa, \eta, \gamma)$ of a child of $u$. The two-server scheme is the case $\ell = 0$: $u$ is the root, $\Sigma_u = \{0,1\}$, and the task of $u$ is the root task, whose one component $\kappa$ has the empty code. The layout is then that of $\DB'_\xi$. By the definition of the string $\DB'_{\hat\xi_\kappa(\DB)}$ before \Cref{lem:tabulated-answer}, the region of a component is the table of \Cref{lem:tabulate}, with the alphabet $\Sigma' = \Sigma_u^{w_{j_*}}$ of $q' = q_{\ell+1}$ letters, $\Phi_\nu = \Phi_{\eta,\gamma,\nu}$, and the array $A$ of the component. For a component we compute:
\begin{enumerate}[leftmargin=2em]
  \item[(a)] the data of the path labels in its code (\Cref{lem:labels-time}), and $\psi_{\eta,\nu}$ for $\nu \in [d]$ (\Cref{lem:functionals-time}), in $d\, 4^J \poly(J)$ steps;
  \item[(b)] the tables of $\Phi_{\eta,\gamma,\nu}$, whose $2^\mu q'$ entries $\psi_{\eta,\nu}(f_{j_*,\ba_{\eta,\nu}}(\by[\sigma]))$ (proof of \Cref{lem:block-summary}) take $O_{t,\varepsilon}(1)$ steps each;
  \item[(c)] the array $A$. Its entry at $(\sigma_1, \dots, \sigma_d)$ is $0$ unless the record $z$ with $z_{\bv_\eta} = \gamma$ and $z \circ \phi_{\eta,\nu} = \sigma_\nu$ exists, and then it is $\hat\xi_\kappa(\DB)_z$. This is $0$ if a padding position of $z$ does not have the letter $\diamond$, and otherwise the entry of the array of $\kappa$ at the word $z_{[D]}$, where $D$ is the arity of the task of $u$; we find it in the same way at the level above. At the root, $\xi_z = \DB_i$ if $z$ is the word of an index $i \in [n]$ (item~2 of the conventions), and $0$ otherwise. An entry takes $O_{t,\varepsilon}(2^J)$ steps.
  \item[(d)] the region, by \Cref{lem:tabulate}, in $O(d\, q'\, 2^{\mu d})$ steps.
\end{enumerate}
As $2^J = 2^{(\ell+1) j_*} d$, the steps of~(a) are $O_{t,\varepsilon}(d^{c})$ for an absolute constant $c$, so $O_{t,\varepsilon}(2^{\mu d})$. As $\mu \ge (w_{j_*} + 1) q_\ell \ge \log q' + 1$, the array has $q'^d \le 2^{(\mu - 1)d}$ entries, so~(c) takes $O_{t,\varepsilon}(2^J 2^{(\mu - 1)d}) = O_{t,\varepsilon}(2^{\mu d})$ steps; (b) takes $O_{t,\varepsilon}(d\, 2^{2\mu})$ steps, which is $O_{t,\varepsilon}(d\, 2^{\mu d})$ as $d \ge 2$; and $q'$ depends only on $t$ and $\varepsilon$. So a region takes $O_{t,\varepsilon}(d\, 2^{\mu d})$ steps, and a region whose string is not a code takes $O_{t,\varepsilon}(2^{\mu d})$ steps. Summing over the regions, and over the at most $t + 1$ leaves, gives $O_{t,\varepsilon}(d\, |\DB'|)$ steps, and $d < 1 + \log n$.
\end{proof}

\paragraph{Servers without preprocessing.}
A server that receives $\DB$ in place of $\DB'$ could compute all of $\DB'$ and then answer, but this takes time $O_{t,\varepsilon}(|\DB'| \log n)$ (\Cref{lem:preprocess-time}). It is enough to compute the bits that the server reads. The bit for a pair $(\eta, \gamma)$ is a sum over the records $z$ with $z_{\bv_\eta} = \gamma$, so for a fixed path label $\eta$ every record enters exactly one of these sums, and one pass over the records for each path label computes all of them. In the next two lemmas, the server returns the same answer as in the scheme with preprocessing.

\begin{lemma}\label{lem:depir-no-prep-time}\leanref{lem:depir-no-prep-time}
Let $0 < \varepsilon \le 1$. Each server of the scheme of \Cref{thm:depir-two} can compute its answer from its query and $\DB$, in place of $\DB'$, in time $O_\varepsilon(n^{1+\varepsilon})$ on a word RAM (\Cref{def:word-ram}), using only addresses $O_\varepsilon(n)$.
\end{lemma}

\begin{proof}
As in \Cref{cor:lagrange-tower}, $n \ge 2$, so $J$ is the least $j$ with $n \le 2^{w_j}$, that is, with $w_j$ at least the number of binary digits of $n - 1$. The server counts these digits with shifts by one position, and finds $J$, in $O(\log n)$ steps. If $J \le j_*$, then $n < 2^{2^{j_* + 1}}$, and the server computes $H_J$ (\Cref{def:lagrange-tower}) and its answer $\Ans(\xi, Y)$ in the scheme of $H_J$ from the definition in \Cref{sec:design-to-pir}; as there are finitely many such $n$, queries and databases, this takes $O_\varepsilon(1)$ steps.

Let $J > j_*$, so that $d \ge 2$, and let $Y$ be the query. By the definition of $\DB'_\xi$ before \Cref{lem:tabulated-answer}, the bit that the server of \Cref{lem:depir-two-time} reads for a pair $(\eta, \gamma)$ is
\[
  \DB'_{\eta,\gamma} = \sum_{z :\, z_{\bv_\eta} = \gamma} \xi_z \prod_{\nu \in [d]} \Phi_{\eta,\gamma,\nu}\bigl(\mathbf{h}_{\eta,\gamma,\nu}(Y),\, z \circ \phi_{\eta,\nu}\bigr).
\]
The server computes these bits in two stages, and then adds each of them to the coordinate $(\bb_\eta, \gamma_{\bb_\eta})$ of its answer, as in \Cref{lem:depir-two-time}, in $O(J)$ steps for each pair.

In the first stage, the server runs the algorithm of \Cref{lem:depir-two-time}, but stores the summaries $\mathbf{h}_{\eta,\gamma,\nu}(Y)$ instead of reading $\DB'$, in a table indexed by $\operatorname{code}(\eta)$ followed by $\gamma$. It also stores the data of each path label and the elements $\zeta$ of \Cref{lem:functionals-time} for its functionals $\psi_{\eta,\nu}$. By the proof of \Cref{lem:depir-two-time}, this takes $O_\varepsilon(n^\varepsilon)$ steps, and there are fewer than $(2n)^\varepsilon 2^{-d}$ pairs, so fewer path labels; the functionals of a path label take $d\, 4^J \poly(J) = O_\varepsilon(2^d)$ steps, as $4^J = 4^{j_*} d^2$.

In the second stage, the server sets every $\DB'_{\eta,\gamma}$ to $0$. Then, for each $i \in [n]$ with $\DB_i = 1$, with word $z$, and for each path label $\eta$, it adds $\prod_{\nu} \Phi_{\eta,\gamma,\nu}(\mathbf{h}_{\eta,\gamma,\nu}(Y), z \circ \phi_{\eta,\nu})$ to $\DB'_{\eta,\gamma}$, where $\gamma = z_{\bv_\eta}$. As $\xi_z = \DB_i$ for the word $z$ of $i$ and $\xi_z = 0$ for every other word, each term with $\xi_z = 1$ of the sum defining $\DB'_{\eta,\gamma}$ is added exactly once.

A record and a path label take $O_\varepsilon(d)$ steps. The server reads the letters of $z$ as in item~2 of the conventions, so $\gamma$ takes $|\bv_\eta| \le (2j_* + 3)d$ steps and $\sigma = z \circ \phi_{\eta,\nu}$ takes $w_{j_*}$ steps for each $\nu$. The word on $B_{\eta,\nu}$ with the letters $\sigma$ agrees with $\gamma$ on $\bv_\eta$, so by the proof of \Cref{lem:block-summary}, the factor $\nu$ is $\psi_{\eta,\nu}(f_{j_*,\ba_{\eta,\nu}}(\by[\sigma]))$, where $\by[\sigma]_\bu$ is read from $\mathbf{h}_{\eta,\gamma,\nu}(Y)$ at the place of $(\bu, \sigma_\bu)$. The coefficients of $H_{j_*}$, computed once in $O_\varepsilon(1)$ steps, are sums of $O_\varepsilon(1)$ products of $2^{j_*}$ entries, so each factor takes $O_\varepsilon(1)$ steps. So the second stage takes $O(n) + n (2n)^\varepsilon 2^{-d} O_\varepsilon(d) = O_\varepsilon(n^{1+\varepsilon})$ steps.

Besides $\DB$, the server stores $n^{o(1)}$ words for the tables of the conventions, the answer and the algorithm of \Cref{lem:summary-time}, and $O_\varepsilon(2^d)$ words for each path label and each pair. So all addresses are $O_\varepsilon(n)$.
\end{proof}

For the $t$-private scheme, a leaf must compute bits of the arrays $\hat\xi_\kappa(\DB)$ of the tasks in the tree, which depend on $\DB$ through the path labels of all levels above it. Let $t \ge 2$ and let $n$ satisfy conditions (i)--(iii) in the proof of \Cref{thm:depir-t}. For $i < r$, let $\cP_i$ be the set of path labels of \Cref{prop:truncation} with $j = j_i$ and $\psi = \pi_{j_i}$, and let $\Sigma_i$ be the alphabet of the tasks at depth $i$, which depends only on $i$. Let $L_0$ list the pairs $(\kappa_0, z)$, where $\kappa_0$ is the component of the root and $z$ is the word of an index at which $\DB$ has the bit $1$. For $i + 1 < r$, let $L_{i+1}$ list the pairs $((\kappa, \eta, z_{\bv_\eta}), \hat z)$ for $(\kappa, z)$ in $L_i$ and $\eta \in \cP_i$, where $\hat z \in \Sigma_{i+1}^{w_{j_{i+1}}}$ has the letters $z \circ \phi_{\eta,\nu}$ at the positions $\nu \in [d_i]$ and $\diamond$ elsewhere.

\begin{lemma}\label{lem:tree-arrays}\leanref{lem:tree-arrays}
For $i < r$, every component $\kappa$ of the task of an internal node at depth $i$ and every record $z \in \Sigma_i^{w_{j_i}}$, the bit $\hat\xi_\kappa(\DB)_z$ is the number of occurrences of $(\kappa, z)$ in $L_i$, modulo $2$.
\end{lemma}

\begin{proof}
For $i = 0$, the array of the root is $\DB$ extended by zeros, and the root task has arity $w_J$, so there is no padding. Let $i + 1 < r$, and let $(\kappa, \eta, \gamma)$ be a component at depth $i + 1$ and $\hat z \in \Sigma_{i+1}^{w_{j_{i+1}}}$. If $\hat z$ has a letter other than $\diamond$ at a position $p > d_i$, then $\hat\xi_{(\kappa,\eta,\gamma)}(\DB)_{\hat z} = 0$ by the padding of \Cref{thm:design-to-pir}, and $((\kappa, \eta, \gamma), \hat z)$ does not occur in $L_{i+1}$. Otherwise, by the proof of \Cref{lem:child-task}, $\hat\xi_{(\kappa,\eta,\gamma)}(\DB)_{\hat z}$ is the sum of $\hat\xi_\kappa(\DB)_z$ over the records $z$ with $z_{\bv_\eta} = \gamma$ and $z \circ \phi_{\eta,\nu} = \hat z_\nu$ for all $\nu \in [d_i]$. These are exactly the records $z$ for which an occurrence of $(\kappa, z)$ in $L_i$, together with $\eta$, gives an occurrence of $((\kappa, \eta, \gamma), \hat z)$ in $L_{i+1}$, and every occurrence in $L_{i+1}$ arises in this way from exactly one occurrence in $L_i$ and one path label. So the claim for $i$ gives the claim for $i + 1$.
\end{proof}

\begin{lemma}\label{lem:depir-no-prep-t-time}\leanref{lem:depir-no-prep-t-time}
Let $t \ge 1$ be an integer and $\varepsilon > 0$. Each server of the scheme of \Cref{thm:depir-t} can compute its answer from its query and $\DB$, in place of $\DB'$, in time $O_{t,\varepsilon}(n^{1+\varepsilon})$ on a word RAM, using only addresses $O_{t,\varepsilon}(n)$.
\end{lemma}

\begin{proof}
For $t = 1$, the scheme is that of \Cref{thm:depir-two} for $\min\{1, \varepsilon\}$, and \Cref{lem:depir-no-prep-time} applies. Let $t \ge 2$. The server finds $J$ as in the proof of \Cref{lem:depir-no-prep-time}. For the finitely many $n$ that fail one of the conditions (i)--(iii), it computes its answer in the scheme of \Cref{thm:t-private}, with the objects fixed in item~4 of the conventions, in $O_{t,\varepsilon}(1)$ steps. Otherwise, let the server be a leaf at depth $\ell + 1$, a child of $u$, with query $\bx'$, and put $d = d_\ell$. By the definition of $\DB'_{\hat\xi}$ before \Cref{lem:tabulated-answer}, the algorithm of \Cref{lem:depir-t-time} reads, for each component $(\kappa, \eta, \gamma)$ of a child of $u$, the bit
\[
  \DB'_{\kappa,\eta,\gamma} = \sum_{z :\, z_{\bv_\eta} = \gamma} \hat\xi_\kappa(\DB)_z \prod_{\nu \in [d]} \Phi_{\eta,\gamma,\nu}\bigl(\mathbf{h}_{\eta,\gamma,\nu}(Y_\kappa(\bx')),\, z \circ \phi_{\eta,\nu}\bigr).
\]

The leaf works in three stages: it computes the summaries, then the bits $\DB'_{\kappa,\eta,\gamma}$, and then it runs that algorithm with these bits in place of the bits read. In the first stage, it runs that algorithm but stores the summaries, instead of reading $\DB'$ and adding vectors, and it computes the functionals of the path labels in $\cP_\ell$ (\Cref{lem:functionals-time}). It also lists $\cP_i$, with the data of its path labels, for each $i \le \ell$, by decoding every string of $\operatorname{len}(j_i)$ bits (\Cref{lem:labels-time}); as $2^{\operatorname{len}(j_i)} \le 2^{c_{\mathrm{tr}} d_i} \le I_{\ell+1}$, this takes at most $I_{\ell+1}\, w_J \poly(J)$ steps for each $i$. As in the proof of \Cref{thm:depir-t}, the first and last stages take $I_{\ell+1} 2^{O_{t,\varepsilon}(J^{2\ell+3})} = O_{t,\varepsilon}(n^\varepsilon)$ steps.

In the second stage, the leaf sets every $\DB'_{\kappa,\eta,\gamma}$ to $0$, generates $L_\ell$ depth first and, for each entry $(\kappa, z)$ and each $\eta \in \cP_\ell$, adds the product above to $\DB'_{\kappa,\eta,z_{\bv_\eta}}$. By \Cref{lem:tree-arrays}, this computes the bits $\DB'_{\kappa,\eta,\gamma}$. For each $i \le \ell$, the search handles one item for each tuple $(z, \eta_0, \dots, \eta_i)$ in which $z$ is the word of an index at which $\DB$ has the bit $1$ and $\eta_{i'} \in \cP_{i'}$: an entry of $L_{i+1}$ if $i < \ell$, and an entry of $L_\ell$ with the label $\eta_\ell$ if $i = \ell$. As $|\cP_{i'}| \le 2^{c_{\mathrm{tr}} d_{i'}}$ and $\log I_{\ell+1} \ge \sum_{i' \le \ell} c_{\mathrm{tr}} d_{i'}$, there are at most $n I_{\ell+1}$ such tuples for each $i$. Each item takes $O_{t,\varepsilon}(2^J)$ steps: a record at depth $i \ge 1$ is a packed string of $w_{j_i} \log q_i < 2^{J+1+i}$ bits, the letters of a record at depth $0$ are read as in item~2 of the conventions, $\eta$ moves $O_{t,\varepsilon}(d_i)$ letters, and at $i = \ell$ the $d$ factors take $O_{t,\varepsilon}(1)$ steps each, as in the proof of \Cref{lem:depir-no-prep-time}. As $2^J < 1 + \log n$ and $I_{\ell+1} \le (2n)^{\varepsilon'/8}$, the second stage takes $O_{t,\varepsilon}(n^{1+\varepsilon'/8} \log n) = O_{t,\varepsilon}(n^{1+\varepsilon})$ steps.

Besides $\DB$, the leaf stores the summaries and the bits, $I_{\ell+1}(d\,\mu(q_\ell) + 1)$ bits; the data of the path labels, $(\ell + 1) I_{\ell+1} w_J \poly(J)$ words; the $n^{o(1)}$ words of the algorithm of \Cref{lem:depir-t-time}; and the stack of the search, at most $r$ records. So all addresses are $O_{t,\varepsilon}(n)$.
\end{proof}

\begin{corollary}[Schemes without preprocessing]\label{cor:depir-no-prep}\leanref{cor:depir-no-prep}
For all sufficiently large $n$ there is a two-server PIR scheme for $n$-bit databases, perfectly private against each server and always correct, in which each server receives and sends together $2^{O((\log\log n)^3)}$ bits and the client runs in time $2^{O((\log\log n)^3)}$ on a word RAM (\Cref{def:word-ram}), and, for every $0 < \varepsilon \le 1$, each server can compute its answer from its query and $\DB$, without preprocessing, in time $O_\varepsilon(n^{1+\varepsilon})$. The queries, the answers as functions of the query and the database, the client and the constants in $2^{O((\log\log n)^3)}$ do not depend on $\varepsilon$; only the algorithm of the servers does. Likewise, for $t \ge 1$ and $\varepsilon > 0$, the scheme of \Cref{thm:depir-t} without preprocessing is $t$-private and always correct, with the communication and client time of \Cref{thm:depir-t}, and each server computes its answer from its query and $\DB$ in time $O_{t,\varepsilon}(n^{1+\varepsilon})$.
\end{corollary}

\begin{proof}
Take the schemes of \Cref{thm:depir-two,thm:depir-t}, with each server given $\DB$ in place of $\DB'$. Their queries, their answers as functions of the query and the database, and their clients do not change, so they are correct and private, with the communication and client times of these theorems. For two servers, the queries and the answers are those of the scheme of $H_J$ (\Cref{cor:lagrange-tower}) for every $\varepsilon$, by the proof of \Cref{thm:depir-two}, and the client is that of \Cref{lem:client-time}(1), which does not depend on $\varepsilon$. The servers run in the stated times by \Cref{lem:depir-no-prep-time,lem:depir-no-prep-t-time}.
\end{proof}

\providecommand{\bmu}{\bm{\mu}}

\section{Codes, distributed point functions and CDS}\label{sec:compiled}

In this section, we turn our schemes into locally decodable codes, distributed point functions and protocols for conditional disclosure of secrets (CDS). The codes and distributed point functions use two properties of our schemes: the answers are $\F_2$-linear in the database, and the client's output is an $\F_2$-linear function of the answers (\Cref{def:pir}). The CDS protocols use the shift identity of a design. \Cref{sec:one-bit} reduces a scheme with long answers to a scheme with one-bit answers, by server doubling or by the cyclic compiler, and turns the result into a code. \Cref{sec:four-query} applies this to the scheme of a design and obtains codes with four queries and distributed point functions for four parties. \Cref{sec:three-query} does the same for three queries and three parties, starting from the $2$-private scheme of \Cref{thm:t-private}, and \Cref{sec:more-parties} records what the schemes of \Cref{sec:multiserver} give. Finally, \Cref{sec:cds} uses the shift identity with a secret bit to obtain CDS and secret sharing for forbidden graphs. We state the bounds in the form $2^{O((\log\log n)^2)}$, or $2^{O((\log\log n)^3)}$ for three queries and three parties; \Cref{rem:explicit-bounds} at the end of the section gives explicit constants.

\subsection{Schemes with one-bit answers}\label{sec:one-bit}

A PIR scheme has \emph{XOR reconstruction} if every answer has one bit and the client outputs $\ans_1 + \dots + \ans_s$. Our schemes have long answers, so we first reduce them to schemes with XOR reconstruction. Server doubling (\Cref{lem:doubling-compile}) does this for two servers by doubling their number. The cyclic compiler (\Cref{lem:cyclic-compile}) does it for three servers and keeps their number, if the scheme is $2$-private. \Cref{lem:smooth-code-compile} then turns a scheme with XOR reconstruction into a code. In both compilers, $\mathbf{c}_b$ denotes the reconstruction vector of server $b$ (\Cref{def:pir}), which is a function of the state.

\paragraph{Server doubling.}
Let $\Pi$ be a two-server PIR scheme for $n$ records with $\F_2$-linear reconstruction. The \emph{doubled scheme} has four servers, indexed by the pairs $(b, e) \in [2] \times \{0,1\}$.

\textbf{Query.} On a target $i$, the client runs the query algorithm of $\Pi$, obtaining $(\st, \qu_1, \qu_2)$ and the reconstruction vectors $\mathbf{c}_1, \mathbf{c}_2$ of $\st$. It draws independent uniform masks $\mathbf{m}_b \in \F_2^{|\ans_b|}$ for $b \in [2]$ and sends $(\qu_b, \mathbf{m}_b + e\,\mathbf{c}_b)$ to server $(b, e)$.

\textbf{Answer.} On a query $(\qu, \bv)$, server $(b, e)$ returns the bit $\langle \bv, \Answer_b^{\DB}(\qu) \rangle$.

\textbf{Reconstruction.} The client outputs the sum of the four bits.

This transformation is due to Goldreich and appears in~\cite[Section~4, Footnote~5]{BIKR02}; Boyle, Gilboa, Ishai and Kolobov use it for distributed point functions~\cite[Section~1.2]{BGIK22}.

\begin{lemma}\label{lem:doubling-compile}\leanref{lem:doubling-compile}
If $\Pi$ is correct and private, the doubled scheme is a correct and private four-server PIR scheme for $n$ records with XOR reconstruction~\cite{BIKR02}, in which server $(b, e)$ receives $|\qu_b| + |\ans_b|$ bits. It is linear if $\Pi$ is linear. If $|\ans_1| = |\ans_2|$ and $\mathbf{c}_1 = \mathbf{c}_2$ for every state, all of this remains true when a single uniform mask $\mathbf{m}$ is used in place of $\mathbf{m}_1$ and $\mathbf{m}_2$.
\end{lemma}

\begin{proof}
With two masks, this is the transformation of~\cite[Section~4, Footnote~5]{BIKR02} for two servers, and its proof applies. Servers $(b, 0)$ and $(b, 1)$ return bits whose sum is $\langle \mathbf{c}_b, \ans_b \rangle$, so the four bits add up to $\sum_b \langle \mathbf{c}_b, \ans_b \rangle$, the output of $\Pi$, which is $\DB_i$ because $\Pi$ is correct. Given the seed of $\Pi$, the masked vector that server $(b, e)$ receives is uniform, so its query is distributed as $\qu_b$ together with an independent uniform vector; the distribution of $\qu_b$ does not depend on the target because $\Pi$ is private. With a single mask, each server still receives one masked vector, $\mathbf{m}$ or $\mathbf{m} + \mathbf{c}_1$, and both computations go through unchanged. The cost and linearity are immediate.
\end{proof}

\paragraph{The cyclic compiler.}
Let $\Pi$ be a three-server PIR scheme for $n$ records with $\F_2$-linear reconstruction. We read indices of servers modulo~$3$, with representatives in $[3]$.

\textbf{Query.} On a target $i$, the client runs the query algorithm of $\Pi$, obtaining $(\st, \qu_1, \qu_2, \qu_3)$ and the reconstruction vectors $\mathbf{c}_1, \mathbf{c}_2, \mathbf{c}_3$ of $\st$. It draws independent uniform masks $\mathbf{m}_b \in \F_2^{|\ans_b|}$ for $b \in [3]$ and sends server $b$ the tuple $(\qu_b, \qu_{b+1}, \mathbf{c}_b + \mathbf{m}_b, \mathbf{m}_{b+1})$.

\textbf{Answer.} On a query $(\qu, \qu', \bv, \bv')$, server $b$ returns the bit
\[
  \langle \bv, \Answer_b^{\DB}(\qu) \rangle + \langle \bv', \Answer_{b+1}^{\DB}(\qu') \rangle.
\]

\textbf{Reconstruction.} The client outputs the sum of the three bits.

Each server thus receives the queries of two servers of $\Pi$, as in the three-party construction of~\cite[Section~3.2, Theorem~9 and Figure~2]{BGIK22}. This is why we need $\Pi$ to be $2$-private.

\begin{lemma}[Cyclic compiler]\label{lem:cyclic-compile}\leanref{lem:cyclic-compile}
If $\Pi$ is correct and $2$-private, the cyclic compiler gives a correct and private three-server PIR scheme for $n$ records with XOR reconstruction, in which server $b$ receives $|\qu_b| + |\qu_{b+1}| + |\ans_b| + |\ans_{b+1}|$ bits. It is linear if $\Pi$ is linear.
\end{lemma}

\begin{proof}
The argument is that of~\cite[Section~3.2]{BGIK22}, with the queries of $\Pi$ in place of the shares of Theorem~9 there. Write $\ans_b = \Answer_b^{\DB}(\qu_b)$. Each term $\langle \mathbf{m}_b, \ans_b \rangle$ occurs in the bits of servers $b$ and $b - 1$, so the three bits add up to $\sum_{b \in [3]} \langle \mathbf{c}_b, \ans_b \rangle = \DB_i$, because $\Pi$ is correct. Given the seed of $\Pi$, the vectors $\mathbf{c}_b + \mathbf{m}_b$ and $\mathbf{m}_{b+1}$ are independent and uniform, so the query of server $b$ is distributed as the pair $(\qu_b, \qu_{b+1})$ of $\Pi$ together with two independent uniform vectors; the distribution of the pair does not depend on the target because $\Pi$ is $2$-private. The cost and linearity are immediate.
\end{proof}

\paragraph{Codes.}
A scheme with XOR reconstruction gives a code whose codeword lists the answers to all queries~\cite[Section~4, pp.~85--86]{KT00}. If the query of some server is not uniformly distributed, we repeat each of its queries according to its probability, as in~\cite[Lemma~7.1]{GKST02}, and we read the positions of the servers in a random order.

\begin{lemma}[{Codes from one-bit answers; cf.~\cite[Section~4]{KT00} and~\cite[Lemma~7.1]{GKST02}}]\label{lem:smooth-code-compile}\leanref{lem:smooth-code-compile}
Let $\Pi$ be a correct, private, linear $s$-server PIR scheme for $n$ records with XOR reconstruction, whose seed is uniform on a set of size $K$.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
  \item There is a linear binary code $\mathsf{C} \colon \F_2^n \to \F_2^N$ of length $N = sK$ with an exact, perfectly smooth $s$-query XOR decoder.
  \item Suppose that all servers have the same answer algorithm $\Answer$ and that, for every target, each query is uniformly distributed on $\{0,1\}^M$. Then $\mathsf{C}(\DB)_{\qu} = \Answer^{\DB}(\qu)$ for $\qu \in \{0,1\}^M$ defines a linear binary code of length $N = 2^M$ with an exact, perfectly smooth $s$-query XOR decoder. On a target $i$, the decoder reads the positions $\qu_1, \dots, \qu_s$ for $(\st, \qu_1, \dots, \qu_s) = \Query(i)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(b) is immediate from \Cref{def:ldc}: each position $\qu_b$ is uniform, and the decoder outputs the client's output, which is $\DB_i$ by correctness. Part~(a) follows the proof of~\cite[Lemma~7.1]{GKST02}, which repeats each position of the code according to the probability that it is read. Let $\mu_b(\qu)$ be the probability that the query to server $b$ is $\qu$; it does not depend on the target because $\Pi$ is private, and $K\mu_b(\qu) = \lvert\{\omega \in \Omega : \qu_b = \qu\}\rvert$ is an integer. The code has $K\mu_b(\qu)$ copies of the bit $\Answer_b^{\DB}(\qu)$ for each server $b$ and each query $\qu$, so $N = sK$, and it is linear because $\Pi$ is. On a target $i$, the decoder draws the queries of $\Pi$, a uniform copy of each queried bit and a uniform order of the $s$ servers, and outputs the sum of the bits it reads, which is $\DB_i$ by XOR reconstruction and correctness. In place of the bound of~\cite{GKST02}, each copy is read for server $b$ with probability exactly $1/K$, and the random order makes the $b'$-th position read uniform on all $sK = N$ positions, for every $b' \in [s]$.
\end{proof}

\paragraph{Distributed point functions.}
Let $\Pi$ be a correct, private PIR scheme for $n$ records with XOR reconstruction, and let $\mathbf{e}_z \in \{0,1\}^n$ be the $z$-th unit vector. The queries of $\Pi$ are keys of a distributed point function~\cite[Section~1.2]{BGIK22}: with $\Eval_b(\qu, z) = \Answer_b^{\mathbf{e}_z}(\qu)$, correctness of $\Pi$ on the database $\mathbf{e}_z$ gives $\sum_b \Eval_b(\qu_b, z) = (\mathbf{e}_z)_i = \mathbf{1}[z = i]$, and by privacy each key has the same distribution for every $i$. This gives the point functions with value~$1$. For a value $g \in \F_2^\ell$, we multiply the reconstruction vectors by the coordinates of $g$ before compiling (\Cref{cor:4dpf,cor:3dpf}), multiply the shift by $g$ (\Cref{cor:many-party-dpf}(a), (b)), or retrieve a record that is always zero when $g = 0$ (\Cref{cor:many-party-dpf}(c)).

\subsection{Four queries and four parties}\label{sec:four-query}

\paragraph{Setup: the scheme of a design.}
Here and in \Cref{sec:cds} we use the scheme of a design (\Cref{sec:design-to-pir}) in the following notation. Fix a design $F$ on $[w]$ with dictionaries $\Us \supseteq \cU(F)$ and $\As \supseteq \cA(F)$, and an alphabet $\Sigma$ with $q \ge 2$ letters. Put $Q = \cost_q(\Us)$ and $A = \cost_q(\As)$, and identify table families with vectors $Y \in \F_2^Q$. For an array $\DB \in \{0,1\}^{\Sigma^w}$, we write $\Ans(\DB, Y) \in \F_2^A$ for the answer of \Cref{sec:design-to-pir}; a database of $n \le q^w$ records is extended by zeros, as there. For a target $i \in \Sigma^w$, $\bd(i) \in \F_2^Q$ is the shift and $\sel(i) \in \F_2^A$ is the selector vector. We use three facts from \Cref{sec:design-to-pir}. First, $\Ans(\DB, Y)$ is $\F_2$-linear in $\DB$ for every $Y$. Second, the shift identity~\eqref{eq:shift-identity}: for all $\DB$, $i$, $Y$ and $\sigma \in \{0,1\}$,
\[
  \bigl\langle \Ans\bigl(\DB, Y + \sigma\bd(i)\bigr) + \Ans(\DB, Y),\ \sel(i) \bigr\rangle = \sigma\,\DB_i.
\]
Third, by \Cref{thm:design-to-pir}, sending a uniform $Y$ to one server and $Y + \bd(i)$ to the other, which both answer $\Ans(\DB, \cdot)$, is a correct, private and linear two-server PIR scheme whose reconstruction vectors are $\mathbf{c}_1 = \mathbf{c}_2 = \sel(i)$.

For codes and distributed point functions we take $\Sigma = \{0,1\}$ and the designs of \Cref{thm:main-design}. Thus, for all sufficiently large $n$, we let $G$ be a design on $w \ge \log n$ positions with $\Us = \cU(G)$, $\As = \cA(G)$ and
\begin{equation}\label{eq:main-design-cost}
  Q + A = \cost_2(\cU(G)) + \cost_2(\cA(G)) = 2^{O((\log\log n)^2)}.
\end{equation}
The vectors $\bd(i)$ and $\sel(i)$ are nonzero, because $\cU(G)$ and $\cA(G)$ are nonempty: $G \ne 0$ since $\Delta G \ne 0$, and $G$ has an entry since otherwise $\Delta G = 0$.

\begin{corollary}[Four-query codes]\label{cor:4ldc-doubling}\leanref{cor:4ldc-doubling}
For all sufficiently large $n$, there is an integer $M = 2^{O((\log\log n)^2)}$ with the following properties.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
  \item There is a correct, private, linear four-server PIR scheme for $n$ records with XOR reconstruction in which all servers have the same answer algorithm and, for every target, each server receives a uniformly distributed query in $\{0,1\}^M$.
  \item There is a linear binary code $\mathsf{C} \colon \F_2^n \to \F_2^N$ of length $N = 2^M$ with an exact, perfectly smooth $4$-query XOR decoder. Identifying $[N]$ with $\F_2^M$, the four positions read for a target $i$ form a coset of a subspace of dimension~$2$ that depends only on $i$.
\end{enumerate}
\end{corollary}

\begin{proof}
Apply server doubling with a single mask (\Cref{lem:doubling-compile}) to the scheme of the design $G$ of~\eqref{eq:main-design-cost}, whose two reconstruction vectors are both $\sel(i)$, and put $M = Q + A$. Server $(b, e) \in [2] \times \{0,1\}$ receives $\bigl(Y + (b - 1)\bd(i),\ \mathbf{m} + e\,\sel(i)\bigr) \in \F_2^Q \times \F_2^A = \F_2^M$ for independent uniform $Y$ and $\mathbf{m}$, and on a query $(Y', \bv)$ it returns $\langle \bv, \Ans(\DB, Y') \rangle$. So each query is uniform and all servers answer alike, which gives~(a). \Cref{lem:smooth-code-compile}(b) gives the code. Its decoder reads the coset through $(Y, \mathbf{m})$ of the span of $(\bd(i), 0)$ and $(0, \sel(i))$, which has dimension~$2$ since both vectors are nonzero.
\end{proof}

\begin{corollary}[Four-party distributed point functions]\label{cor:4dpf}\leanref{cor:4dpf}
For all sufficiently large $n$, there are integers $Q, A$ with $Q + A = 2^{O((\log\log n)^2)}$ such that, for every $\ell \ge 1$, there is a perfectly secure four-party distributed point function for the point functions $[n] \to \F_2^\ell$ whose keys have $Q + \ell A$ bits.
\end{corollary}

\begin{proof}
The keys are the queries of the doubled scheme of \Cref{cor:4ldc-doubling}, with one masked copy of the selector vector for each coordinate of the value, multiplied by that coordinate. Let $G$, $Q$ and $A$ be as in~\eqref{eq:main-design-cost} and let $\mathbf{e}_z \in \{0,1\}^n$ be the $z$-th unit vector. On input $(i, g)$ with $g = (g_1, \dots, g_\ell) \in \F_2^\ell$, $\Gen$ draws independent uniform $Y \in \F_2^Q$ and $\mathbf{m}_1, \dots, \mathbf{m}_\ell \in \F_2^A$ and sets
\[
  \mathsf{key}_{(b,e)} = \bigl(Y + (b - 1)\bd(i),\ (\mathbf{m}_\nu + e\,g_\nu\sel(i))_{\nu \in [\ell]}\bigr),
\]
and coordinate $\nu$ of $\Eval_{(b,e)}((Y', \bv_1, \dots, \bv_\ell), z)$ is $\langle \bv_\nu, \Ans(\mathbf{e}_z, Y') \rangle$. Each key is uniform on $\F_2^{Q + \ell A}$. As in \Cref{lem:doubling-compile}, coordinate $\nu$ of the four evaluations adds up to $g_\nu$ times the sum over $b \in [2]$ of $\langle \sel(i), \Ans(\mathbf{e}_z, Y + (b - 1)\bd(i)) \rangle$, which is $g_\nu\mathbf{1}[z = i]$ by the shift identity.
\end{proof}

The four-query codes also follow from answer recursion (\Cref{prop:binary-recursion}) with two levels, without the designs of \Cref{thm:main-design}: a stage design of \Cref{thm:stages} reduces the degree to its answer cap, and a seed design reduces it to zero.

\begin{corollary}[Four queries by answer recursion]\label{cor:4ldc-2step}\leanref{cor:4ldc-2step}
Let $j \ge 0$ be least such that the stage design $G_j$ of \Cref{thm:stages} has $w_j \ge \log n$ positions. For all sufficiently large $n$, answer recursion with two levels, using $G_j$ and a seed design, gives the conclusions of \Cref{cor:4ldc-doubling} with an integer $M = 2^{O((\log\log n)^2)}$, and a perfectly secure four-party distributed point function for the point functions $[n] \to \F_2$ with keys of $M$ bits.
\end{corollary}

\begin{proof}
Put $w = \lceil \log n \rceil$, so that $w_j \ge w$, and let $T_j = 64(j+1)$ be the answer cap of $G_j$. Apply \Cref{prop:binary-recursion} with two levels, degrees $w$, $T_j$ and $0$, and query cap $T_j$, to the design $G_j$, which has query cap $1 + 64j \le T_j$ and answer cap $T_j$, and to the seed design on $T_j$ positions (\Cref{lem:seed-design}), which has query cap $T_j$ and answer cap~$0$. By \Cref{prop:binary-recursion}, the resulting scheme is correct, private and linear, with four servers and XOR reconstruction. By the Query and Answer steps of its proof, server $\bb = (b_1, b_2)$ receives $(Y_1 + b_1\bmu(i),\, Y_2 + b_2\bmu(i))$ for independent uniform tables $Y_1, Y_2 \in \F_2^{\cP_{T_j}}$ of $\sum_{e \le T_j}\binom{w}{e}$ bits each, and every server returns $g_\DB[Y'_1, Y'_2]$ on a query $(Y'_1, Y'_2)$; here $\bmu(i) \ne 0$ because $\bmu(i)_\emptyset = 1$. So each query is uniform, the four queries form a coset of a subspace of dimension~$2$, and \Cref{lem:smooth-code-compile}(b) gives the code with $M = 2\sum_{e \le T_j}\binom{w}{e}$. The distributed point function comes from this scheme as in the proof of \Cref{cor:many-party-dpf}(a). Finally, $\sum_{e \le T_j}\binom{w}{e} \le (w + 1)^{T_j}$, and $2^j \le w$ if $j \ge 1$, so $\log M = O((\log\log n)^2)$.
\end{proof}

\subsection{Three queries and three parties}\label{sec:three-query}

For three servers we start from a $2$-private scheme. Let $\Pi$ be the correct, $2$-private three-server PIR scheme of \Cref{thm:t-private} for $t = 2$, the server tree of \Cref{prop:tree-scheme} on the tree of \Cref{rem:three-leaf}, whose root has a leaf as its left child and a node with two leaves as its right child. Its answers are linear, its reconstruction is $\F_2$-linear, and its communication is $C = 2^{O((\log\log n)^3)}$. We use one further property of $\Pi$: the client's only random choices are uniform table families, each of which it sends unchanged to one of the servers. In the scheme of a design, the client's only randomness is its table families $(Y_\kappa)_{\kappa \in I}$, which it sends unchanged to the first server (\Cref{sec:design-to-pir}). In the composition of \Cref{prop:fork} it runs the scheme at a node and the schemes of its two children with independent seeds, the one-server scheme of a leaf uses no randomness, and an internal child only applies a fixed map to its target (\Cref{lem:subtree-scheme}). So the seed of $\Pi$ is the pair of the table family of the scheme of $F_0$ at the root, which is the query $\qu_1$ of the leaf of depth $1$, and the $M_1$ table families of the scheme of $F_1$ at the right child, which form the query $\qu_2$ of the first leaf of depth $2$. In particular, the seed is uniform on the bit strings of some length at most $|\qu_1| + |\qu_2| + |\qu_3|$.

\begin{corollary}[Three-query codes]\label{cor:3ldc}\leanref{cor:3ldc}
For all sufficiently large $n$, there is a linear binary code $\mathsf{C} \colon \F_2^n \to \F_2^N$ with an exact, perfectly smooth $3$-query XOR decoder and $\log N = 2^{O((\log\log n)^3)}$.
\end{corollary}

\begin{proof}
The cyclic compiler (\Cref{lem:cyclic-compile}) turns $\Pi$ into a correct, private, linear three-server PIR scheme with XOR reconstruction. Its seed consists of a seed of $\Pi$ and the three masks, so it is uniform on a set of size $K \le 2^C$. \Cref{lem:smooth-code-compile}(a) gives a code of length $N = 3K$, so $\log N \le C + 2 = 2^{O((\log\log n)^3)}$.
\end{proof}

\begin{corollary}[Three-party distributed point functions]\label{cor:3dpf}\leanref{cor:3dpf}
For all sufficiently large $n$ and every $\ell \ge 1$, there is a perfectly secure three-party distributed point function for the point functions $[n] \to \F_2^\ell$ whose keys have at most $\ell \cdot 2^{O((\log\log n)^3)}$ bits, where the constant in $O(\cdot)$ does not depend on $\ell$.
\end{corollary}

\begin{proof}
The keys are the queries of the cyclic compiler applied to $\Pi$, with one masked copy of the reconstruction vectors for each coordinate of the value, multiplied by that coordinate. Let $\mathbf{c}_1, \mathbf{c}_2, \mathbf{c}_3$ be the reconstruction vectors of $\Pi$ and $\mathbf{e}_z \in \{0,1\}^n$ the $z$-th unit vector. On input $(i, g)$, $\Gen$ runs the query algorithm of $\Pi$ on $i$ and draws independent uniform masks $\mathbf{m}_b^{\nu}$ for $b \in [3]$ and $\nu \in [\ell]$; the key of party $b$ is
\[
  \mathsf{key}_b = \bigl(\qu_b,\ \qu_{b+1},\ (g_\nu\mathbf{c}_b + \mathbf{m}_b^{\nu})_{\nu \in [\ell]},\ (\mathbf{m}_{b+1}^{\nu})_{\nu \in [\ell]}\bigr),
\]
and coordinate $\nu$ of $\Eval_b(\mathsf{key}_b, z)$ is the bit that server $b$ of the cyclic compiler returns on the database $\mathbf{e}_z$ for the $\nu$-th pair of masked vectors. The proof of \Cref{lem:cyclic-compile}, with $g_\nu\mathbf{c}_b$ in place of $\mathbf{c}_b$, shows that coordinate $\nu$ of the three evaluations adds up to $g_\nu(\mathbf{e}_z)_i$, and that each key is distributed as a pair of queries of $\Pi$ together with independent uniform vectors. A key has at most $\ell C$ bits.
\end{proof}

Boyle, Gilboa, Ishai and Kolobov asked whether a perfectly secure three-party distributed point function with keys of $n^{o(1)}$ bits exists~\cite[Section~5]{BGIK22}, and the question is repeated in~\cite{BGIS26}. \Cref{cor:3dpf} answers it for the output groups $\F_2^\ell$.

\subsection{More parties and more queries}\label{sec:more-parties}

The schemes of \Cref{sec:multiserver} have XOR reconstruction and linear answers, so they give distributed point functions and codes directly. We record the results. Each proof combines a scheme of \Cref{sec:multiserver} with a compiler of \Cref{sec:one-bit}.

\begin{corollary}[Distributed point functions for many parties]\label{cor:many-party-dpf}\leanref{cor:many-party-dpf}
For all sufficiently large $n$, there are perfectly secure distributed point functions for the point functions $[n] \to \F_2$ with the following parameters.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
  \item For every integer $c \ge 4$: $O((\log n)^{1/c})$ parties, and keys of $O_c((\log n)^{17c - 36}\log\log n)$ bits each.
  \item For every integer $R_0$ with $8 \le R_0 \le x_0$, where $x_0$ is as in \Cref{thm:s-servers}: at most $2^{R_0}$ parties, and keys of $2^{O((\log\log n)^2/R_0)}$ bits in total.
  \item $O(\log\log n)$ parties, and keys of $O(\log^2 n\log\log n)$ bits each.
\end{enumerate}
\end{corollary}

\begin{proof}
For~(a) and~(b), we use the schemes of \Cref{thm:s-servers,cor:s-servers-tradeoff}, which come from answer recursion (\Cref{prop:binary-recursion}). There the servers are indexed by $\bb \in \{0,1\}^R$ for some $R \ge 1$. Server $\bb$ receives the tables $Y_\ell + b_\ell\bmu(i)$ for $\ell \in [R]$, where $Y_1, \dots, Y_R$ are independent and uniform and $\bmu(i)$ depends only on the target $i$, and it returns one bit; reconstruction is XOR. All servers use the same answer algorithm: on a query $(Y'_1, \dots, Y'_R)$ a server returns $g_\DB[Y'_1, \dots, Y'_R]$ (proof of \Cref{prop:binary-recursion}). On input $(i, g)$, $\Gen$ gives party $\bb$ the tables $Y_\ell + g\,b_\ell\bmu(i)$ for $\ell \in [R]$, and $\Eval_\bb(\mathsf{key}, z)$ is the bit that server $\bb$ returns on the database $\mathbf{e}_z$. Each key is uniform. If $g = 1$, the evaluations add up to $(\mathbf{e}_z)_i$ by correctness. If $g = 0$, the key of $\bb$ does not depend on $b_R$, so the evaluations for $\bb$ and for $\bb$ with its last bit flipped are equal, and the sum is~$0$. The numbers of parties and the key sizes are the numbers of servers and the query lengths of the schemes; in~(b) the total key size is at most the communication. In~(a), \Cref{thm:s-servers} gives $2^R \le 2^{x_0/c + 4}$ servers and queries of at most $R \cdot 2^{(17c - 36)x_0}$ bits, with $R = O(\log\log n)$ and $2^{x_0} \le 4\log n$.

For~(c), $\Gen$ outputs the queries of the scheme of \Cref{thm:loglog-servers} for $n + 1$ records, for the target $i$ if $g = 1$ and for the target $n + 1$ if $g = 0$, and $\Eval_b(\mathsf{key}, z)$ is the bit that server $b$ returns on the database $\mathbf{e}_z \in \{0,1\}^{n+1}$, whose record $n + 1$ is zero. The evaluations add up to $g\,\mathbf{1}[z = i]$, and privacy of the scheme gives security. By \Cref{thm:loglog-servers}, there are at most $R_{\max} + 1 = O(\log\log n)$ parties, and each key has at most $R_{\max}N_w = O(\log^2 n\log\log n)$ bits.
\end{proof}

\begin{corollary}[Codes with $O(\log\log n)$ queries]\label{cor:loglog-query-code}\leanref{cor:loglog-query-code}
For all sufficiently large $n$, there are an integer $s = O(\log\log n)$ and a linear binary code $\mathsf{C} \colon \F_2^n \to \F_2^N$ with an exact, perfectly smooth $s$-query XOR decoder and $\log N = O(\log^2 n\log\log n)$.
\end{corollary}

\begin{proof}
Let $R_{\max}$ and $N_w$ be as in \Cref{thm:loglog-servers}. Its scheme is correct and private, with $s \le R_{\max} + 1$ servers, linear answers and XOR reconstruction, and its seed consists of $s - 1$ independent uniform tables of $N_w$ bits each. Its servers receive queries of different lengths, so we apply \Cref{lem:smooth-code-compile}(a) with $K = 2^{(s-1)N_w}$, which gives $N = s \cdot 2^{(s-1)N_w}$. Since $s - 1 \le R_{\max} = O(\log\log n)$ and $N_w \le (w+1)^2 = O(\log^2 n)$, we get $\log N = \log s + (s-1)N_w = O(\log^2 n\log\log n)$.
\end{proof}

\subsection{Conditional disclosure of secrets}\label{sec:cds}

In this subsection, we obtain CDS (\Cref{def:cds}) and secret sharing for forbidden graphs (\Cref{def:ss}) from designs, using the setup of \Cref{sec:four-query} for an alphabet $\Sigma$ with $q \ge 2$ letters. \Cref{thm:cds-2party} applies the transformation of Liu, Vaikuntanathan and Wee~\cite[Section~1.2 and Remark~4.3]{LVW17} (see also~\cite[Theorem~3.1]{LVW18}) to the scheme of a design: the index holder sends the second server's query with the shift multiplied by the secret, and the shift identity gives $\sigma\DB_i$. \Cref{thm:cds-split} extends this to an index split among several holders, who compute the coordinates of $\bd(i)$ and $\sel(i)$ together with a private product protocol (\Cref{def:private-product,lem:private-product}). \Cref{lem:graph-from-cds} turns two-party CDS into secret sharing for forbidden graphs, following~\cite[Section~7 and Appendix~J of the full version]{BIKK14} and~\cite[Theorem~2.6 and Corollary~2]{LVW17}. The corollaries at the end use the designs of \Cref{thm:main-design}.

\paragraph{Two parties.}
Let $F$, $\Sigma$, $Q$ and $A$ be as in the setup. In the following protocol, Alice holds a database $\DB \in \{0,1\}^{\Sigma^w}$, the index holder Bob holds an index $i \in \Sigma^w$, and both know the secret $\sigma$ and a common string $(Y, \mathbf{r})$, where $Y \in \F_2^Q$ and $\mathbf{r} \in \F_2^A$ are uniform and independent.

\textbf{Messages.} Alice sends $\bv = \Ans(\DB, Y) + \mathbf{r}$. Bob sends $Y' = Y + \sigma\bd(i)$ and the bit $\theta = \langle \mathbf{r}, \sel(i) \rangle$.

\textbf{Reconstruction.} Carol outputs $\langle \bv + \Ans(\DB, Y'), \sel(i) \rangle + \theta$.

\begin{theorem}[Two-party CDS from a design; cf.~\cite{LVW17}]\label{thm:cds-2party}\leanref{thm:cds-2party}
For every design $F$ on $[w]$ with dictionaries $\Us \supseteq \cU(F)$ and $\As \supseteq \cA(F)$, and every alphabet $\Sigma$ with $q \ge 2$ letters, the protocol above is a correct and private two-party CDS protocol for $\INDEX$ on databases $\DB \in \{0,1\}^{\Sigma^w}$ and indices $i \in \Sigma^w$ (\Cref{def:cds} with $p = 1$). Alice sends $A$ bits and Bob sends $Q + 1$ bits, where $Q = \cost_q(\Us)$ and $A = \cost_q(\As)$.
\end{theorem}

\begin{proof}
This is the protocol of~\cite[Section~1.2, equations~(1)--(3)]{LVW17}, built from a two-server scheme as in~\cite[Remark~4.3]{LVW17}, here the scheme of the design: $Y$, $\mathbf{r}$ and $\Ans(\DB, Y)$ play the roles of their $b$, $c$ and $y_{D,b}$, Bob's first message uses $\bd(i)$ and the inner products use $\sel(i)$ in place of their $u_i$, and the shift identity replaces their equation~(3). By the shift identity, Carol's output is $\sigma\DB_i$ for every common string, which gives correctness. For privacy, fix $\DB$ and $i$ with $\DB_i = 0$, and fix $\sigma$. The map $(Y, \mathbf{r}) \mapsto (\bv, Y')$ is a bijection, so $(\bv, Y')$ is uniform, and $\theta = \langle \bv + \Ans(\DB, Y'), \sel(i) \rangle$ is a function of $(\bv, Y')$ that does not involve $\sigma$.
\end{proof}

\paragraph{Private products.}
When the index is split among several holders, each coordinate of $\bd(i)$ and of $\sel(i)$ is a product of bits held by different holders (see~\eqref{eq:factor} below). We compute these products with the following kind of protocol.

\begin{definition}[Private product protocols]\label{def:private-product}\leanref{def:private-product}
In a \emph{private product protocol} for $p \ge 1$ parties, party $j \in [p]$ holds a bit $x_j$, and all parties know two bits $\alpha, \mu$ and a common string drawn uniformly from a finite set. Each party sends one message of fixed length, computed deterministically from its bit, $\alpha$, $\mu$ and the common string, to a referee, who knows none of these and outputs a bit computed deterministically from the $p$ messages. The protocol is \emph{correct} if the output is always $\omega = \mu + \alpha x_1 \cdots x_p$. It is \emph{private} if there is, for each $\omega \in \{0,1\}$, a distribution $\mathrm{Sim}(\omega)$ on tuples of messages such that, for all inputs, the joint distribution of the $p$ messages equals $\mathrm{Sim}(\omega)$.
\end{definition}

In other words, a correct and private product protocol is a private simultaneous messages protocol for $\omega$ in the sense of~\cite[Definition~2.3]{LVW18}, with $\alpha$ and $\mu$ as common input.

\begin{lemma}\label{lem:private-product}\leanref{lem:private-product}
For every $p \ge 1$ there is a correct and private product protocol for $p$ parties (\Cref{def:private-product})~\cite{IK02,LVW18}. We write $K_p$ for the total length of its messages; then $K_p \le 6p^3$.
\end{lemma}

\begin{proof}[Proof sketch]
The bit $\omega$ is the value of the mod-$2$ branching program on the vertices $1, \dots, p + 2$ with an edge $(1, 2)$ labelled $\alpha$, an edge $(j + 1, j + 2)$ labelled $x_j$ for each $j \in [p]$, and an edge $(1, p + 2)$ labelled $\mu$: its two paths from $1$ to $p + 2$ have the values $\alpha x_1 \cdots x_p$ and $\mu$. For branching programs with $p + 2$ vertices whose edge labels are affine in the parties' inputs, with the program as common input, \cite[Theorem~A.4]{LVW18} gives a private simultaneous messages protocol over $\F_2$ in which each party sends $(p+2)(p+3)/2$ bits; it is obtained there from the randomizing polynomials of~\cite[Theorem~1]{IK02} (see also~\cite[Section~4.2]{CFIK03}), and~\cite{LVW18} uses it for the same products in the proof of their Theorem~5.1. This gives $K_p = p(p+2)(p+3)/2 \le 6p^3$.
\end{proof}

\begin{remark}[Products from commutators]\label{rem:other-products}
Private product protocols can also be obtained from products in a group. By Barrington's commutator construction~\cite[Section~3, Theorem~1]{Bar89}, $\omega$ is determined by a product of permutations of five points, each of which depends on a single one of the bits $\alpha, \mu, x_1, \dots, x_p$, and Kilian's randomization of products in a group~\cite[Sections~2.3 and~4.1]{Kil88} (see also~\cite[Section~4.3]{CFIK03}) hides everything about the factors except the product.
\end{remark}

\paragraph{Several holders.}
Let $P_1, \dots, P_p$ be a partition of $[w]$, and let holder $H_j$ hold $i_{P_j}$ (\Cref{def:cds}). For every set $\bs \subseteq [w]$ and every word $\gamma \in \Sigma^{\bs}$, the sets $\bs \cap P_j$ ($j \in [p]$) partition $\bs$, so
\begin{equation}\label{eq:factor}
  \mathbf{1}[\gamma = i_{\bs}] = \prod_{j \in [p]} \mathbf{1}\bigl[\gamma_{\bs \cap P_j} = i_{\bs \cap P_j}\bigr].
\end{equation}
Holder $H_j$ knows the $j$-th factor, which is $1$ if $\bs \cap P_j = \emptyset$; we call it the \emph{share} of $H_j$. Each coordinate $\bd(i)_{(\bu, \gamma)} = \mathbf{1}[\gamma = i_\bu]$ of the shift and each coordinate $\sel(i)_{(\ba, \gamma)} = \mathbf{1}[\gamma = i_\ba]$ of the selector vector is such a product.

\textbf{Common string.} Uniform $Y \in \F_2^Q$ and $\mathbf{r} \in \F_2^A$; a uniform vector $\boldsymbol{\eta}$ in the set of vectors of $\F_2^A$ whose coordinates add up to~$0$; and, for each of the $Q + A$ coordinates of $\F_2^Q$ and $\F_2^A$, a common string for one run of the protocol of \Cref{lem:private-product}. All of these are independent.

\textbf{Messages.} Alice sends $\bv = \Ans(\DB, Y) + \mathbf{r}$. For each coordinate $\kappa$ of $\F_2^Q$, the holders run the private product protocol with $\alpha = \sigma$, $\mu = Y_\kappa$, and their shares in $\bd(i)_\kappa$. For each coordinate $\kappa$ of $\F_2^A$, they run it with $\alpha = r_\kappa$, $\mu = \eta_\kappa$, and their shares in $\sel(i)_\kappa$. The message of a holder is the concatenation of its messages in the $Q + A$ runs.

\textbf{Reconstruction.} As the referee of the runs, Carol obtains $Y'_\kappa = Y_\kappa + \sigma\bd(i)_\kappa$ for each coordinate $\kappa$ of $\F_2^Q$ and $\zeta_\kappa = \eta_\kappa + r_\kappa\sel(i)_\kappa$ for each coordinate $\kappa$ of $\F_2^A$. She puts $\theta = \sum_\kappa \zeta_\kappa$ and outputs $\langle \bv + \Ans(\DB, Y'), \sel(i) \rangle + \theta$.

\begin{theorem}\label{thm:cds-split}\leanref{thm:cds-split}
Let $F$, $\Sigma$, $Q$ and $A$ be as in \Cref{thm:cds-2party}, let $p \ge 1$, and let $P_1, \dots, P_p$ be a partition of $[w]$. The protocol above is a correct and private split-index CDS protocol for $\INDEX$ with this partition (\Cref{def:cds}; cf.~\cite{LVW18}). Alice sends $A$ bits and the holders send $K_p(Q + A)$ bits together, so the communication is at most $7p^3(Q + A)$.
\end{theorem}

\begin{proof}
This is the protocol of~\cite[Theorem~3.1 and Figure~1]{LVW18} for the scheme of the design, with its private simultaneous messages protocol made of one private product per coordinate, as in the proof of~\cite[Theorem~5.1]{LVW18}, where $\boldsymbol{\eta}$ plays the role of their vector~$s$; by~\eqref{eq:factor}, the holders can run these products. By \Cref{lem:private-product}, Carol obtains $Y' = Y + \sigma\bd(i)$ and $\theta = \sum_\kappa \eta_\kappa + \sum_\kappa r_\kappa\sel(i)_\kappa = \langle \mathbf{r}, \sel(i) \rangle$, which are Bob's messages in \Cref{thm:cds-2party}, so the protocol is correct. For privacy, fix $\DB$ and $i$ with $\DB_i = 0$, and fix $\sigma$. As in the proof of \Cref{thm:cds-2party}, $(\bv, Y')$ is uniform. Given $(\bv, Y')$, the vector $\boldsymbol{\zeta}$ is uniform on the vectors whose coordinates add up to $\langle \mathbf{r}, \sel(i) \rangle = \langle \bv + \Ans(\DB, Y'), \sel(i) \rangle$, because $\boldsymbol{\eta}$ is uniform on the vectors with coordinate sum~$0$ and independent of $(Y, \mathbf{r})$. Fix $(Y, \mathbf{r}, \boldsymbol{\eta})$. The $Q + A$ runs use common strings that are independent of each other and of $(Y, \mathbf{r}, \boldsymbol{\eta})$. So by \Cref{lem:private-product}, the messages of the run for a coordinate $\kappa$ of $\F_2^Q$ are distributed as $\mathrm{Sim}(Y'_\kappa)$, those of the run for a coordinate $\kappa$ of $\F_2^A$ as $\mathrm{Sim}(\zeta_\kappa)$, and the runs are independent. Hence all messages together are distributed as $\bigl(\bv, (\mathrm{Sim}(Y'_\kappa))_\kappa, (\mathrm{Sim}(\zeta_\kappa))_\kappa\bigr)$ with independent runs of $\mathrm{Sim}$. This distribution is determined by that of $(\bv, Y', \boldsymbol{\zeta})$, which does not depend on $\sigma$. The communication is $A + K_p(Q + A) \le (1 + 6p^3)(Q + A) \le 7p^3(Q + A)$.
\end{proof}

\paragraph{Forbidden graphs.}
Let $\Gamma$ be a graph on $[v]$, $v \ge 2$, and take a two-party CDS protocol for the index function on $v + 1$ inputs, in which Alice holds a database in $\{0,1\}^{v+1}$ and Bob holds an index in $[v + 1]$. Put $L = \lceil \log v \rceil$, give the vertices distinct labels $\mathrm{lab}(x) \in \{0,1\}^L$, and say that vertex $x$ lies on side $\mathrm{lab}(x)_h$ of the cut $h \in [L]$. Let $\mathbb{K}$ be the field with $2^{\lceil \log(v+1) \rceil}$ elements, which contains $\F_2$, and fix distinct nonzero elements $\pi_x \in \mathbb{K}$ for $x \in [v]$. For a cut $h$ and a vertex $x$, let $\DB^{h,x} \in \{0,1\}^{v+1}$ be the database whose record $y$ is $1$ exactly when $y \in [v]$ lies on side~$1$ of cut $h$ and $\{x, y\}$ is not an edge of $\Gamma$. In particular, its record $v + 1$ is~$0$.

\textbf{Sharing.} To share a bit $\sigma$, the dealer draws uniform bits $\sigma_1, \dots, \sigma_L$ with $\sigma_1 + \dots + \sigma_L = \sigma$. For each cut $h$, it draws a common string for the CDS protocol and uniform $c_{h,0}, c_{h,1} \in \mathbb{K}$, all independent. For each cut $h$, a vertex $x$ on side~$0$ receives Alice's message for the database $\DB^{h,x}$ and the secret $\sigma_h$, and a vertex $y$ on side~$1$ receives Bob's message for the index $y$ and the secret $\sigma_h$. In addition, every vertex $x$, on side $\varepsilon$ of cut $h$, receives $\sigma_h + c_{h,\varepsilon}\pi_x \in \mathbb{K}$.

\begin{lemma}\label{lem:graph-from-cds}\leanref{lem:graph-from-cds}
Let $v \ge 2$ and let $\Gamma$ be a graph on $[v]$. If there is a correct and private two-party CDS protocol for the index function on $v + 1$ inputs in which each party sends at most $B$ bits, then there is a forbidden-graph secret-sharing scheme for $\Gamma$ (\Cref{def:ss}; cf.~\cite{BIKK14,LVW17}) with share size at most $\lceil \log v \rceil\bigl(B + \lceil \log(v+1) \rceil\bigr)$.
\end{lemma}

\begin{proof}[Proof sketch]
The sharing above, built from the given protocol, is such a scheme. It is the construction of~\cite[Appendix~J, Theorem~J.1]{BIKK14} (full version): the secret is split as $\sigma = \sigma_1 + \dots + \sigma_L$, and $\sigma_h$ is shared for the bipartite graph of the edges of $\Gamma$ across the cut $h$. For this we use the construction of~\cite[Theorem~2.6]{LVW17}, which~\cite{LVW17} credits to~\cite[Section~7, Definition~4 and Lemma~2]{BIKK14}, with the line $\sigma_h + c_{h,\varepsilon}\pi$ as the $2$-out-of-$v$ sharing on side $\varepsilon$, and with the CDS protocol for the index function applied to the rows $\DB^{h,x}$ of the truth table of the cut, as in~\cite[Section~2.3]{LVW17}; the index $v + 1$ plays the role of their input $N + 1$. Privacy of a single vertex on side~$1$, which the proof of~\cite[Theorem~2.6]{LVW17} does not treat, follows from privacy of the CDS protocol for the zero database. Each vertex receives one CDS message and one element of $\mathbb{K}$ per cut, so its share has at most $\lceil \log v \rceil\bigl(B + \lceil \log(v+1) \rceil\bigr)$ bits.
\end{proof}

\paragraph{Instantiation.}
We now take $\Sigma = \{0,1\}$ and the designs of~\eqref{eq:main-design-cost}.

\begin{corollary}[CDS for the index function]\label{cor:cds-index}\leanref{cor:cds-index}
For all sufficiently large $n$, there is a correct and private two-party CDS protocol for the index function on $n$ inputs, in which Alice holds $\DB \in \{0,1\}^n$ and Bob holds $i \in [n]$, with communication $2^{O((\log\log n)^2)}$.
\end{corollary}

\begin{proof}
Apply \Cref{thm:cds-2party} to the design $G$ of~\eqref{eq:main-design-cost}, on $w \ge \log n$ positions, identifying $[n]$ with a subset of $\{0,1\}^w$ and extending $\DB$ by zeros. The communication is $Q + A + 1 = 2^{O((\log\log n)^2)}$.
\end{proof}

\begin{corollary}[CDS for every predicate]\label{cor:cds-pred}\leanref{cor:cds-pred}
For every $v \ge 2$ and every predicate $f \colon \{0,1\}^{v_1} \times \{0,1\}^{v_2} \to \{0,1\}$ with $v_1, v_2 \le v$, there is a correct and private two-party CDS protocol for $f$ (\Cref{def:cds}) with communication $v^{O(\log v)}$, where the constant in $O(\cdot)$ does not depend on $v$ or $f$.
\end{corollary}

\begin{proof}
This is the truth-table reduction of~\cite[Section~2.3]{LVW17} applied to \Cref{cor:cds-index}. Pad the input $y$ of party~$2$ by zeros to a word in $\{0,1\}^v$. Party~$1$, holding $x$, acts as Alice with the database of $2^v$ records whose record $y$ is $f(x, y)$ for the padded words $y$ and $0$ elsewhere, and party~$2$ acts as Bob with the index $y$; the referee knows both. \Cref{cor:cds-index} for $n = 2^v$ gives communication $2^{O((\log v)^2)} = v^{O(\log v)}$. For the finitely many $v$ for which $2^v$ is too small for \Cref{cor:cds-index}, we apply it to a fixed larger number of records and extend the database by zeros; the communication is then bounded by a constant, which is $v^{O(\log v)}$ as $v \ge 2$.
\end{proof}

\begin{corollary}[CDS with many parties]\label{cor:cds-pparty}\leanref{cor:cds-pparty}
The following hold.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
  \item For all integers $\ell, p \ge 1$ and every partition $P_1, \dots, P_p$ of $[\ell]$, there is a correct and private split-index CDS protocol for $\INDEX$ on databases $\DB \in \{0,1\}^{\{0,1\}^\ell}$ and indices $i \in \{0,1\}^\ell$, with this partition, and with communication $O(p^3) \cdot 2^{O((\log \ell)^2)}$.
  \item For all integers $p \ge 2$ and $v \ge 1$ and every predicate $f \colon (\{0,1\}^v)^p \to \{0,1\}$, there is a correct and private $p$-party CDS protocol for $f$ (\Cref{def:cds}) with communication $O(p^3) \cdot 2^{O((\log(pv))^2)}$.
\end{enumerate}
\end{corollary}

\begin{proof}
For~(a), apply \Cref{thm:cds-split} to the design $G$ of~\eqref{eq:main-design-cost} for $n = 2^\ell$ records, on $w \ge \ell$ positions, with the index and the database extended by zeros and the added positions given to holder~$H_1$. The communication is at most $7p^3(Q + A) = O(p^3) \cdot 2^{O((\log \ell)^2)}$, since $\log\log n = \log \ell$. For the finitely many $\ell$ for which~\eqref{eq:main-design-cost} does not apply to $n = 2^\ell$, we use the design $G$ for a fixed larger $n$, which has at least $\ell$ positions; then $Q + A$ is bounded by a constant, and the communication is $O(p^3)$.

For~(b), parties $2, \dots, p$ act as the $p - 1$ holders of the index $(x_2, \dots, x_p) \in \{0,1\}^{(p-1)v}$, each holding its own block of $v$ positions, and party~$1$ acts as Alice with the truth table $\DB_{(x_2, \dots, x_p)} = f(x_1, x_2, \dots, x_p)$. Part~(a) with $\ell = (p-1)v \le pv$ gives the bound.
\end{proof}

\begin{corollary}[Secret sharing for forbidden graphs]\label{cor:cds-graph}\leanref{cor:cds-graph}
For all sufficiently large $v$ and every graph $\Gamma$ on $[v]$, there is a forbidden-graph secret-sharing scheme for $\Gamma$ (\Cref{def:ss}) with share size $2^{O((\log\log v)^2)}$, where the constant in $O(\cdot)$ does not depend on $v$ or $\Gamma$.
\end{corollary}

\begin{proof}
Apply \Cref{lem:graph-from-cds} to the protocol of \Cref{cor:cds-index} for $v + 1$ inputs, in which each party sends at most $B = 2^{O((\log\log v)^2)}$ bits. The share size is at most $\lceil \log v \rceil\bigl(B + \lceil \log(v+1) \rceil\bigr) = 2^{O((\log\log v)^2)}$.
\end{proof}

\begin{remark}[Constants]\label{rem:explicit-bounds}
The bounds of this section that come from~\eqref{eq:main-design-cost} have an explicit leading constant. By \Cref{thm:main-design}, for all sufficiently large $n$, the designs there have $\log(Q + A) \le (\gamma_{24}/2 + o(1))(\log\log n)^2$. For example, for all sufficiently large $n$, the code of \Cref{cor:4ldc-doubling} has $\log\log N \le (\gamma_{24}/2 + o(1))(\log\log n)^2$, and, for all sufficiently large $v$, the protocol of \Cref{cor:cds-pred} has communication $v^{(\gamma_{24}/2 + o(1))\log v}$. With the designs that \Cref{prop:general-schedule} gives for the row polynomials of \Cref{sec:finer}, as in the proof of \Cref{thm:main-sharp}, the constant $\gamma_{24}/2$ can be replaced by $3.777$.
\end{remark}

% Macros used only in this section.
\providecommand{\cE}{\mathcal{E}}

\section{A lower bound for linear reconstruction}\label{sec:lowerbound}

In this section, we prove that every two-server scheme whose client reconstructs by a linear function of the two answers over a finite field communicates $\Omega(\log^2 n/\log\log n)$ bits (\Cref{thm:linear-lb}). The servers may compute arbitrary functions of the database, and the coefficients of the linear function may depend on the target and on all of the client's randomness. \Cref{sec:lb-model} defines the model and shows that the answers may be taken to be linear in the database. \Cref{sec:lb-transcendence} proves the main lemma, which bounds $n$ in terms of the number of queries to one server and the length of the answers. \Cref{sec:lb-theorem} chooses the parameters, proves \Cref{thm:linear-lb}, and ends with a remark on schemes in which only one server is restricted.

\subsection{The model}\label{sec:lb-model}

The client may use any distribution on pairs of queries, the servers any answer functions, and the client any affine function of the two answers, chosen after it has seen its randomness.

\begin{definition}[Two-server schemes with linear reconstruction]\label{def:lb-model}\leanref{def:lb-model}
Let $\F$ be a field. A \emph{two-server scheme over $\F$ with linear reconstruction} for $n$ records consists of the following.
\begin{itemize}[leftmargin=2em]
  \item Disjoint countable sets $\cQ_1, \cQ_2$ of queries and, for each target $i \in [n]$, a probability distribution $\mu_i$ on $\cQ_1 \times \cQ_2$. A \emph{query pair for $i$} is a pair $(\qu_1, \qu_2)$ with $\mu_i(\qu_1, \qu_2) > 0$.
  \item For each server $b \in \{1,2\}$, an integer $\ell_b \ge 0$ and an answer function that maps a database $\DB \in \{0,1\}^n$ and a query $\qu \in \cQ_b$ to $\Answer_b^{\DB}(\qu) \in \F^{\ell_b}$.
\end{itemize}
These must satisfy two conditions.
\begin{itemize}[leftmargin=2em]
  \item \emph{Privacy}: for each $b \in \{1,2\}$, the distribution $\pi_b$ of $\qu_b$, when $(\qu_1, \qu_2)$ is drawn from $\mu_i$, is the same for every $i \in [n]$.
  \item \emph{Linear reconstruction}: for every $i \in [n]$ and every query pair $(\qu_1, \qu_2)$ for $i$, there are $\bv_1 \in \F^{\ell_1}$, $\bv_2 \in \F^{\ell_2}$ and $\theta \in \F$ such that
  \begin{equation}\label{eq:lb-reconstruct}
    \langle \bv_1, \Answer_1^{\DB}(\qu_1) \rangle + \langle \bv_2, \Answer_2^{\DB}(\qu_2) \rangle + \theta = \DB_i \qquad \text{for all } \DB \in \{0,1\}^n,
  \end{equation}
  where the bit $\DB_i$ is read as an element of $\F$.
\end{itemize}
To count bits when $\F$ is finite, we write queries as binary strings and an answer in $\F^{\ell_b}$ with $\ell_b \lceil \log|\F| \rceil$ bits. The \emph{communication} of the scheme is the largest total number of bits sent and received, over all targets and query pairs, and its \emph{upload} is the largest total length of the two queries.
\end{definition}

The probabilities $\mu_i(\qu_1, \qu_2)$ are arbitrary real numbers, and the answers need not be linear in $\DB$. Only the existence of $\bv_1, \bv_2, \theta$ for each target and query pair is required, so the coefficients may depend on the target, on both queries and on any further randomness of the client. A two-server PIR scheme (\Cref{def:pir}) whose answers are vectors over $\F$, and whose reconstruction is an affine function of the two answers for each value of the client's state, is a scheme of this kind: $\mu_i$ is the distribution of the two queries that $\Query(i)$ produces. In particular, the scheme of every design (\Cref{thm:design-to-pir}) is one, with $\F = \F_2$.

The first step replaces the answers by linear functions of the database. For $j \in [n]$, let $\mathbf{e}_j \in \{0,1\}^n$ be the $j$-th unit vector, and let $\mathbf{0}$ be the zero vector.

\begin{lemma}[Linear answers]\label{lem:unit-linearize}\leanref{lem:unit-linearize}
For $b \in \{1,2\}$ and $\qu \in \cQ_b$, let $\mathbf{M}_\qu \in \F^{\ell_b \times n}$ be the matrix whose $j$-th column is $\Answer_b^{\mathbf{e}_j}(\qu) - \Answer_b^{\mathbf{0}}(\qu)$. Let $(\qu_1, \qu_2)$ be a query pair for a target $i$, and let $\bv_1, \bv_2, \theta$ satisfy \eqref{eq:lb-reconstruct}. Then
\[
  \bv_1^\top \mathbf{M}_{\qu_1} + \bv_2^\top \mathbf{M}_{\qu_2} = \mathbf{e}_i^\top .
\]
\end{lemma}

\begin{proof}
For $j \in [n]$, the $j$-th entry of the left side is the left side of \eqref{eq:lb-reconstruct} at $\DB = \mathbf{e}_j$ minus the left side at $\DB = \mathbf{0}$; the offset $\theta$ cancels. By \eqref{eq:lb-reconstruct}, this difference is $(\mathbf{e}_j)_i - 0$, which is $1$ if $j = i$ and $0$ otherwise.
\end{proof}

So the servers might as well answer $\mathbf{M}_\qu \DB$: the queries, their distributions and the reconstruction vectors stay the same.

\subsection{Polynomials along a curve}\label{sec:lb-transcendence}

The main lemma bounds the number of records in terms of the number of queries to one server and the length of the answers.

\begin{lemma}[A bound on the number of records]\label{lem:transcendence-bound}\leanref{lem:transcendence-bound}
Consider a scheme as in \Cref{def:lb-model}, and let $\ell = \max\{1, \ell_1, \ell_2\}$. Let $b \in \{1,2\}$, and let $\cH \subseteq \cQ_{b}$ be a finite set with $\pi_{b}(\cH) \ge \delta > 0$. Then for all integers $k \ge 1$ and $d \ge k$,
\begin{equation}\label{eq:trdeg-implication}
  \binom{d}{k} > |\cH| \binom{\ell+k}{k} \quad \Longrightarrow \quad \delta n \le k(2dk+1)\binom{\ell+k}{k} .
\end{equation}
In particular, if $\cQ_{b}$ is finite, then
\[
  \binom{d}{k} > |\cQ_b| \binom{\ell+k}{k} \quad \Longrightarrow \quad n \le k(2dk+1)\binom{\ell+k}{k} .
\]
\end{lemma}

Here is the idea of the proof. Give each record $j$ its own indeterminate $\xi_j$, and place the record at the point $\mathbf{m}(\xi_j)$ of a curve $\mathbf{m}$ in $d$ dimensions. By \Cref{lem:unit-linearize}, on every query pair for $i$ the reconstruction vectors turn the two answer matrices into two points, one for each server, that add up to $\mathbf{m}(\xi_i)$. Counting dimensions gives a nonzero polynomial that vanishes at the points of all queries in $\cH$, and differentiating it $k$ times gives a nonzero constant. So at some step, for many targets, a derivative $P$ vanishes at the point of one server while the next derivative $Q$ does not vanish at the point of the other server. We show that then $\xi_i$ is a root of a nonzero polynomial whose coefficients are determined by $P$ and the second server's query alone (\Cref{lem:curve-coefficient,lem:few-targets}). Since $\xi_1, \dots, \xi_n$ are algebraically independent, only a few of them can be such roots, and privacy turns this into a bound on $n$.

Counting these roots is where transcendence degree comes in. Recall that elements $\eta_1, \dots, \eta_{N'}$ of a field containing $\F$ are \emph{algebraically independent} over $\F$ if no nonzero polynomial over $\F$ in $N'$ variables vanishes at $(\eta_1, \dots, \eta_{N'})$, and that an element is \emph{algebraic} over a field $E$ if it is a root of a nonzero polynomial with coefficients in $E$. We use one standard fact. In the language of~\cite{Lan02}, a field that is algebraic over a subfield generated over $\F$ by $N$ elements has transcendence degree at most $N$ over $\F$, and a field of transcendence degree at most $N$ contains at most $N$ elements that are algebraically independent over $\F$. Together these give the following lemma.

\begin{lemma}[Algebraic independence~{\cite[Chapter~VIII, Section~1]{Lan02}}]\label{lem:exchange}\leanref{lem:exchange}
Let $E$ be a field generated over a subfield $\F$ by $N$ elements, and let $\eta_1, \dots, \eta_{N'}$ be elements of a field containing $E$. If $\eta_1, \dots, \eta_{N'}$ are algebraically independent over $\F$ and each of them is algebraic over $E$, then $N' \le N$.
\end{lemma}

\paragraph{Setup.}
For the rest of this subsection, fix a scheme as in \Cref{def:lb-model}, let $\ell = \max\{1, \ell_1, \ell_2\}$, and fix integers $k \ge 1$ and $d \ge k$. For each target $i$ and each query pair $(\qu_1, \qu_2)$ for $i$, fix vectors $\bv_1(i, \qu_1, \qu_2)$ and $\bv_2(i, \qu_1, \qu_2)$ that satisfy \eqref{eq:lb-reconstruct} together with some $\theta$. Let $\widetilde{\F} = \F(\xi_1, \dots, \xi_n)$ be the field of rational functions over $\F$ in $n$ indeterminates; the elements $\xi_1, \dots, \xi_n$ are algebraically independent over $\F$. For an indeterminate $U$, let
\[
  \mathbf{m}(U) = (U^d, U^{d+1}, \dots, U^{2d-1}) .
\]
(We use the exponents $d, \dots, 2d-1$ rather than $0, \dots, d-1$ so that a product of two or more coordinates has larger degree than every single coordinate.) For $b \in \{1,2\}$, $\qu \in \cQ_b$ and a vector $\bx$ of length $\ell_b$, whose entries are elements of $\widetilde{\F}$ or indeterminates, let
\[
  Z_\qu(\bx) = \sum_{j=1}^n (\bx^\top \mathbf{M}_\qu)_j \, \mathbf{m}(\xi_j),
\]
a vector of length $d$ whose coordinates are linear forms in $\bx$. By \Cref{lem:unit-linearize}, for every target $i$ and every query pair $(\qu_1, \qu_2)$ for $i$,
\begin{equation}\label{eq:Z-sum}
  Z_{\qu_1}(\bv_1) + Z_{\qu_2}(\bv_2) = \sum_{j=1}^n (\mathbf{e}_i)_j \, \mathbf{m}(\xi_j) = \mathbf{m}(\xi_i), \qquad \text{where } \bv_b = \bv_b(i, \qu_1, \qu_2).
\end{equation}
A polynomial in $Y_1, \dots, Y_d$ is \emph{multilinear} if it has degree at most one in each variable.

The curve $\mathbf{m}$ is chosen so that one coefficient of a multilinear polynomial along it is a value of a derivative.

\begin{lemma}\label{lem:curve-coefficient}\leanref{lem:curve-coefficient}
Let $R$ be a commutative ring, let $P \in R[Y_1, \dots, Y_d]$ be multilinear, let $\nu \in [d]$ and $Q = \partial P / \partial Y_\nu$, and let $\bz \in R^d$. Then the coefficient of $U^{d+\nu-1}$ in $P(\mathbf{m}(U) - \bz) \in R[U]$ is $Q(-\bz)$.
\end{lemma}

\begin{proof}
Let $G \in R[Y_1, \dots, Y_d]$ be multilinear and not contain $Y_\nu$. Expand $G(\mathbf{m}(U) - \bz)$ monomial by monomial. A term that takes the coordinates of $\mathbf{m}(U)$ for a set $S$ of variables, and the coordinates of $-\bz$ for the other variables of its monomial, has degree $\sum_{\nu' \in S} (d+\nu'-1)$ in $U$. This degree is $0$ if $S = \emptyset$, at least $2d+1$ if $|S| \ge 2$, and $d+\nu'-1 \ne d+\nu-1$ if $S = \{\nu'\}$, since $\nu' \ne \nu$. So $G(\mathbf{m}(U) - \bz)$ has no term in $U^{d+\nu-1}$, its constant term is $G(-\bz)$, and all its other terms have degree at least $d$.

Since $P$ is multilinear, $P = Y_\nu Q + P'$, where $Q$ and $P'$ do not contain $Y_\nu$. Hence
\[
  P(\mathbf{m}(U) - \bz) = U^{d+\nu-1} \, Q(\mathbf{m}(U) - \bz) - z_\nu \, Q(\mathbf{m}(U) - \bz) + P'(\mathbf{m}(U) - \bz) .
\]
By the first paragraph, applied to $G = Q$ and $G = P'$, the coefficient of $U^{d+\nu-1}$ is $Q(-\bz)$ in the first summand and $0$ in the other two.
\end{proof}

\begin{lemma}\label{lem:few-targets}\leanref{lem:few-targets}
In the setup above, let $b \in \{1,2\}$, let $\bar b$ be the other server, and let $\qu \in \cQ_b$. Let $P \in \widetilde{\F}[Y_1, \dots, Y_d]$ be multilinear and homogeneous of degree at most $k$, let $\nu \in [d]$, and let $Q = \partial P/\partial Y_\nu$. Let $\cE$ be the set of targets $i \in [n]$ for which some query pair $(\qu_1, \qu_2)$ for $i$ with $\qu_b = \qu$ satisfies
\[
  P\bigl(Z_{\qu_{\bar b}}(\bv_{\bar b})\bigr) = 0 \quad \text{and} \quad Q\bigl(Z_{\qu}(\bv_b)\bigr) \ne 0, \qquad \text{where } \bv_{b'} = \bv_{b'}(i, \qu_1, \qu_2).
\]
Then $|\cE| \le (2dk+1)\tbinom{\ell+k}{k}$.
\end{lemma}

\begin{proof}
Let $\bx = (x_1, \dots, x_{\ell_b})$ be indeterminates, and let $G(U, \bx) = P(\mathbf{m}(U) - Z_\qu(\bx))$, a polynomial over $\widetilde{\F}$. Its degree in $U$ is at most $(2d-1)k$, since $P$ has degree at most $k$ and every coordinate of $\mathbf{m}(U)$ has degree at most $2d-1$, and its total degree in $\bx$ is at most $k$. So $G$ has at most $((2d-1)k+1)\binom{\ell_b+k}{k} \le (2dk+1)\binom{\ell+k}{k}$ monomials. Let $K_P \subseteq \widetilde{\F}$ be the field generated over $\F$ by the coefficients of $G$. It depends on $P$ and $\qu$, but not on the target.

We claim that $\xi_i$ is algebraic over $K_P$ for every $i \in \cE$. Take a query pair $(\qu_1, \qu_2)$ for $i$ as in the statement, and let $g(U) = G(U, \bv_b)$. Since $\bv_b$ has entries in $\F$, the coefficients of $g$ lie in $K_P$. By \eqref{eq:Z-sum}, $\mathbf{m}(\xi_i) - Z_\qu(\bv_b) = Z_{\qu_{\bar b}}(\bv_{\bar b})$, so $g(\xi_i) = P(Z_{\qu_{\bar b}}(\bv_{\bar b})) = 0$. By \Cref{lem:curve-coefficient} with $\bz = Z_\qu(\bv_b)$, the coefficient of $U^{d+\nu-1}$ in $g$ is $Q(-\bz)$, which is $\pm Q(\bz) \ne 0$ because $Q$ is homogeneous. So $g$ is a nonzero polynomial over $K_P$ with the root $\xi_i$. This proves the claim.

The elements $\xi_i$, $i \in \cE$, are algebraically independent over $\F$ and algebraic over $K_P$. By \Cref{lem:exchange}, $|\cE|$ is at most the number of generators of $K_P$, which is at most $(2dk+1)\binom{\ell+k}{k}$.
\end{proof}

\begin{proof}[Proof of \Cref{lem:transcendence-bound}]
Use the setup above with the given $k$ and $d$, and put $B = \tbinom{\ell+k}{k}$.

We first find a polynomial that vanishes at the points of $\cH$. Let $\mathcal{M}$ be the $\widetilde{\F}$-vector space of multilinear polynomials in $Y_1, \dots, Y_d$ that are homogeneous of degree $k$; its dimension is $\binom{d}{k}$. For $P \in \mathcal{M}$ and $\qu \in \cH$, the polynomial $P(Z_\qu(\bx))$ in $\ell_{b}$ indeterminates $\bx$ is homogeneous of degree $k$. It has at most $\binom{\ell_{b}+k-1}{k} \le B$ coefficients, and each is a linear function of the coefficients of $P$. Requiring $P(Z_\qu(\bx)) = 0$ for all $\qu \in \cH$ is therefore a system of at most $|\cH| B < \binom{d}{k}$ homogeneous linear equations over $\widetilde{\F}$, and it has a nonzero solution $P_0 \in \mathcal{M}$. In particular, $P_0(Z_{\qu}(\bv)) = 0$ for every $\qu \in \cH$ and every $\bv \in \F^{\ell_{b}}$.

Next we differentiate. Choose a monomial $Y_{\nu_1} \cdots Y_{\nu_k}$ that has a nonzero coefficient in $P_0$, and let $P_r = \partial P_{r-1}/\partial Y_{\nu_r}$ for $r = 1, \dots, k$. Each $P_r$ is multilinear and homogeneous of degree $k-r$, and $P_k$ is the coefficient of $Y_{\nu_1} \cdots Y_{\nu_k}$ in $P_0$, a nonzero constant, since no other monomial of $P_0$ contains all of $Y_{\nu_1}, \dots, Y_{\nu_k}$.

Finally we follow the derivatives through a random experiment. Draw a target $i \in [n]$ uniformly, then $(\qu_1, \qu_2)$ from $\mu_i$, and let $\bv_1 = \bv_1(i, \qu_1, \qu_2)$ and $\bv_2 = \bv_2(i, \qu_1, \qu_2)$. By privacy, the distributions of $\qu_1$ and of $\qu_2$ do not depend on $i$, so $i$ is independent of $\qu_1$ and of $\qu_2$. Let $\bar b$ be the other server. For $0 \le r \le k$, let $b_r = b$ if $r$ is even and $b_r = \bar b$ if $r$ is odd, and let
\[
  p_r = \Pr\bigl[\qu_{b} \in \cH \text{ and } P_r\bigl(Z_{\qu_{b_r}}(\bv_{b_r})\bigr) \ne 0\bigr] .
\]
Then $p_0 = 0$ by the choice of $P_0$, and $p_k = \pi_{b}(\cH) \ge \delta$. Let $1 \le r \le k$. If the event of $p_r$ holds and that of $p_{r-1}$ does not, then $P_{r-1}(Z_{\qu_{b_{r-1}}}(\bv_{b_{r-1}})) = 0$ and $P_r(Z_{\qu_{b_r}}(\bv_{b_r})) \ne 0$, so $i \in \cE_r(\qu_{b_r})$, where $\cE_r(\qu)$ denotes the set $\cE$ of \Cref{lem:few-targets} for the server $b_r$, the query $\qu$, $P = P_{r-1}$ and $\nu = \nu_r$. Since $i$ is uniform and independent of $\qu_{b_r}$, and $|\cE_r(\qu)| \le (2dk+1)B$ for every $\qu \in \cQ_{b_r}$,
\[
  p_r - p_{r-1} \le \Pr\bigl[i \in \cE_r(\qu_{b_r})\bigr] = \sum_{\qu \in \cQ_{b_r}} \pi_{b_r}(\qu) \, \frac{|\cE_r(\qu)|}{n} \le \frac{(2dk+1)B}{n} .
\]
Summing over $r$ gives $\delta \le p_k - p_0 \le k(2dk+1)B/n$. The last sentence of the lemma is the case $\cH = \cQ_b$, $\delta = 1$.
\end{proof}

\subsection{The lower bound}\label{sec:lb-theorem}

We first put \Cref{lem:transcendence-bound} in logarithmic form by choosing $d$.

\begin{corollary}\label{cor:lb-log-form}\leanref{cor:lb-log-form}
In the setting of \Cref{lem:transcendence-bound}, for every integer $k \ge 1$,
\[
  \log(\delta n) \le \frac{\log|\cH|}{k} + \log\binom{\ell+k}{k} + 7\log(\ell+k) .
\]
\end{corollary}

\begin{proof}
Let $h = |\cH|$ and $d = \lceil 2h^{1/k}(\ell+k) \rceil \ge k$. Each factor of $\binom{d}{k}/\binom{\ell+k}{k} = \prod_{j=0}^{k-1} \frac{d-j}{\ell+k-j}$ is at least $\frac{d-k+1}{\ell+k} > h^{1/k}$, so \Cref{lem:transcendence-bound} applies. Since $2dk+1 \le 3dk$, $d \le 3h^{1/k}(\ell+k)$ and $k \le \ell+k$, it gives $\delta n \le k(2dk+1)\binom{\ell+k}{k} \le 9h^{1/k}(\ell+k)^3\binom{\ell+k}{k}$. Taking logarithms, with $\log 9 < 4\log(\ell+k)$, proves the corollary.
\end{proof}

The next lemma chooses $k$. It is used three times in the proof of \Cref{thm:linear-lb}, with $L = \log n$ and with $X$ standing for the logarithm of the number of queries to one server.

\begin{lemma}\label{lem:lb-choice-of-k}\leanref{lem:lb-choice-of-k}
There are absolute constants $c_0, \varepsilon > 0$ with the following property. Let $\ell \ge 1$ be an integer, and let $L$ and $X \ge 0$ be reals such that $L \ge c_0\log(\ell+2)$ and
\begin{equation}\label{eq:lb-choice-hyp}
  L - 1 \le \frac{X}{k} + \log\binom{\ell+k}{k} + 7\log(\ell+k) \qquad \text{for every integer } k \ge 1 .
\end{equation}
Then $X \ge \varepsilon L^2/\log(2+\ell/L)$.
\end{lemma}

\begin{proof}
Let $\sigma = \log(2+\ell/L) \ge 1$. Fix $\varepsilon_0 \in (0,1]$ with $\varepsilon_0(\log(3e/\varepsilon_0) + 2) \le 1/4$, let $k = \max\{1, \lfloor \varepsilon_0 L/\sigma \rfloor\}$, and put $\varepsilon = \varepsilon_0/4$. Then $\varepsilon_0 L/(2\sigma) \le k \le L+1$.

We claim that $\log\binom{\ell+k}{k} \le L/4 + \log(\ell+1)$. This is clear if $k = 1$. If $k \ge 2$, then $k \le \varepsilon_0 L/\sigma$ and $1 + \ell/k \le 3(2+\ell/L)^2/\varepsilon_0$, and the standard estimate $\log\binom{x+y}{y} \le y\log(e(1+x/y))$, for integers $x \ge 0$ and $y \ge 1$, gives $\log\binom{\ell+k}{k} \le k\log(e(1+\ell/k)) \le (\varepsilon_0 L/\sigma)(\log(3e/\varepsilon_0) + 2\sigma) \le \varepsilon_0(\log(3e/\varepsilon_0) + 2)L \le L/4$, using $\sigma \ge 1$. This proves the claim.

Since $\ell + k \le (\ell+2)(L+1)$, inequality \eqref{eq:lb-choice-hyp} for this $k$ and the claim give
\[
  L \le \frac{X}{k} + \frac{L}{4} + 8\log(\ell+2) + 7\log(L+1) + 1 .
\]
Since $\ell \ge 1$ and $L \ge c_0\log(\ell+2)$, for $c_0$ large enough $L$ is large and the last three terms add up to at most $L/4$. So $X \ge kL/2 \ge \varepsilon_0 L^2/(4\sigma) = \varepsilon L^2/\sigma$.
\end{proof}

We can now prove the lower bound. Communication and upload are as in \Cref{def:lb-model}.

\begin{theorem}[A lower bound for linear reconstruction]\label{thm:linear-lb}\leanref{thm:linear-lb}
Let $\F$ be a finite field, and consider a two-server scheme over $\F$ with linear reconstruction (\Cref{def:lb-model}) for $n$ records, with queries written as binary strings. Let $\ell = \max\{1, \ell_1, \ell_2\}$. If the query sets are finite, then, with $a = \log(|\cQ_1| + |\cQ_2|)$, for every integer $k \ge 1$,
\begin{equation}\label{eq:linear-lb-master}
  \log n \le \frac{a}{k} + \log\binom{\ell+k}{k} + 7\log(\ell+k) .
\end{equation}
Consequently:
\begin{enumerate}[label=(\arabic*),leftmargin=2.2em]
  \item For all sufficiently large $n$, the communication is $\Omega(\log^2 n/\log\log n)$.
  \item If $\ell \le c_1 \log n$ for a constant $c_1$, then, for all sufficiently large $n$, the upload is $\Omega_{c_1}(\log^2 n)$.
  \item There are absolute constants $c_2, \varepsilon > 0$ such that, if $\log n \ge c_2 \log(\ell+2)$, then for each server $b$ the expected length and the entropy of $\qu_b$ are at least $\varepsilon\log^2 n/\log(2+\ell/\log n)$. This holds also when the query sets are infinite, so that queries are strings of unbounded length (with no prefix condition).
  \item $n \le (a+\ell)^{O(\ell)}$, uniformly over all finite fields $\F$. In particular, if $\ell$ is bounded, then $n$ is at most a polynomial in $a$.
\end{enumerate}
As in~(4), the constants in~(1)--(3) do not depend on~$\F$.
\end{theorem}

\begin{proof}
For \eqref{eq:linear-lb-master}, apply \Cref{cor:lb-log-form} with $\cH = \cQ_1$ and $\delta = 1$, and use $|\cQ_1| \le 2^a$.

For~(1), let $C$ be the communication, and assume $C < \log^2 n$. After discarding the queries that are never sent, every query has at most $C$ bits, so $|\cQ_1| + |\cQ_2| < 2^{C+2}$ and $a < C+2$. Every answer symbol takes at least one bit, so $\ell \le \max\{1, C\} \le \log^2 n$. So \eqref{eq:linear-lb-master} gives the hypothesis \eqref{eq:lb-choice-hyp} of \Cref{lem:lb-choice-of-k} with $L = \log n$ and $X = a$, and for $n$ large enough $\log n \ge c_0\log(\log^2 n + 2) \ge c_0\log(\ell+2)$. The lemma gives $a \ge \varepsilon\log^2 n/\log(2+\log n)$, and $C > a - 2$.

We prove~(3) before~(2), which follows from it. For~(3), fix $b$, let $\tau$ be the expected length of $\qu_b$ and $H_b = \E[-\log \pi_b(\qu_b)]$ its entropy, and assume both are finite. By Markov's inequality, the queries in $\cQ_b$ with at most $2\tau$ bits form a set $\cH$ with $\pi_b(\cH) \ge 1/2$ and $|\cH| < 2^{2\tau+1}$, and the queries $\qu$ with $\pi_b(\qu) \ge 2^{-2H_b}$ form a set $\cH'$ with $\pi_b(\cH') \ge 1/2$ and $|\cH'| \le 2^{2H_b}$. \Cref{cor:lb-log-form} with $\delta = 1/2$, applied to $\cH$ and to $\cH'$, gives \eqref{eq:lb-choice-hyp} with $L = \log n$ and with $X = 2\tau+1$ and $X = 2H_b$. Let $c_0$ and $\varepsilon$ be the constants of \Cref{lem:lb-choice-of-k}, put $c_2 = \max\{1, c_0, 2/\varepsilon\}$, and suppose that $\log n \ge c_2\log(\ell+2)$. Then the lemma gives that $2\tau + 1$ and $2H_b$ are at least $\varepsilon\log^2 n/\sigma$, where $\sigma = \log(2+\ell/\log n)$. Moreover $\log n \ge c_2\log 3 \ge 1$, so $\sigma \le \log(\ell+2) \le \log n/c_2$ and $\varepsilon\log^2 n/\sigma \ge \varepsilon c_2\log n \ge 2$. Hence $2\tau \ge \varepsilon\log^2 n/(2\sigma)$, and~(3) holds with the constants $c_2$ and $\varepsilon/4$.

For~(2), if $\ell \le c_1 \log n$, then $\log n \ge c_2\log(c_1\log n + 2) \ge c_2\log(\ell+2)$ for all sufficiently large $n$, and $\log(2+\ell/\log n) \le \log(2+c_1)$. By~(3), the query to each server has expected length $\Omega(\log^2 n/\log(2+c_1))$, and the upload is at least this.

For~(4), note that $a \ge 1$, since both query sets are nonempty, and take $k = \lceil a \rceil$ in \eqref{eq:linear-lb-master}. Then $a/k \le 1$, $\ell + k \le a+\ell+1$ and $\log\binom{\ell+k}{\ell} \le \ell\log(e(1+k/\ell)) \le \ell\log(e(a+2))$. Hence $\log n \le 1 + \ell\log(e(a+2)) + 7\log(a+\ell+1) = O(\ell\log(a+\ell))$, since $a, \ell \ge 1$. No bound in this proof depends on $|\F|$.
\end{proof}

The proof uses that there are two servers in one place only: by \eqref{eq:Z-sum}, the point of one server determines the point of the other. The bound also holds for some schemes in which only one server is restricted. Below, $H(\cdot)$ and $I(\cdot\,;\cdot)$ denote Shannon entropy and mutual information.

\begin{remark}[One unrestricted server]\label{rem:asymmetric-lb}
Consider a two-server PIR scheme for $\DB \in \{0,1\}^n$, perfectly private and exact, in which the queries, the answers of the first server and the reconstruction are arbitrary, but the answer of the second server to each query $\qu$ is nearly determined by $\rho$ linear functions of the database: there is a real $0 < \gamma \le 1$ such that for every query $\qu$ to the second server there is a matrix $\mathbf{R}_\qu \in \F_2^{\rho \times n}$ with $H(\ans_2 \mid \mathbf{R}_\qu\DB) \le 1-\gamma$ when $\DB$ is uniform. (For $\gamma = 1$, this says that $\ans_2$ is a function of $\mathbf{R}_\qu\DB$.) If $\rho$ and $1/\gamma$ are at most $(\log n)^{c}$ for a constant $c$, then, for all sufficiently large $n$, the communication is $\Omega_c(\log^2 n/\log\log n)$. This includes the case in which the second server sends $\mathbf{R}_\qu \DB$ itself, with $\gamma = 1$ and $\rho$ the rank of $\mathbf{R}_\qu$: then the communication is at least $\rho$, so either $\rho < \log^2 n$ or there is nothing to prove.

The bound also holds, with a constant depending on $\kappa$, if the condition $H(\ans_2 \mid \mathbf{R}_\qu\DB) \le 1-\gamma$ is required only for the queries $\qu$ in a set $\cS$ of queries to the second server with $\pi_2(\cS) \ge n^{-1+\kappa}$, for a constant $0 < \kappa \le 1$, where $\pi_2$ is the distribution of $\qu_2$. Then, for $n$ large enough in terms of $c$ and $\kappa$, the communication is $\Omega(\kappa^2\log^2 n/((c+1)\log\log n))$, with an absolute constant.
\end{remark}

\begin{proof}
We turn the scheme into one with linear reconstruction and the same queries. Let $\DB$ be uniform in $\{0,1\}^n$. For a subspace $V \subseteq \F_2^n$, let $V\DB$ denote the values $\langle \bv, \DB \rangle$ for $\bv$ in a basis of $V$; note that $H(V\DB) = \dim V$. Fix a query $\qu$ to the first server, with answer $\ans_1$, and let $\phi(V) = I(V\DB; \ans_1)$, which lies between $0$ and $H(\ans_1)$. Start with $V = \{0\}$. While some target $i$ and query pair $(\qu, \qu_2)$ for $i$ have $\mathbf{e}_i \notin W := V + \operatorname{row}(\mathbf{R}_{\qu_2})$, replace $V$ by $V' = W + \F_2\mathbf{e}_i$. Since the client recovers $\DB_i$ from $\ans_1$ and $\ans_2$, and $W\DB$ determines $\mathbf{R}_{\qu_2}\DB$,
\[
  H(\DB_i \mid \ans_1, W\DB) \le H(\ans_2 \mid \ans_1, W\DB) \le H(\ans_2 \mid \mathbf{R}_{\qu_2}\DB) \le 1 - \gamma .
\]
By the chain rule,
\[
  \phi(V') - \phi(V) = \bigl[\dim W - \dim V - H(W\DB \mid \ans_1, V\DB)\bigr] + \bigl[1 - H(\DB_i \mid \ans_1, W\DB)\bigr] \ge 0 + \gamma .
\]
The first bracket is nonnegative because $H(W\DB \mid \ans_1, V\DB) \le H(W\DB \mid V\DB) = \dim W - \dim V$. So the process stops after at most $H(\ans_1)/\gamma$ steps, each of which adds at most $\rho+1$ dimensions. Call the final space $V_\qu$; then $\dim V_\qu \le (\rho+1)H(\ans_1)/\gamma$.

Now let the first server answer $V_{\qu_1}\DB$ and the second $\mathbf{R}_{\qu_2}\DB$, on the same queries. On every query pair for $i$, $\mathbf{e}_i \in V_{\qu_1} + \operatorname{row}(\mathbf{R}_{\qu_2})$, so $\DB_i$ is a linear function of the new answers. This is a scheme as in \Cref{def:lb-model} over $\F_2$ with the same queries and with $\ell \le (\rho+1)C/\gamma$, where $C$ is the communication of the original scheme and we used $H(\ans_1) \le C$. If $C < \log^2 n$ and $\log n \ge 2$, then $\ell \le ((\log n)^c + 1)(\log n)^{c+2} \le (\log n)^{2c+3}$, and the proof of \Cref{thm:linear-lb}(1), with \Cref{lem:lb-choice-of-k} applied to this $\ell$, gives $C = \Omega_c(\log^2 n/\log\log n)$.

Now suppose that the condition on the second server holds only for the queries in $\cS$. We run the process that defines $V_\qu$ with only the query pairs $(\qu, \qu_2)$ that have $\qu_2 \in \cS$. The bound on $H(\DB_i \mid \ans_1, W\DB)$ was used only for such $\qu_2$, so again $\dim V_\qu \le (\rho+1)H(\ans_1)/\gamma$. Let the servers answer $V_{\qu_1}\DB$ and $\mathbf{R}_{\qu_2}\DB$ as before, with $\mathbf{R}_{\qu_2} = 0$ for $\qu_2 \notin \cS$. This satisfies \Cref{def:lb-model} over $\F_2$, with the same queries and $\ell \le (\rho+1)C/\gamma$, except that \eqref{eq:lb-reconstruct} holds only on the query pairs with $\qu_2 \in \cS$; in the setup of \Cref{sec:lb-transcendence} we fix $\bv_1, \bv_2$ only on these pairs. The proofs of \Cref{lem:unit-linearize,lem:few-targets} use neither privacy nor any query pair other than the one at hand (for \Cref{lem:few-targets}, a pair that puts $i$ in $\cE$). So \eqref{eq:Z-sum} holds on the query pairs with $\qu_2 \in \cS$, and \Cref{lem:few-targets} holds when $\cE$ is defined using only these pairs.

We claim that, for all integers $k \ge 1$ and $d \ge k$, $\binom{d}{k} > |\cQ_1|B$, where $B = \binom{\ell+k}{k}$, implies $\pi_2(\cS)\,n \le k(2dk+1)B$. Take $P_0, \dots, P_k$, $\nu_1, \dots, \nu_k$ and $b_0, \dots, b_k$ as in the proof of \Cref{lem:transcendence-bound} with $b = 1$ and $\cH = \cQ_1$, and draw $i$ and $(\qu_1, \qu_2)$ as there. When $\qu_2 \in \cS$, the vectors $\bv_{b'} = \bv_{b'}(i, \qu_1, \qu_2)$ are defined, and we let
\[
  p_r = \Pr\bigl[\qu_2 \in \cS \text{ and } P_r\bigl(Z_{\qu_{b_r}}(\bv_{b_r})\bigr) \ne 0\bigr] .
\]
Then $p_0 = 0$, and $p_k = \Pr[\qu_2 \in \cS] = \pi_2(\cS)$ by privacy. Let $1 \le r \le k$, and let $\cE_r(\qu)$ be as in that proof but defined using only the query pairs with $\qu_2 \in \cS$, so that $|\cE_r(\qu)| \le (2dk+1)B$. If the event of $p_r$ holds and that of $p_{r-1}$ does not, then the drawn pair has $\qu_2 \in \cS$ and shows that $i \in \cE_r(\qu_{b_r})$. We do not condition on $\qu_2 \in \cS$, because under this condition $i$ need not be independent of $\qu_1$. Instead we drop the condition: since $i$ is uniform and independent of $\qu_{b_r}$,
\[
  p_r - p_{r-1} \le \Pr\bigl[i \in \cE_r(\qu_{b_r})\bigr] = \sum_{\qu \in \cQ_{b_r}} \pi_{b_r}(\qu) \, \frac{|\cE_r(\qu)|}{n} \le \frac{(2dk+1)B}{n} ,
\]
and summing over $r$ proves the claim.

The proof of \Cref{cor:lb-log-form} uses only \eqref{eq:trdeg-implication}. With the claim in its place, $\cH = \cQ_1$, and $\pi_2(\cS)$ in place of $\delta$, it gives
\[
  \log\bigl(\pi_2(\cS)\,n\bigr) \le \frac{\log|\cQ_1|}{k} + \log\binom{\ell+k}{k} + 7\log(\ell+k) \qquad \text{for every integer } k \ge 1 .
\]

Finally, assume that $\log n \ge 2$, and suppose first that $C < \log^2 n$. As in the proof of \Cref{thm:linear-lb}(1), $a = \log(|\cQ_1| + |\cQ_2|) < C+2$. Note that $c \ge 0$, since $1 \le 1/\gamma \le (\log n)^c$. Also $\ell \le (\rho+1)C/\gamma \le ((\log n)^c + 1)(\log n)^{c+2} \le (\log n)^{2c+3}$, so $\log(\ell+2) \le (2c+4)\log\log n$. Let $L = \kappa\log n$, so that $L \le \log(\pi_2(\cS)\,n)$. Then \eqref{eq:lb-choice-hyp} holds with $X = a$, and $L \ge \max\{1, c_0\log(\ell+2)\}$ once $n$ is large enough in terms of $c$ and $\kappa$. \Cref{lem:lb-choice-of-k} gives
\[
  C + 2 > a \ge \frac{\varepsilon L^2}{\log(2+\ell/L)} \ge \frac{\varepsilon\kappa^2\log^2 n}{\log(2+\ell)} \ge \frac{\varepsilon\kappa^2\log^2 n}{(2c+4)\log\log n} .
\]
The outer inequality $C + 2 > \varepsilon\kappa^2\log^2 n/((2c+4)\log\log n)$ also holds when $C \ge \log^2 n$, since we may take $\varepsilon \le 1$ and since $\kappa \le 1$ and $\log\log n \ge 1$. For $n$ large enough in terms of $c$ and $\kappa$, it gives $C \ge \varepsilon\kappa^2\log^2 n/(8(c+1)\log\log n)$.
\end{proof}

\section{Discussion and open problems}\label{sec:discussion}

We have shown that two servers can retrieve one of $n$ bits with $2^{O((\log\log n)^2)}$ bits of communication (\Cref{thm:main,thm:main-sharp}), and that with $\operatorname{poly}(n)$ storage and server time $O(n^\varepsilon)$ they can do so with $2^{O((\log\log n)^3)}$ bits (\Cref{thm:depir-two}). We analyse running times only for the doubly-efficient schemes of \Cref{sec:depir}; for the other schemes in this paper, including those of \Cref{thm:main}, we bound the communication and not the running time. Every PIR scheme in this paper reconstructs linearly over $\F_2$, and every two-server scheme that reconstructs linearly over a finite field communicates $\Omega(\log^2 n/\log\log n)$ bits (\Cref{thm:linear-lb}). We list the questions that these results leave open.

\paragraph{Two servers.}
The communication of two-server PIR is now between $(6 - o(1))\log n$~\cite{Lee26} and $2^{O((\log\log n)^2)}$, and between $\Omega(\log^2 n/\log\log n)$ and $2^{O((\log\log n)^2)}$ for schemes with linear reconstruction. In terms of designs: the scheme of a design $F$ on $w$ positions serves $2^w$ records with $\F_2$-linear reconstruction, and each server receives $\cost_2(\cU(F))$ bits and sends $\cost_2(\cA(F))$ bits (\Cref{thm:design-to-pir}). So \Cref{thm:linear-lb} shows that every design $F$ on $w$ positions has $\cost_2(\cU(F)) + \cost_2(\cA(F)) = \Omega(w^2/\log w)$, while our designs have cost $2^{O((\log w)^2)}$ (\Cref{thm:main-design}). In the designs of \Cref{thm:stages}, every query set and every answer set has $O(\log w)$ positions, and the cost comes from the numbers of distinct query sets and answer sets, each at most $w^{O(\log w)}$.
\begin{itemize}[leftmargin=2em]
  \item Is there a two-server scheme with communication $(\log n)^{O(1)}$? By~\cite{WanDesigns26}, designs cannot give one.
  \item Is there a two-server scheme with communication $2^{o((\log\log n)^2)}$, for instance from designs on $w$ positions with cost $2^{o((\log w)^2)}$?
  \item By \Cref{prop:general-schedule}, if, for some $A \ge 10$ and some constant $c_0$, every gap $h$ and every number $D$ of variables admit a row polynomial $P$ with $\log\deg P \le Ah + 3\log D + c_0$ and entry degree at most $D + 8h$ (row polynomials of slope $A$, \Cref{def:slope}), then there are two-server schemes with communication $2^{(\gamma_A/2 + o(1))(\log\log n)^2}$, with $\gamma_A$ as defined at the start of \Cref{sec:main}. The slopes $A = 24$ (\Cref{thm:row-poly}) and $A \approx 11.40$ (\Cref{sec:finer}) give the constants $\gamma_{24}/2 < 8.144$ (\Cref{thm:main}) and $c^* < 3.777$ (\Cref{thm:main-sharp}). What is the least $A$ for which row polynomials of slope $A$ exist?
  \item Is there an elementary construction of row polynomials of gap $h$ in $D$ variables with degree $2^{O(h + \log D)}$ and entry degree $O(D) + 2^{O(h)}$? By \Cref{rem:stage-hypotheses}, the induction that proves \Cref{thm:stages} works, with other constants, for any such family of row polynomials, so such a construction would give a shorter proof that two servers can retrieve one of $n$ bits with $2^{O((\log\log n)^2)}$ bits of communication.
\end{itemize}

\paragraph{Lower bounds.}
Besides our schemes, \Cref{thm:linear-lb} applies to the two-server scheme of Dvir and Gopi over $\F_3$~\cite[Section~4.1]{DG16}. Its answers are $\F_3$-linear in the database, and its client obtains $\pm\DB_i$ by multiplying the answers by the adjugate of a fixed $4 \times 4$ matrix whose determinant maps to $2 \ne 0$ in $\F_3$~\cite[Section~4]{DG16}, so its reconstruction is linear over $\F_3$ (see also~\cite[Remark~4.3]{LVW17}). It also applies to linear reconstruction over a finite commutative ring $R$: reducing the answers, the coefficients, and the offset modulo a maximal ideal $\mathfrak{m}$ of $R$ gives linear reconstruction over the field $R/\mathfrak{m}$, in which $0 \ne 1$.
\begin{itemize}[leftmargin=2em]
  \item Does every two-server scheme with linear reconstruction communicate $\Omega(\log^2 n)$ bits? \Cref{thm:linear-lb}(2) gives this for the upload when the answers have $O(\log n)$ field elements; the factor $\log\log n$ is lost only for longer answers.
  \item Does every two-server scheme communicate $\omega(\log n)$ bits? \Cref{rem:asymmetric-lb} allows one server to be arbitrary, provided the answer of the other is nearly determined by few linear functions of the database.
  \item Does every three-server scheme with linear reconstruction communicate $(\log n)^{1+\Omega(1)}$ bits? The proof of \Cref{thm:linear-lb} uses two servers through~\eqref{eq:Z-sum}: the point of one server determines the point of the other.
\end{itemize}

\paragraph{Preprocessing.}
\begin{itemize}[leftmargin=2em]
  \item In \Cref{thm:depir-two}, the storage is $n^{\alpha}$ for an exponent $\alpha$ that grows quickly as $\varepsilon \to 0$. Is there, for every $\varepsilon > 0$, a scheme with $O(n^\varepsilon)$ bit reads and XOR gates, storage $n^{c}$ for an absolute constant $c$, and communication $n^{o(1)}$?
\end{itemize}

\paragraph{Fewer servers, codes, and distributed point functions.}
\begin{itemize}[leftmargin=2em]
  \item Is there a constant $s$ and an $s$-server scheme with communication $(\log n)^{O(1)}$? We have $O(\log\log n)$ servers with communication $O(\log^2 n\,(\log\log n)^2)$ (\Cref{thm:loglog-servers}), and $s$ servers with communication $2^{O((\log\log n)^2/\log s)}$ for $2 \le s \le \log n$ (\Cref{cor:s-servers-all}).
  \item A four-server polynomial (\Cref{def:four-design}) on $w$ positions whose families have cost $w^{O(1)}$ would give a four-server scheme with one-bit answers and communication $(\log n)^{O(1)}$ (\Cref{sec:group-algebra}). Designs are the four-server polynomials of degree at most one in the second copy (\Cref{thm:wy-reduce}). Do four-server polynomials of higher degree in the second copy have smaller cost than designs on the same number of positions?
\end{itemize}

\bibliographystyle{alpha}
\bibliography{refs}

@preamble{"\providecommand{\noopsort}[1]{}"}

@inproceedings{CGKS95,
  author    = {Benny Chor and Oded Goldreich and Eyal Kushilevitz and Madhu Sudan},
  title     = {Private Information Retrieval},
  booktitle = {Proceedings of the 36th Annual {IEEE} Symposium on Foundations of Computer Science (FOCS)},
  pages     = {41--50},
  publisher = {IEEE Computer Society},
  year      = {1995},
  doi       = {10.1109/SFCS.1995.492461}
}

@article{CGKS98,
  author    = {Benny Chor and Oded Goldreich and Eyal Kushilevitz and Madhu Sudan},
  title     = {Private Information Retrieval},
  journal   = {Journal of the ACM},
  volume    = {45},
  number    = {6},
  pages     = {965--981},
  year      = {1998},
  doi       = {10.1145/293347.293350}
}

@inproceedings{Amb97,
  author    = {Andris Ambainis},
  title     = {Upper Bound on the Communication Complexity of Private Information Retrieval},
  booktitle = {Proceedings of the 24th International Colloquium on Automata, Languages and Programming (ICALP)},
  series    = {Lecture Notes in Computer Science},
  volume    = {1256},
  pages     = {401--407},
  publisher = {Springer},
  year      = {1997},
  doi       = {10.1007/3-540-63165-8_196}
}

@inproceedings{KO97,
  author    = {Eyal Kushilevitz and Rafail Ostrovsky},
  title     = {Replication Is Not Needed: Single Database, Computationally-Private Information Retrieval},
  booktitle = {Proceedings of the 38th Annual {IEEE} Symposium on Foundations of Computer Science (FOCS)},
  pages     = {364--373},
  publisher = {IEEE Computer Society},
  year      = {1997},
  doi       = {10.1109/SFCS.1997.646125}
}

@article{GIKM00,
  author    = {Yael Gertner and Yuval Ishai and Eyal Kushilevitz and Tal Malkin},
  title     = {Protecting Data Privacy in Private Information Retrieval Schemes},
  journal   = {Journal of Computer and System Sciences},
  volume    = {60},
  number    = {3},
  pages     = {592--629},
  year      = {2000},
  doi       = {10.1006/jcss.1999.1689}
}

@article{Gro00,
  author    = {Vince Grolmusz},
  title     = {Superpolynomial Size Set-Systems with Restricted Intersections mod 6 and Explicit {Ramsey} Graphs},
  journal   = {Combinatorica},
  volume    = {20},
  number    = {1},
  pages     = {71--86},
  year      = {2000},
  doi       = {10.1007/s004930070032}
}

@inproceedings{KT00,
  author    = {Jonathan Katz and Luca Trevisan},
  title     = {On the Efficiency of Local Decoding Procedures for Error-Correcting Codes},
  booktitle = {Proceedings of the 32nd Annual {ACM} Symposium on Theory of Computing (STOC)},
  pages     = {80--86},
  publisher = {ACM},
  year      = {2000},
  doi       = {10.1145/335305.335315}
}

@inproceedings{BIM00,
  author    = {Amos Beimel and Yuval Ishai and Tal Malkin},
  title     = {Reducing the Servers Computation in Private Information Retrieval: {PIR} with Preprocessing},
  booktitle = {Proceedings of the 20th Annual International Cryptology Conference (CRYPTO)},
  series    = {Lecture Notes in Computer Science},
  volume    = {1880},
  pages     = {55--73},
  publisher = {Springer},
  year      = {2000},
  doi       = {10.1007/3-540-44598-6_4}
}

@article{BIM04,
  author    = {Amos Beimel and Yuval Ishai and Tal Malkin},
  title     = {Reducing the Servers' Computation in Private Information Retrieval: {PIR} with Preprocessing},
  journal   = {Journal of Cryptology},
  volume    = {17},
  number    = {2},
  pages     = {125--151},
  year      = {2004},
  doi       = {10.1007/s00145-004-0134-y}
}

@inproceedings{BI01,
  author    = {Amos Beimel and Yuval Ishai},
  title     = {Information-Theoretic Private Information Retrieval: {A} Unified Construction},
  booktitle = {Proceedings of the 28th International Colloquium on Automata, Languages and Programming (ICALP)},
  series    = {Lecture Notes in Computer Science},
  volume    = {2076},
  pages     = {912--926},
  publisher = {Springer},
  year      = {2001},
  doi       = {10.1007/3-540-48224-5_74}
}

@inproceedings{BIKR02,
  author    = {Amos Beimel and Yuval Ishai and Eyal Kushilevitz and Jean-Fran{\c{c}}ois Raymond},
  title     = {Breaking the {$O(n^{1/(2k-1)})$} Barrier for Information-Theoretic Private Information Retrieval},
  booktitle = {Proceedings of the 43rd Annual {IEEE} Symposium on Foundations of Computer Science (FOCS)},
  pages     = {261--270},
  publisher = {IEEE Computer Society},
  year      = {2002},
  doi       = {10.1109/SFCS.2002.1181949}
}

@article{BIK05,
  author    = {Amos Beimel and Yuval Ishai and Eyal Kushilevitz},
  title     = {General Constructions for Information-Theoretic Private Information Retrieval},
  journal   = {Journal of Computer and System Sciences},
  volume    = {71},
  number    = {2},
  pages     = {213--247},
  year      = {2005},
  doi       = {10.1016/j.jcss.2005.03.002}
}

@article{GKST02,
  author    = {Oded Goldreich and Howard Karloff and Leonard J. Schulman and Luca Trevisan},
  title     = {Lower Bounds for Linear Locally Decodable Codes and Private Information Retrieval},
  journal   = {Computational Complexity},
  volume    = {15},
  number    = {3},
  pages     = {263--296},
  year      = {2006},
  doi       = {10.1007/s00037-006-0216-3},
  note      = {Preliminary version in Proceedings of the 17th Annual {IEEE} Conference on Computational Complexity (CCC), 2002}
}

@article{Kut02,
  author    = {Samuel Kutin},
  title     = {Constructing Large Set Systems with Given Intersection Sizes Modulo Composite Numbers},
  journal   = {Combinatorics, Probability and Computing},
  volume    = {11},
  number    = {5},
  pages     = {475--486},
  year      = {2002},
  doi       = {10.1017/S0963548302005242}
}

@article{KW04,
  author    = {Iordanis Kerenidis and Ronald de Wolf},
  title     = {Exponential Lower Bound for 2-Query Locally Decodable Codes via a Quantum Argument},
  journal   = {Journal of Computer and System Sciences},
  volume    = {69},
  number    = {3},
  pages     = {395--420},
  year      = {2004},
  doi       = {10.1016/j.jcss.2004.04.007}
}

@inproceedings{WdW05,
  author    = {Stephanie Wehner and Ronald de Wolf},
  title     = {Improved Lower Bounds for Locally Decodable Codes and Private Information Retrieval},
  booktitle = {Proceedings of the 32nd International Colloquium on Automata, Languages and Programming (ICALP)},
  series    = {Lecture Notes in Computer Science},
  volume    = {3580},
  pages     = {1424--1436},
  publisher = {Springer},
  year      = {2005},
  doi       = {10.1007/11523468_115}
}

@inproceedings{WY05,
  author    = {David P. Woodruff and Sergey Yekhanin},
  title     = {A Geometric Approach to Information-Theoretic Private Information Retrieval},
  booktitle = {Proceedings of the 20th Annual {IEEE} Conference on Computational Complexity (CCC)},
  pages     = {275--284},
  publisher = {IEEE Computer Society},
  year      = {2005},
  doi       = {10.1109/CCC.2005.2}
}

@article{DS07,
  author    = {Zeev Dvir and Amir Shpilka},
  title     = {Locally Decodable Codes with Two Queries and Polynomial Identity Testing for Depth 3 Circuits},
  journal   = {SIAM Journal on Computing},
  volume    = {36},
  number    = {5},
  pages     = {1404--1434},
  year      = {2007},
  doi       = {10.1137/05063605X}
}

@article{Yek08,
  author    = {Sergey Yekhanin},
  title     = {Towards 3-Query Locally Decodable Codes of Subexponential Length},
  journal   = {Journal of the ACM},
  volume    = {55},
  number    = {1},
  pages     = {1:1--1:16},
  year      = {2008},
  doi       = {10.1145/1326554.1326555}
}

@article{Efr12,
  author    = {Klim Efremenko},
  title     = {3-Query Locally Decodable Codes of Subexponential Length},
  journal   = {SIAM Journal on Computing},
  volume    = {41},
  number    = {6},
  pages     = {1694--1703},
  year      = {2012},
  doi       = {10.1137/090772721}
}

@article{BIW10,
  author    = {Omer Barkol and Yuval Ishai and Enav Weinreb},
  title     = {On Locally Decodable Codes, Self-Correctable Codes, and {$t$}-Private {PIR}},
  journal   = {Algorithmica},
  volume    = {58},
  number    = {4},
  pages     = {831--859},
  year      = {2010},
  doi       = {10.1007/s00453-008-9272-1}
}

@article{DGY11,
  author    = {Zeev Dvir and Parikshit Gopalan and Sergey Yekhanin},
  title     = {Matching Vector Codes},
  journal   = {SIAM Journal on Computing},
  volume    = {40},
  number    = {4},
  pages     = {1154--1178},
  year      = {2011},
  doi       = {10.1137/100804322}
}

@article{Yek12,
  author    = {Sergey Yekhanin},
  title     = {Locally Decodable Codes},
  journal   = {Foundations and Trends in Theoretical Computer Science},
  volume    = {6},
  number    = {3},
  pages     = {139--255},
  year      = {2012},
  doi       = {10.1561/0400000030}
}

@inproceedings{BDL13,
  author    = {Abhishek Bhowmick and Zeev Dvir and Shachar Lovett},
  title     = {New Bounds for Matching Vector Families},
  booktitle = {Proceedings of the 45th Annual {ACM} Symposium on Theory of Computing (STOC)},
  pages     = {823--832},
  publisher = {ACM},
  year      = {2013},
  doi       = {10.1145/2488608.2488713}
}

@article{CFLWZ13,
  author    = {Yeow Meng Chee and Tao Feng and San Ling and Huaxiong Wang and Liang Feng Zhang},
  title     = {Query-Efficient Locally Decodable Codes of Subexponential Length},
  journal   = {Computational Complexity},
  volume    = {22},
  number    = {1},
  pages     = {159--189},
  year      = {2013},
  doi       = {10.1007/s00037-011-0017-1}
}

@inproceedings{GI14,
  author    = {Niv Gilboa and Yuval Ishai},
  title     = {Distributed Point Functions and Their Applications},
  booktitle = {Proceedings of the 33rd Annual International Conference on the Theory and Applications of Cryptographic Techniques (EUROCRYPT)},
  series    = {Lecture Notes in Computer Science},
  volume    = {8441},
  pages     = {640--658},
  publisher = {Springer},
  year      = {2014},
  doi       = {10.1007/978-3-642-55220-5_35}
}

@inproceedings{BIKK14,
  author    = {Amos Beimel and Yuval Ishai and Ranjit Kumaresan and Eyal Kushilevitz},
  title     = {On the Cryptographic Complexity of the Worst Functions},
  booktitle = {Proceedings of the 11th Theory of Cryptography Conference (TCC)},
  series    = {Lecture Notes in Computer Science},
  volume    = {8349},
  pages     = {317--342},
  publisher = {Springer},
  year      = {2014},
  doi       = {10.1007/978-3-642-54242-8_14}
}

@inproceedings{BGI15,
  author    = {Elette Boyle and Niv Gilboa and Yuval Ishai},
  title     = {Function Secret Sharing},
  booktitle = {Proceedings of the 34th Annual International Conference on the Theory and Applications of Cryptographic Techniques (EUROCRYPT)},
  series    = {Lecture Notes in Computer Science},
  volume    = {9057},
  pages     = {337--367},
  publisher = {Springer},
  year      = {2015},
  doi       = {10.1007/978-3-662-46803-6_12}
}

@article{DG16,
  author    = {Zeev Dvir and Sivakanth Gopi},
  title     = {2-Server {PIR} with Subpolynomial Communication},
  journal   = {Journal of the ACM},
  volume    = {63},
  number    = {4},
  pages     = {39:1--39:15},
  year      = {2016},
  doi       = {10.1145/2968443}
}

@inproceedings{LVW17,
  author    = {Tianren Liu and Vinod Vaikuntanathan and Hoeteck Wee},
  title     = {Conditional Disclosure of Secrets via Non-Linear Reconstruction},
  booktitle = {Proceedings of the 37th Annual International Cryptology Conference (CRYPTO)},
  series    = {Lecture Notes in Computer Science},
  volume    = {10401},
  pages     = {758--790},
  publisher = {Springer},
  year      = {2017},
  doi       = {10.1007/978-3-319-63688-7_25}
}

@inproceedings{LVW18,
  author    = {Tianren Liu and Vinod Vaikuntanathan and Hoeteck Wee},
  title     = {Towards Breaking the Exponential Barrier for General Secret Sharing},
  booktitle = {Proceedings of the 37th Annual International Conference on the Theory and Applications of Cryptographic Techniques (EUROCRYPT)},
  series    = {Lecture Notes in Computer Science},
  volume    = {10820},
  pages     = {567--596},
  publisher = {Springer},
  year      = {2018},
  doi       = {10.1007/978-3-319-78381-9_21}
}

@article{AARV21,
  author    = {Benny Applebaum and Barak Arkis and Pavel Raykov and Prashant Nalini Vasudevan},
  title     = {Conditional Disclosure of Secrets: Amplification, Closure, Amortization, Lower-Bounds, and Separations},
  journal   = {SIAM Journal on Computing},
  volume    = {50},
  number    = {1},
  pages     = {32--67},
  year      = {2021},
  doi       = {10.1137/18M1217097}
}

@inproceedings{BGIK22,
  author    = {Elette Boyle and Niv Gilboa and Yuval Ishai and Victor I. Kolobov},
  title     = {Information-Theoretic Distributed Point Functions},
  booktitle = {Proceedings of the 3rd Conference on Information-Theoretic Cryptography (ITC)},
  series    = {Leibniz International Proceedings in Informatics (LIPIcs)},
  volume    = {230},
  pages     = {17:1--17:14},
  publisher = {Schloss Dagstuhl -- Leibniz-Zentrum f{\"u}r Informatik},
  year      = {2022},
  doi       = {10.4230/LIPIcs.ITC.2022.17}
}

@inproceedings{GKS25,
  author    = {Fatemeh Ghasemi and Swastik Kopparty and Madhu Sudan},
  title     = {Improved {PIR} Schemes Using Matching Vectors and Derivatives},
  booktitle = {Proceedings of the 57th Annual {ACM} Symposium on Theory of Computing (STOC)},
  pages     = {1648--1656},
  publisher = {ACM},
  year      = {2025},
  doi       = {10.1145/3717823.3718313}
}

@inproceedings{GLM25,
  author    = {Ashrujit Ghoshal and Baitian Li and Yaohua Ma and Chenxin Dai and Elaine Shi},
  title     = {Scalable Multi-Server Private Information Retrieval},
  booktitle = {Proceedings of the 23rd Theory of Cryptography Conference (TCC)},
  series    = {Lecture Notes in Computer Science},
  volume    = {16271},
  pages     = {582--610},
  publisher = {Springer},
  year      = {2025},
  doi       = {10.1007/978-3-032-12290-2_19},
  note      = {Cryptology ePrint Archive, Paper 2024/765}
}

@inproceedings{ABL25,
  author    = {Bar Alon and Amos Beimel and Or Lasri},
  title     = {Simplified {PIR} and {CDS} Protocols and Improved Linear Secret-Sharing Schemes},
  booktitle = {Proceedings of the 23rd Theory of Cryptography Conference (TCC)},
  series    = {Lecture Notes in Computer Science},
  volume    = {16269},
  pages     = {365--398},
  publisher = {Springer},
  year      = {2025},
  doi       = {10.1007/978-3-032-12293-3_12},
  note      = {Cryptology ePrint Archive, Paper 2024/1599}
}

@article{LKZ25,
  author    = {Junru Li and Pengzhen Ke and Liang Feng Zhang},
  title     = {Efficient Information-Theoretic Distributed Point Functions with General Output Groups},
  journal   = {Designs, Codes and Cryptography},
  volume    = {93},
  number    = {5},
  pages     = {1501--1530},
  year      = {2025},
  doi       = {10.1007/s10623-024-01562-z},
  note      = {Cryptology ePrint Archive, Paper 2023/625}
}

@article{Zha25,
  author    = {Liangfeng Zhang},
  title     = {A Unified Framework for Constructing Information-Theoretic Private Information Retrieval},
  journal   = {Pragmatic Cybersecurity},
  volume    = {1},
  number    = {1},
  pages     = {3},
  year      = {2026},
  doi       = {10.53941/pc.2026.100003},
  note      = {arXiv:2512.00480}
}

@inproceedings{GK26,
  author    = {Fatemeh Ghasemi and Swastik Kopparty},
  title     = {Fourier Sparsity of Delta Functions and Matching Vector {PIRs}},
  booktitle = {Proceedings of the 17th Innovations in Theoretical Computer Science Conference (ITCS)},
  series    = {Leibniz International Proceedings in Informatics (LIPIcs)},
  volume    = {362},
  pages     = {68:1--68:22},
  publisher = {Schloss Dagstuhl -- Leibniz-Zentrum f{\"u}r Informatik},
  year      = {2026},
  doi       = {10.4230/LIPIcs.ITCS.2026.68},
  note      = {arXiv:2512.09941}
}

@inproceedings{HR26a,
  author    = {Alexandra Henzinger and Seyoon Ragavan},
  title     = {{\noopsort{a}}{T}wo-Server Private Information Retrieval in Sublinear Time and Quasilinear Space},
  booktitle = {Proceedings of the 45th Annual International Conference on the Theory and Applications of Cryptographic Techniques (EUROCRYPT)},
  series    = {Lecture Notes in Computer Science},
  volume    = {16545},
  pages     = {64--94},
  publisher = {Springer},
  year      = {2026},
  doi       = {10.1007/978-3-032-25330-9_3},
  note      = {Full version: Cryptology ePrint Archive, Paper 2025/2008}
}

@misc{HR26b,
  author    = {Alexandra Henzinger and Seyoon Ragavan},
  title     = {{\noopsort{b}}{D}oubly-Efficient Private Information Retrieval from Modular Forms},
  year      = {2026},
  note      = {arXiv:2611.11859}
}

@misc{GR26,
  author    = {Aparna Gupte and Seyoon Ragavan},
  title     = {Exponentially Fewer-Server {PIR} from Sparser {$S$}-Decoding Polynomials},
  year      = {2026},
  note      = {arXiv:2607.22033; Electronic Colloquium on Computational Complexity, Report TR26-126}
}

@inproceedings{AIS26,
  author    = {Benny Applebaum and Yuval Ishai and Shahar Shechter},
  title     = {On Arithmetic Private Information Retrieval: Why Code-Based {PIR} (Usually) Fails},
  booktitle = {Proceedings of the 46th Annual International Cryptology Conference (CRYPTO)},
  series    = {Lecture Notes in Computer Science},
  volume    = {16809},
  pages     = {514--543},
  publisher = {Springer},
  year      = {2026},
  doi       = {10.1007/978-3-032-35428-0_17},
  note      = {Cryptology ePrint Archive, Paper 2026/1224}
}

@misc{AS26,
  author    = {Benny Applebaum and Shahar Shechter},
  title     = {Retrieve-Compute {PIR} and Its Applications},
  year      = {2026},
  note      = {Cryptology ePrint Archive, Paper 2026/1372; Electronic Colloquium on Computational Complexity, Report TR26-113}
}

@misc{Lee26,
  author    = {Keewoo Lee},
  title     = {Information-Theoretic Two-Server {PIR} Requires {$(6-o(1))\log n$} Bits of Communication},
  year      = {2026},
  note      = {Cryptology ePrint Archive, Paper 2026/1959}
}

@misc{Alo26,
  author    = {Bar Alon},
  title     = {The Limits of {$t$}-Private Share Conversion},
  year      = {2026},
  note      = {Cryptology ePrint Archive, Paper 2026/1780}
}

@article{BGIS26,
  author    = {Elette Boyle and Niv Gilboa and Yuval Ishai and Peter Scholl},
  title     = {Distributed Point Functions and Function Secret Sharing},
  journal   = {Proceedings of the IEEE},
  volume    = {114},
  number    = {6},
  pages     = {866--889},
  year      = {2026},
  doi       = {10.1109/JPROC.2026.3719236},
  note      = {arXiv:2607.27696}
}

@inproceedings{DZ26,
  author    = {Hang Deng and Liang Feng Zhang},
  title     = {Information-Theoretic Distributed Point Functions with Shorter Keys},
  booktitle = {Proceedings of the IEEE International Symposium on Information Theory (ISIT)},
  pages     = {1--6},
  publisher = {IEEE},
  year      = {2026},
  doi       = {10.1109/ISIT62367.2026.11653998},
  note      = {arXiv:2604.24385}
}

@misc{PW26,
  author    = {Qian Peng and Peiwei Wu},
  title     = {Cross-Characteristic Dyadic Clique Merging: Subexponential Bounds for Composite-Modulus Matching-Vector Families and Restricted Set Systems},
  year      = {2026},
  doi       = {10.5281/zenodo.24895373},
  note      = {Hexagon preprint hexagon:2612.00564}
}

@inproceedings{Efr12rep,
  author    = {Klim Efremenko},
  title     = {From Irreducible Representations to Locally Decodable Codes},
  booktitle = {Proceedings of the 44th Annual {ACM} Symposium on Theory of Computing (STOC)},
  pages     = {327--338},
  publisher = {ACM},
  year      = {2012},
  doi       = {10.1145/2213977.2214008},
  note      = {Electronic Colloquium on Computational Complexity, Report TR11-154}
}

@article{Dvi25,
  author    = {Zeev Dvir},
  title     = {Rank-Metric Separation in Irreducible Representations of Finite Groups},
  journal   = {Linear Algebra and its Applications},
  volume    = {748},
  pages     = {1--14},
  year      = {2026},
  doi       = {10.1016/j.laa.2026.06.010},
  note      = {arXiv:2512.19638}
}

@misc{OAI26,
  author    = {{OpenAI}},
  title     = {The {Unique Games} Theorem},
  month     = sep,
  year      = {2026},
  note      = {Technical report, \url{https://github.com/openai/math/blob/main/preprints/The-Unique-Games-Theorem-September-23-2026/paper.pdf}}
}

@misc{Mos26,
  author    = {Dana Moshkovitz},
  title     = {On the Proof of the {Unique Games} Conjecture},
  year      = {2026},
  note      = {Electronic Colloquium on Computational Complexity, Report TR26-353}
}

@book{LN97,
  author    = {Rudolf Lidl and Harald Niederreiter},
  title     = {Finite Fields},
  edition   = {2nd},
  series    = {Encyclopedia of Mathematics and its Applications},
  volume    = {20},
  publisher = {Cambridge University Press},
  year      = {1997},
  doi       = {10.1017/CBO9780511525926}
}

@book{Lan02,
  author    = {Serge Lang},
  title     = {Algebra},
  edition   = {Revised 3rd},
  series    = {Graduate Texts in Mathematics},
  volume    = {211},
  publisher = {Springer},
  year      = {2002},
  doi       = {10.1007/978-1-4613-0041-0}
}

@book{Juk12,
  author    = {Stasys Jukna},
  title     = {Boolean Function Complexity: Advances and Frontiers},
  series    = {Algorithms and Combinatorics},
  volume    = {27},
  publisher = {Springer},
  year      = {2012},
  doi       = {10.1007/978-3-642-24508-4}
}

@article{MM95,
  author  = {Oscar Moreno and Carlos J. Moreno},
  title   = {Improvements of the {Chevalley--Warning} and the {Ax--Katz} Theorems},
  journal = {American Journal of Mathematics},
  volume  = {117},
  number  = {1},
  pages   = {241--244},
  year    = {1995},
  doi     = {10.2307/2375042}
}

@inproceedings{IK02,
  author    = {Yuval Ishai and Eyal Kushilevitz},
  title     = {Perfect Constant-Round Secure Computation via Perfect Randomizing Polynomials},
  booktitle = {Proceedings of the 29th International Colloquium on Automata, Languages and Programming (ICALP)},
  series    = {Lecture Notes in Computer Science},
  volume    = {2380},
  pages     = {244--256},
  publisher = {Springer},
  year      = {2002},
  doi       = {10.1007/3-540-45465-9_22}
}

@inproceedings{CFIK03,
  author    = {Ronald Cramer and Serge Fehr and Yuval Ishai and Eyal Kushilevitz},
  title     = {Efficient Multi-party Computation over Rings},
  booktitle = {Proceedings of the International Conference on the Theory and Applications of Cryptographic Techniques (EUROCRYPT)},
  series    = {Lecture Notes in Computer Science},
  volume    = {2656},
  pages     = {596--613},
  publisher = {Springer},
  year      = {2003},
  doi       = {10.1007/3-540-39200-9_37}
}

@inproceedings{Kil88,
  author    = {Joe Kilian},
  title     = {Founding Cryptography on Oblivious Transfer},
  booktitle = {Proceedings of the 20th Annual {ACM} Symposium on Theory of Computing (STOC)},
  pages     = {20--31},
  publisher = {ACM},
  year      = {1988},
  doi       = {10.1145/62212.62215}
}

@article{Bar89,
  author    = {David A. Mix Barrington},
  title     = {Bounded-Width Polynomial-Size Branching Programs Recognize Exactly Those Languages in {NC}$^1$},
  journal   = {Journal of Computer and System Sciences},
  volume    = {38},
  number    = {1},
  pages     = {150--164},
  year      = {1989},
  doi       = {10.1016/0022-0000(89)90037-8}
}

@misc{BPP26,
  author    = {Marshall Ball and Vladimir Podolskii and Morgan Prior},
  title     = {Quasipolynomial-size Private Simultaneous Messages, Improved {PIR} and {LDC}},
  year      = {2026},
  note      = {arXiv:2612.15483}
}

@misc{Bha26,
  author    = {Arnab Bhattacharyya},
  title     = {Improved bounds for binary linear 3-query locally decodable codes},
  year      = {2026},
  note      = {Hexagon preprint hexagon:2612.01538}
}

@misc{WanArith26,
  author    = {Runsen Wang},
  title     = {Two-Server Arithmetic {PIR} with Quasi-Polylogarithmic Communication},
  year      = {2026},
  note      = {Hexagon preprint hexagon:2612.01306}
}

@misc{BVL26,
  author    = {Kevin Bogner and Philip {Verduyn Lunel}},
  title     = {Perfect classical conditional disclosure of secrets with polynomial communication and shared randomness},
  year      = {2026},
  note      = {Hexagon preprint hexagon:2612.01087}
}

@misc{Yue26,
  author    = {Henry Yuen},
  title     = {Post on {X}, December 10, 2026},
  year      = {2026},
  howpublished = {\url{https://x.com/henryquantum/status/2131041937868104004}}
}

@misc{AHY26,
  author    = {Josh Alman and Yizhi Huang and Kevin Yeo},
  title     = {$t$-Private, $(t+1)$-Server {PIR} with Subpolynomial Communication},
  year      = {2026},
  note      = {Cryptology ePrint Archive, Paper 2026/3307}
}

@misc{WanDesigns26,
  author    = {Runsen Wang},
  title     = {Superpolynomial Table-Cost Lower Bounds for Boolean {PIR} Designs},
  year      = {2026},
  note      = {Hexagon preprint hexagon:2612.01898}
}

@misc{ZysMulti26,
  author    = {Guy Zyskind},
  title     = {Quasi-Polylogarithmic Multi-Server {PIR} at the Cost of Two},
  year      = {2026},
  note      = {Hexagon preprint hexagon:2612.02062}
}

@misc{ZysDEPIR26,
  author       = {Guy Zyskind},
  title        = {Doubly-Efficient Multi-Server {PIR} with $2^{O((\log\log n)^2)}$ Communication},
  year         = {2026},
  howpublished = {\url{https://github.com/guyz/papers/tree/main/2026/doubly-efficient-pir}},
  note         = {Manuscript, December 14, 2026}
}

\end{document}